\documentclass[11pt,a4paper]{article}
\usepackage[margin=23.8mm,top=22mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,tikz}
\usepackage[hidelinks]{hyperref}
\newcommand{\authorname}{Chunhao Cai}
\author{\authorname}
\newcommand{\paperkeywords}{Schramm--Loewner evolution, stable minimal disks,
 asymptotic Plateau problem, Loewner energy, Weil--Petersson quasicircles,
 response calculus}
\hypersetup{pdfauthor={\authorname},
 pdftitle={Loss and recovery of uniqueness for stable minimal disks spanning SLE equipotentials},
 pdfkeywords={\paperkeywords},
 bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=3}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\HH}{\mathbb H}
\newcommand{\Sf}{\mathcal S}
\newcommand{\proofdestination}[1]{%
  \ifcsname r@#1\endcsname\label{proof.\getrefnumber{#1}}\fi}
\newtheoremstyle{linked}{\topsep}{\topsep}{\itshape}{}{\bfseries}{.}{.5em}{%
  \ifcsname r@proof.#2\endcsname
    \hyperref[proof.#2]{#1~#2}%
  \else #1~#2\fi}
\theoremstyle{linked}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
 \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
 \setlength{\jot}{3pt}%
}
\newcommand{\R}{\mathbb R}
\newcommand{\U}{\mathbb U}
\newcommand{\db}{\bar\partial}
\newcommand{\K}{\mathcal K}
\newcommand{\one}{\mathbf 1}
\newcommand{\Dh}{\widehat D}
\newcommand{\del}{\widehat\delta}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}

\newtheorem{consequence}{Corollary}[thm]

\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{4pt}%
  \begingroup
    \bfseries\@dottedtocline{1}{0em}{2.15em}{#1}{#2}%
  \endgroup\nobreak}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.15em}{3.25em}}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Loss and recovery of uniqueness for\\[3pt]
stable minimal disks spanning SLE equipotentials\par}
\medskip
{\large\authorname\par}
\smallskip
{\small School of Mathematics (Zhuhai), Sun Yat-Sen University, China\par}
{\small\href{mailto:caichh9@mail.sysu.edu.cn}{\texttt{caichh9@mail.sysu.edu.cn}}\par}
\end{center}

\begin{abstract}
Let $n_\kappa(t)$ count properly embedded stable minimal disks in $\HH^3$
spanning the equipotential at logarithmic depth $t$ inside a marked
SLE$_\kappa$ loop. Every Weil--Petersson quasicircle spans finitely many
such disks. The minimum Loewner energy $I_*$ among curves spanning a
degenerate stable disk is the sharp uniqueness threshold. Each minimizer
is smooth and spans a unique stable disk.

As $\kappa\downarrow0$, uniqueness up to depth $t$ and uniqueness at $t$
have critical windows near $I_*/\kappa$ separated by order
$\log(1/\kappa)$. At centered depth $y$, the respective probabilities
converge to $e^{-C_*e^y}$ and $e^{-C_se^y}$. On an expanding interval
between them, the fold count divided by $\log(1/\kappa)$ diverges in
probability while the expected duration of multiplicity vanishes. We
locate the final loss of uniqueness. For fixed $0<\kappa\le4$, $\log\log
n_\kappa(t)\sim t$ almost surely.

We combine two transverse welding variations with divergence identities
for random directions in the closed response calculus to estimate joint
avoidance probabilities.

\end{abstract}

\begingroup
\pdfbookmark[1]{Contents}{contents}
\renewcommand*{\ref}[1]{\getrefnumber{#1}}
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

A circle at infinity in $\HH^3$ spans a single minimal disk, the
totally geodesic plane. Huang, Lowe and Seppi \cite[Theorem~1.5]{HLS}
constructed a quasicircle spanning uncountably many stable minimal
disks. The first interior equipotentials of a Jordan curve are nearly
round after rescaling and span a unique disk. Once a second stable
disk appears, must multiplicity persist?

For a marked SLE loop, uniqueness returns repeatedly with high
probability as the noise tends to zero. On an expanding interval,
a prescribed depth typically has a unique disk. Following the same
loop reveals many births and deaths of stable disks, yet the expected
time spent with several disks tends to zero.

\subsection{The count and the cost of a second disk}\label{model}

Identify the sphere at infinity of $\HH^3$ with the Riemann sphere.
Throughout, spanning surfaces are properly embedded and have no
finite boundary. Disks are homeomorphic to the open unit disk and
are counted as images. For a Jordan curve $\Gamma$ put
\[
 \mathcal D(\Gamma)=\{S:S\text{ is a stable minimal disk},
                         \ \partial_\infty S=\Gamma\}.
\]
For a minimal disk $S$, let $A_S$ denote its second fundamental form.
With $\Delta_S=\operatorname{div}_S\nabla_S$, define the stability
operator and the bottom of its spectrum by
\[
 Q_S=-\Delta_S+2-|A_S|^2,\qquad
 \lambda_0(S)=
 \inf_{\substack{u\in C_c^\infty(S)\\ \|u\|_2=1}}
       \langle Q_Su,u\rangle .
\]
Stability means $\lambda_0(S)\ge0$, with equality in the degenerate
case. By \cite[Theorems 1.1 and 2.6]{HLS},
\[
 \#\mathcal D(\Gamma)\ge1,\qquad
 \#\mathcal D(\Gamma)=1\ \Longleftrightarrow\
 \Gamma\text{ spans a unique properly embedded minimal surface}.
\]

Write $\D$ for the unit disk and $\T$ for its boundary. For
$0<\kappa\le4$ take an SLE$_\kappa$ loop separating $0$ and $\infty$
with the unit conformal radius law of \cite[(B.47)]{RC}.
Let $f$ and $g_{\rm out}$ map $\D$ and its exterior conformally
onto the components containing $0$ and $\infty$, respectively, with
\[
 f(0)=0,\qquad f'(0)=1,\qquad g_{\rm out}(\infty)=\infty .
\]
Choose $\arg g_{\rm out}'(\infty)$ uniformly modulo $2\pi$, independently
of the loop. The marked welding and its law are
\[
 h=g_{\rm out}^{-1}\circ f\ \text{on }\T,\qquad
 \nu_\kappa=\operatorname{Law}(h).
\]
This is $\widetilde\nu_\kappa$ in \cite[Section~1.1 and (B.48)--(B.49)]{RC}.
Write $\Prob_\kappa,\E_\kappa$ for probability and expectation under
the completed law, omitting $\kappa$ when clear.

For $0<r<1$ define
\[
 \Gamma_r=f(r\T),\qquad
 \mathcal D_r=\mathcal D(\Gamma_r),\qquad N(r)=\#\mathcal D_r .
\]
We use the same notation for any univalent $f$ on $\D$ with
$f(0)=0$ and $f'(0)=1$, and record infinite counts as $+\infty$.
In logarithmic depth $t=-\log(1-r)$, define the random count and
the set of depths at which uniqueness fails by
\[
 n_\kappa(t)=N(1-e^{-t}),\qquad
 D_\kappa=\{t>0:n_\kappa(t)\ge2\}.
\]
Write $\kappa D_\kappa=\{\kappa t:t\in D_\kappa\}$ for the set of
rescaled depths of multiplicity. Define the depths of first and
final loss of uniqueness by
\[
 T_\kappa=\inf D_\kappa,\qquad
 U_\kappa=\sup\{t>0:n_\kappa(t)=1\},
 \qquad \inf\varnothing=+\infty .
\]
Measurability follows from Section~\ref{A:meas}. By Sections~\ref{A:score},
\ref{A:tail} and~\ref{G:turns}, almost surely
\[
 0<T_\kappa\le U_\kappa<\infty,\qquad T_\kappa,U_\kappa\in D_\kappa .
\]

For the loop driving function $W$ in capacity time \cite[Section~6]{W}
we use the Loewner energy
\[
 I^L(\Gamma)=
 \begin{cases}
 \tfrac12\displaystyle\int_\R|\dot W(s)|^2\,ds
       &\text{if } W \text{ is locally absolutely continuous},\\
 +\infty &\text{otherwise}.
 \end{cases}
\]
Finite energy characterizes Weil--Petersson quasicircles
\cite[Theorem~8.1]{W}. Small Loewner energy implies uniqueness
\cite[Section~10]{VW24}, by Seppi's small-dilatation criterion
\cite[Theorem~B]{Se}. To locate the threshold, let $\mathcal B$
consist of finite-energy curves spanning at least two stable disks
or a degenerate stable disk. Put
\[
 I_*=\inf_{\Gamma\in\mathcal B} I^L(\Gamma).
\]
Call a curve attaining this infimum a minimizing boundary.
In \eqref{A:sharpvalue}, $\Gamma$ ranges over Jordan curves and $S$
over properly embedded minimal disks with Jordan ideal boundary.

\begin{thm}\label{A:sharp}
The critical energy $I_*$ satisfies
\begin{equation}\label{A:sharpvalue}
 0<I_*=\inf_{\#\mathcal D(\Gamma)\ge2} I^L(\Gamma)
      =\min_{\lambda_0(S)=0} I^L(\partial_\infty S)<\infty .
\end{equation}
Every minimizing boundary is smooth. The only properly embedded
minimal surface it spans is a degenerate stable disk.

For each $\eta>0$ there are $c_\eta,C_\eta>0$ such that, for all
sufficiently small $\kappa$,
\begin{equation}\label{A:sharpbound}
 \Prob_\kappa\!\bigl\{\,
 [I_*+\eta,\infty)\subseteq\kappa D_\kappa
 \subseteq(I_*-\eta,\infty)\,\bigr\}
 \ge 1-C_\eta e^{-c_\eta/\kappa}.
\end{equation}
\end{thm}

Thus $I^L(\Gamma)\le I_*$ guarantees uniqueness, and no larger
constant does. By \eqref{A:sharpbound}, both $\kappa T_\kappa$ and $\kappa U_\kappa$
converge in probability to $I_*$. How far apart are the two depths
before rescaling?

\subsection{Two observations of the same loop}

Uniqueness at depth $t>0$ does not rule out an earlier loss.
By Section~\ref{G:turns}, almost surely $D_\kappa$ is closed in
$(0,\infty)$ and hence
\[
 \{T_\kappa>t\}=\{D_\kappa\cap(0,t]=\varnothing\}
     \ \subseteq\ \{t\notin D_\kappa\}=\{n_\kappa(t)=1\}.
\]

Let $P_*$ be the recentered inner Schwarzian of a minimizing boundary.
For nearby $P$ the loop energy $I(P)$ equals the insertion cost by
\eqref{A:restriction}. Let $\mathcal F(P,z)$ be the reduced mean curvature
at height $z$ along the Jacobi field as in Sections~\ref{geo:gauge}
and~\ref{germ:sec}. Put
\[
 P(w)=\sum_{j\ge2}P_j w^{j-2},\qquad
 X_z(P)=(\partial_z\mathcal F(P,z),\mathcal F(P,z)).
\]
For large $N$ let $L_N$ retain the real coordinates of $P_2,\ldots,P_N$
except for two on which $DX_0(P_*)$ is invertible. For
$n=\operatorname{rank}L_N$ and $x\in\R^n$ take the local minimum
\[
 J(x,z)=\min\{I(P)-I_*:X_z(P)=0,\ L_N(P-P_*)=x\}.
\]

In each box of Section~\ref{law:volume} we minimize over $z$ for first
loss and integrate over $z$ at fixed depth. For $\eta>0$ define the
Lebesgue volumes
\[
 V(\eta)=|\{x:\min_z J(x,z)\le\eta\}|,\qquad
 V_s(\eta)=|\{(x,z):J(x,z)\le\eta\}|.
\]
Sum over a finite cover of the minimizers recentered near a maximum
of the positive Jacobi field. Using each box's dimension $n$, define
$\nu,b,\nu_s,b_s$ by the leading orders as $\eta\downarrow0$,
\[
 \sum\eta^{-n/2}V(\eta)\asymp\eta^{-\nu}\log^b(1/\eta),\qquad
 \sum\eta^{-n/2}V_s(\eta)\asymp\eta^{-\nu_s}\log^{b_s}(1/\eta).
\]
By \eqref{law:power} and
\eqref{snap:power}, $\nu,\nu_s\in\mathbb Q$ and $b,b_s\in\mathbb Z_{\ge0}$.
For $0<\kappa<1$ put $L_\kappa=\log(1/\kappa)$ and
\[
 \begin{aligned}
 t_*(\kappa)&=I_*/\kappa+(2-\nu)L_\kappa-b\log L_\kappa,\\
 t_s(\kappa)&=I_*/\kappa+(2-\nu_s)L_\kappa-b_s\log L_\kappa .
 \end{aligned}
\]
We suppress the argument $\kappa$ in $t_*,t_s$ and write $O_{\Prob}(1)$
for a family bounded in probability as $\kappa\downarrow0$.

\begin{thm}\label{main:windows}
The exponents are independent of the cover, with
$\nu\ge3/2$ and $\nu-1/2\le\nu_s<\nu$.
There are $C_*,C_s>0$ such that for each fixed $y\in\R$, as $\kappa\downarrow0$,
\begin{align*}
 \Prob_\kappa\{T_\kappa>t_*+y\}&\longrightarrow\exp(-C_*e^y),\\
 \Prob_\kappa\{n_\kappa(t_s+y)=1\}&\longrightarrow\exp(-C_se^y),\\
 U_\kappa&=t_s+\log L_\kappa+O_{\Prob}(1).
\end{align*}
\end{thm}

The two depths are therefore separated by
\[
 U_\kappa-T_\kappa=(\nu-\nu_s)L_\kappa+
              (1+b-b_s)\log L_\kappa+O_{\Prob}(1).
\]
How often do stable disks appear and disappear between the two windows?

\subsection{Changes in the number of disks}

For an interval $I\subset(0,1)$ put
\[
 B(I)=\#\{(r,S):r\in I,\ S\in\mathcal D_r,\ \lambda_0(S)=0\}.
\]
A fold is a pair at which the radius has a nondegenerate critical
point on the local curve of minimal disks. Let $B_+(I)$ and $B_-(I)$
count folds at local minima and maxima, respectively.

\begin{thm}\label{G:finite}
Every finite-energy Jordan curve spans finitely many stable disks.
For each \mbox{$0<R<1$} there is a constant $M_R<\infty$ such that
every normalized univalent map $f$ satisfies
\[
 \sup_{0<r\le R}N(r)+B((0,R])\le M_R.
\]
Fix $0<\kappa\le4$. With probability one, every pair counted by $B$
is a fold and the identity
\begin{equation}\label{H:balance}
 N(r)=1+B_+((0,r])-B_-((0,r))
\end{equation}
holds simultaneously for all $0<r<1$.
\end{thm}

Coskunuzer \cite[Section~5.1]{Co04}, \cite[Section~5.3]{Co06} asked
whether a smooth Jordan curve $\Gamma$ at infinity can bound infinitely
many least area planes. Its arclength parametrization in a planar
chart is bi-Lipschitz and belongs to $H^{3/2}$, so $I^L(\Gamma)<\infty$
by \cite[Theorem~1.1]{Bi} and \cite[Theorem~8.1]{W}.

Every complete embedded least area plane spanning $\Gamma$ is proper
\cite{Co09} and stable by the second variation. Thus Theorem~\ref{G:finite}
gives finiteness in this class.

A disk is stable at the fold itself. In \eqref{H:balance} it enters
the count at a local minimum and leaves only after a local maximum.

Choose $R_\kappa\to\infty$ with $R_\kappa=o(L_\kappa)$ and put
\[
 t_-=t_*+R_\kappa,\qquad t_+=t_s-R_\kappa,\qquad
 I_\kappa=(1-e^{-t_-},1-e^{-t_+}).
\]
The corresponding depth interval has length
$t_+-t_-\sim(\nu-\nu_s)L_\kappa$.

\begin{consequence}\label{main:cor}
As $\kappa\downarrow0$,
\begin{align}
 |D_\kappa\cap(0,t_+]|&\longrightarrow0
                \quad\text{in } L^1,\label{exc:time}\\
 L_\kappa^{-1}\min\{B_+(I_\kappa),B_-(I_\kappa)\}
          &\longrightarrow+\infty\quad\text{in probability}.\label{G:bothturns}
\end{align}
\end{consequence}

\subsection{Growth along a single loop}

How fast does the count grow beyond $U_\kappa$?
Fix $0<\kappa\le4$ and put
$B_\kappa(t)=B((0,1-e^{-t}])$.

\begin{thm}\label{H:main}
There are constants $c_\kappa,C>0$, with $C$ independent of $\kappa$,
such that almost surely, for all sufficiently large $t$,
\begin{equation}\label{H:upper}
 \frac{c_\kappa e^t}{1+t}\le\log n_\kappa(t)
 \le\log(1+B_\kappa(t))\le C(1+t)e^t .
\end{equation}
On the same event,
\begin{equation}\label{H:both}
 \lim_{t\to\infty}\frac{\log\log n_\kappa(t)}t
 =\lim_{t\to\infty}\frac{\log\log(1+B_\kappa(t))}t=1 .
\end{equation}
\end{thm}

Huang and Wang \cite[Theorem~1.2]{HW} constructed, for each $k$,
a curve spanning at least $2^k$ minimal surfaces. Here $k$ disjoint
pairs of linked barriers give $2^k$ stable disks throughout an
interval of radii. For the upper bound we exclude folds with small
third variation and count the rest by polynomial approximation.

\paragraph{Method and organization.}
For the $m$ local isotopies of Section~\ref{A:changes} write
\[
 T_i h=h\circ\psi_{i,1},\qquad
 r_i=\frac{d(T_i)_*\nu_\kappa}{d\nu_\kappa}.
\]
Transporting measurable weights $0\le G_i\le1$ gives $U_G$ in \eqref{A:field}.
Let $\del$ be the divergence of Section~\ref{A:score}. Starting from the
horizontal identity \cite[Proposition~4.4, (4.17)]{RC},
Proposition~\ref{A:mix} gives, for bounded measurable $F$,
\[
 \del U_G=\frac1m\sum_i\big[r_i(G_i\circ T_i^{-1})-G_i\big],\qquad
 \E[F\del U_G]=\frac1m\sum_i\E[G_i(F\circ T_i-F)] .
\]
Testing one chart against a product over the others gives
\eqref{block:product} in Section~\ref{ef:windows}.

By \eqref{C:det} the Jacobian of $X_0$ in two directions stays bounded
away from zero as smoothing vanishes. Integration in these directions
contributes $\kappa$ per chart. When $\kappa t\to I_*$ the angular
scale $e^{-t}/\kappa$ gives $\asymp\kappa e^t$ charts. Thus, componentwise,
\[
 \kappa^2 e^{t-I_*/\kappa}
 \sum \kappa^{-n/2}\begin{pmatrix}V(\kappa)\\V_s(\kappa)\end{pmatrix}
 \asymp \begin{pmatrix}e^{t-t_*}\\e^{t-t_s}\end{pmatrix}.
\]

Sections~\ref{A:sec:sharp}, \ref{ef:last}, \ref{G:results}
and~\ref{H:result} conclude the proofs of Theorems~\ref{A:sharp}--\ref{H:main},
respectively. Section~\ref{ef:returns} proves Corollary~\ref{main:cor}.

\section{Response calculus and local insertions}\label{A:opening}

We use the divergence of a random direction to bound the lower tail
of the number of charts whose Schwarzian lies in a prescribed open set.

\subsection{Right variations and the welding law}\label{A:score}

On $\operatorname{Homeo}_+(\T)$ take the evaluation $\sigma$-field
and the law $\nu_\kappa$. Use the measurable normalized pair
$(f,g_{\rm out})$ of \cite[Appendix B.2.2]{RC}, setting both maps
equal to the identity on the exceptional set.

Write $\Sf f$ for the Schwarzian derivative and set
\[
 \Sf f=(f''/f')'-\tfrac12(f''/f')^2,\qquad
 a_\kappa=\tfrac1{12}\big(1+6(\sqrt\kappa/2+2/\sqrt\kappa)^2\big).
\]
Following \cite[(1.13)--(1.14)]{RC}, define $t_n$ by
\[
 A_f(z)=a_\kappa\Sf f(z)+(f'(z)/f(z))^2
       =z^{-2}+\sum_{n\ge1}t_nz^{n-2}.
\]
For a smooth real angular field $v$ with flow $\psi_s^v$, write
\[
 v(x)=\sum_{n\in\mathbb Z} v_ne^{inx}
     =v_0+\sum_{n\ge1}(b_n\cos nx+c_n\sin nx).
\]
Its right derivative and score are
\[
 D_v F(h)=\left.\frac d{ds}F(h\circ\psi_s^v)\right|_{s=0},
 \qquad \rho_v=\sum_{n\ge1}(b_n\Im t_n+c_n\Re t_n).
\]
Adjoin the three infinitesimal disk automorphisms to the horizontal
space of \cite[(1.2)--(1.3)]{RC}. The resulting real Hilbert space
$\widehat H$ has squared norm
\[
 \|v\|_{\widehat H}^2=v_0^2+b_1^2+c_1^2+
           \sum_{|n|\ge2}(|n|^3-|n|)|v_n|^2 .
\]
For smooth real $2\pi$-periodic $p$ and smooth $q:\T\to\R$ put
\[
 J_{p,q}(h)=\int_0^{2\pi}p(x)q(h(e^{ix}))\,\frac{dx}{2\pi}.
\]
For a graph cylinder $F$ define its gradient $\Dh F$ by
\[
 F=\varphi(J_{p_1,q_1},\ldots,J_{p_k,q_k}),\quad
 \varphi\in C_b^\infty(\R^k),\qquad
 \langle \Dh F,v\rangle_{\widehat H}=D_v F .
\]

For a smooth circle isotopy $(\psi_s)_{0\le s\le1}$ starting at
the identity, set $T_sh=h\circ\psi_s$. In angular coordinates put
\[
 w_s=\dot\psi_s\circ\psi_s^{-1},\qquad v_s=\dot\psi_s/\psi_s'.
\]
Changing variables in $J_{p,q}$ gives, uniformly in $h$,
\begin{equation}\label{A:velocities}
 \begin{aligned}
 J_{p,q}\circ T_s&=J_{(p\circ\psi_s^{-1})(\psi_s^{-1})',q},\\
 \partial_s(F\circ T_s)&=(D_{v_s}F)\circ T_s=D_{w_s}(F\circ T_s).
 \end{aligned}
\end{equation}

\begin{lemma}\label{A:modes}
The gradient is closable in $L^2(\nu_\kappa)$. For every graph
cylinder $F$ and smooth real field $v$,
\begin{equation}\label{A:ibp}
 \E D_vF=\E(F\rho_v).
\end{equation}
For each $s\in[0,1]$, the law of $T_sh$ is equivalent to $\nu_\kappa$,
with density
\begin{equation}\label{A:RN}
 r_s(h)=\frac{d(T_s)_*\nu_\kappa}{d\nu_\kappa}(h)
 =\exp\left(\int_0^s\rho_{w_q}(T_q^{-1}h)\,dq\right).
\end{equation}
\end{lemma}

For quasi-invariance under Weil--Petersson changes see
\cite[Corollary~4.12]{FS} for $\kappa<4$ and
\cite[Theorem~1.4]{Fan} for $\kappa\le4$. For densities under analytic
changes and finite Fourier flows see \cite[Corollary~1.3]{BJ} and
\cite[Lemmas~6.8--6.9]{Fan}, respectively.

Starting from \cite[Proposition~4.4]{RC} for $v_0=v_{\pm1}=0$,
Appendix~\ref{A:app-analytical} recovers $0,\pm1$ by commutation
and proves \eqref{A:RN} for smooth isotopies.
Write the closure and its adjoint as
\[
 \Dh:\operatorname{Dom}\Dh\subset L^2(\nu_\kappa)
       \longrightarrow L^2(\nu_\kappa;\widehat H),\qquad
 \del=\Dh^*.
\]
By equivalence and removability, straightening agrees with
reconstruction from $T_sh$ almost surely for each $s$, hence for
$ds\,d\nu_\kappa(h)$-almost every $(s,h)$.

For $u$ univalent on $\D$ and $z\in\D$ put
\[
 \beta_z(w)=\frac{w+z}{1+\bar z w},\qquad
 X_u(z)=(1-|z|^2)^2|\Sf u(z)|=|\Sf(u\circ\beta_z)(0)|.
\]

\begin{lemma}\label{A:schw}
For some absolute $c,C>0$ and all $0<r<1$, $x>0$,
\begin{equation}\label{A:early}
 \sup_{\alpha\in\operatorname{Aut}(\D)}
 \Prob_\kappa\!\left\{\max_{|z|\le r}X_{f\circ\alpha}(z)>x\right\}
 \le \frac{C}{1-r}\, e^{-cx^2/\kappa}.
\end{equation}
\end{lemma}

For $0<s\le r$ and $w\in\D$,
\[
 (1-|w|^2)^2|\Sf(f(s\,\cdot))(w)|
 =s^2\left(\frac{1-|w|^2}{1-s^2|w|^2}\right)^2 X_f(sw)
 \le s^2\max_{|z|\le r}X_f(z).
\]
For a conformal map $u$ onto a Jordan domain, take
$S\in\mathcal D(u(\T))$. By Ahlfors--Weill \cite{AW} and
\cite[Corollaries 1.6--1.7]{HLS}, some absolute $\delta_0>0$ gives
\begin{equation}\label{A:round}
 \|X_u\|_\infty\le\delta_0
 \quad\Longrightarrow\quad
 \mathcal D(u(\T))=\{S\},\qquad
 \|A_S\|_\infty^2\le 2(1/2)^2,\qquad Q_S\ge3/2 .
\end{equation}
Fix $0<r_{\rm in}<1/2$ with $6r_{\rm in}^2<\delta_0$. Since $X_f\le6$,
\[
 0<s\le r_{\rm in}\quad\Longrightarrow\quad
 N(s)=1,\quad B((0,s])=0 .
\]
Thus $T_\kappa\ge-\log(1-r_{\rm in})>0$ for every sample.

\subsection{Disjoint insertions and the divergence estimate}\label{A:changes}

Let $\U=\{w=x+iy:y>0\}$. For $\zeta\in\T$ and $\eps>0$ define
\[
 M_{\zeta,\eps}(w)=\zeta\,\frac{1+i\eps w/2}{1-i\eps w/2}.
\]
A local path is a smooth isotopy of $\R$ from the identity with
common compact support. For a finite family of paths choose
$Q=[-R,R]\times[0,R]$ containing the supports of the extensions below.
For small $\eps$ take $m\asymp\eps^{-1}$ equally spaced centers
$\zeta_j\in\T$ and set
\[
 M_j=M_{\zeta_j,\eps},\qquad F_j=f\circ M_j,\qquad P_j^{\U}=\Sf F_j .
\]
Choose the spacing so that the sets $M_j(Q)$ are disjoint and
avoid $0$. For a local path $\psi$ write
\[
 \psi_{j,s}=M_j\circ\psi_s\circ M_j^{-1},\qquad
 T_{j,s}h=h\circ\psi_{j,s},\qquad
 r_{j,s}=\frac{d(T_{j,s})_*\nu_\kappa}{d\nu_\kappa}.
\]
Put $T_j=T_{j,1}$ and $r_j=r_{j,1}$. For any fixed nonempty
subfamily use $m$ for its size.

Write $\partial=(\partial_x-i\partial_y)/2$,
$\db=(\partial_x+i\partial_y)/2$ and $dA=dx\,dy$.
For $V\in C_c^\infty((-R,R),\R)$ choose a smooth extension $\eta$
supported away from the upper and vertical edges of $Q$. Near $y=0$ take
\[
 \eta(x+iy)=\sum_{k=0}^3\frac{(iy)^k}{k!}V^{(k)}(x),\qquad
 \db\eta(x+iy)=\frac{(iy)^3}{12}V^{(4)}(x).
\]
Extend the velocities $\dot\psi_s\circ\psi_s^{-1}$ in this way to
$\eta_s$ and solve $\dot\Psi_s=\eta_s\circ\Psi_s$, $\Psi_0=\id$.
Then $\Psi_s=\id$ off $Q$ and its Beltrami coefficient
$\mu_{\Psi_s}=\db\Psi_s/\partial\Psi_s$ satisfies
\[
 \partial_s\mu_{\Psi_s}=
 ((\db\eta_s)\circ\Psi_s)
 \frac{\overline{\partial\Psi_s}}{\partial\Psi_s}(1-|\mu_{\Psi_s}|^2).
\]
Since $\Im\eta_s=O(y)$, the flow and its inverse satisfy, near $\R$,
\[
 \Im\Psi_s(x+iy)\asymp y,\qquad
 |\mu_{\Psi_s}(x+iy)|+|\mu_{\Psi_s^{-1}}(x+iy)|\le Cy^3.
\]

For the angular field $v$ induced by $V$ in chart $M_j$,
\begin{equation}\label{A:stress}
 \rho_v=-\frac2\pi\Re\int_{\U}
     \left(a_\kappa\Sf F_j+(F'_j/F_j)^2\right)\db\eta\,dA.
\end{equation}
Indeed $\eta_D\circ M_j=M_j'\eta$ defines an extension vanishing near $0$,
with
$\eta_D(e^{ix})=ie^{ix}v(x)$. Cauchy--Green gives, for $0<q<1$,
\[
 \begin{aligned}
 \int_\D q^2A_f(qz)\db\eta_D(z)\,dA(z)
 &=\frac1{2i}\int_\T q^2A_f(qz)\eta_D(z)\,dz\\
 &=\pi i\Big(v_0+\sum_{n\ge1}q^nt_n v_{-n}\Big).
 \end{aligned}
\]
For $F_{j,q}=f(qM_j)$ the zero $2i/\eps$ lies outside $B(w,y/2)$
when $w=x+iy\in Q\cap\U$. The Schwarzian bound and Koebe's quarter
theorem give
\[
 \sup_{0<q\le1}\big(|\Sf F_{j,q}(w)|+|F'_{j,q}(w)/F_{j,q}(w)|^2\big)
     \le C y^{-2}.
\]
Pull back by $M_j$ and let $q\uparrow1$. Dominated convergence and
$2v_{-n}=b_n+ic_n$ give \eqref{A:stress}. For a fixed finite family
of paths, \eqref{A:RN} yields
\begin{equation}\label{A:bounds}
 \|\rho_v\|_\infty\le C/\kappa,\qquad
 e^{-C/\kappa}\le r_{j,s}\le e^{C/\kappa}\quad(0\le s\le1).
\end{equation}
To measure the effect of the other charts on chart $j$, let
$S_{i,u}$ be the time-$u$ map of a fixed smooth local flow in chart
$i$. Take $X_j=\int_\U P_j^{\U}\db\eta\,dA$ or a Lipschitz function of
finitely many values of $P_j^{\U}$ in the interior of $Q$.

\begin{lemma}\label{A:cross}
For each $j$ and each sufficiently small $u$, almost surely
\begin{gather}
 \sum_{i\ne j}|\log r_j(T_i h)-\log r_j(h)|\le C/\kappa,
 \label{A:diff}\\
 \sum_{i\ne j}|X_j\circ S_{i,u}-X_j|\le C|u|,
 \qquad
 \sum_{i\ne j}|X_j\circ T_i-X_j|\le C.\label{A:flow-diff}
\end{gather}
\end{lemma}

For measurable $0\le G_i\le1$ take versions before completion. With
$v_{i,s}=\dot\psi_{i,s}/\psi'_{i,s}$ and $R_i=r_i(G_i\circ T_i^{-1})$,
define the random direction
\begin{equation}\label{A:field}
 U_G(h)=\frac1m\sum_{i=1}^m\int_0^1
 r_{i,s}(h)G_i(T_{i,s}^{-1}h)v_{i,s}\,ds .
\end{equation}
By \eqref{A:RN} and Fubini, $U_G$ is independent of the versions chosen.

For the tail bound let $G_i$ be a common Lipschitz function of finitely
many values of $P_i^{\U}$ inside $Q$. By \eqref{A:bounds} take $D\ge1$ with
\[
 r_i\le D \quad\text{on }\{G_i\circ T_i^{-1}>0\}
       \quad\text{almost surely for all }i .
\]
The constants below may depend on the path, the evaluations and the
Lipschitz constant.

\begin{prop}\label{A:mix}
For measurable $0\le G_i\le1$, $U_G\in\operatorname{Dom}\del$ and
\begin{equation}\label{A:div}
 \del U_G=\frac1m\sum_{i=1}^m(R_i-G_i).
\end{equation}
For the Lipschitz weights above and $x>0$,
\begin{equation}\label{A:neg}
 \Prob\{\del U_G\le-x\}\le
 \exp\left(-\frac{c m x^2}{(1+\kappa^{-1})D}\right).
\end{equation}
\end{prop}
\begin{proof}
For fixed charts the velocities are continuous in $\widehat H$.
The bounds in \eqref{A:bounds} give $U_G\in L^2(\nu_\kappa;\widehat H)$.
For a graph cylinder $F$, \eqref{A:RN} and \eqref{A:velocities} give
\[
\begin{aligned}
 \E\langle\Dh F,U_G\rangle_{\widehat H}
 &=\frac1m\sum_i\int_0^1 \E[G_i((D_{v_{i,s}}F)\circ T_{i,s})]\,ds\\
 &=\frac1m\sum_i\int_0^1\frac{d}{ds}\E[G_i(F\circ T_{i,s})]\,ds\\
 &=\frac1m\sum_i\E[G_i(F\circ T_i-F)]
  =\E\left[F\frac1m\sum_i(R_i-G_i)\right].
\end{aligned}
\]
The last multiplier is bounded. Passing to the graph closure gives
$U_G\in\operatorname{Dom}\del$ and \eqref{A:div}. For $Y=\del U_G$
and any bounded measurable $F$, change of variables alone gives
\begin{equation}\label{A:test-div}
 \E[F Y]=\frac1m\sum_i\E[G_i(F\circ T_i-F)].
\end{equation}
For the Lipschitz weights, almost surely
\[
 R_j=(r_j\wedge D)(G_j\circ T_j^{-1}),\qquad
 -1\le R_j-G_j\le D,\qquad -1\le Y\le D .
\]
For $i\ne j$ the changes commute. Since $x\mapsto e^x\wedge D$
is $D$-Lipschitz,
\[
 |R_j\circ T_i-R_j|
 \le D\big(|(\log r_j)\circ T_i-\log r_j|
             +|G_j\circ T_i-G_j|\circ T_j^{-1}\big).
\]
By equivalence of laws, \eqref{A:diff} and \eqref{A:flow-diff},
\[
 \sum_{i\ne j}|R_j\circ T_i-R_j|\le CD(1+\kappa^{-1}),\qquad
 \sum_{i\ne j}|G_j\circ T_i-G_j|\le C .
\]
Each diagonal difference is at most $1+D\le2D$. Thus
\[
 \sum_i|Y\circ T_i-Y|
 \le 2D+\frac1m\sum_j\sum_{i\ne j}
      \big(|R_j\circ T_i-R_j|+|G_j\circ T_i-G_j|\big)
 \le C(1+\kappa^{-1})D .
\]
For $\lambda\ge0$ put $M(\lambda)=\E e^{-\lambda Y}$. Test
\eqref{A:test-div} with $F=e^{-\lambda Y}$. Since $G_i\ge0$
and $1-e^{-s}\le s_+$ for real $s$, we get
\[
 M'(\lambda)=\frac1m\sum_i\E\big[
 G_i e^{-\lambda Y}\{1-e^{-\lambda(Y\circ T_i-Y)}\}\big]
 \le \frac{C\lambda(1+\kappa^{-1})D}{m}M(\lambda).
\]
With $\sigma^2=C(1+\kappa^{-1})D/m$, integration and Markov's
inequality give
\[
 \log M(\lambda)\le\tfrac12\sigma^2\lambda^2,\qquad
 \Prob\{Y\le-x\}\le e^{-x^2/\sigma^2}M(x/\sigma^2)
 \le e^{-x^2/(2\sigma^2)},
\]
which proves \eqref{A:neg}.
\end{proof}

\subsection{Schwarzian profiles and insertion costs}\label{A:actionsec}

Let $\K$ be the space of Schwarzians of univalent meromorphic maps
on $\U$, with the compact-open topology. Sending an omitted value
to $\infty$ gives
\[
 \K=\{\Sf F:F:\U\to\C\text{ univalent},\ F(i)=0,\ F'(i)=1\}.
\]
Distortion and Hurwitz's theorem give compactness.

For $P=\Sf F$ use the extensions $\Psi_s$ of Section~\ref{A:changes}
and $\Psi_s^{-1}$ for the inverse changes. Push a Beltrami coefficient
$\mu$ forward by
\[
 (F_*\mu)\circ F=\mu\,F'/\overline{F'},\qquad
 F_*\mu=0\quad\text{off }F(\U).
\]
With $W$ fixing $0,1,\infty$, set
\[
 \beta=F_*\mu_{\Psi_s^{-1}},\qquad
 \db W=\beta\,\partial W,
 \qquad \mathcal A_{\psi_s}P=\Sf(W\circ F\circ\Psi_s).
\]
For a M\"obius map $M$ the solution $\widetilde W$ for $M\circ F$
satisfies $\mu_{\widetilde W\circ M}=\mu_W$, so the action is
independent of normalization. By removability and \eqref{A:RN},
for each fixed $s$,
\[
 P_j^{\U}\circ T_{j,s}=\mathcal A_{\psi_s}P_j^{\U}\quad\text{almost surely}.
\]

Suppose $P_n\to P$ and $s_n\to s$. From any subsequence extract
$F_n\to F$ locally uniformly, with $\Sf F=P$. Define $\beta_n$ using
$(F_n,\Psi_{s_n})$. For a smooth cutoff $\chi_\delta(y)$ vanishing
below $\delta$ and equal to one above $2\delta$, put
\[
 \beta_n^\delta=(F_n)_*(\chi_\delta\mu_{\Psi_{s_n}^{-1}}),
 \qquad \beta^\delta=F_*(\chi_\delta\mu_{\Psi_s^{-1}}).
\]
For fixed $\delta$ the source supports lie in a common compact subset
of $\U$. Thus for some compact $K_\delta\subset F(\U)$ and all large $n$,
\[
 \supp\beta_n^\delta\cup\supp\beta^\delta\subset K_\delta,\qquad
 F_n^{-1}\to F^{-1}\quad\text{in }C^1(K_\delta).
\]
The cubic boundary estimate gives
\[
 \|\beta_n-\beta\|_\infty
 \le C\delta^3+\|\beta_n^\delta-\beta^\delta\|_\infty
 \le C\delta^3+o_{n\to\infty}(1).
\]
Let $\delta\downarrow0$. The normalized solutions converge uniformly
in the spherical metric \cite{AB}. Applying this also to inverse changes,
\[
 \mathcal A_{\psi_{s_n}}P_n\longrightarrow\mathcal A_{\psi_s}P,\qquad
 \mathcal A_{\psi_{s_n}^{-1}}P_n\longrightarrow\mathcal A_{\psi_s^{-1}}P
 \quad\text{in }\K .
\]

For $0<r<1$ use the Cayley map $L_0:\D\to\U$ to define
\[
 L_0(z)=i\,\frac{1+z}{1-z},\qquad
 P_r=\Sf\big(F\circ L_0\circ(r\,\id)\circ L_0^{-1}\big).
\]
For a $C^2$ disk diffeomorphism $\Psi$ conformal on $\T$, the
cutoff error in disk coordinates tends to zero since
\[
 \sup_{|z|>1-2\delta}|\mu_{\Psi^{-1}}(z)|=o(1)
 \qquad(\delta\downarrow0).
\]
Let $\mathcal A^{(1)},\mathcal A^{(2)}$ arise from two such extensions
of the same boundary map. The images of the analytic curve for $P_r$
are quasicircles with the same welding. Uniqueness gives
\[
 \mathcal A^{(1)}P=\lim_{r\uparrow1}\mathcal A^{(1)}P_r
  =\lim_{r\uparrow1}\mathcal A^{(2)}P_r=\mathcal A^{(2)}P .
\]
Right composition of weldings at $P_r$ and the same limit give
\[
 \mathcal A_{\psi}\mathcal A_{\chi}P=\mathcal A_{\chi\circ\psi}P
\]
for boundary changes $\psi,\chi$.

For a test $V$ with extension $\eta$ and angular field $v$ in
chart $j$ as in \eqref{A:stress}, define
\[
 \ell_V(P)=-\frac4\pi\Re\int_\U P\,\db\eta\,dA .
\]
The uniform bound $|P(x+iy)|\le Cy^{-2}$ gives continuity. For two compactly
supported extensions of $V$ with $\db\eta_j=O(y^2)$, Cauchy--Green
and dominated convergence give
\[
 \int_\U P\,\db(\eta_1-\eta_2)\,dA
 =\lim_{r\uparrow1}\int_\U P_r\,\db(\eta_1-\eta_2)\,dA=0 .
\]
For the real velocity $W_s=\dot\psi_s\circ\psi_s^{-1}$ and the
profile $P_\psi=\mathcal A_{\psi_1}0$, put
\[
 H_\psi(P)=\int_0^1\ell_{W_s}(\mathcal A_{\psi_s^{-1}}P)\,ds,
 \qquad J_\psi=H_\psi(P_\psi).
\]
Since $\kappa a_\kappa=2+13\kappa/12+\kappa^2/8$, \eqref{A:stress}
and \eqref{A:RN} give, for each $0<\kappa\le4$, $\nu_\kappa$-almost
surely with error bounds uniform in $\kappa$ and the charts,
\begin{equation}\label{A:action}
 \kappa\rho_v=\ell_V(P_j^{\U})+O(\kappa),\qquad
 \kappa\log r_j=H_\psi(P_j^{\U})+O(\kappa).
\end{equation}
Taking the supremum over all local paths defines the cost
\begin{equation}\label{A:costdef}
 I(P)=\sup_\psi H_\psi(P).
\end{equation}
The continuous $H_\psi$ include zero, so $I\ge0$ is lower semicontinuous.
For closed $\mathcal C\subset\K$ and $d<\inf_{\mathcal C}I$,
uniformly over the centers for small $\eps,\kappa$,
\begin{equation}\label{A:uppercost}
 \Prob_\kappa\{P_j^{\U}\in\mathcal C\}\le C e^{-d/\kappa}.
\end{equation}
Indeed, cover $\mathcal C$ by finitely many sets $\{H_{\psi_l}>d\}$,
$1\le l\le J$. For the corresponding densities $r_{jl}$, \eqref{A:action} gives
\[
 \Prob\{P_j^{\U}\in\mathcal C\}
 \le\sum_{l=1}^J\Prob\{r_{jl}>e^{d/\kappa-C}\}
 \le e^{C-d/\kappa}\sum_{l=1}^J\E r_{jl}=J e^{C-d/\kappa}.
\]

For $P=\Sf F$ and a M\"obius embedding $\alpha:\U\to\U$ set
\[
 E(P)=\begin{cases}
 I^L(\partial F(\U))&\text{if }F(\U)\text{ is a quasidisk on the sphere},\\
 +\infty&\text{otherwise},
 \end{cases}
 \qquad \alpha^*P=(P\circ\alpha)(\alpha')^2 .
\]
M\"obius invariance makes $E(P)$ independent of the representative.
For finite energy, the strict decrease under proper restriction
is the disk or half-plane case of \cite[Corollary~1.5]{VW20} after
M\"obius normalization. We quantify the loss in \eqref{A:columnloss}.

\begin{prop}\label{A:energy}
For every $P\in\K$ the insertion cost satisfies
\begin{equation}\label{A:restriction}
 I(\alpha^*P)\le I(P)=E(P).
\end{equation}
The inequality is strict if $0<I(P)<\infty$ and $\alpha(\U)\ne\U$.
There are local paths $\psi^{(n)}$ such that
\[
 P_{\psi^{(n)}}\longrightarrow P\quad\text{in }\K,\qquad
 J_{\psi^{(n)}}\longrightarrow I(P).
\]
\end{prop}

For comparison, Carfagnini and Wang \cite{CW} study ratios of loop
measures in shrinking neighborhoods at fixed $\kappa$. For the law
obtained by welding two independent normalized quantum boundary
measures, the rate function in \cite[Theorem~1.4]{Hu} includes an
electrical thickness term.

\subsection{Grunsky matrices and the energy identity}\label{A:grunskysec}

In disk coordinates we identify $P$ with $L_0^*P=(P\circ L_0)(L_0')^2$.
Normalize $F$ so that $u=F\circ L_0$ is holomorphic and $u(0)=0$.
The interior Grunsky matrix is
\[
 B_{mn}=-\sqrt{mn}\,[z^m w^n]\log\frac{u(z)-u(w)}{z-w},
 \qquad m,n\ge1 .
\]
Only mixed terms enter, so M\"obius postcomposition preserves $B=B(P)$.
Taking a mixed derivative and then setting $w=z$ gives
\begin{equation}\label{A:grdiag}
 \frac16\Sf u(z)=-\sum_{m,n\ge1}\sqrt{mn}\,B_{mn}z^{m+n-2}.
\end{equation}
Grunsky's inequality gives $\|B\|\le1$ on $\ell^2$. For a contraction $B$
define
\[
 \mathcal E(B)=-12\log\det(1-B^*B)
\]
when $B$ is Hilbert--Schmidt with $\|B\|<1$, and set $\mathcal E(B)=+\infty$
otherwise. For quasidisks, \cite[Corollary~II.2.9 and Theorem~II.3.8]{TT}
and \cite[Theorems 8.1 and H]{W} give $E(P)<\infty$ exactly when
$B$ is Hilbert--Schmidt. In that case, with $S_1$ the universal Liouville action,
\[
 -12\log\det(1-B^*B)=-12\log\det(1-BB^*)=S_1/\pi=I^L(\partial F(\U)).
\]
Hence for every quasidisk,
\begin{equation}\label{A:ttenergy}
 \mathcal E(B(P))=E(P).
\end{equation}

For a smooth orientation-preserving circle diffeomorphism
$h=g_{\rm out}^{-1}\circ u$, take $u(0)=0$, $g_{\rm out}(\infty)=\infty$
and write $B[h]$ for the matrix of $u$. On homogeneous $H^{1/2}$
modulo constants use the basis $e^{inx}/\sqrt{|n|}$, $n\ne0$,
with positive frequencies first. Write
\[
 C_h q=q\circ h,\qquad
 C_h=\begin{pmatrix} a_h&b_h\\ \bar b_h&\bar a_h\end{pmatrix},\qquad
 J_{\pm}=\operatorname{diag}(1,-1).
\]
The double-integral seminorm bounds $C_h$ and $C_{h^{-1}}$.
Invariance of $\int\bar q\,dp$ gives
\[
 C_h^*J_{\pm} C_h=J_{\pm}=C_h J_{\pm} C_h^*,\qquad a_h^*a_h\ge1,\quad a_ha_h^*\ge1 .
\]
Thus $a_h$ is invertible with $\|a_h^{-1}\|\le1$. The image of the
negative frequencies under $C_h$ is the graph of
\begin{equation}\label{A:graphmatrix}
 B[h]=b_h\bar a_h^{-1}
\end{equation}
from negative to positive frequencies, as verified in
Appendix~\ref{A:app-analytical}.

For a local path $\psi$ put
\[
 \phi_s=L_0^{-1}\circ\psi_s\circ L_0,\qquad A=B[\phi_1],\qquad B=B(P).
\]
Write $\|\cdot\|_1$ for the trace norm. Let $h_j,h$ be smooth circle
diffeomorphisms with
\[
 h_j\to h\ \text{in }C^2,\qquad \sup_j\|h_j\|_{C^3}<\infty,\qquad
 \inf_{j,x}h_j'(x)>0.
\]

\begin{lemma}\label{A:increment}
For smooth $h$ the matrix $B[h]$ is trace class, with
$\|B[h]\|<1$ and $\|B[h_j]-B[h]\|_1\to0$.
For every $P\in\K$,
\begin{equation}\label{A:polarH}
 H_\psi(P)=-\mathcal E(A)-24\log|\det(1-A^*B)|.
\end{equation}
If $B=B[h]$ for a smooth welding $h$,
\[
 H_\psi(P)=\mathcal E(B)-\mathcal E(B[h\circ\phi_1^{-1}]).
\]
\end{lemma}

For the determinant identity compare \cite[Theorems~5.4 and~5.16]{AST}
for analytic weldings and \cite[Lemma~6.11]{Fan} for Weil--Petersson
weldings. Formula \eqref{A:polarH} also covers non-Jordan domains.

\begin{proof}[Proof of Proposition~\ref{A:energy}]
\phantomsection\proofdestination{A:energy}The profiles $P_r$ of
Section~\ref{A:actionsec} have smooth weldings and
\[
 B_r=B(P_r)=D_r B D_r,\qquad D_r=\operatorname{diag}(r^n)_{n\ge1}.
\]
Write $s_k$ for singular values. For $0<s<r<1$,
\[
 B_s=D_{s/r}B_rD_{s/r},\qquad s_k(B_s)\le s_k(B_r).
\]
If $B$ is Hilbert--Schmidt,
\[
 \|B_r^*B_r-B^*B\|_1
 \le 2\|B\|_{\rm HS}\|B_r-B\|_{\rm HS}\longrightarrow0 .
\]
The determinants therefore converge, to zero if $\|B\|=1$.
For $B$ outside the Hilbert--Schmidt class,
\[
 \mathcal E(B_r)\ge12\sum_{m,n\ge1}r^{2(m+n)}|B_{mn}|^2\longrightarrow\infty .
\]
In all cases $P_r\to P$ and $\mathcal E(B_r)\uparrow\mathcal E(B)$.
By Lemma~\ref{A:increment}, $H_\psi(P_r)\le\mathcal E(B_r)$, so
\[
 I(P)=\sup_\psi\lim_{r\uparrow1} H_\psi(P_r)
 \le\lim_{r\uparrow1}\mathcal E(B_r)=\mathcal E(B).
\]

For a smooth welding $\phi$ use real projective coordinates centered
at $L_0^{-1}(\infty)$ and its image. For $a>0$,
\[
 \phi(x)=ax+bx^2+O(x^3),\qquad
 \sigma(y)=\frac{y}{a+(b/a)y}
 \quad\Longrightarrow\quad \sigma\circ\phi(x)=x+O(x^3).
\]
The circle M\"obius map $\sigma$ preserves negative frequencies
modulo constants, so \eqref{A:graphmatrix} gives
$B[\sigma\circ\phi]=B[\phi]$. Rename $\sigma\circ\phi$ as $\phi$.

In an angular coordinate centered at $L_0^{-1}(\infty)$ take a
smooth $\chi$ vanishing on
$[-1,1]$ and equal to one off $[-2,2]$. Since $\phi(x)-x=O(x^3)$,
\[
 \phi_\delta(x)=x+\chi(x/\delta)(\phi(x)-x),\quad
 \|\phi_\delta-\phi\|_{C^2}=O(\delta),\quad
 \sup_{\delta\ll1}\|\phi_\delta\|_{C^3}<\infty.
\]
For small $\delta$ these are diffeomorphisms, joined to the identity
in line coordinates by compactly supported linear interpolation.
By Lemma~\ref{A:increment},
\[
 \|B[\phi_\delta]-B[\phi]\|_1\longrightarrow0,\qquad
 \mathcal E(B[\phi_\delta])\longrightarrow\mathcal E(B[\phi]).
\]
Thus \eqref{A:polarH} passes to the limit, and \eqref{A:grdiag}
gives locally uniform convergence of the Schwarzians.

Apply this approximation to the welding with matrix $B_r$.
With $D=D_{\sqrt r}$, cyclicity of the Fredholm
determinant gives
\[
 \det(1-B_r^*B)=\det(1-D^2B^*D^2B)
 =\det(1-DB^*D^2BD)=\det(1-B_{\sqrt r}^*B_{\sqrt r}).
\]
It follows from \eqref{A:polarH} that
\[
 I(P)\ge-\mathcal E(B_r)-24\log|\det(1-B_r^*B)|
 =2\mathcal E(B_{\sqrt r})-\mathcal E(B_r)\ge\mathcal E(B_r).
\]
Letting $r\uparrow1$ gives $I(P)=\mathcal E(B)$. The welding of
$P_\psi$ is $\phi_1$ up to M\"obius normalization, so
$B(P_\psi)=A$ in \eqref{A:polarH}. Thus
\begin{equation}\label{A:exact}
 J_\psi=H_\psi(P_\psi)=-\mathcal E(A)-24\log\det(1-A^*A)
          =\mathcal E(A)=I(P_\psi) .
\end{equation}
For $\varrho_n\uparrow1$ choose the cutoffs so that
\[
 \|B(P_{\psi^{(n)}})-B_{\varrho_n}\|_1+
    |J_{\psi^{(n)}}-\mathcal E(B_{\varrho_n})|\le 1/n .
\]
Now \eqref{A:grdiag} gives $P_{\psi^{(n)}}\to P$, and
$J_{\psi^{(n)}}\to\mathcal E(B)$ even when the limit is infinite.

If $\mathcal E(B)<\infty$, \eqref{A:ttenergy} gives
\[
 \sup_{0<r<1} I^L(u(r\T))=\sup_{0<r<1}\mathcal E(B_r)=\mathcal E(B)<\infty.
\]
By \cite[Proposition 2.9]{RW} and reflection, $u(r\,\cdot)$ has
uniformly quasiconformal extensions. As $r\uparrow1$, three distinct
interior images prevent collapse, so $u$ extends quasiconformally. By \eqref{A:ttenergy},
\[
 I(P)=\mathcal E(B)=E(P)\qquad(P\in\K).
\]

For the restriction bound assume $I(P)<\infty$.
Put $p=L_0^{-1}\circ\alpha\circ L_0$ and let $C$ represent $q\mapsto q\circ p$ modulo
constants in the Dirichlet basis $z^n/\sqrt n$. By change of variables,
\[
 \frac1\pi\int_\D |(q\circ p)'|^2\,dA
   =\frac1\pi\int_{p(\D)} |q'|^2\,dA
   \le\frac1\pi\int_\D |q'|^2\,dA .
\]
Since $\log((p(z)-p(w))/(z-w))$ has no mixed terms, substitution
in finite sums followed by Hilbert--Schmidt approximation gives
\[
 B(\Sf(u\circ p))=CBC^\top,\qquad
 s_k(CBC^\top)\le s_k(CB)\le s_k(B).
\]
This proves \eqref{A:restriction}. Let $g_j$ have Dirichlet coefficient
vector $Be_j$ for the $j$th unit vector $e_j$. Monotonicity of
$-\log(1-x)-x$ on $[0,1)$ gives
\begin{equation}\label{A:columnloss}
 \begin{aligned}
 I(\Sf u)-I(\Sf(u\circ p))
  &\ge 12\big(\|B\|_{\rm HS}^2-\|CB\|_{\rm HS}^2\big)\\
  &=\frac{12}{\pi}\sum_{j\ge1}\int_{\D\setminus p(\D)}
                 |g_j'(w)|^2\,dA(w) .
 \end{aligned}
\end{equation}
If $p(\D)\ne\D$, the omitted set contains an open disk.
For $I(P)>0$ at least one column of $B$ is nonzero, so the
corresponding integral in \eqref{A:columnloss} is positive.
\end{proof}

\subsection{Counting Schwarzian profiles}\label{A:countsec}

The orbit of $P\in\K$ consists of the profiles
$\mathcal A_{\psi_1}P$ as $\psi$ ranges over local paths.

\begin{lemma}\label{H:orbit}
For every $P\in\K$ the closure of its orbit contains zero.
\end{lemma}

For a nonempty open set $\mathcal O\subset\K$ put
\[
 I_{\mathcal O}=\inf_{P\in\mathcal O}I(P).
\]
Fix $d>I_{\mathcal O}$. Choose the spacing in Section~\ref{A:changes}
depending only on $\mathcal O,d$. For any fixed nonempty subfamily
of $m$ charts set
\[
 Z(\mathcal O)=\#\{1\le i\le m:P_i^{\U}\in\mathcal O\}.
\]

\begin{prop}\label{A:many}
There are $c,C,\eps_0>0$ depending only on $\mathcal O,d$ such that
for $0<\kappa\le4$ and $0<\eps<\eps_0$,
\begin{equation}\label{A:allnoise}
 \Prob_\kappa\!\left\{Z(\mathcal O)<cm e^{-d/\kappa}\right\}
 \le C\exp\!\left(-c\kappa m e^{-d/\kappa}\right).
\end{equation}
\end{prop}
\begin{proof}
For a local path $\psi$ put
\[
 c_\psi(P)=H_\psi(\mathcal A_{\psi_1}P),\qquad
 V(P)=\inf_{\psi:\,\mathcal A_{\psi_1}P\in\mathcal O}c_\psi(P).
\]
For smooth weldings Lemma~\ref{A:increment} gives
$c_\psi(P)=I(\mathcal A_{\psi_1}P)-I(P)$. With paths composed
pointwise in time, the right action gives
\[
 \mathcal A_{(\psi\circ\chi)_1}=\mathcal A_{\chi_1}\mathcal A_{\psi_1},
 \qquad c_{\psi\circ\chi}(P)=c_\psi(P)+c_\chi(\mathcal A_{\psi_1}P),
 \qquad c_{\psi^{-1}}(P)=-H_\psi(P).
\]
Apply these identities to the radial profiles $P_r$ of
Section~\ref{A:actionsec}. Continuity of the actions and of $H_\psi$
extends them to every $P\in\K$ as $r\uparrow1$.

By Proposition~\ref{A:energy} and \eqref{A:exact},
\[
 V(0)=\inf_{\psi:\,P_\psi\in\mathcal O}J_\psi=I_{\mathcal O}<\infty .
\]
Choose $\chi$ with $P_\chi\in\mathcal O$. Every orbit meets the
neighborhood $\mathcal A_{\chi_1}^{-1}\mathcal O$ of zero by
Lemma~\ref{H:orbit}. Thus $V$ takes values in $[-\infty,\infty)$ and
\[
 \{V<s\}=\bigcup_\psi
 \left(\mathcal A_{\psi_1}^{-1}\mathcal O\cap\{c_\psi<s\}\right)
\]
is open. By compactness choose $P_0$ with
$0\le V(0)\le V(P_0)=\max_\K V<\infty$.
Inserting $\psi^{-1}$ first gives
\[
 V(P_0)\le -H_\psi(P_0)+V(\mathcal A_{\psi_1}^{-1}P_0)
          \le -H_\psi(P_0)+V(P_0).
\]
Thus $H_\psi(P_0)\le0$ for every $\psi$. By Proposition~\ref{A:energy}
and \eqref{A:grdiag}--\eqref{A:ttenergy},
\[
 0=I(P_0)=\mathcal E(B(P_0))
 \quad\Longrightarrow\quad B(P_0)=0
 \quad\Longrightarrow\quad P_0=0,\qquad \max_\K V=I_{\mathcal O}<d .
\]

The open sets $\mathcal A_{\psi_1}^{-1}\mathcal O\cap\{c_\psi<d\}$
therefore cover $\K$. Point evaluations generate its topology by
compactness. Choose paths $\psi^l$ and Lipschitz cutoffs $\xi_l$ in
finitely many evaluations, $1\le l\le J$, with
\[
 0\le\xi_l\le1,\qquad \sum_l\xi_l\ge1,\qquad
 \supp\xi_l\subset\mathcal A_{\psi^l_1}^{-1}\mathcal O\cap\{c_{\psi^l}<d\}.
\]
Choose $Q$ for all paths and evaluations before fixing the spacing.
Write $T_{il},r_{il}$ for the changes and densities, and put
$G_{il}=\xi_l(P_i^\U)$, $P_{il}=P_i^\U\circ T_{il}^{-1}$.
By equivalence of laws and \eqref{A:action}, for some $C_0\ge0$,
almost surely
\[
 G_{il}\circ T_{il}^{-1}>0
 \quad\Longrightarrow\quad
 \begin{cases}
 P_i^\U=\mathcal A_{\psi^l_1}P_{il}\in\mathcal O,\\
 \kappa\log r_{il}\le H_{\psi^l}(P_i^\U)+C_0\kappa
   =c_{\psi^l}(P_{il})+C_0\kappa<d+C_0\kappa .
 \end{cases}
\]
Apply Proposition~\ref{A:mix} to each path with weights $G_{il}$,
direction $U_l$ and $D=e^{C_0+d/\kappa}$. By \eqref{A:div},
\[
 \frac{JD}{m}Z(\mathcal O)
 \ge\frac1m\sum_{i,l}r_{il}(G_{il}\circ T_{il}^{-1})
 =\frac1m\sum_{i,l}G_{il}+\sum_l\del U_l
 \ge1+\sum_l\del U_l .
\]
Take the minimum $c_1>0$ of the $J$ constants in \eqref{A:neg}. Then
\begin{align*}
 \Prob_\kappa\{Z(\mathcal O)<m/(2JD)\}
 &\le\sum_{l=1}^J\Prob_\kappa\{\del U_l<-1/(2J)\}\\
 &\le J\exp\!\left(-\frac{c_1m}{4J^2(1+\kappa^{-1})D}\right).
\end{align*}
Since $(1+\kappa^{-1})^{-1}\ge\kappa/5$, this gives \eqref{A:allnoise} with
\[
 C=J,\qquad c=e^{-C_0}\min\left\{\frac1{2J},\frac{c_1}{20J^2}\right\}.
 \qedhere
\]
\end{proof}

\section{Minimal disks and critical boundaries}\label{A:geom}

We enclose two stable disks from opposite sides. If the enclosing
surfaces coalesce, their normalized separation yields a bounded
Jacobi field. Perturbing a degenerate disk then recovers persistent
multiplicity at nearby energies.

\subsection{Counting disks and linked barriers}\label{A:meas}

In the closed ball model let $\overline S$ denote the
closure of a disk $S$ and $d_H$ the Hausdorff distance.
Suppose smooth Jordan curves $\Gamma_j$ converge in $C^2$ to a
smooth Jordan curve $\Gamma$.

\begin{lemma}\label{A:collar}
Every sequence $S_j\in\mathcal D(\Gamma_j)$ has a subsequence
converging to some $S\in\mathcal D(\Gamma)$ with
\[
 S_j\longrightarrow S\quad\text{smoothly with multiplicity one on compact sets},
 \qquad d_H(\overline S_j,\overline S)\longrightarrow0 .
\]
\end{lemma}

The normalized univalent maps form a compact metric space for
local uniform convergence by distortion and Hurwitz's theorem.
For $r(t)=1-e^{-t}$ and $t>0$, Cauchy's formula gives
\[
 f_j\to f,\quad t_j\to t
 \quad\Longrightarrow\quad
 f_j(r(t_j)\,\cdot)\to f(r(t)\,\cdot)\quad\text{in }C^2(\T).
\]
For integers $k,\ell\ge1$ put
\[
 C_{k,\ell}=\bigl\{(f,t):\ \exists\,S_1,\ldots,S_k\in\mathcal D_{r(t)},
 \quad d_H(\overline S_i,\overline S_j)\ge 1/\ell\quad(i<j)\bigr\}.
\]
Lemma~\ref{A:collar} gives closedness of $C_{k,\ell}$ in the product
with $(0,\infty)$. Hence
\[
 \{(f,t):N(r(t))\ge k\}=\bigcup_{\ell\ge1}C_{k,\ell}.
\]
Let $\pi_f$ project onto the map coordinate. For $b>0$ the events
in map space satisfy
\[
\begin{aligned}
 \{T_\kappa<b\}
 &=\bigcup_{\ell,m\ge1}\pi_f
     \big(C_{2,\ell}\cap\{1/m\le t\le b-1/m\}\big),\\
 \{U_\kappa>b\}
 &=\pi_f\{(f,t):t>b,\ N(r(t))=1\}.
\end{aligned}
\]
The first set is $\sigma$-compact. Projection gives analyticity of
the second, the failures of the inclusions in \eqref{A:sharpbound}
and the event in \eqref{A:growth}. Universal measurability gives
measurable pullbacks under $h\mapsto f$ for the completed law.

For unit circles centered at $(\pm c,0)$ the spanning planes $P_\pm$ satisfy
\[
 d(P_+,P_-)=\operatorname{arcosh}(2c^2-1)
           =2\operatorname{arcosh}c\longrightarrow0\qquad(c\downarrow1).
\]
We use the linked barriers of \cite[Lemma~3.12]{HW} and
\cite[Section~5]{HLS}. By \cite[Theorem~5.3]{HLS} we may choose
$1<c<2$ so that the circles span a rotational minimal catenoid.
Let $A$ consist of the two closed unit disks and the polygonal arc
with vertices
\[
 (-c,0),\ (-4,0),\ (-4,9),\ (0,9),\ (0,3),\ (c,3),\ (c,0).
\]
Define $B$ in the same way with centers $(\pm c,6)$ and vertices
\[
 (-c,6),\ (-c,2),\ (0,2),\ (0,-3),\ (4,-3),\ (4,6),\ (c,6).
\]
The sets are disjoint and admit arbitrarily small closed disk
neighborhoods with smooth boundary.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.36,line cap=round,line join=round]
\def\cc{1.31}
\foreach \x in {-\cc,\cc}{
  \draw[fill=black!12,thick] (\x,0) circle(1);
  \draw[fill=white,thick] (\x,6) circle(1);}
\draw[very thick] (-\cc,0)--(-4,0)--(-4,9)--(0,9)--(0,3)--(\cc,3)--(\cc,0);
\draw[very thick] (-\cc,6)--(-\cc,2)--(0,2)--(0,-3)--(4,-3)--(4,6)--(\cc,6);
\draw[densely dashed] (-\cc,0)--(\cc,0) (-\cc,6)--(\cc,6);
\draw[white,line width=3.5pt] (-.29,0)--(.29,0) (-.29,6)--(.29,6);
\draw[thick] (-.29,0)--(.29,0) (-.29,6)--(.29,6);
\node[left] at (-4,5) {$A$};
\node[right] at (4,1) {$B$};
\end{tikzpicture}
\caption{Two connected sets on the ideal sphere. The gaps are enlarged.
At each crossing the horizontal axis passes above the vertical
closing arc in the upper half-space model.}
\label{A:fig}
\end{figure}

Let $(A_i,B_i)$, $1\le i\le k$, be M\"obius copies of $(A,B)$,
each contained in a different member of a family of pairwise
disjoint closed round disks.

\begin{lemma}\label{A:mult}
If a smooth Jordan curve $\Gamma$ separates $A_i$ from $B_i$ for
every $i$, then
\[
 \#\mathcal D(\Gamma)\ge 2^k .
\]
\end{lemma}

Each catenoid bounds a solid containing its axis. Choosing one
solid per pair gives a spanning disk, and the linking in
Figure~\ref{A:fig} distinguishes the $2^k$ choices.

\subsection{Finite-energy disks and their deformations}\label{A:sec:centering}\label{A:deform}

Identify disk and half-plane profiles via $L_0$ of
Section~\ref{A:actionsec}. Use the metric, distance and ends
\[
 h_\D=\frac{4|dz|^2}{(1-|z|^2)^2},\qquad
 d_\D=d_{h_\D},\qquad E_R=\{z\in\D:d_\D(0,z)>R\}.
\]
Curves converge uniformly in spherical distance $d_{\rm sph}$ after
parametrization. Uniform quasicircles have bounded quasicircle constants.
For M\"obius maps $M_j$ a subsequential limit of $M_j\Lambda_j$
is \emph{noncollapsed} if along the subsequence there are
$a_{j,1},a_{j,2},a_{j,3}\in M_j\Lambda_j$ with
\[
 \inf_j\min_{k<l} d_{\rm sph}(a_{j,k},a_{j,l})>0 .
\]
Let $\iota:\D\to\HH^3$ be the isometric plane embedding fixing
$\T$ at infinity. For univalent meromorphic $u$ on $\D$ let $m_z$
be the M\"obius map matching its two-jet at $z$. Using isometric
extensions of M\"obius maps $M$ and $\alpha\in\operatorname{Aut}(\D)$, put
\[
 p_u(z)=m_z(\iota(z)),\qquad
 p_{M\circ u\circ\alpha}=M\circ p_u\circ\alpha .
\]

Let $u_j$ be univalent on neighborhoods of $\overline\D$. Suppose
there is $A_0<\infty$ such that for every subsequence and every
choice $\alpha_k\in\operatorname{Aut}(\D)$,
\[
 \Sf(u_{j_k}\circ\alpha_k)\longrightarrow P\ \text{locally uniformly}
 \quad\Longrightarrow\quad I(P)\le A_0 .
\]

\begin{lemma}\label{A:allcenters}
The curves $u_j(\T)$ are uniform quasicircles and every noncollapsed
limit $\Lambda$ satisfies $I^L(\Lambda)\le A_0$. For some $a\ge1$ and
$b\ge0$, uniformly in $j$ and $x,y\in\D$,
\[
 a^{-1}d_\D(x,y)-b\le d(p_{u_j}(x),p_{u_j}(y))
                       \le a\,d_\D(x,y)+b .
\]
\end{lemma}

Write $C(\Lambda)$ for the hyperbolic convex hull of $\Lambda$.
For compact $K\subset\HH^3$, the Klein ball model gives
\[
 C(\Lambda_j)\cap K\ne\varnothing
 \quad\Longrightarrow\quad
 \operatorname{diam}_{\rm sph}\Lambda_j\ge c(K)>0 .
\]
Connectedness gives a triple separated by $c(K)/2$. For uniform
quasicircles, quasiconformal compactness now gives a noncollapsed limit.

For a minimal disk $S$ spanning a finite-energy curve $\Gamma$, write
$O_D(S)$ for the region facing side $D$. Distances to surfaces are ambient.

\begin{lemma}\label{A:end}
The disk $S$ has a uniform normal tube and compactifies to an embedded
closed disk. It separates the ideal sides, with
$\partial_\infty\overline{O_D(S)}=\overline D$. For every $k\ge0$,
\[
 \int_S |A_S|^2\,dA<\infty,\qquad
 |\nabla^k A_S(x)|\longrightarrow0\quad (x\to\infty\text{ in }S).
\]
The convex hull satisfies
\begin{equation}\label{A:eq:thin-hull}
 d(x,S)\longrightarrow0\quad (x\to\infty\text{ in }C(\Gamma)).
\end{equation}
\end{lemma}

Write $L_S=-Q_S=\Delta_S+|A_S|^2-2$. A Jacobi field solves $L_Sv=0$.
In the next lemma $S$ is stable and kernels are real. Strict stability
means $\lambda_0(S)>0$.

\begin{lemma}\label{A:spectral}
If $\lambda_0(S)=0$, there is a positive $\phi\in H^4(S)$ with
$\|\phi\|_2=1$ and
\[
 \ker_{L^\infty}Q_S=\ker_{L^2}Q_S=\R\phi,\qquad
 \inf\operatorname{spec}(Q_S|_{\phi^\perp})>0 .
\]
If $\lambda_0(S)>0$, the bounded kernel vanishes and there is a
smooth function $w$ with bounded derivatives of every order such that
\[
 w\ge1,\qquad Q_S w=2,\qquad w(x)\longrightarrow1
                    \quad(x\to\infty\text{ in }S).
\]
\end{lemma}

To control the ideal boundary under deformation, we estimate the ends.
Let $F_j:\D\to\HH^3$ be conformal immersions converging in
$C^\infty_{\rm loc}$ to a proper embedding $F_0$ with Jordan ideal
boundary $\Gamma^{(0)}$. For the induced metrics $I_j$ and their
Gaussian curvatures $K_{I_j}$ assume
\[
 C^{-1}h_\D\le I_j\le Ch_\D,\qquad K_{I_j}\le-1/2\qquad(j\ge0).
\]
Assume all $F_j$ are minimal outside a fixed compact set and their
absolute principal curvatures $\lambda_j$ there satisfy
\[
 \lim_{R\to\infty}\sup_{j\ge0}
 \left(\|\lambda_j\|_{L^\infty(E_R)}
       +\|\lambda_j\|_{L^2(E_R,dA_{h_\D})}\right)=0 .
\]
Denote the ball compactification by $\overline{\HH^3}$ and write
$\gamma_j=F_j|_\T$, $\Gamma^{(j)}=\gamma_j(\T)$ when the trace exists.

\begin{lemma}\label{A:gauss-tail}
For $j=0$ and all sufficiently large $j$, $F_j$ extends to an embedding
of $\overline\D$ into $\overline{\HH^3}$. As $j\to\infty$,
\[
 F_j\longrightarrow F_0\quad\text{uniformly on }\overline\D,
 \qquad I^L(\Gamma^{(j)})\longrightarrow I^L(\Gamma^{(0)})<\infty .
\]
\end{lemma}

Now let $S$ be a degenerate stable disk with finite-energy boundary
$\Gamma$ and induced metric $g$. Use the positive unit field $\phi$
of Lemma~\ref{A:spectral} and choose $\chi$ with
\[
 0\le\chi\in C_c^\infty(S),\qquad
 \int_S\chi\phi\,dA_g=1 .
\]
For a deformation $S_{s,\tau}$ with $(s,\tau)$ near $(0,0)$ write
$C_{s,\tau}=\partial_\infty S_{s,\tau}$ and pull its fundamental
forms $g_{s,\tau},A_{s,\tau}$ back to $S$.

\begin{lemma}\label{B:t:family}
There is a family of properly embedded disks through $S_{0,0}=S$ with
\[
 \operatorname{tr}_{g_{s,\tau}}A_{s,\tau}=\tau\chi,\qquad
 (C_{s,\tau},I^L(C_{s,\tau}))\longrightarrow(\Gamma,I^L(\Gamma))
 \quad\text{as }(s,\tau)\to0 .
\]
The map $(s,\tau)\mapsto(g_{s,\tau}-g,A_{s,\tau}-A_S)$ is analytic
into $H^4(S)\times H^2(S)$. On $\tau=0$ there are analytic functions
$s\mapsto(u_s,\sigma_s)\in H^4(S)\times\R$ with
\[
 g_{s,0}=e^{2u_s}g,\quad A_{s,0}=\sigma_s A_S,\qquad
 (u_0,\sigma_0)=(0,1),\quad(\dot u_0,\dot\sigma_0)=(-\phi,0).
\]
\end{lemma}

For the corresponding bifurcation on closed surfaces see
\cite[Section~4]{HLT}. On the branch $\tau=0$ compare stability
forms in the fixed measure $dA_g$. Put $\lambda^2=|A_S|^2/2$.

\begin{prop}\label{A:destab}
For all sufficiently small $s>0$ the minimal disk $S_{s,0}$ satisfies
\[
 \lambda_0(S_{s,0})<0 .
\]
\end{prop}
\begin{proof}
By conformal invariance the Dirichlet term is unchanged. The
potential satisfies
\[
 \begin{aligned}
 V_s&=2(e^{2u_s}-\sigma_s^2\lambda^2 e^{-2u_s})\\
    &=2(1-\lambda^2)-4s(1+\lambda^2)\phi+O_{L^\infty}(s^2)
 \end{aligned}
\]
by Lemma~\ref{B:t:family} and Sobolev embedding. Boundedness of $V_s$
permits the test $\phi$ by $H^1$ approximation. Using $Q_S\phi=0$
and $\|\phi\|_2=1$ gives
\[
 \lambda_0(S_{s,0})\le
 \frac{\int_S(V_s-V_0)\phi^2\,dA_g}{\int_S e^{2u_s}\phi^2\,dA_g}
 =-4s\int_S(1+\lambda^2)\phi^3\,dA_g+O(s^2)<0 .
 \qedhere
\]
\end{proof}

\subsection{Limits and persistence of multiplicity}\label{A:limitsec}\label{A:persistsec}

To obtain a common local area bound, enclose each side by an
outward minimizing region. In perimeter comparisons identify regions
up to null sets, using open representatives for smooth boundaries.
With $P(E;V)$ denoting perimeter, outward minimization means
\[
 E\subset F,\quad F\setminus E\Subset V\Subset\HH^3
 \quad\Longrightarrow\quad P(E;V)\le P(F;V)
\]
for every open $V$ and locally finite perimeter competitor $F$.

On side $D$ of a Jordan curve $\Lambda$ use open geodesic
half-spaces with closed ideal disk in $D$. Take a closed region $K$
locally a finite union of smooth closed regions $K_i$. For their
trace mean curvature vectors $\mathbf H_i$ and outward normals
$\nu_i$, require
\[
 \partial_\infty K\subset\overline D,\qquad
 \langle \mathbf H_i,\nu_i\rangle\ge0 .
\]

\begin{lemma}\label{A:lem:enclosure}
There is an outward minimizing region $E\supset K$ up to null sets
with smooth properly embedded stable minimal boundary. It contains
every half-space on side $D$, and $\overline E$ misses every half-space
on the other side. Moreover
\[
 \partial E\subset C(\Lambda),\qquad
 \partial_\infty(\partial E)=\Lambda ,
\]
and for every hyperbolic ball
\begin{equation}\label{A:eq:envelope-area}
 \Area(\partial E\cap B_R(p))\le\Area(\partial B_R(p)).
\end{equation}
\end{lemma}

For finite-energy limits we need the ideal boundary of each component.

\begin{lemma}\label{A:component}
If $\Lambda$ has finite energy, each component of a properly embedded
stable minimal surface in $C(\Lambda)$ without finite boundary has
ideal boundary $\Lambda$.
\end{lemma}

On a two-sided minimal surface $\Sigma$ use $Q_\Sigma=-L_\Sigma$
as for disks. For unit normal $\nu$ and shape operator
$A^\sharp X=-\nabla_X\nu$, a small normal graph of height $v$ has metric
\[
 M_v=\cosh v\,\id-\sinh v\,A^\sharp,\qquad
 g_v=g_\Sigma(M_v\cdot,M_v\cdot)+dv\otimes dv .
\]
Orient the graph toward increasing height. Its area density $J$
relative to $dA_\Sigma$ and signed trace mean curvature $\mathcal H$
satisfy, with $\xi=\nabla v$,
\begin{equation}\label{A:graph-curvature}
 \begin{aligned}
 J(v,\xi)&=\det M_v\sqrt{1+|M_v^{-1}\xi|^2},\\
 (\det M_v)\mathcal H(v)&=
    \operatorname{div}_\Sigma J_\xi(v,\nabla v)-J_v(v,\nabla v).
 \end{aligned}
\end{equation}
Indeed a height variation $a$ has normal speed $a\det M_v/J$.
Since $\operatorname{tr} A^\sharp=0$,
\[
 \det M_v=1+(1-|A_\Sigma|^2/2)\sinh^2 v,\qquad
 D\mathcal H(0)=\Delta_\Sigma+|A_\Sigma|^2-2=L_\Sigma .
\]

Let $\Lambda_j$ be smooth uniform quasicircles with
$\#\mathcal D(\Lambda_j)\ge2$. Suppose every noncollapsed
M\"obius limit has finite energy. Recall the class $\mathcal B$
from Section~\ref{sec:intro}.

\begin{prop}\label{A:prop:critical-limit}
Some noncollapsed M\"obius limit of $(\Lambda_j)$ belongs to $\mathcal B$.
\end{prop}
\begin{proof}
Suppose otherwise. By \cite[Theorems~1.1 and~2.6]{HLS} each such
limit spans a unique minimal surface, a strictly stable disk.

For each $j$ choose two distinct stable disks spanning $\Lambda_j$.
Let $O_1,O_2$ be their regions facing the same ideal side.
By Lemmas~\ref{A:end} and~\ref{A:lem:enclosure} choose $E_j^+$ enclosing
$\overline O_1\cup\overline O_2$ and $E_j^-$ enclosing the analogous
union on the opposite side. Up to null sets,
\[
 (E_j^-)^c\subset O_i\subset E_j^+\quad(i=1,2),\qquad
 S_j^\pm:=\partial E_j^\pm .
\]
Counting crossings from a prescribed half-space along transverse paths gives
\[
 S_j^+=S_j^-\quad\Longrightarrow\quad E_j^+=(E_j^-)^c
 \quad\Longrightarrow\quad O_1=O_2
\]
up to null sets, contradicting distinctness.

After any recentering with $C(\Lambda_j)$ meeting a fixed compact
set, extract a noncollapsed limit $\Lambda$. Uniform convergence
preserves the side of each fixed closed ideal disk disjoint from
$\Lambda$ once the sides are consistently labeled.
By \eqref{A:eq:envelope-area} and \cite[Corollary~2.5]{HLS},
\[
 \Area(S_j^\pm\cap B_R(p))\le\Area(\partial B_R(p)),\qquad
 \sup_{S_j^\pm}|A_{S_j^\pm}|\le C .
\]
These bounds control local graph radii, derivatives and the sheet
count. By compactness and convergence of the closed convex hulls
in the Klein ball,
\[
 S_j^\pm\longrightarrow S^\pm\subset C(\Lambda)
 \quad\text{smoothly on compact sets, possibly with multiplicity}.
\]
Both limits meet a fixed path between opposite half-spaces.
Crossings would persist and ordered tangent sheets coincide by the
maximum principle. Each component $\Sigma$ is proper by local
finiteness and two-sided by mod-two intersection with loops.

Lift $\zeta\in C_c^\infty(\Sigma)$ to one ordered sheet over a
larger compact subsurface. The lifts $\zeta_j$ satisfy
\[
 \langle Q_\Sigma\zeta,\zeta\rangle
 =\lim_j\langle Q_{S_j^\pm}\zeta_j,\zeta_j\rangle\ge0 .
\]
Lemma~\ref{A:component} and uniqueness now give
\[
 \partial_\infty\Sigma=\Lambda
 \quad\text{for each component }\Sigma,\qquad S^+=S^-=S
\]
with $S$ the unique limiting disk.

Join the ends of a short transverse segment $\eta$ through $S$ to
opposite half-spaces by compact paths off $S$. They eventually miss
all sheets, so
\[
 \#(\eta\cap S_j^\pm)\equiv1\pmod 2.
\]
With at least three sheets, some consecutive graphs $u_j^l<u_j^{l+1}$
over a small closed disk $U\Subset S$ bound a gap $W_j$ outside
$E=E_j^\pm$. For a fixed ball $V$ with $W_j\Subset V$, outward
minimization gives
\[
 \begin{aligned}
 0&\le P(E\cup W_j;V)-P(E;V)\\
 &\le -2\Area(U)+o(1)+C\,\operatorname{length}(\partial U)
       \sup_U |u_j^{l+1}-u_j^l|\longrightarrow-2\Area(U)<0 .
 \end{aligned}
\]
Thus both limits have multiplicity one.

Write $\operatorname{inj}^{\perp}$ for the normal injectivity radius.
Recentering anywhere on $S_j^\pm$ gives, for some $\rho>0$ and large $j$,
\[
 \operatorname{inj}^{\perp}(S_j^+)\ge \rho,\qquad
 \sup_{x\in S_j^-}d(x,S_j^+)=o(1).
\]
Curvature excludes nearby focal points. Intersecting short normals
contradict single-sheet convergence. Recenter on $S_j^-$ for the
second bound.

In the $\rho/2$ tube normal height equals signed distance. A missing
or repeated fiber contradicts local graph convergence upon recentering
at its foot. In fixed-radius intrinsic charts this gives
\[
 S_j^-=\operatorname{graph}_{S_j^+}u_j,\qquad
 \|u_j\|_{C^k}\longrightarrow0\quad(k\ge0).
\]

Put $m_j=\|u_j\|_\infty>0$, $v_j=u_j/m_j$. Recenter at $o$ with
$|v_j(o)|\ge1/2$ and again denote the limit disk by $S$.
For the signed trace mean curvature $\mathcal H_j$ over $S_j^+$,
\[
 \left(\int_0^1D\mathcal H_j(\theta u_j)\,d\theta\right)v_j
 =\frac{\mathcal H_j(u_j)-\mathcal H_j(0)}{m_j}=0,\qquad
 \|v_j\|_\infty=1 .
\]
The coefficients converge smoothly on compact sets to those of $L_S$.
Interior estimates on an exhaustion give a subsequential limit $v$ with
\[
 L_Sv=0,\qquad \tfrac12\le |v(o)|\le\|v\|_\infty\le1 .
\]
This contradicts strict stability by Lemma~\ref{A:spectral}.
\end{proof}

We now use enclosures to preserve multiplicity under perturbation.
Call a Jordan curve \emph{robust} if all sufficiently close Jordan
curves span at least two stable disks.

\begin{prop}\label{A:prop:recovery}
A finite-energy curve $\Lambda$ is robust if it spans an unstable
minimal disk or two distinct strictly stable minimal disks.
\end{prop}
\begin{proof}
It suffices to construct obstacles $K_D$ as in
Lemma~\ref{A:lem:enclosure} with $\partial_\infty K_D\Subset D$
whose interiors join a common ball to half-spaces on their respective
sides.

Winding numbers keep the traces on opposite sides of nearby
$\widetilde\Lambda$. For the enclosure $E$ and a compact transverse
path $\eta$ joining opposite half-spaces,
\[
 \operatorname{int}K_D\subset E,\qquad \#(\eta\cap\partial E)\equiv1\pmod2 .
\]
The inclusion follows from positive exterior density at $\partial E$.
By Jordan--Brouwer separation some component $\Sigma$ separates the
endpoints, hence the ideal sides by chains of overlapping half-spaces.
Moreover,
\[
 \Sigma\subset C(\widetilde\Lambda),\qquad
 \partial_\infty\Sigma=\widetilde\Lambda ,
\]
since a missing ideal point would allow a path between opposite
half-spaces near that point.

Interior paths put the common ball on the assigned side of each
separating component. Coincidence would put it on both sides.
Thus by \cite[Theorems~1.1 and~2.6]{HLS},
\[
 \#\mathcal D(\widetilde\Lambda)\ge2 .
\]

To build the obstacles, deform $\overline{O_D(S)}$ on each chosen disk
$S$ to a closed region $G_D$. Use the outward normal.
For $h$ bounded through order two, Lemma~\ref{A:end} and
\eqref{A:graph-curvature} give
\[
 \mathcal H(th)=tL_Sh+O(t^2)\quad\text{uniformly on }S .
\]
For some $c>0$ and compact $K_0\subset S$ we seek
\[
 L_Sh\ge c\quad\text{on }S,\qquad h\le-c\quad\text{on }S\setminus K_0.
\]

Put $V=|A_S|^2-2$. In the unstable case choose a connected smooth
$\Omega\Subset S$ containing $\{V\ge-1\}$ and the support of a
negative test for $Q_S$. Its first Dirichlet eigenpair satisfies
\[
 Q_S\psi=-\mu\psi,\qquad \mu>0,\qquad\psi>0\ \text{in }\Omega .
\]
For $\delta>0$ take a smooth convex $\chi_\delta$ vanishing near
and below zero, with $0\le\chi_\delta'\le1$ and $\chi_\delta'=1$
above $\delta$. Extend $\chi_\delta(\psi)$ by zero. On $\Omega$,
\[
 L_S\chi_\delta(\psi)=\chi_\delta'(\psi)\mu\psi+
 \chi_\delta''(\psi)|\nabla\psi|^2+V\big(\chi_\delta(\psi)-\psi\chi_\delta'(\psi)\big).
\]
Instability implies $\sup V>0$, so $K_1=\{V\ge-1\}\Subset\Omega$
is nonempty. Since $-\delta\le\chi_\delta(r)-r\chi_\delta'(r)\le0$
for $r\ge0$, choose $\delta<\min_{K_1}\psi$ so small that
\[
 a=\mu\min_{K_1}\psi-\delta\|V\|_\infty>0,\qquad
 L_S\chi_\delta(\psi)\ge a\one_{K_1}.
\]
Put $h=\chi_\delta(\psi)-\eps$ and $K_0=K_1\cup\supp\chi_\delta(\psi)$.
Since $V<-1$ off $K_1$, for sufficiently small $\eps>0$,
\[
 L_Sh\ge\min\{a-\eps\|V\|_\infty,\eps\}>0,\qquad
 \min_{K_1}h>0,\qquad h=-\eps\quad\text{off }K_0 .
\]
Moving both sides by $th$ along their respective outward normals
gives an open overlap for small $t>0$.

For distinct strictly stable disks, the regions facing the same
side differ on an open set. Thus opposite sides can be chosen with
open overlap. By Lemma~\ref{A:spectral}, on each disk take
\[
 h=-w\le-1,\qquad L_Sh=Q_Sw=2 .
\]
Small inward displacements preserve a ball of overlap.

Off a compact set $G_D$ remains on its original side with
$d(x,S)\ge ct$ by the height bound and the fixed tube radius.
By \eqref{A:eq:thin-hull} choose a large closed ball $B$ around
the overlap ball with
\[
 G_D\cap\partial B\cap C(\Lambda)=\varnothing
 \qquad\text{for both sides }D.
\]
In the Klein ball, strict separation from the closed convex hull
gives a finite cover of $G_D\cap\partial B$ by open half-spaces
$H_i$. Each misses $S$ and meets $O_D(S)$, hence has closed ideal
disk in $D$. Put
\[
 K_D=(G_D\cap B)\ \cup\ \bigcup_i\overline H_i .
\]
The cover removes the cut, preserving the local curvature condition,
and $\partial_\infty K_D=\bigcup_i\partial_\infty H_i\Subset D$.
The tube isotopy preserves connectedness and unboundedness of
$\operatorname{int}G_D$. A path from the common ball first exits
$B$ inside some $H_i$, as required.
\end{proof}

\subsection{Minimizing boundaries and their disks}\label{A:minsec}

We compare robustness and degeneracy. As in \eqref{A:sharpvalue},
$S$ ranges over minimal disks with Jordan ideal boundary.

\begin{prop}\label{A:min}
The critical energy satisfies
\begin{equation}\label{A:variational}
 0<I_*=\inf_{\Gamma\ {\rm robust}}I^L(\Gamma)
       =\min_{\lambda_0(S)=0} I^L(\partial_\infty S)<\infty .
\end{equation}
\end{prop}
\begin{proof}
A smooth disk neighborhood of $A$ disjoint from $B$ has a
finite-energy boundary. Lemma~\ref{A:mult} yields $I_*<\infty$.
If $I^L(\Gamma_j)\to0$, let $u_j$ map $\D$ conformally onto one side
and $B_j$ be its Grunsky matrix. By \eqref{A:ttenergy}, \eqref{A:grdiag}
and Cauchy--Schwarz,
\[
 12\|B_j\|_{\rm HS}^2\le I^L(\Gamma_j),\qquad
 \sup_{z\in\D}(1-|z|^2)^2|\Sf u_j(z)|
 \le6\|B_j\|_{\rm HS}\longrightarrow0 .
\]
For large $j$, \eqref{A:round} gives
\[
 \mathcal D(\Gamma_j)=\{S_j\},\qquad
 \lambda_0(S_j)\ge3/2,\qquad \Gamma_j\notin\mathcal B .
\]
Thus $I_*>0$.

If $\Gamma\in\mathcal B$ spans two strictly stable disks, it is
robust by Proposition~\ref{A:prop:recovery}. Otherwise it spans a
degenerate stable disk. Lemma~\ref{B:t:family} and
Propositions~\ref{A:destab} and~\ref{A:prop:recovery} give, as $s\downarrow0$,
\[
 C_{s,0}\ \text{robust},\qquad C_{s,0}\to\Gamma,\qquad
 I^L(C_{s,0})\to I^L(\Gamma).
\]
Every finite-energy robust curve belongs to $\mathcal B$. Thus
\[
 I_*=\inf_{\Gamma\ {\rm robust}} I^L(\Gamma).
\]

For a finite-energy robust curve $\Gamma$, let $u$ map $\D$
conformally onto either side and put $P=\Sf u$, $P_r=\Sf(u(r\,\cdot))$.
By Carath\'eodory's theorem $u(r\,\cdot)\to u$ uniformly on $\T$.
Lower semicontinuity and Proposition~\ref{A:energy} give
\[
 I^L(\Gamma)=I(P)\le\liminf_{r\uparrow1} I(P_r)
 \le\limsup_{r\uparrow1} I(P_r)\le I(P).
\]
The levels near $1$ still span several disks. We can therefore choose
analytic curves $\Gamma_j$ with
\[
 \#\mathcal D(\Gamma_j)\ge2,\qquad I^L(\Gamma_j)\longrightarrow I_* .
\]
These are uniform quasicircles by \cite[Proposition~2.9]{RW}.
For a noncollapsed limit $\Lambda=\lim_j M_j\Gamma_j$, fix the
preimages of three separated boundary points. Quasiconformal
compactness on $\overline\D$, local Schwarzian convergence and lower
semicontinuity give
\[
 I^L(\Lambda)\le\liminf_j I^L(M_j\Gamma_j)
              =\lim_j I^L(\Gamma_j)=I_* .
\]
Proposition~\ref{A:prop:critical-limit} gives a limit $\Lambda\in\mathcal B$,
hence $I^L(\Lambda)=I_*$.

If any minimizing boundary $\Gamma$ lacked a degenerate stable disk,
it would be robust. For a Riemann map $u$ onto one side,
Proposition~\ref{A:energy} would give
\[
 I_*\le I^L(u(r\T))<I^L(\Gamma)=I_* \qquad(r\ \text{near }1).
\]
Thus every minimizer spans a degenerate stable disk, proving
\eqref{A:variational}.
\end{proof}

\smallskip\noindent
\emph{The compact height.}
Let $S$ be any minimal disk with finite-energy trace and put $L=L_S$.
By Lemma~\ref{A:end}, $|A_S|^2$ tends to zero with all derivatives.
The first step in the proof of Lemma~\ref{A:spectral} gives
\begin{equation}\label{G:bounded}
 u\in L^\infty(S),\quad Lu\in L^2(S)
 \quad\Longrightarrow\quad u\in H^2(S).
\end{equation}
Use uniform H\"older spaces $C_b^{k,\beta}$ in bounded geometry
charts, $k\ge0$, $0<\beta<1$. Exhaustion by balls, the maximum
principle and Schauder estimates give
\[
 2\|u\|_\infty\le\|(\Delta_S-2)u\|_\infty,\qquad
 \Delta_S-2:C_b^{k+2,\beta}\xrightarrow{\ \sim\ }C_b^{k,\beta}.
\]
By truncation,
\[
 |A_S|^2:C_b^{k+2,\beta}\longrightarrow C_b^{k,\beta}
 \quad\text{is compact},\qquad\operatorname{ind}L=0 .
\]
Strict stability gives invertibility by Lemma~\ref{A:spectral}.

At a degenerate stable $S$ take $\phi,\chi$ as in
Lemma~\ref{B:t:family} and set
\[
 \ell_0(v)=\int_S\chi v\,dA,\qquad \ell_0(\phi)=1 .
\]
The augmented map
\[
 (v,c)\longmapsto(Lv-c\chi,\ell_0(v))
\]
has index zero. Its kernel is trivial by \eqref{G:bounded},
\[
 Lv=c\chi,\quad\ell_0(v)=0
 \quad\Longrightarrow\quad
 c=\langle v,L\phi\rangle=0,\qquad v=\ell_0(v)\phi=0 .
\]
On $H^4\times\R$ its inverse at $(f,t)\in H^2\times\R$ is given by
\begin{equation}\label{G:augmented}
 c=-\langle f,\phi\rangle,\qquad
 u=(L|_{\phi^\perp})^{-1}(f+c\chi),\qquad
 v=u+(t-\ell_0(u))\phi
\end{equation}
by the spectral gap and elliptic regularity.

By \eqref{A:graph-curvature} and the $H^2$ algebra estimate,
$\mathcal H$ is analytic near zero as a map $H^4\to H^2$ and as a
map $C_b^{k+2,\beta}\to C_b^{k,\beta}$. Analytic inversion gives
\begin{equation}\label{G:compactgauge}
 \begin{aligned}
 \mathcal H(v(z))&=F_0(z)\chi, &\ell_0(v(z))&=z,\\
 v(0)&=0,\quad v_z(0)=\phi, & F_0(0)&=F_0'(0)=0 .
 \end{aligned}
\end{equation}
The solutions agree by $H^4\hookrightarrow C_b^{2,\beta}$ and
local uniqueness. Twice differentiating and pairing with $\phi$ gives
\begin{equation}\label{G:second}
 \begin{aligned}
 F_0''(0)&=\langle\phi,D^2\mathcal H(0)[\phi,\phi]\rangle
                   +\langle L\phi,v_{zz}(0)\rangle\\
         &=\langle\phi,D^2\mathcal H(0)[\phi,\phi]\rangle .
 \end{aligned}
\end{equation}

For a nearby minimal disk $S'$ with finite-energy trace let
$h\in C_c^\infty(S')$ and $\ell'(u)=\int_{S'}hu\,dA_{S'}$.
Write $g',g$ for the induced metrics. Under identification
with $S$, take
\[
 \|g'-g\|_\infty+\big\||A_{S'}|^2-|A_S|^2\big\|_\infty
      +\|h-\chi\|_2
\]
sufficiently small.

\begin{lemma}\label{G:signlemma}
For a bounded field $Y$ and $\sigma\in\R$,
\begin{equation}\label{G:compare}
 L_{S'}Y=\sigma h,\qquad \ell'(Y)>0
 \quad\Longrightarrow\quad
 \operatorname{sgn}\lambda_0(S')=-\operatorname{sgn}\sigma .
\end{equation}
\end{lemma}

Now fix a minimizing boundary $\Gamma$ and a degenerate stable disk
$S$ spanning it. Use \eqref{G:compactgauge} on $S$.

\begin{prop}\label{B:t:unique}
The only properly embedded minimal surface spanning $\Gamma$ is a
degenerate stable disk. For an integer $m\ge1$ and $c>0$,
\begin{equation}\label{B:odd}
 F_0(z)=-c z^{2m+1}+O(z^{2m+2}),\qquad
 \int_S\phi D^2\mathcal H(0)[\phi,\phi]\,dA=0.
\end{equation}
\end{prop}

\begin{proof}
For each complementary domain $D$ of $\Gamma$ fix a Riemann map
$u_D:\D\to D$ and put $D_r=u_D(r\D)$, $\Gamma_r^D=\partial D_r$.
By Proposition~\ref{A:energy}, for $0<r<1$,
\[
 I^L(\Gamma_r^D)<I^L(\Gamma)=I_*,\qquad \Gamma_r^D\notin\mathcal B .
\]
By \cite[Theorems~1.1 and~2.6]{HLS} each $\Gamma_r^D$ spans a unique
minimal surface, a strictly stable disk. Thus $\Gamma$ is not robust
and Proposition~\ref{A:prop:recovery} excludes unstable disks.

\smallskip\noindent
\emph{A one-sided obstruction.}
For a minimal disk $S$ spanning $\Gamma$ let $D,D'$ be the two
ideal sides. Deform $\overline{O_D(S)}$ to $G$ by a smooth outward
normal graph of small $C^2$ norm and height $v$ with
\[
 \mathcal H(v)>0,\qquad \limsup_{x\to\infty}v(x)<0 .
\]
For every minimal disk $S'$ spanning $\Gamma$, including $S$, we claim
\begin{equation}\label{B:onetrap}
 \operatorname{int}G\ \cap\ O_{D'}(S')=\varnothing .
\end{equation}

Otherwise retain a ball of overlap when clipping $G$ and adding
half-spaces as in Proposition~\ref{A:prop:recovery}. By
\eqref{A:eq:thin-hull} the resulting obstacle $K$ satisfies, for $r$ near $1$,
\[
 \partial_\infty K\Subset D_r,\qquad
 \partial_\infty\overline{O_{D'}(S')}=\overline{D'}
       \Subset\widehat{\mathbb C}\setminus\overline D_r .
\]
Each obstacle joins the ball to its half-space, the second with
minimal boundary. By Lemma~\ref{A:lem:enclosure} and the path argument
of Proposition~\ref{A:prop:recovery}, $\#\mathcal D(\Gamma_r^D)\ge2$,
a contradiction.

\smallskip\noindent
\emph{Reduction at a degenerate disk.}
The Simons equation $\nabla^*\nabla A_S=(2+|A_S|^2)A_S$ and the
interior estimate in Appendix~\ref{B:sec:family} give $A_S\in H^2$,
hence $|A_S|^2\in H^2$.
Since $I_*>0$, the disk is nonplanar. Set
\[
 c_0=\bigg(\int_S |A_S|^2\phi\,dA\bigg)^{-1}>0,\qquad
 L\xi=c_0|A_S|^2-\chi,\quad \xi\perp\phi,\qquad h=-c_0+\xi .
\]
The right side is orthogonal to $\phi$. By \eqref{G:augmented},
$\xi\in H^4$ and $Lh=2c_0-\chi$. Elliptic regularity gives smooth heights
\[
 u(z)=v(z)+F_0(z)h .
\]
Since $\xi,v(z)$ vanish at infinity and $F_0(z)=O(z^2)$, Taylor
expansion in the uniform $C^2$ norm gives
\[
 \begin{aligned}
 \lim_{x\to\infty}u(z,x)&=-c_0F_0(z),\\
 \mathcal H(u(z))&=F_0(z)\big(\chi+Lh+O(|z|)\big)
                 =F_0(z)\big(2c_0+O(|z|)\big).
 \end{aligned}
\]
As $z\downarrow0$, $u(z)/z\to\phi>0$ on compact patches. Thus
$F_0(z)>0$ would violate \eqref{B:onetrap} with $S'=S$.
Reversing the normal gives
\[
 v(z)\longmapsto-v(-z),\qquad
 F_0(z)\longmapsto-F_0(-z),\qquad z F_0(z)\le0 .
\]

\smallskip\noindent
\emph{Finite order and uniqueness.}
Proposition~\ref{G:order} gives finite order for \eqref{G:compactgauge}.
Analyticity and the sign above imply
\[
 F_0(z)=-c z^{2m+1}+O(z^{2m+2}),\qquad c>0,\quad m\ge1 .
\]
This and \eqref{G:second} give \eqref{B:odd}.
For either outward normal and small $z<0$,
\[
 F_0(z)>0,\qquad
 \lim_{x\to\infty}u(z,x)=-c_0F_0(z)<0,\qquad
 \mathcal H(u(z))\ge c_0F_0(z)>0 .
\]
As $u(z)\to0$ uniformly, each point of $O_D(S)$ eventually lies inside
the deformed region. Applying \eqref{B:onetrap} on both sides gives
\[
 O_D(S)\cap O_{D'}(S')=\varnothing,\qquad
 O_{D'}(S)\cap O_D(S')=\varnothing .
\]
Every ball centered on $S'$ meets both sides of $S'$, so $S'\subset S$.
Properness and connectedness give $S'=S$. Uniqueness extends to all
spanning minimal surfaces by \cite[Theorem~1.1]{HLS}.
\end{proof}

\section{The critical scale}\label{A:sec:sharp}

For the lower tail we control profiles at all centers. For the
upper tail we apply Proposition~\ref{A:many} to $m\asymp e^t$ charts,
first for a robust boundary of energy near $I_*$ and then for linked
barriers at larger depths.

\subsection{Uniform quasicircles and robust boundaries}\label{A:controlsec}\label{A:robustsec}

Put $f_s(z)=f(sz)$ for $0<s<1$ and $\K_\D=L_0^*\K$. By lower
semicontinuity and \eqref{A:restriction}, the compact sublevels
of $I$ satisfy, for $A>0$ and every M\"obius embedding $p:\D\to\D$,
\[
 \K_\D(A)=\{P\in\K_\D:I(P)\le A\},\qquad
 p^*\K_\D(A)\subseteq\K_\D(A).
\]

Fix $0<a'<d<A$ and an open neighborhood $\mathcal V$ of $\K_\D(A)$.
For $r_-=1-e^{-a'/\kappa}$ use the two families of maps
\[
 \mathcal P_-=\{s\alpha:0<s\le r_-,\ \alpha\in\operatorname{Aut}(\D)\}
                 \cup\{\beta_z:|z|\le r_-\}.
\]
A hyperbolic net of size $O(e^{a'/\kappa})$ accounts for the loss
$a'$ in the exponent.

\begin{lemma}\label{A:control}
For all sufficiently small $\kappa$,
\begin{equation}\label{A:control-eq}
 \Prob_\kappa\!\left\{\Sf(f\circ p)\in\mathcal V
  \text{ for every } p\in\mathcal P_-\right\}
 \ge1-C e^{-(d-a')/\kappa}.
\end{equation}
\end{lemma}

Fix $a',M>0$. The two estimates below hold for sufficiently small $\kappa$,
with constants depending on $(a',M)$ and $(a',d)$, respectively.

\begin{cor}\label{A:uniform}
There exists $K=K(a',M)<\infty$ such that
\[
 \Prob_\kappa\{\Gamma_s\text{ is a }K\text{-quasicircle for every }
                    0<s\le r_-\}\ge 1-C e^{-M/\kappa}.
\]
If $0<a'<d<I_*$, then
\[
 \Prob_\kappa\{N(s)=1\text{ for every }0<s\le r_-\}
 \ge 1-Ce^{-(d-a')/\kappa}.
\]
\end{cor}
\begin{proof}
For fixed $s$, suppose $f_j\to f$ locally uniformly and $f_j(s\T)$
are $K$-quasicircles. Normalize the $K$-quasiconformal sphere
maps $\Phi_j$ by
\[
 \Phi_j(\T)=f_j(s\T),\qquad
 \Phi_j(\zeta)=f_j(s\zeta)\quad(\zeta=1,i,-1).
\]
The three distinct limits exclude collapse. A subsequence converges
to a $K$-quasiconformal $\Phi$ with $\Phi(\T)=f(s\T)$.
This proves closedness for each $s$, hence for
\[
 \bigcap_{0<s\le r_-}\{f:\Gamma_s\text{ is a }K\text{-quasicircle}\}.
\]

Use a metric for compact-open convergence. For $u_j$ univalent
near $\overline\D$ suppose
\[
 \sup_{\alpha\in\operatorname{Aut}(\D)}
 \operatorname{dist}\big(\Sf(u_j\circ\alpha),\K_\D(A)\big)\longrightarrow0 .
\]
Every limit of recentered profiles has cost at most $A$.
Lemma~\ref{A:allcenters} gives uniform quasicircles with
$I^L(\Lambda)\le A$ for every noncollapsed limit.
Proposition~\ref{A:prop:critical-limit} then gives
\[
 \#\mathcal D(u_j(\T))\ge2\ \text{infinitely often}
 \quad\Longrightarrow\quad
 \exists\,\Lambda\in\mathcal B:\ I_*\le I^L(\Lambda)\le A .
\]
Thus some fixed neighborhood forces a uniform quasicircle bound
and, when $A<I_*$, uniqueness. Otherwise take the $1/j$-neighborhood
and test the bound $K=j$.

Apply Lemma~\ref{A:control} to $f_s\circ\alpha=f\circ(s\alpha)$,
first with $d=a'+M<A$, then with $a'<d<A<I_*$.
\end{proof}

Now fix $a'>I_*$ and a quasicircle constant $K_0$. A robust
boundary of energy below $a'$ gives a test over a depth interval
of length $\log2$, uniformly in $f$ and the center $\zeta\in\T$.

\begin{lemma}\label{A:realize}
There exist $d_0>0$ and an open set $\mathcal O\subset\K$
with $I_{\mathcal O}<a'$ such that for all sufficiently small
$\eps$ and all $d\in[d_0,2d_0]$,
\[
 \left.
 \begin{array}{l}
 \Sf(f\circ M_{\zeta,\eps})\in\mathcal O,\\
 \Gamma_{1-d\eps}\text{ is a }K_0\text{-quasicircle}
 \end{array}\right\}
 \ \Longrightarrow\ N(1-d\eps)\ge2 .
\]
\end{lemma}

\subsection{Linked barriers at large depths}\label{A:tail}

To apply Lemma~\ref{A:mult} without a quasicircle bound, first
separate the preimages of its linked sets $A,B$ by height.

\begin{lemma}\label{A:neck}
There is a bounded smooth Jordan domain $\Omega$ containing $A\cup B$,
with a conformal map $F:\U\to\Omega$ such that
\[
 \min_{z\in A}\Im F^{-1}(z)>3,\qquad
 \max_{z\in B}\Im F^{-1}(z)<1/4 .
\]
\end{lemma}

The nested domains $f_s(\D)$ allow us to test only the two
endpoints of a depth interval.

\begin{lemma}\label{A:insert}
There exist a compact set $K\Subset\U$ and a nonempty open set
$\mathcal O\subset\K$ such that for all sufficiently small $\eps$,
each chart with $P_j^{\U}\in\mathcal O$ admits a M\"obius copy
$(A_j,B_j)$ of $(A,B)$ with
\[
 A_j\cup B_j\subset F_j(K),\qquad
 A_j\subset f_{1-\eps}(\D),\qquad
 B_j\cap f_{1-\eps/2}(\overline\D)=\varnothing .
\]
\end{lemma}

Require $K\cup\{i\}\subset\operatorname{int}Q$ before choosing the
centers in Section~\ref{A:changes}. Fix one copy in each of the
$Z=Z(\mathcal O)$ charts with $P_j^{\U}\in\mathcal O$. Let $k$ be the
largest number of copies lying in pairwise disjoint closed round disks.

\begin{lemma}\label{A:pack}
For a constant $c>0$ independent of $\eps$ and $f$,
\[
 k\ge \frac{cZ}{1+|\log\eps|}.
\]
\end{lemma}

For $\mathcal O$ from Lemma~\ref{A:insert}, fix $L>I_{\mathcal O}$.

\begin{prop}\label{A:main}
There are $c_0,c_2,C_0,u_1>0$ such that for all $0<\kappa\le4$
and $u\ge u_1$,
\begin{equation}\label{A:growth}
 \Prob_\kappa\left\{\exists\,t\ge u:\
 \log n_\kappa(t)< \frac{c_0}{1+t}\exp(t-L/\kappa)\right\}
 \le C_0 \exp\left[-c_2\kappa\,e^{u-L/\kappa}\right].
\end{equation}
\end{prop}
\begin{proof}
Choose $Q$ for Proposition~\ref{A:many} with $d=L$ and for
Lemma~\ref{A:pack}. At scale $\eps_\ell=2^{-\ell}$ take
$m_\ell\asymp2^\ell$ centers with disjoint $M_j(Q)$.
For all large $\ell$, \eqref{A:allnoise} gives
\[
 Z_\ell=\#\{j:P_j^{\U}\in\mathcal O\},\qquad
 \Prob_\kappa\{Z_\ell<c_1 2^\ell e^{-L/\kappa}\}
 \le C\exp\{-c\kappa 2^\ell e^{-L/\kappa}\}
\]
with $c_1>0$. By Lemmas~\ref{A:insert} and~\ref{A:pack} we can
retain $k_\ell\ge c Z_\ell/(1+\ell)$ pairs in disjoint disks.
Each pair is separated by $\Gamma_{r(t)}$ throughout the interval since
\[
 \ell\log2\le t\le(\ell+1)\log2
 \quad\Longrightarrow\quad e^{-t}/\eps_\ell\in[1/2,1].
\]
By Lemma~\ref{A:mult},
\[
 \inf_{\ell\log 2\le t\le(\ell+1)\log 2}\log n_\kappa(t)
       \ge k_\ell\log2\ge\frac{c Z_\ell\log 2}{1+\ell}.
\]
On the same interval $2^\ell/(1+\ell)\ge(\log2)e^t/(2(1+t))$.
For large $u$ put
\[
 \ell_0=\lfloor u/\log2\rfloor,\qquad x=\kappa e^{u-L/\kappa},
 \qquad \kappa 2^{\ell_0+j}e^{-L/\kappa}\ge2^{j-1}x\quad(j\ge0).
\]
For sufficiently small $c_0$,
\[
 \begin{aligned}
 &\Prob_\kappa\left\{\exists\,t\ge u:\
   \log n_\kappa(t)<c_0 e^{t-L/\kappa}/(1+t)\right\}\\
 &\qquad\le\sum_{\ell\ge\ell_0}\Prob_\kappa\{Z_\ell<c_1 2^\ell e^{-L/\kappa}\}
 \le C\sum_{j\ge0}e^{-c2^{j-1}x}.
 \end{aligned}
\]
Since $2^j\ge j+1$,
\begin{equation}\label{A:dyadic-sum}
 \sum_{j\ge0}e^{-2^jy}\le\frac{e^{-y}}{1-e^{-y}}\qquad(y>0).
\end{equation}
For $x\ge1$ take $y=cx/2$ and $c_2=c/2$. For $x<1$ use
$1\le C_0 e^{-c_2 x}$ with $C_0\ge e^{c_2}$.
\end{proof}

\subsection{Proof of Theorem~\ref{A:sharp}}\proofdestination{A:sharp}

\noindent By the definition of $I_*$ and Proposition~\ref{A:min},
\[
 0<I_*\le\inf_{\#\mathcal D(\Gamma)\ge2} I^L(\Gamma)
 \le \inf_{\Gamma\ {\rm robust}}I^L(\Gamma)
 =I_*=\min_{\lambda_0(S)=0}I^L(\partial_\infty S)<\infty .
\]
By Propositions~\ref{B:t:unique} and~\ref{reg:thm}, each minimizing
boundary is smooth and its only properly embedded minimal surface
is a degenerate stable disk.

For $0<\eta<I_*$ take $a'=I_*-\eta$ and $d=I_*-\eta/2$
in Corollary~\ref{A:uniform}. Then
\[
 \Prob_\kappa\{\kappa D_\kappa\not\subseteq(I_*-\eta,\infty)\}
 =\Prob_\kappa\{\exists\,0<t\le (I_*-\eta)/\kappa:
                      n_\kappa(t)\ge2\}\le C e^{-\eta/(2\kappa)} .
\]
For $\eta\ge I_*$ this time interval is empty.

For the upper tail take $a'=I_*+\eta$ and choose
$A>\max\{a',L\}$ with $L$ from Proposition~\ref{A:main}.
For $u=A/\kappa$, \eqref{A:growth} gives
\[
 \Prob_\kappa\{\exists\,t\ge A/\kappa:n_\kappa(t)=1\}
 \le C_0\exp\{-c_2\kappa\,e^{(A-L)/\kappa}\},
\]
since $c_0 e^{t-L/\kappa}/(1+t)>0$. For $K_0=K(A,1)$,
Corollary~\ref{A:uniform} gives
\[
 E=\{\Gamma_{r(t)}\text{ is a }K_0\text{-quasicircle for }0<t\le A/\kappa\},
 \qquad \Prob_\kappa(E^c)\le Ce^{-1/\kappa}.
\]
Take $\mathcal O,d_0$ from Lemma~\ref{A:realize}.
Put $b=(a'-I_{\mathcal O})/2>0$.
For $j\ge0$ with $t_j=a'/\kappa+j\log2\le A/\kappa$, set
\[
 \eps_j=\frac{e^{-t_j}}{2d_0},\qquad
 t\in[t_j,t_j+\log2]\ \Longrightarrow\
 \frac{e^{-t}}{\eps_j}=2d_0e^{-(t-t_j)}\in[d_0,2d_0].
\]
Choose $m_j\asymp\eps_j^{-1}\asymp 2^j e^{a'/\kappa}$ charts with the
spacing of Proposition~\ref{A:many} for $d=a'-b>I_{\mathcal O}$. Write
$Z_j=Z(\mathcal O)$ at scale $\eps_j$. On $E$, Lemma~\ref{A:realize} gives
\[
 Z_j>0\quad\Longrightarrow\quad
 [t_j,t_j+\log2]\cap[a'/\kappa,A/\kappa]\subseteq D_\kappa .
\]
By \eqref{A:allnoise},
\[
 \Prob_\kappa\{Z_j=0\}
 \le C\exp\{-c\kappa m_j e^{-(a'-b)/\kappa}\}
 \le C\exp\{-c'\kappa 2^j e^{b/\kappa}\}.
\]
Summing over these intervals by \eqref{A:dyadic-sum} gives
\[
 \begin{aligned}
 \Prob_\kappa\{[a',\infty)\not\subseteq\kappa D_\kappa\}
 &\le Ce^{-1/\kappa}+C\exp(-c\kappa e^{b/\kappa})
       +C_0\exp(-c_2\kappa e^{(A-L)/\kappa})\\
 &\le C_\eta e^{-c_\eta/\kappa}.
 \end{aligned}
\]
Together with the lower tail this proves \eqref{A:sharpbound}.
\qed

\section{Two boundary variations at a minimizing disk}\label{sec:coordinates}

To distinguish first entrance from multiplicity at a fixed depth,
we vary the constant and linear terms of the reduced equation
independently. Both variations act on the welding before smoothing.
Their Jacobian stays bounded away from zero as the smoothing scale
vanishes.

\subsection{The scalar equation}\label{geo:gauge}

Fix a minimizing boundary $\Gamma$ and orient its disk $S$ of
Proposition~\ref{B:t:unique}.
For the induced metric $g$, put
\[
 L=-Q_S,\qquad \lambda^2=|A_S|^2/2,\qquad
 L\phi=0,\quad\phi>0,\quad \|\phi\|_{L^2(g)}=1.
\]
Let $f_*:\D\to\Omega$ map conformally onto a bounded side of
$\Gamma$ in a plane chart. Fix distinct $w_1,w_2,w_3\in\D$.
For a univalent input $G$ with Jordan boundary define the
normalizing M\"obius map $M_G$ and the marked curve $C(G)$ by
\[
 M_G(G(w_j))=f_*(w_j)\quad(1\le j\le3),\qquad
 C(G)=M_G G(\T)\quad\text{with inner side }M_G G(\D).
\]

Let $\mathcal U_\delta$ consist of the marked images of $\Gamma$
and $\Omega$ under orientation-preserving quasiconformal sphere maps $W$ with
\[
 \|\mu_W\|_\infty+\sup_\xi d_{\rm sph}(W(\xi),\xi)<\delta .
\]
For small $\delta$ the displacement bound prevents collapse.
Quasiconformal compactness and lower semicontinuity of dilatation
give, in the Hausdorff topology on curves and closed sides,
\[
 \mathcal U_\delta=\bigcup_{n\ge1:\,1/n<\delta}
         \overline{\mathcal U_{\delta-1/n}},\qquad
 \overline{\mathcal U_{\delta-1/n}}\ \text{compact}.
\]

Use the hyperbolic metric $h_0$ on the conformal disk of $S$ and
set $\rho=d_{h_0}(0,\cdot)$. By Lemma~\ref{A:end} and the metric
comparison in Appendix~\ref{B:sec:family},
\[
 g=e^{2u}h_0,\qquad -C\le u\le0,\qquad
 \lambda^2\in L^1(dA_{h_0})\cap C_0(\D).
\]
Here $C_0$ denotes continuous functions vanishing at infinity.
The Gauss equation gives bounded derivatives of $u$ in uniform charts.

\begin{lemma}\label{C:decay}
The function $\phi$ and its derivatives of each fixed order
are $O(e^{-2\rho})$. The same holds for a bounded solution of
$L\eta=P$ if $P$ and the required derivatives are $O(e^{-4\rho})$.
\end{lemma}

Use the normal and test $0\le\chi\in C_c^\infty(S)$ of
\eqref{G:compactgauge}, so $\int_S\chi\phi\,dA_g=1$.
Extend it constantly along short normal fibers and cut off to obtain
$0\le\chi_0\in C_c^\infty(\HH^3)$. For a disk $S'$ close to $S$ on
this patch let $v_{\rm loc}$ be its normal height and $H_{S'}$ its
signed trace mean curvature. Define the compact height by
\[
 Z(S')=\int_S\chi\,v_{\rm loc}\,dA_g .
\]
For $C\in\mathcal U_\delta$ and small $z$ we solve
\begin{equation}\label{C:augeq}
 \partial_\infty S'=C,\qquad
 H_{S'}=\mathcal F(C,z)\chi_0|_{S'},\qquad Z(S')=z .
\end{equation}
A zero of $\mathcal F$ gives a minimal disk. The two coordinates are
\begin{equation}\label{geo:coordinates}
 b(C)=\mathcal F(C,0),\qquad a(C)=\partial_z\mathcal F(C,0).
\end{equation}

For $C=W\Gamma$ let $E(W)$ be the conformally natural barycentric
extension to the hyperbolic ball \cite[Section~11]{DE}. We seek
\[
 S'=E(W)(\operatorname{graph}_S v).
\]
Use $C_b^k$ norms in uniform hyperbolic charts.
For parameter derivatives of order at most $j$ consider families with
\[
 \max_{|\alpha|\le j}\|\partial^\alpha\mu_W\|_\infty\le C_j .
\]
For local estimates on $E(W)$ itself use a fixed separated
source triple with separated images and bounded image derivatives
through order $j$, uniformly over the families.

\begin{lemma}\label{C:extension}
For small $\|\mu_W\|_\infty$, $E(W)$ is a diffeomorphism.
The pullback metric has uniformly bounded parameter jets in every
fixed $C_b^k$ norm and
\[
 \|E(W)^*g_{\HH^3}-g_{\HH^3}\|_{C^k_b}\longrightarrow0
 \qquad(\|\mu_W\|_\infty\to0).
\]
Local convergence of normalized sphere maps and their parameter
jets gives local convergence of extension jets.
\end{lemma}

For $v\in C_b^{k+2,\beta}$ Green's formula and
Lemma~\ref{C:decay} give
\[
 \left|\int_{\rho<R}\phi Lv\,dA_g\right|
 =\left|\int_{\rho=R}(\phi\,\partial_\rho v
          -v\,\partial_\rho\phi)\sinh R\,d\theta\right|
 \le C e^{-R}\|v\|_{C_b^1},
\]
where $\theta$ is the polar angle for $h_0$. Hence by
Lemmas~\ref{A:spectral} and~\ref{C:decay},
\[
 \ker L=\R\phi,\qquad
 \operatorname{ran}L=\{u_0\in C_b^{k,\beta}:\int_S\phi u_0\,dA_g=0\}.
\]
Thus for $(u_0,t)\in C_b^{k,\beta}\times\R$ the inverse from
Section~\ref{A:minsec} satisfies
\[
 Lv-c\chi=u_0,\qquad c=-\int_S\phi u_0\,dA_g,\qquad
 \ell_0(v)=t .
\]

On a compact patch $K$ containing $\supp\chi$ in its interior,
let $X_{\rm loc}$ parametrize the moving surface. Write $\pi,h_S$
for normal projection and signed height. Then
\[
 Z(S')=\int_K (\chi\circ\pi\circ X_{\rm loc})(h_S\circ X_{\rm loc})
                  \operatorname{Jac}_g(\pi\circ X_{\rm loc})\,dA_g .
\]
By Lemma~\ref{C:extension}, $E(W)\to\id$ locally smoothly, so
$E(W)^{-1}(\supp\chi_0)$ stays in a fixed compact set.
Implicit inversion of the second-order equation \eqref{C:augeq}
gives uniform derivative bounds. At $C=\Gamma$ use $W=\id$.
Since $\chi_0$ restricts to $\chi$ along short normal graphs,
\eqref{G:compactgauge} and \eqref{B:odd} give
\begin{equation}\label{C:base-height}
 \mathcal F(\Gamma,z)=F_0(z),\qquad
 v_z(0)=\phi,\qquad
 \mathcal F_z(\Gamma,0)=\mathcal F_{zz}(\Gamma,0)=0 .
\end{equation}
At a nearby minimal root $S'$ with finite-energy trace, let $Y$ be
the normal velocity in $z$. The lift is fixed, so $Y$ is bounded.
Differentiation at $\mathcal F=0$ and convergence on $\supp\chi_0$ give
\begin{equation}\label{C:normal-speed}
 L_{S'}Y=\mathcal F_z\chi_0|_{S'},\qquad
 \int_{S'}\chi_0Y\,dA_{S'}=1+o(1) .
\end{equation}
Lemma~\ref{C:extension} and graph convergence in $C_b^2$ give the
metric and curvature bounds of Lemma~\ref{G:signlemma}. Hence
\[
 \operatorname{sgn}\lambda_0(S')=-\operatorname{sgn}\mathcal F_z .
\]

Write $(v_j,c_j)$ for the graph and scalar of \eqref{C:augeq}
for lifts $W_j$ at height $z$. For every fixed order $m$ with
uniform bounds, locally smoothly in space,
\[
 \partial^\alpha E(W_j)\to\partial^\alpha E(W)\quad(|\alpha|\le m)
 \quad\Longrightarrow\quad
 \partial^\alpha(v_j,c_j)\to\partial^\alpha(v,c)\quad(|\alpha|\le m).
\]
One spare spatial derivative gives local compactness. The equation
and its invertible linearizations identify every limit, also after
differentiation in $z$.

\begin{lemma}\label{geo:lift}
For $C\in\mathcal U_\delta$ and $|z|$ sufficiently small, the solution
of \eqref{C:augeq} as a physical surface is independent of the lift
$W$ with small dilatation and displacement.
\end{lemma}

On smooth levels $P=\Sf G$ varies continuously in Bers norm with
$G$ on a slightly larger disk. Use a local holomorphic Bers section
\cite[Theorem 2.2]{Ma} with the disks exchanged by inversion.
For its sphere solutions $\widetilde f_P$ normalized at the fixed
triple and any small lift $W_0$ at $P_0$,
\[
 W(P)=\widetilde f_P\circ\widetilde f_{P_0}^{-1}\circ W_0,\qquad
 W(P)\Gamma=C(G).
\]
These continuous local lifts give measurable coordinates.

\subsection{Right variations before and after smoothing}\label{geo:full}

In Lemma~\ref{B:t:family} take the height cutoff $\chi$.
For the disks $S_{s,\tau}$ with traces $C_{s,\tau}$, the parameter
$s$ changes stability and $\tau$ prescribes trace mean curvature.
The glued Gauss maps $U_{s,\tau}$ of Appendix~\ref{B:lifts} give
\[
 W_{s,\tau}=U_{s,\tau}\circ U_{0,0}^{-1},\qquad
 W_{s,\tau}\Gamma=C_{s,\tau}.
\]
With three marked points in the smooth caps the lifts are twice
differentiable at the base in Beltrami coordinates. Write
$D(a,b)[V]$ for the derivative along a sphere motion of velocity
$V$, before normalizing the target.

\begin{lemma}\label{C:full}
At $(s,\tau)=(0,0)$ the variations satisfy
\[
 \partial_\tau b=1,\qquad \partial_s b=0,\qquad
 \partial_s a=4\int_S(1+\lambda^2)\phi^3\,dA_g>0 .
\]
\end{lemma}

Let $S_t$ be isometric images through $S$, with ideal curves $C_t$,
heights $z_t$ and transported fields $\phi_t$. Minimality and
the pairing of the height equation with $\phi_t$ give
\[
 \mathcal F(C_t,z_t)=0,\qquad
 0=\mathcal F_z(C_t,z_t)\int_{S_t}\chi_0\phi_t\,dA
   =\mathcal F_z(C_t,z_t)(1+o(1)).
\]
Since $\mathcal F_z=\mathcal F_{zz}=0$ at the base, both
$Db$ and $Da$ annihilate infinitesimal M\"obius motions.

For either infinitesimal Beltrami coefficient $\nu$ of
Lemma~\ref{C:full}, choose smooth approximants $\nu_j$ compactly
supported off the zero-area curve $\Gamma$ with
\[
 \sup_j\|\nu_j\|_\infty<\infty,\qquad \nu_j\longrightarrow\nu
 \quad\text{a.e.}
\]
Write $\dot W_j,\dot W$ for the normalized infinitesimal solutions.
The three-point Cauchy kernel and equicontinuity \cite{AB} give
uniform convergence. By Lemma~\ref{C:extension} and \eqref{C:augeq},
\[
 \dot W_j\to\dot W
 \quad\Longrightarrow\quad
 D(a,b)[\dot W_j]\longrightarrow D(a,b)[\dot W].
\]
Thus motions conformal near $\Gamma$ approximate both columns.

To pass to right variations we estimate the normal trace.
Let $\mathcal H$ denote graph curvature in the original tube.
Define $p_\phi$ by formal integration by parts
\[
 \int_S p_\phi k\,dA_g=
 \int_S\phi\,D^2\mathcal H(0)[\phi,k]\,dA_g
 \qquad(k\in C^\infty_c(S)).
\]
There are at most two derivatives on either argument. By
Lemma~\ref{C:decay}, integration by parts and \eqref{B:odd},
\[
 |\nabla^j p_\phi|=O_j(e^{-4\rho}),\qquad
 \int_S p_\phi\phi\,dA_g=\int_S\phi D^2\mathcal H(0)[\phi,\phi]\,dA_g=0 .
\]
The augmented inverse and Lemma~\ref{C:decay} therefore give
\[
 L\eta=p_\phi,\qquad\int_S\eta\chi\,dA_g=0,\qquad
 |\eta|+|\nabla\eta|=O(e^{-2\rho}).
\]

Choose conformal coordinates on $S$ whose trace $\gamma$ has the
orientation of $f_*|_{\T}$. Let $g_-$ map the exterior disk onto
the other side of $\Gamma$, with $g_-(\infty)=\infty$.
Up to disk automorphisms the boundary maps $H_\pm$ in the proof of
Lemma~\ref{A:gauss-tail} give
\[
 \gamma=f_*\circ H_+=g_-\circ H_-,\qquad h_*=g_-^{-1}\circ f_* .
\]
Since $H_\pm,h_*$ are Weil--Petersson, they and their inverses
are absolutely continuous \cite[Theorem 1.1]{Sh}. The exterior unit normal is
\[
 n(g_-(w))=\frac{w g_-'(w)}{|g_-'(w)|}\qquad\text{a.e. on }\T .
\]
For a smooth sphere motion conformal near $\Gamma$ write $V$
for its boundary velocity in the plane chart.

\begin{lemma}\label{C:flux}
For these motions the two derivatives of the reduced equation obey
\begin{equation}\label{C:trace}
 |Db[V]|+|Da[V]|
 \le C\int_0^{2\pi}
 \left|\Re\big(\overline{n(\gamma(e^{i\theta}))}
                           V(\gamma(e^{i\theta}))\big)\right|\,d\theta .
\end{equation}
Only the reference disk and the fixed gauge enter the constant.
\end{lemma}

For a smooth real angular field $v$, straighten $h_*\circ\psi_t^v$
as in Section~\ref{A:changes}. If $C_t$ is the resulting curve, put
\[
 T(v)=\left.\frac d{dt}(a,b)(C_t)\right|_{t=0},\qquad
 |T(v)|\le C\|v\|_{C^1(\T)} .
\]
For the bound, extend the angular field with a fixed radial cutoff
and apply Lemma~\ref{C:extension} to \eqref{C:augeq}. Two extensions
give the same welding, hence the same quasicircle up to a M\"obius map.

\begin{prop}\label{C:right}
There are smooth real fields $v_1,v_2$ with disjoint supports in
$\T\setminus\{1\}$ such that
\[
 \det\big(T(v_1),T(v_2)\big)=1 .
\]
\end{prop}

\begin{proof}
Take a rational velocity of at most linear growth at infinity with
all finite poles in $\Omega$. Cut it off near the poles. Its flow $W_t$
is conformal near the closed exterior. Solve on $\D$ for a normalized
self-map $\Phi_t$ with
\[
 \mu_{\Phi_t}=\mu_{W_t f_*},\qquad \supp\mu_{\Phi_t}\subset\{|w|\le r_0\},\quad r_0<1 .
\]
Reflection and \cite{AB} give smooth dependence of $\Phi_t|_\T$ on $t$.
The new conformal pair and welding are
\[
 (W_t f_*\Phi_t^{-1},W_t g_-),\qquad h_*\circ\Phi_t^{-1}.
\]
Thus for the velocity $V$ of $W_t$,
\[
 D(a,b)[V]=T(v),\qquad
 iwv(\theta)=\left.\partial_t\Phi_t^{-1}(w)\right|_{t=0}
 \quad(w=e^{i\theta}).
\]

Change variables in \eqref{C:trace} by $H_-$. In angular coordinates
$w=e^{i\theta}$ the density is $m=(H_-^{-1})'$. With $\mathrm{VMO}$
denoting vanishing mean oscillation,
\[
 \log m,\log|g_-'|\in H^{1/2}(\T)\subset\mathrm{VMO}(\T)
 \quad\Longrightarrow\quad m,|g_-'|\in L^p(\T)\quad(1\le p<\infty)
\]
by \cite[Theorem 1.1]{Sh}, \cite[Theorem~F]{W}, smooth
approximation and local John--Nirenberg.
Jensen's inequality for the harmonic extension of $\log|g_-'|$
and the Hardy space boundary theorem give
\[
 \sup_{R>1}\|g_-'(R\,\cdot)\|_2\le\|g_-'\|_2,\qquad
 \|g_-'(R\,\cdot)-g_-'\|_2\longrightarrow0\quad(R\downarrow1).
\]

For a polynomial $P_0$ put
\[
 V_R(g_-(w))=w g_-'(Rw)P_0(1/w),\qquad |w|\ge1,\quad R>1 .
\]
The difference $V_R(z)-P_0(0)z$ is continuous on the closed
exterior and holomorphic in its interior, including at infinity.
Inversion about a point of $\Omega$ and Mergelyan's theorem
therefore give uniform rational approximation on $\Gamma$ by
the velocities above. Moreover,
\[
 \begin{aligned}
 &\|\Re(\overline{n(g_-)}\,V_R(g_-))-|g_-'|\Re P_0(1/w)\|_{L^1(m\,d\theta)}\\
 &\qquad\le\|P_0\|_{\infty,\T}\|m\|_2\|g_-'(R\,\cdot)-g_-'\|_2
 \longrightarrow0\quad(R\downarrow1).
 \end{aligned}
\]
Trigonometric polynomials are dense in $L^1(|g_-'|m\,d\theta)$.
Since $|g_-'|>0$ a.e., the normal traces are dense in $L^1(m\,d\theta)$.
By Lemma~\ref{C:flux}, $D(a,b)[V]\in\operatorname{ran}T$ for
every smooth motion conformal near $\Gamma$. Passing to the
approximations after Lemma~\ref{C:full} gives
\[
 \operatorname{rank}T\ge
 \operatorname{rank}\begin{pmatrix}\partial_s a&\partial_\tau a\\0&1\end{pmatrix}=2.
\]

Suppose a scalar combination of the rows of $T$ is supported
on at most two points. At each such point where $v$ vanishes,
localize $v$ by a smooth cutoff of radius $\delta$ equal to one
near the point. The localized field $v_\delta$ satisfies
\[
 \|v_\delta\|_\infty=O(\delta),\qquad
 \|v_\delta\|_{C^1}=O(1),\qquad T(v_\delta)\longrightarrow0 .
\]
A radial cutoff of thickness $\delta$ gives bounded infinitesimal
Beltrami coefficients tending to zero a.e. Apply the convergence
argument after Lemma~\ref{C:full}. Thus the combination depends
only on the values at its support. It vanishes since for $p\ne q$,
\[
 T(1)=T(\cos)=T(\sin)=0,\qquad
 \operatorname{rank}
 \begin{pmatrix}1&\cos p&\sin p\\1&\cos q&\sin q\end{pmatrix}=2
\]
in angular coordinates. The three fields generate disk automorphisms.

It follows that $T$ has rank two on tests supported off $1$.
Suppose all disjoint pairs of such tests have collinear images.
At a support point $p\ne1$ of $T$ choose tests $v_j$ with
\[
 \supp v_j\subset B(p,1/j),\qquad T(v_j)\ne0,\qquad
 \frac{T(v_j)}{|T(v_j)|}\longrightarrow e,\qquad |e|=1
\]
after extraction. Then
$T(v)\in\R e$ whenever $\supp v$ avoids $\{1,p\}$.
Projection onto $e^\perp$ gives a nonzero combination supported
on $\{1,p\}$, a contradiction. Rescale one field to make the
determinant one.
\end{proof}

\smallskip\noindent
\emph{The determinant after smoothing.}\phantomsection\label{geo:collar}
Take $\alpha=\id$ with $\varepsilon=1$, or
$\alpha=M_{\zeta,\varepsilon}\circ L_0$ with $\zeta\in\T$ and
$0<\varepsilon\le1$. Given $0<r<1$ set
\[
 p=\alpha^{-1}\circ(r\alpha),\qquad d=(1-r)/\varepsilon,\qquad
 F=f\circ\alpha,\qquad C_r=C(F\circ p)=C(f(r\alpha)).
\]
Fix the fields $v_1,v_2$ of Proposition~\ref{C:right} with commuting flows
$\psi^1,\psi^2$. For $t=(t_1,t_2)$ put
\[
 \psi_t=\psi^1_{t_1}\circ\psi^2_{t_2},\qquad
 h_t=h\circ\alpha\circ\psi_t\circ\alpha^{-1}.
\]
Straighten $h_t$ as in Section~\ref{A:changes} before smoothing
and call the resulting level $C_r(t)$. At each fixed $t$ this version
agrees with reconstruction $\nu_\kappa$-almost surely by \eqref{A:RN}
and removability.

\begin{prop}\label{C:main}
For some $\delta,d_*>0$, uniformly in the chart,
\begin{equation}\label{C:det}
 C_r\in\mathcal U_\delta,\quad 0<d<d_*
 \quad\Longrightarrow\quad
 \left|\det D_t\!\left[(a,b)(C_r(t))\right]_{t=0}\right|\ge\tfrac12 .
\end{equation}
After decreasing $\delta,d_*$, for small $t,z$ we have
\[
 |\partial_t^\nu\partial_z^j\mathcal F(C_r(t),z)|\le C_{\nu,j}
 \qquad (\nu\in\mathbb N_0^2,\ j\ge0).
\]
\end{prop}

We first use the unsmoothed variations to study the minimizer.
The comparison on a thin collar will then prove Proposition~\ref{C:main}.

\subsection{Regularity of the minimizing boundary}\label{reg:regularity}

Changing the conformal frame preserves the energy. We first count
the resulting tangent directions.

\begin{lemma}\label{B:l:frame}
For a nonzero finite-energy profile $P=\Sf u$, the stabilizer of $P$
under pullback by $\operatorname{Aut}(\D)$ is finite. The orbit has
three independent tangent directions in the compact-open topology.
\end{lemma}

Put $D_n=n^3-n$ for $n\ge2$. Use the Hilbert space $H$ of holomorphic
functions on $\D$ with finite norm
\[
 P(w)=\sum_{n\ge2}P_n w^{n-2},\qquad
 \|P\|_H^2=4\sum_{n\ge2}|P_n|^2/D_n,\qquad
 J_{\rm B}P(w)=(1-|w|^2)^2P(w).
\]
Since $\sum_{n\ge2}D_n t^{n-2}=6(1-t)^{-4}$ for $0\le t<1$,
Cauchy--Schwarz and polynomial approximation give
\[
 H\hookrightarrow\mathcal B_0=\{P\text{ holomorphic}:J_{\rm B}P\in C_0(\D)\},
 \qquad \|P\|_{\rm B}=\|J_{\rm B}P\|_\infty .
\]
For $P_*=\Sf f_*$, \eqref{A:grdiag} and $\sum_{j+k=n}jk=D_n/6$ give
\[
 \|P_*\|_H^2\le 24\|B(P_*)\|_{\rm HS}^2\le 2I_*<\infty .
\]
Near $P_*$ in $\mathcal B_0$ let $f_P$ have Schwarzian $P$ and the
fixed triple normalization. Write
\[
 \mathcal F(P,z)=\mathcal F(C(f_P),z),\qquad
 X(P)=(a(P),b(P))=(\mathcal F_z(P,0),\mathcal F(P,0)).
\]
Differentiate $I(P)=I^L(C(f_P))$ on $H$ and use real differentials.

Take an exterior Bers section $\nu(P)$ as in Section~\ref{geo:gauge}
and extend by zero on $\D$. For $\widetilde f_*=\widetilde f_{P_*}$
the lift $W_P=\widetilde f_P\circ\widetilde f_*^{-1}$ satisfies
\[
 \mu_{W_P}\circ\widetilde f_*=
 \frac{\partial\widetilde f_*}{\overline{\partial\widetilde f_*}}\,
 \frac{\nu(P)-\nu(P_*)}{1-\overline{\nu(P_*)}\nu(P)} .
\]
This coefficient is holomorphic in $P$ in $L^\infty$ and vanishes
at $P_*$. Cauchy estimates on a common ball and Lemma~\ref{C:extension}
give, for $g_P=E(W_P)^*g_{\HH^3}$ on every finite-dimensional slice,
\[
 \|D^j g_P[U_1,\ldots,U_j]\|_{C_b^{k,\beta}}
 \le C_{j,k}\prod_{l=1}^j\|U_l\|_{\rm B}.
\]
Use one spare spatial derivative for the H\"older seminorm.
The bound at order $j+2$ yields, with the operator norm on $j$-linear maps,
\[
 \left\|D^jg_{P+U}-D^jg_P-D^{j+1}g_P[U,\cdot]\right\|
 \le C_{j,k}\|U\|_{\rm B}^2
\]
by Taylor's formula. The gauge patch admits the same estimates.
Implicit inversion gives real Fr\'echet smoothness of $\mathcal F$,
also in additional smooth parameters of the coefficient and triple.

Polynomial density and the lifts above give
\[
 r^2P_*(r\,\cdot)\to P_*\ \text{in }\mathcal B_0
 \quad\Longrightarrow\quad C(f_*(r\,\cdot))\in\mathcal U_\delta
 \quad(r\ \text{near }1).
\]

\begin{lemma}\label{reg:factor}
For a continuous real bilinear form $Q$ on $\mathcal B_0$ there
is a positive measure $\mu$ on $\D$ of mass at most one such that
\[
 |Q(U,V)|\le C\|Q\|\,\|J_{\rm B}U\|_{L^2(\mu)}\|J_{\rm B}V\|_{L^2(\mu)} .
\]
The restriction to $H$ is trace class.
\end{lemma}

\begin{prop}\label{reg:thm}
Each minimizing boundary is a smooth Jordan curve with smooth
diffeomorphic welding. The differential $DX(P_*):H\to\R^2$ is
onto, and there are unique real $A,B$ with
\begin{equation}\label{reg:mult}
 DI(P_*)=A\,Da(P_*)+B\,Db(P_*)\qquad\text{on }H .
\end{equation}
On the local constraints $\mathcal F=\mathcal F_z=0$ in $H\times\R$
the constrained Hessian at $(P_*,0)$ is nonnegative and Fredholm.
\end{prop}
\begin{proof}
\emph{The constraints.}
Integration of monomials gives
\[
 \|U\|_H^2=\frac2\pi\int_\D |U(w)|^2(1-|w|^2)^2\,dA(w).
\]
The Weil--Petersson Bers domain is open in $H$ and $P\mapsto B(P)$
is holomorphic in Hilbert--Schmidt norm \cite[Sections~I.2 and~II.2]{TT}.
To test $DX(P_*)$ from the inner side take a polynomial $P_0$ and put
\[
 V_r(f_*(w))=w f_*'(rw)P_0(w),\qquad
 m_+=(H_+^{-1})',\qquad |w|\le1,\quad 0<r<1 .
\]
Mergelyan approximation on $\overline\Omega$ gives polynomial
velocities in the target, cut off near infinity. With
$n_+(f_*(w))=wf_*'(w)/|f_*'(w)|$ on $\T$, the estimates of
Section~\ref{geo:full} give
\[
 \begin{aligned}
 &\|\Re(\overline{n_+(f_*)}\,V_r(f_*))-|f_*'|\Re P_0\|_{L^1(m_+\,d\theta)}
 \\
 &\qquad\le \|P_0\|_{\infty,\T}\|m_+\|_2
                 \|f_*'(r\,\cdot)-f_*'\|_2\longrightarrow0 .
 \end{aligned}
\]
The two normal lines agree almost everywhere. Density for
$|f_*'|m_+\,d\theta$ and Lemma~\ref{C:flux} again yield rank two.

For such a polynomial motion $W_s$ and $q$ holomorphic near $\overline\Omega$,
\[
 \begin{aligned}
 \Sf(W_s\circ f_*)-P_*&=(\Sf W_s\circ f_*)(f_*')^2,\\
 \|(q\circ f_*)(f_*')^2\|_H^2
 &\le (2/\pi)M^2\int_\Omega |q|^2\,dA,\qquad
 M=\sup_\D(1-|w|^2)|f_*'(w)|<\infty .
 \end{aligned}
\]
Apply this to $q=\partial_s\Sf W_s$ to differentiate in $H$.
For the velocity $V$ of $W_s$, target normalization contributes zero,
so
\[
 DX(P_*)[(V^{(3)}\circ f_*)(f_*')^2]=D(a,b)[V].
\]
Since $DX(P_*)|_H$ is onto, the constraints define, locally at
$(P_*,0)$, a smooth submanifold
\[
 \mathcal M=\{(P,z)\in H\times\R:
       \mathcal F(P,z)=\mathcal F_z(P,z)=0\}.
\]
For the corresponding disk $S'$ the trace has finite energy.
By \eqref{C:normal-speed} and \eqref{G:compare},
\[
 \mathcal F_z=0\quad\Longrightarrow\quad\lambda_0(S')=0 .
\]
Consequently
\[
 I|_{\mathcal M}\ge I_*,
 \qquad T_{(P_*,0)}\mathcal M=\ker DX(P_*)\times\R ,
\]
since both constraint derivatives in $z$ vanish at the base.
The multiplier rule gives \eqref{reg:mult} and nonnegativity
of the constrained Hessian.

\smallskip\noindent
\emph{The Hessian.}
For $U\in H$ set
\[
 G=B(P_*),\quad R=(1-G^*G)^{-1},\quad
 T_U=DB(P_*)[U],\quad N=T_U^*G+G^*T_U .
\]
Twice differentiating the determinant in Section~\ref{A:grunskysec} gives
\begin{align*}
 D^2 I(P_*)[U,U]
 &=24\operatorname{Tr}(RT_U^*T_U)
  +12\operatorname{Tr}\big((R^{1/2}NR^{1/2})^2\big)\\
 &\quad+24\Re\operatorname{Tr}\big(RG^*D^2B(P_*)[U,U]\big).
\end{align*}
For $\|G\|<1$, $R\ge1$ and the second trace on the
first line is nonnegative. Differentiating \eqref{A:grdiag} gives
\[
 |U_n|^2\le6D_n\sum_{j+k=n}|(T_U)_{jk}|^2,\qquad
 \|U\|_H^2\le24\|T_U\|_{\rm HS}^2
       \le24\operatorname{Tr}(RT_U^*T_U).
\]
For the remaining term let $R_k$ be the compression of $RG^*$
to the first $k$ modes. Then
\[
 \sup_{\|U\|_H\le1}
 |\operatorname{Tr}((RG^*-R_k)D^2B(P_*)[U,U])|
 \le C\|RG^*-R_k\|_{\rm HS}\longrightarrow0 .
\]
In the local normalization $f_P(w)=w+O(w^3)$ the Schwarzian
equation and mixed logarithm use finitely many coefficients per entry.
Thus the limit form is compact. On $T_{(P_*,0)}\mathcal M$ the constrained Hessian is
\[
 D^2(I|_{\mathcal M})=D^2I-A D^2\mathcal F_z-B D^2\mathcal F .
\]
The multiplier terms in the $P$ variables are trace class by
Lemma~\ref{reg:factor}. All height terms have finite rank.
Adding and subtracting the height square gives
\[
 D^2(I|_{\mathcal M})=Q_0+K_0,\qquad
 Q_0[(U,s),(U,s)]\ge\|U\|_H^2+s^2,\qquad K_0\text{ compact},
\]
so the Hessian is Fredholm.

\smallskip\noindent
\emph{Regularity by rotations.}
In a Hilbert chart centered at $(P_*,0)$ let $K$ be the kernel
and $\pi^\perp$ the projection onto $K^\perp$. Implicit inversion
gives a smooth $w_K:K\to K^\perp$ near zero. For small $(u,v)\in K\times K^\perp$,
\[
 \pi^\perp\nabla (I|_{\mathcal M})(u+v)=0\ \Longleftrightarrow\
 v=w_K(u).
\]
All nearby critical points lie on this graph. The differentials
of $\Re P_n,\Im P_n$ and $z$ separate tangent vectors. A finite
selection gives smooth coordinates by the inverse function theorem.

For $|\theta|$ small let
\[
 P_\theta(w)=e^{2i\theta}P_*(e^{i\theta}w),\qquad
 P_{\theta,n}=e^{in\theta}P_{*,n}.
\]
The path is continuous in $H$. The three interior values of
$f_*(e^{i\theta}\,\cdot)$ determine its target normalization
$m_\theta$ smoothly. Put $z_\theta=Z(m_\theta S)$. Pairing with
the transported field as after Lemma~\ref{C:full} yields
\[
 \mathcal F(P_\theta,z_\theta)=\mathcal F_z(P_\theta,z_\theta)=0,
 \qquad I(P_\theta)=I_* .
\]
These points are critical. Their selected coordinates are smooth
in $\theta$, hence so is the entire path in $H$. Consequently
\[
 \sum_{n\ge2} n^{2j}|P_{*,n}|^2/D_n<\infty\qquad(j=0,1,\ldots).
\]
Thus $P_*\in C^\infty(\overline\D)$. For independent solutions of
$y''+P_*y/2=0$ representing $f_*$, boundedness and the Wronskian give
\[
 f_*=\frac{y_1}{y_2},\qquad \min_{\overline\D}|y_2|>0,\qquad
 f_*'=\frac{y_1'y_2-y_1y_2'}{y_2^2}\ne0 .
\]
The boundary is Jordan. Kellogg--Warschawski regularity for the
exterior map gives a smooth welding.
\end{proof}

The smooth $\operatorname{Aut}(\D)$ orbit in $H$ lifts to constrained
minima by the same height adjustment. By Lemma~\ref{B:l:frame} its
three independent tangent vectors lie in the constrained kernel.

\subsection{Crossing speeds and thin collars}\label{st:section}

Let $\mathbf n$ be the outward planar unit normal to $\Gamma$.
For a smooth velocity $V$ of $\Gamma$ write $V\cdot\mathbf n=
\Re(\overline{\mathbf n}V)$, and set $V_0(f_*(\zeta))=\zeta f_*'(\zeta)$
for $\zeta\in\T$.

\begin{lemma}\label{st:flux}
For every $V$ with $V\cdot\mathbf n>0$ on $\Gamma$,
\begin{equation}\label{st:formula}
 Db[V]\,Db[V_0]>0 .
\end{equation}
\end{lemma}

Take $p_d(z)=(1-d)z$ for radial smoothing. In a moving chart use
$p_d=\alpha^{-1}((1-\varepsilon d)\alpha)$ as in Section~\ref{geo:collar},
$0<\varepsilon\le1$. Include the limiting parabolic map
$p_d=L_0^{-1}(L_0+i d)$ at $\varepsilon=0$. Set
\[
 P_d=\Sf(f_*\circ p_d),\quad
 v_a=Da[\dot P_0],\quad v_b=Db[\dot P_0],\quad
 \alpha_{\rm loss}=-DI[\dot P_0].
\]
Take right derivatives at $d=0$ and differentials at $P_*$.
Smoothness on $\overline\D$ and $P_d=(P_*\circ p_d)(p_d')^2$ give
$\dot P_0\in H$.

For the radial energy derivative in terms of the Schwarzian action
see \cite[Theorem~1.7]{VPW}. We bound $|v_b|$ and $\alpha_{\rm loss}$
from below up to the parabolic limit.

\begin{prop}\label{st:velocity}
The multiplier $A$ is positive. For both types of smoothing,
uniformly in $0\le\varepsilon\le1$,
\begin{equation}\label{st:strict}
 |v_b|\ge c_1>0,\qquad
 \alpha_{\rm loss}=-A v_a-B v_b\ge c_2>0 .
\end{equation}
\end{prop}
\begin{proof}
By Section~\ref{geo:full}, target normalization contributes zero.
Write $\dot p_0(\zeta)=-\zeta\omega(\zeta)$ on $\T$.
The radial weight is $1$. In a moving chart, up to rotation,
\[
 \alpha(z)=\frac{q_\varepsilon-z}{1-q_\varepsilon z},\qquad
 q_\varepsilon=\frac{2-\varepsilon}{2+\varepsilon},\qquad
 \dot p_0=-\varepsilon\alpha/\alpha' .
\]
Hence
\[
 \omega(\zeta)=\frac{\varepsilon|1-q_\varepsilon\zeta|^2}{1-q_\varepsilon^2}
 =1-\Re\zeta+\tfrac14\varepsilon^2(1+\Re\zeta).
\]
At $\varepsilon=0$, $\dot p_0(z)=(1-z)^2/2$ gives the same formula.
The trace velocity satisfies
\[
 V(f_*(\zeta))=-\omega(\zeta)V_0(f_*(\zeta)),\qquad
 V_0(f_*(\zeta))=|f_*'(\zeta)|\,\mathbf n(f_*(\zeta)).
\]
Set $v_0=\mathbf n(f_*(1))$. On a fixed arc about $1$,
$v_0\cdot\mathbf n\ge1/2$. Off this arc,
$\omega\ge(1-\Re\zeta)/2\ge c_0>0$.
Choose $\delta>0$ small and then $c>0$ small, uniformly in the smoothing.
Then
\[
 (-V+\delta v_0-cV_0)\cdot\mathbf n
 =(\omega-c)|f_*'|+\delta v_0\cdot\mathbf n>0 .
\]
Since $Db[v_0]=0$ by translation invariance, Lemma~\ref{st:flux} gives
\[
 (-v_b-c\,Db[V_0])Db[V_0]>0
 \quad\Longrightarrow\quad |v_b|\ge c|Db[V_0]|>0 .
\]
Since $\Gamma$ is nonround, choose a nonzero column $g_j$ in
\eqref{A:columnloss}. The divided difference of $f_*$ is smooth and
nonvanishing on the closed bidisk, so $g_j\in C^\infty(\overline\D)$.
Retaining this column gives
\[
 \begin{aligned}
 -DI[\dot P_0]
 &\ge \lim_{d\downarrow0}\frac{12}{\pi d}
     \int_{\D\setminus p_d(\D)}|g_j'(w)|^2\,dA(w)\\
 &=\frac{12}{\pi}\int_0^{2\pi}\omega(e^{it})|g_j'(e^{it})|^2\,dt
 \ge c_2>0 .
 \end{aligned}
\]
Indeed $\omega(e^{it})\ge(1-\cos t)/2$ in both families, and
$g_j'$ is not identically zero.

By Proposition~\ref{reg:thm} and polynomial density, $(a,b)$ are
local coordinates on an affine plane through $P_*$ with polynomial
directions. Write $C=C(f_P)$. Since $\mathcal F_{zz}(\Gamma,0)=0$,
\[
 \mathcal F(C,z)=b+az+O((|a|+|b|)z^2+|z|^3),\qquad
 \mathcal F_z(C,z)=a+O((|a|+|b|)|z|+z^2).
\]
Set $a=s>0$ and $b=\pm s^{7/4}$. Locally uniformly in $x$,
\[
 s^{-7/4}\mathcal F(C,s^{3/4}x)\longrightarrow\pm1+x
 \quad\text{in }C^1 .
\]
Thus a root $z=\mp s^{3/4}+o(s^{3/4})$ has
$\mathcal F_z=s+o(s)>0$. For its minimal disk $S'$,
\eqref{C:normal-speed} and \eqref{G:compare} give
\[
 \lambda_0(S')<0 .
\]
Proposition~\ref{A:prop:recovery} gives
\[
 0\le I^L(C)-I_* = A s\pm B s^{7/4}+O(s^2)
\]
for both signs. Hence $A\ge0$, and $A=0$ would force $B=0$,
contradicting $DI\ne0$. The remaining equality follows from
the multiplier identity.
\end{proof}

Extend the two flows to $\overline\D$ as in Section~\ref{A:changes},
with disjoint supports in a thin collar away from $1$. For their
product $\Psi_t$ we have
\[
 \Psi_t=\id\ \text{near }\{w_1,w_2,w_3\},\qquad
 \mu_{\Psi_t^{-1}}(w)=O((1-|w|)^3).
\]
In a moving chart put $q=q_\varepsilon$. Then
\[
 p(w)-w=\frac{d(q-w)(1-qw)}{8/(2+\varepsilon)^2+dq(q-w)} .
\]
For $\alpha=\id$ we have $p(w)-w=-dw$. In both cases $p\T$
is a radial graph. With $\omega$ as above its depth satisfies
\[
 D(\theta)=d\,\omega(e^{i\theta})+O_{C^k}(d^2).
\]
Fix a finite union $J$ of open arcs containing the angular supports
of both extended fields, with $1\notin\overline J$. Then
\[
 c_-d\le D(\theta)\le c_+d\qquad(e^{i\theta}\in\overline J),
 \qquad \|D\|_{C^k(\overline J)}\le C_k d .
\]
In the next lemma allow any radial graph $p\T$ with these bounds.
For $0<c_3<c_-/4$ and $d,|t|$ small take the collar
\[
 K=\{(1-y)e^{i\theta}:e^{i\theta}\in J,\ |y-D(\theta)|<c_3d\}.
\]

\begin{lemma}\label{C:collar}
There are disk diffeomorphisms $B_t$ equal to the identity off $K$
with
\[
 B_0=\id,\qquad B_t(p\T)=\Psi_t(p\T),\qquad
 \|B_t-\id\|_{C^1}\le C|t| .
\]
For each multi-index $\nu$ with $|\nu|\ge1$,
\[
 d^{-1}\|\partial_t^\nu B_t\|_\infty+
 \|\partial_t^\nu B_t\|_{C^1}\le C_\nu .
\]
\end{lemma}

\subsection{Proof of Proposition~\ref{C:main}}\label{geo:thin}\proofdestination{C:main}

\noindent Normalize $F$ by $Fp(w_l)=f_*(w_l)$ for $1\le l\le3$.
With coefficients extended by zero outside $F(\D)$, take
\[
 \mu_{W_t}=F_*\mu_{\Psi_t^{-1}},\qquad W_t(f_*(w_l))=f_*(w_l).
\]
Then $W_tF\Psi_t$ is conformal. For small $d$ the extensions in
Lemma~\ref{C:collar} satisfy
\[
 B_t(p(w_l))=\Psi_t(p(w_l))=p(w_l),\qquad
 W_tF B_t(p\T)=W_tF\Psi_t(p\T)=C_r(t).
\]
Extend $F B_t F^{-1}$ by the identity. The composition rule gives
\begin{equation}\label{C:move}
 Y_t:=W_t\circ(F B_t F^{-1}),\qquad
 Y_t(C_r)=C_r(t),\qquad
 \mu_{Y_t}=F_*\mu_{\Psi_t^{-1}\circ B_t}.
\end{equation}
Since $\Psi_t^{-1}$ is smooth up to $\T$, the $C^1$ bounds of
Lemma~\ref{C:collar} yield, uniformly in $F$,
\[
 \|\mu_{Y_t}\|_\infty\le C|t|,\qquad
 \|\partial_t^\nu\mu_{Y_t}\|_\infty\le C_\nu\quad(|\nu|\ge1).
\]

Take $d_j,\delta_j\to0$ with $C_{r_j}\in\mathcal U_{\delta_j}$.
Reflection across these uniform quasicircles gives uniformly
quasiconformal extensions of $F_jp_j$. The triple rules out collapse
and fixes the limit on the chosen side. Thus
\[
 F_jp_j\longrightarrow f_* \ \text{uniformly on }\overline\D,\qquad
 F_j\longrightarrow f_* \ \text{in }C^\infty_{\rm loc}(\D)
\]
since $p_j\to\id$ smoothly. For $x\in\overline K_j$ take $y$ on
the same radius at depth $D_j(\theta)+2c_3d_j$. Since
$\|D_j\|_{C^1(\T)}=O(d_j)$, for fixed small $c>0$,
\[
 d_\D(x,y)\le C,\quad B(y,cd_j)\subset p_j\D,\quad
 \operatorname{diam}p_j^{-1}(B(y,cd_j))=O(d_j).
\]
Thus $\operatorname{diam}_{\rm sph}F_j(B(y,cd_j))=o(1)$ by uniform
convergence. The ball contains a hyperbolic ball of fixed radius.
Koebe distortion on a larger hyperbolic ball about $y$, in the chart
omitting $f_*(w_1)$, gives uniformly in $x$
\[
 d_{\rm sph}(F_j(x),\Gamma)
 \le d_{\rm sph}(F_j(y),\Gamma)
       +C\operatorname{diam}_{\rm sph} F_j(B(y,cd_j))=o(1).
\]
Indeed $p_j(w_1)$ lies outside the larger ball and $F_j(y)$
stays away from $f_*(w_1)$.

Write a dot for $\partial_{t_i}|_{t=0}$ and put
$\nu_i=\left.\partial_{t_i}\mu_{\Psi_t^{-1}}\right|_{t=0}$.
Since $B_{j,0}=\Psi_0=\id$, \eqref{C:move} gives
\[
 \dot\mu_{Y_j}=(F_j)_*(\nu_i+\db\dot B_j),\qquad
 \supp (F_j)_*(\db\dot B_j)\subset F_j(\overline K_j).
\]
On $\Omega$ the local inverses converge smoothly. For
$\xi\notin\overline\Omega$ any preimages $F_j^{-1}(\xi)$
escape compact subsets of $\D$. Since $\nu_i|_\T=0$ and
$\Area(\Gamma)=0$,
\[
 \dot\mu_{Y_j}\longrightarrow (f_*)_*\nu_i\quad\text{a.e.},
 \qquad \sup_j\|\dot\mu_{Y_j}\|_\infty<\infty .
\]
Let $\dot Y_*$ denote the normalized first variation for $(f_*)_*\nu_i$.
The three-point Cauchy kernel gives $\dot Y_j\to\dot Y_*$ uniformly,
as after Lemma~\ref{C:full}.

For each $j$ take a lift $U_j$ as in the definition of
$\mathcal U_{\delta_j}$. Then
\[
 \mu_{Y_{j,t}\circ U_j}
 =\frac{\mu_{U_j}+\theta_j(\mu_{Y_{j,t}}\circ U_j)}
        {1+\overline{\mu_{U_j}}\theta_j(\mu_{Y_{j,t}}\circ U_j)},
 \qquad \theta_j=\frac{\overline{\partial U_j}}{\partial U_j}.
\]
Here $|\theta_j|=1$ a.e., so the coefficient derivatives are uniformly
bounded. Since $U_j\to\id$ uniformly,
\[
 \left.\partial_{t_i}(Y_{j,t}\circ U_j)\right|_{t=0}
   =\dot Y_j\circ U_j\longrightarrow\dot Y_*
   \quad\text{uniformly}.
\]
Apply Lemma~\ref{C:extension} and Section~\ref{geo:gauge} to
\eqref{C:augeq} and its height derivative. The limiting sphere
variation straightens $h_*\circ\psi^i_{t_i}$ at zero, so
\begin{equation}\label{C:matrixlimit}
 \left.\partial_{t_i}(a,b)(C_{r_j}(t))\right|_{t=0}
       \longrightarrow T(v_i)\qquad(j\to\infty,\ i=1,2).
\end{equation}
The limiting determinant is $1$, proving \eqref{C:det}.

For $C_r\in\mathcal U_\delta$ with lift $U$, the same composition
formula and normalized dependence \cite{AB} give
\[
 \|\mu_{Y_t\circ U}\|_\infty+
 \sup_\xi d_{\rm sph}(Y_t U(\xi),\xi)\le C(\delta+|t|),\qquad
 \|\partial_t^\nu\mu_{Y_t\circ U}\|_\infty\le C_\nu\quad(|\nu|\ge1).
\]
The separated triple $U^{-1}(f_*(w_l))$ has fixed images under
$Y_t U$. Lemma~\ref{C:extension} and the uniform inverse in
\eqref{C:augeq} give the mixed bounds on a smaller box.
\qed

\section{Two geometric volumes}\label{ef:volume}

The equations $\mathcal F=\partial_z\mathcal F=0$ give a cost in
boundary coordinates $x$ and height $z$. First entrance uses the
projection of its sublevel onto $x$. A fixed depth uses the full sublevel.

\subsection{A height test for two disks}\label{jet:sec}

Fix a minimizing disk with profile $P_*$. By \eqref{B:odd}
and \eqref{C:base-height}, in the gauge of Section~\ref{geo:gauge},
\begin{equation}\label{jet:low}
 \mathcal F(P_*,z)=-cz^{2m+1}+O(z^{2m+2}),\qquad c>0,\quad m\ge1 .
\end{equation}
Use $X=(a,b)$ and the multipliers $A,B$ of \eqref{reg:mult}.
Put $E=\ker DX(P_*)\subset\mathcal B_0$.

\smallskip\noindent
\emph{Passing to the full boundary.}\phantomsection\label{dst:transfer}
Orient the reference disk out of the region facing the inner side.
Let $g_\circ$ range over a compact $C^\infty$ family of conformal
embeddings of $\overline\D$ in a bounded chart. Take the boundaries
in a smaller neighborhood of the reference curve in Section~\ref{geo:gauge}.

For $N>0$ and a univalent meromorphic map $G=G_\kappa$ on $\D$,
choose the M\"obius map $T$ by
\[
 s=1-\kappa^N,\qquad \widehat s=1-\kappa^N/2,\qquad
 TG(sw_j)=g_\circ(w_j)\quad(1\le j\le3).
\]
Put $\delta_\kappa=\|\Sf(G(\widehat s\,\cdot))-\Sf g_\circ\|_{\rm B}$.

\begin{lemma}\label{dst:trunc}
If $\delta_\kappa L_\kappa\to0$, then
\[
 \|TG(s\,\cdot)-g_\circ\|_{C^1(\overline\D)}\longrightarrow0 .
\]
\end{lemma}

Let $\widetilde C,\Lambda$ be parametrized Jordan curves in the
same target coordinates, with
\[
 \|\widetilde C-g_\circ\|_{C^1(\T)}=o(1),\qquad
 \|\Lambda-\widetilde C\|_\infty=o(\kappa^3).
\]
For the application to $TG(s\T)$ and $TG(\T)$ we use a single $T$.
Choose $z_0>0$ so that the physical equation \eqref{C:augeq}
is defined throughout $|z|\le 2z_0$ and fix $a_0>0$.

\begin{prop}\label{dst:twodisks}
For some $c_1>0$, uniformly in $|z|\le z_0$ and all small $\kappa$,
\[
 \mathcal F_z(\widetilde C,z)\ge a_0\kappa,\quad
 |\mathcal F(\widetilde C,z)|\le c_1\kappa^2
 \quad\Longrightarrow\quad \#\mathcal D(\Lambda)\ge2 .
\]
\end{prop}

\begin{proof}
In a collar about $g_\circ(\T)$ with outward coordinate $y$, write
$\widetilde C=\{y=h(x)\}$. Since $\|h\|_{C^1}=o(1)$, translation by
$h$ with a fixed cutoff preserves a uniform chart margin.
Flow by an extension of $\partial_y$ for times $\pm\kappa^3$. Then
\[
 C^\pm=\{y=h(x)\pm\kappa^3\},\qquad
 \sup_\Lambda |y-h(x)|\le C\|\Lambda-\widetilde C\|_\infty=o(\kappa^3).
\]
By the short homotopy, $\Lambda$ winds once, separating the closed
inner side of $C^-$ from the closed outer side of $C^+$.
Keep the target coordinates fixed. Lemma~\ref{C:extension} and
Section~\ref{geo:gauge} give
\[
 |\mathcal F(C^\pm,z)-\mathcal F(\widetilde C,z)|\le C\kappa^3,
 \qquad |\mathcal F_{zz}(\widetilde C,z)|\le M
\]
for $|z|\le2z_0$, since the flow gives bounded derivatives of
the lift's Beltrami coefficient and normalizing triple.
Take $0<\theta$ with $M\theta\le a_0/2$, $c_1=a_0\theta/4$ and
$\theta\kappa<z_0$. Taylor's formula gives
\[
 \begin{aligned}
 \mathcal F(C^-,z+\theta\kappa)
   &\ge (a_0\theta-c_1-M\theta^2/2)\kappa^2-C\kappa^3>0,\\
 \mathcal F(C^+,z-\theta\kappa)
   &\le -(a_0\theta-c_1-M\theta^2/2)\kappa^2+C\kappa^3<0 .
 \end{aligned}
\]
Take the closed inner region of the first augmented disk and
the closed outer region of the second. Since $\chi_0\ge0$, both
mean curvature vectors point weakly outwards. For the respective
local normal heights $v_1,v_2$,
\[
 \int_S\chi(v_1-v_2)\,dA_g=2\theta\kappa>0 .
\]
For signed height $\nu$ the two regions contain the open set
\[
 \{(x,\nu):x\in\{\chi>0\},\ v_2(x)<\nu<v_1(x)\}\ne\varnothing .
\]
The graph diffeomorphisms extend to infinity, so a ball in this
set connects within each region to a half-space on its prescribed
side. Lemma~\ref{A:lem:enclosure} and the path argument of
Proposition~\ref{A:prop:recovery} give distinct spanning surfaces.
By \cite[Theorems 1.1 and 2.6]{HLS} there are two stable disks.
\end{proof}

\subsection{Localization at a Jacobi field}\label{nec:sec}

For a converse to Proposition~\ref{dst:twodisks} we use a divided
difference valid even at coalescence.
Call a level \emph{critical} if it spans a degenerate stable disk or
two distinct stable disks. By Section~\ref{A:score} and local constancy
away from degenerate disks in Section~\ref{G:charts},
\[
 T_\kappa<\infty
 \quad\Longrightarrow\quad T_\kappa\in(0,\infty)\cap\partial D_\kappa
 \quad\Longrightarrow\quad
 \exists\,S\in\mathcal D_{1-e^{-T_\kappa}}:\ \lambda_0(S)=0 .
\]

\smallskip\noindent
\emph{Centering at a Jacobi field.}
Let $\Lambda_j$ be uniform quasicircles of finite energy, with
$I^L(\Lambda)\le I_*$ for every noncollapsed limit $\Lambda$.
By \cite[Theorem 2.6]{HLS}, the definition of $\mathcal B$
and Proposition~\ref{B:t:unique},
\[
 \mathcal D(\Lambda)=\{S\},\qquad
 \lambda_0(S)=0\ \Longleftrightarrow\ \Lambda\in\mathcal B .
\]
By \cite[Theorem 1.1]{HLS}, $S$ is the unique properly embedded
minimal surface spanning $\Lambda$.

For $S_j\in\mathcal D(\Lambda_j)$ let $O_j$ face the chosen inner
side. Use Lemma~\ref{A:lem:enclosure} on the two sides, with
enclosures $E_j^\pm$ and boundaries $S_j^\pm$,
\[
 (E_j^-)^c\subset O_j\subset E_j^+\quad\text{up to null sets},
 \qquad S_j^\pm=\partial E_j^\pm .
\]
Recenter at a hull point. For the area and gap estimates of
Proposition~\ref{A:prop:critical-limit}, finite energy suffices for
Lemma~\ref{A:end} on the initial disks. Uniqueness at each limit gives
along a subsequence
\[
\Lambda_j\to\Lambda,\qquad S_j^\pm\to S
   \ \text{locally smoothly with multiplicity one},\qquad
 \liminf_j\operatorname{inj}^\perp(S_j^+)>0 .
\]
Join a closed ball off $S$ to a prescribed half-space on its side.
The opposite enclosure eventually misses the path and ball. Thus $S_j$
accumulates only on $S$ and meets each short transversal across it.
Stable curvature bounds and recentering give for normal projection
$\pi_j:S_j\to S_j^+$,
\[
 \sup_{x\in S_j}d(x,S_j^+)\to0,\qquad
 \inf_{x\in S_j}|\operatorname{Jac}\pi_j(x)|\to1 .
\]
Recenter at the foot of a missed fiber. Its endpoints would lie
on opposite sides of $S_j$ for large $j$, a contradiction. Thus
\[
 \pi_j(S_j)=S_j^+,\qquad \pi_j:S_j\longrightarrow S_j^+
       \ \text{is a proper local diffeomorphism},
\]
since the tube over a compact set is relatively compact.
Height ordering splits the finite cover into graphs.
Connectedness of $S_j$ leaves one sheet.

At a critical level take the positive Jacobi field $\phi_j$ on
a degenerate disk or, for two disks, enclose both as in
Proposition~\ref{A:prop:critical-limit}. In the latter case
$S_j^-=\operatorname{graph}_{S_j^+}u_j$ with $u_j\not\equiv0$. Choose
\[
 v_j=\begin{cases}
   \phi_j/\|\phi_j\|_\infty &\text{at a degenerate disk},\\
   u_j/h_j,\quad h_j=\|u_j\|_\infty>0 &\text{for two disks},
 \end{cases}
 \qquad |v_j(x_j)|\ge1/2 .
\]
Use frames keeping $x_j$ bounded. Interior estimates for the
Jacobi equation or the integrated linearization in that proof give
after extraction,
\[
 x_j\to x,\qquad v_j\to v\ \text{smoothly on compact sets},\qquad
 L_Sv=0,\quad \tfrac12\le|v(x)|\le\|v\|_\infty\le1 .
\]
By Lemma~\ref{A:spectral} the limit minimizes in $\mathcal B$
and $v$ is a nonzero multiple of the positive null field.

For $P=\Sf u$ minimizing, let $S,\phi$ denote its disk and positive
Jacobi field. With $p_u$ from Section~\ref{A:sec:centering} put, for $D\ge0$,
\[
 \mathcal P_D=\{P:\exists\,x\in S,\ d(x,p_u(0))\le D,\
                            \phi(x)\ge\tfrac12\|\phi\|_\infty\}.
\]
Equivariance of $p_u$ makes this condition independent of target
normalization.

\begin{prop}\label{nec:compact}
For every finite $D\ge0$, $\mathcal P_D$ is compact in $H$.
\end{prop}
\begin{proof}
Take $P_j=\Sf f_j\in\mathcal P_D$, $\Gamma_j=f_j(\T)$.
Fix three interior values. Reflection and
\cite[Proposition 2.9]{RW} give, after extraction,
\[
 f_j\longrightarrow u\ \text{uniformly on }\overline\D,\qquad
 P_j\longrightarrow P=\Sf u\ \text{locally uniformly}.
\]
For any noncollapsed $\Lambda=\lim M_j\Gamma_j$ fix preimages
of three separated boundary values. Local Schwarzian convergence
and Proposition~\ref{A:energy} give
\[
 I^L(\Lambda)\le\liminf_j I^L(M_j\Gamma_j)=I_* .
\]
Take $x_j$ as in the definition of $\mathcal P_D$.
Since $p_{f_j}(0)\to p_u(0)$ by two-jet convergence, $x_j$ stays
bounded. The preceding argument gives a minimizing limit and
\[
 d(x,p_u(0))\le D,\qquad
 v(x)\ge\tfrac12\ge\tfrac12\|v\|_\infty ,
 \qquad P\in\mathcal P_D .
\]
For the interior Grunsky matrices, entrywise convergence and
the energy bound give $B_j\rightharpoonup B$ weakly in the
Hilbert--Schmidt space. In the expansion
\[
 I=12\sum_{k\ge1}k^{-1}\operatorname{Tr}((B^*B)^k)
\]
each term is lower semicontinuous by finite compressions. Since
the total energies converge, Fatou's lemma for $k\ge2$ gives
$\limsup_j\|B_j\|_{\rm HS}^2\le\|B\|_{\rm HS}^2$. Thus
\[
 B_j\to B\ \text{in Hilbert--Schmidt norm},\qquad
 \|P_j-P\|_H^2\le24\|B_j-B\|_{\rm HS}^2\to0
\]
by \eqref{A:grdiag}.
\end{proof}

\subsubsection{The approximate equations}

Take a horizon $t_\kappa$ with $\kappa t_\kappa\to I_*$ and fix
a precision $N_{\rm err}>0$.
For fixed $a'>I_*$ use the common H\"older exponent $\eta_0$ from
reflection and Corollary~\ref{A:uniform} up to $a'/\kappa$. Choose
\[
 L_1>2N_{\rm err}+2,\qquad M\ge4,\qquad M\eta_0>2L_1+1 .
\]
At $\varepsilon=2^{-j}$, $j\ge1$, take $\lceil2\pi/\varepsilon\rceil$
equally spaced $\zeta\in\T$ and $\alpha=M_{\zeta,\varepsilon}L_0$.
For $0<s<1$ write $S_sP(w)=s^2P(sw)$. Put
\[
 \begin{gathered}
 P_\alpha=\Sf(f\circ\alpha),\qquad
 Q_\alpha=S_{1-\kappa^M}P_\alpha,\qquad
 Q'_\alpha=S_{1-\kappa^{M+8}}P_\alpha,\\
 d=e^{-t}/\varepsilon,\qquad p_d=\alpha^{-1}\circ((1-e^{-t})\alpha).
 \end{gathered}
\]
Use the gauge of Section~\ref{geo:gauge} at a minimizing $P_0$. The source triple may depend
smoothly on finitely many Taylor coefficients, with the target
triple and normalization at $P_0$ fixed. Set
\[
 \mathcal J(P,z_1,z_2)=
 \left(\int_0^1 \mathcal F_z(P,(1-s)z_1+s z_2)\,ds,\
                    \mathcal F(P,z_1)\right).
\]
Its first entry is the divided difference, equal to $\mathcal F_z(P,z_1)$
on the diagonal.

Fix $D<\infty$, $P_0\in\mathcal P_D$ and a small interval $|z|<z_0$.
Take a sequence $\kappa\downarrow0$ and critical levels $t\le t_\kappa$
with the stated quasicircle bound and all noncollapsed limits
of energy at most $I_*$.
For $r=1-e^{-t}$ take charts satisfying
\[
 d\to0,\qquad d_{\HH^3}(x,p_{f_r\alpha}(0))\le D,\qquad
 Q_\alpha\ \text{in a sufficiently small Bers neighborhood of }P_0 .
\]
Here $x$ is a point where the field or graph difference attains
at least half its supremum in modulus. Normalize
$(f\alpha)p_d$ and $(f\alpha)((1-\kappa^M)\id)p_d$ by the triple
of the second. Set $P=p_d^*Q_\alpha$ and $R_0=L_1L_\kappa$. Then
\[
 \kappa^{M\eta_0}e^{2R_0}=o(\kappa),\qquad
 e^{-R_0/2}=o(\kappa^{N_{\rm err}+1}).
\]
These control the recentered boundary discrepancy and the graph
cutoff at radius $R_0$, respectively. Take the compact heights $z_1,z_2$
of the two enclosures, or repeat the height of a degenerate disk,
in the common normalization.

\begin{lemma}\label{ef:gap}
For all sufficiently small $\kappa$, $|z_i|<z_0$ with $z_1\ne z_2$
for distinct enclosing boundaries, and
\[
 \begin{aligned}
 |\mathcal F(P,z_1)|&\le Ce^{-R_0/2},\\
 |\mathcal F_z(P,z_1)|&\le Ce^{-R_0/2} &&(z_1=z_2),\\
 |\mathcal F(P,z_2)-\mathcal F(P,z_1)|&\le Ce^{-R_0/2}|z_2-z_1|
                                    &&(z_1\ne z_2).
 \end{aligned}
\]
\end{lemma}

By Proposition~\ref{nec:compact} choose a finite cover by these
gauge neighborhoods. All $o(1)$ bounds are deterministic and uniform
over the levels. When both cases occur, choose charts separately.

\begin{prop}\label{nec:main}
For $D$ sufficiently large there are events $\Omega_\kappa$ with
$\Prob_\kappa(\Omega_\kappa^c)\le\kappa^3$ on which every critical
level $t\le t_\kappa$ admits a grid chart satisfying
\begin{equation}\label{nec:place}
 \begin{gathered}
 \kappa\log(1/\varepsilon)=I_*+o(1),\qquad d=o(1),\\
 \operatorname{dist}_{\rm B}(Q_\alpha,\mathcal P_D)
          +\|Q'_\alpha-Q_\alpha\|_{\rm B}=o(1).
 \end{gathered}
\end{equation}
For each $Q\in\{Q_\alpha,Q'_\alpha\}$ and each gauge of the cover
containing $Q$, there are heights $|z_i|<z_0$ with
\begin{equation}\label{nec:two}
 |\mathcal J(p_d^*Q,z_1,z_2)|\le\kappa^{N_{\rm err}} .
\end{equation}
A degenerate disk gives $z_1=z_2$, in particular at $T_\kappa$
if $T_\kappa\le t_\kappa$. Two disks admit a choice with
$z_1\ne z_2$.
\end{prop}

\subsubsection{Proof of Proposition~\ref{nec:main}}\proofdestination{nec:main}

\noindent Use a metric for compact-open convergence. For
$a\in\{I_*\}\cup(\mathbb Q\cap(0,I_*))$ and integers $l\ge1$ set
\[
 r_{a,l}=1-e^{-(a+1/l)/\kappa},\qquad
 \mathcal V_{a,l}=\{P:\operatorname{dist}(P,\mathcal K_\D(a+2/l))<1/l\}.
\]
By Lemma~\ref{A:control}, outside an event of probability
$\le C_{a,l}e^{-c_{a,l}/\kappa}$, simultaneously in the indicated ranges,
\[
 \begin{aligned}
 \Sf(f\circ\beta_z)&\in\mathcal V_{a,l}
                   &&(|z|\le r_{a,l}),\\
 \Sf(f_s\circ\alpha)&\in\mathcal V_{a,l}
                   &&(0<s\le r_{a,l},\ \alpha\in\operatorname{Aut}(\D)).
 \end{aligned}
\]
Enumerate the conditions,
starting with the quasicircle bound at $a'/\kappa$ in
Corollary~\ref{A:uniform}. For their failure events $E_j$ take
$k(\kappa)\to\infty$ sufficiently slowly that
\[
 \Prob_\kappa\!\left(\bigcup_{j\le k(\kappa)}E_j\right)
 \le\sum_{j\le k(\kappa)}C_j e^{-c_j/\kappa}\le\kappa^3/2 .
\]
Outside this union, any sequence of profiles as above with
$\limsup\kappa\log(1/(1-|z|))\le a$ or
$\limsup\kappa\log(1/(1-s))\le a$, respectively, has
\[
 P\longrightarrow P_\infty
 \quad\Longrightarrow\quad
 P_\infty\in\bigcap_{l\ge1}\mathcal K_\D(a+2/l)=\mathcal K_\D(a).
\]
Indeed the bounds hold eventually for each $l$ and the compact
sublevels are nested. With $a=I_*$, Lemma~\ref{A:allcenters} gives energy
at most $I_*$ for every noncollapsed level limit up to $t_\kappa$.

\smallskip\noindent
\emph{Choice of chart.}
For a sequence of critical levels set $r=1-e^{-t}$, $f_r=f(r\,\cdot)$
and take $x$ as above. The hull and Morse estimates in the proofs
of Lemmas~\ref{A:end} and~\ref{A:allcenters} give
\[
 q\in\D,\qquad d_{\HH^3}(x,p_{f_r}(q))\le C .
\]
Thus $x$ stays bounded in the frame $f_r\beta_q$ normalized at an
interior triple. Every limit minimizes. Set $z=rq$. Then
\[
 f_r\beta_q=f\beta_z\,p,\qquad
 p=\beta_z^{-1}(r\beta_q).
\]
After a rotation with $a=|q|$, this is
\[
 p(w)=\frac{cw}{1+bw},\qquad
 c=\frac{r(1-a^2)}{1-r^2a^2},\qquad b=\frac{a(1-r^2)}{1-r^2a^2}.
\]
Take limits $\Sf(f\beta_z)\to P$ and $p\to p_\infty$ along a
subsequence. A constant $p_\infty$ would give zero Schwarzian.
Otherwise
\[
 I_*=I(p_\infty^*P)\le I(P)\le I_* .
\]
By \eqref{A:columnloss}, $p_\infty$ is onto. Thus $|p'(0)|\to1$.
Since
\[
 1-|p'(0)|=\frac{(1-r)(1+r|q|^2)}{1-r^2|q|^2},
\]
we have $(1-r)/(1-|z|)\to0$. The raw limit minimizes. The rational
horizons and $1-|z|\ge e^{-t_\kappa}$ therefore imply
\[
 \kappa\log(1/(1-|z|))\to I_* .
\]
Take $\varepsilon$ dyadic within a factor two of $1-|z|$ and the
nearest grid angle to $\arg z$. The disk distance formula gives
\[
 d_\D(z,\alpha(0))+d_\D(q,\alpha(0))=O(1),\qquad
 d=e^{-t}/\varepsilon\to0 .
\]
By Lemma~\ref{A:allcenters} take $D$ large enough that
\[
 d_{\HH^3}(x,p_{f_r\alpha}(0))
 \le C+d_{\HH^3}(p_{f_r}(q),p_{f_r}(\alpha(0)))\le D .
\]
Since $p_d\to\id$ smoothly and $\Sf(f_r\alpha)=p_d^*P_\alpha$,
all limits of $P_\alpha$ lie in $\mathcal P_D$ by the Jacobi field
argument above. The first two limits in \eqref{nec:place} are uniform.

\smallskip\noindent
\emph{From compact-open to Bers convergence.}
Fix $M\ge4$, $P_0\in\mathcal P_D$ and $\delta>0$. There is a
compact-open neighborhood $\mathcal O$ of $P_0$ and $b>0$ such
that, uniformly over the grid with
$\kappa\log(1/\varepsilon)\ge I_*/2$,
\begin{equation}\label{nec:upgrade}
 \Prob\{P_\alpha\in\mathcal O,\
           \|Q_\alpha-P_0\|_{\rm B}>\delta\}
      \le C e^{-(I_*+b)/\kappa}.
\end{equation}
Let $\psi_{\rm cut}$ be the welding of the smooth template $P_0$
cut off on the arc of scale $\kappa^4$ as in Section~\ref{tight:sec}.
At zero flow parameters apply the insertion of Lemma~\ref{late:lik}
to the welding $\omega$,
\[
 T\omega=\omega\circ\alpha\psi_{\rm cut}\alpha^{-1},\qquad
 \varepsilon\le e^{-I_*/(2\kappa)}=o(\kappa^4).
\]
For $R=1-\kappa^{M+4}$, \eqref{C:buffer} and \eqref{late:near} give
\[
 \|Q_\alpha(T\omega)-P_0\|_{\rm B}
 \le C\big(\|S_R P_\alpha(\omega)\|_{\rm B}+\kappa^4\big)
\]
on a small input ball chosen to give error at most $\delta$.
By \eqref{A:early}, for some $b>0$ the complementary probability is
$O(e^{-2b/\kappa})$, absorbing $\kappa^{-M-4}$.

By \eqref{motion:matrix},
\[
 G=B[\psi_{\rm cut}]\longrightarrow G_*=B(P_0)
 \quad\text{in trace norm},\qquad \|G\|\le q<1 .
\]
Let $G_k$ be the compression to the first $k$ rows and columns.
Since $\|B(P)\|\le1$, logarithmic differentiation on the segment gives
\[
 \left|\log\frac{|\det(1-G^*B(P))|}{|\det(1-G_k^*B(P))|}\right|
 \le (1-q)^{-1}\|G-G_k\|_1 .
\]
The compression uses only finitely many entries of $B(P)$, and
$\lim_{k\to\infty}\limsup_{\kappa\downarrow0}\|G-G_k\|_1=0$.
Thus, as $\kappa\downarrow0$ and $P\to P_0$ locally uniformly,
\[
 -\mathcal E(G)-24\log|\det(1-G^*B(P))|\longrightarrow
 \mathcal E(G_*)=I_*
\]
by entrywise continuity and \eqref{A:polarH}. Shrink $\mathcal O$.
By \eqref{late:det}, $\nu_\kappa$-almost surely,
\[
 P_\alpha\in\mathcal O
 \quad\Longrightarrow\quad
 \frac{dT_*\nu_\kappa}{d\nu_\kappa}\ge e^{(I_*-b)/\kappa}.
\]
For the event $E_\delta$ in \eqref{nec:upgrade},
\[
 \nu_\kappa(E_\delta)\le e^{-(I_*-b)/\kappa}(T_*\nu_\kappa)(E_\delta)
              \le C e^{-(I_*+b)/\kappa}.
\]

Intersect the neighborhoods of \eqref{nec:upgrade} for $M,M+8$ at each $P_0$.
Let $b'$ be the minimum of $I_*$ and all exponents $b$ in a
finite subcover of $\mathcal P_D$. On
$|\kappa\log(1/\varepsilon)-I_*|\le b'/2$ the union bound costs at most
\[
 C_\delta e^{-(I_*+b')/\kappa}
       \sum_{2^j\le e^{(I_*+b'/2)/\kappa}}2^j
 \le C'_\delta e^{-b'/(2\kappa)} .
\]
For fixed $\delta$ the selected charts eventually lie in this
band with raw profiles in the cover. Off this exception,
each selected chart admits $P_0\in\mathcal P_D$ with
\[
 \max\{\|Q_\alpha-P_0\|_{\rm B},\|Q'_\alpha-P_0\|_{\rm B}\}\le\delta .
\]
Take $\delta=\delta(\kappa)\downarrow0$ slowly enough to retain
these inclusions with $C'_\delta e^{-b'/(2\kappa)}\le\kappa^3/2$.
The intersection $\Omega_\kappa$ of the two good events satisfies
\[
 \Prob_\kappa(\Omega_\kappa^c)
 \le\kappa^3/2+C'_\delta e^{-b'/(2\kappa)}\le\kappa^3 .
\]
On $\Omega_\kappa$ we have \eqref{nec:place}. By compactness both
truncations fit a common gauge. In every applicable gauge
Lemma~\ref{ef:gap} bounds the derivative
or the divided difference, giving
\[
 |\mathcal J(p_d^*Q,z_1,z_2)|\le C e^{-R_0/2}=o(\kappa^{N_{\rm err}}).
\]
Only profile and curve tests enter the events. The subsequence
argument gives uniformity in the levels and the finite gauge family.
\qed

\subsubsection{Uniform estimates under radial restriction}

For Section~\ref{law:price} fix a gauge at $P_0\in\mathcal P_D$.
Let $R=\Sf g_R$ be near $P_0$ in Bers norm, where $g_R$ ranges over
a compact $C^\infty$ family of normalized conformal embeddings of
$\overline\D$ in a bounded chart. Take holomorphic embeddings $p_d:\D\to\D$ smooth
up to the circle with
\[
 \|p_d-\id\|_{C^1(\overline\D)}\le Cd .
\]
This includes the preceding maps and their conjugates by a compact
family of automorphisms. Fix $0<\xi<1$ and an integer $k\ge0$.

\begin{lemma}\label{nec:trace}
In sufficiently small neighborhoods, uniformly in $R$ and $|z|\le z_0$,
\[
 \max_{0\le j\le k}
 \|D_P\partial_z^j\mathcal F(R,z)(p_d^*-1)\|_{\mathcal B_0'\!}
       \le C_{\xi,k}d^\xi .
\]
The same bound holds for the two tests of $\mathcal J$ with
$|z_1|,|z_2|\le z_0$, including their fixed-order height
derivatives after increasing $k$.
\end{lemma}

\subsection{A finite-dimensional constrained minimum}\label{germ:sec}

We use a local normalization in which source rotations have no
effect on the physical curve. Write
$U_\theta P(w)=e^{2i\theta}P(e^{i\theta}w)$.
Choose $n_0$ with $P_{*,n_0}\ne0$ and set
\[
 \beta(P)=n_0^{-1}\arg(P_{n_0}/P_{*,n_0})
\]
with the branch through zero. For the fixed inner triple $w_j$
choose the representative $f_P$ by
\[
 f_P(e^{-i\beta(P)}w_j)=f_*(w_j)
 \quad\Longrightarrow\quad
 f_{U_\theta P}(w)=f_P(e^{i\theta}w)\quad(|\theta|\ \text{small}).
\]
Use $\mathcal F$ in this normalization.
Write
\[
 X_z(P)=(\partial_z\mathcal F(P,z),\mathcal F(P,z)).
\]
Interior evaluation and M\"obius normalization are real analytic
in $P$. The target adjustment contributes zero to the differential
by Section~\ref{geo:full}. Thus
\[
 DX_0(P_*)=DX(P_*),\qquad \ker DX_0(P_*)=E .
\]
At $P_*$ both normalizations give the same function of $z$.
Thus \eqref{jet:low} and \eqref{reg:mult} hold with the same $c,m,A,B$.
The chosen normalization gives
\[
 I(U_\theta P)=I(P),\qquad X_z(U_\theta P)=X_z(P).
\]

\begin{lemma}\label{germ:ana}
The map $(P,z)\mapsto\mathcal F(P,z)$ is real analytic near
$(P_*,0)$ in $\mathcal B_0\times\R$.
\end{lemma}

\subsubsection{Minimization over the high coefficients}

Let $D_{\rm low}$ span two real Taylor columns mapped to a basis
by $DX_0(P_*)$, and let $\Pi^\circ$ delete them.
Let $\Pi_N$ truncate at mode $N$, keeping both columns. On $H$ this
is orthogonal projection. In orthonormal coordinates on the range
of $L_N=\Pi_N\Pi^\circ$, consider
\[
 \min_P I(P)\quad\text{subject to}\quad
 X_z(P)=0,\quad L_N(P-P_*)=x
\]
locally at $P_*$. Write $R_N(x,z)$ for the minimizer and
$\lambda_N,r_N$ for the multipliers in the stationary system
\begin{equation}\label{germ:kkt}
 \begin{aligned}
 L_N(R_N-P_*)&=x,\qquad X_z(R_N)=0,\\
 DI(R_N)&=\lambda_N D_P X_z(R_N)+r_N L_N .
 \end{aligned}
\end{equation}
Put $J_N=I(R_N)-I_*$ and, for $\delta>0$, use the norm
\[
 \|P\|_{H,\delta}^2=4\sum_{n\ge2}e^{2\delta n}|P_n|^2/D_n .
\]

\begin{prop}\label{germ:high}
For all sufficiently large $N$ the local minimizer and multipliers
exist uniquely and are real analytic near $(0,0)$, with
\[
 R_N(0,0)=P_*,\qquad \lambda_N(0,0)=(A,B).
\]
For some $\delta_H>0$, $R_N$ is analytic in $\|\cdot\|_{H,\delta_H}$.
The excess satisfies
\begin{align}
 J_N&\ge0,\quad D_xJ_N=r_N,\quad
 \partial_zJ_N=-(\lambda_N)_1\partial_z^2\mathcal F(R_N,z),
 \quad |\nabla J_N|\le C_N\sqrt{J_N},\label{germ:grad}\\
 J_N(0,z)&=\big((2m+1)c A+o_{N\to\infty}(1)\big)z^{2m}
                               +O_N(|z|^{2m+1}).\label{germ:order}
\end{align}
On the same constraints in a small neighborhood,
\begin{equation}\label{germ:convex}
 c_0\|P-R_N(x,z)\|_H^2
 \le I(P)-I_*-J_N(x,z)
 \le C_0\|P-R_N(x,z)\|_H^2
\end{equation}
for $c_0,C_0>0$. All constrained minimizers of energy $I_*$
in the chart extend holomorphically to a common larger disk.
\end{prop}

\begin{proof}
Let $J_0:\R^2\to D_{\rm low}$ invert $DX_0(P_*)$ on $D_{\rm low}$.
For $u$ close to zero in $D_{\rm low}^\perp$ solve $X_z(P)=0$ as
\[
 P=P(u,z)=P_*+u+J_0 t(u,z).
\]
This parametrization is analytic by Lemma~\ref{germ:ana}.
The Grunsky map is holomorphic in Hilbert--Schmidt norm.
As in Proposition~\ref{reg:thm}, \eqref{C:normal-speed} and
\eqref{G:compare} give a degenerate stable disk on $X_z(P)=0$. Thus
\[
 G(u,z)=I(P)-I_*=-12\log\det(1-B(P)^*B(P))-I_*\ge0 .
\]
Let $Q_{\rm fix},Q_{\rm rot}$ be the constrained Hessians at
$(P_*,0)$ in the fixed and rotated normalizations.
For $(U,s)\in(E\cap H)\times\R$,
\[
 \Im(U_{n_0}/P_{*,n_0})=0
 \ \Longrightarrow\ \beta(P_*+tU)=0\quad(|t|\ll1)
 \ \Longrightarrow\ (Q_{\rm rot}-Q_{\rm fix})[(U,s),(U,s)]=0 .
\]
Indeed the two constraints agree along $(P_*+tU,ts)$ and the
multipliers coincide. By polarization the difference has finite rank.
Hence $Q_{\rm rot}$ is Fredholm by Proposition~\ref{reg:thm}
and nonnegative since $G$ has a minimum at zero. Put $K_*=\ker Q_{\rm rot}$,
$T=1-J_0 DX_0(P_*)$, $u=x+y$, $y\in(1-\Pi_N)H$.
For unit vectors $v_N\in(1-\Pi_N)H$,
\[
 v_N\rightharpoonup0,\qquad Tv_N\rightharpoonup0,\qquad
 \|Tv_N\|_H\ge\|\Pi^\circ Tv_N\|_H=1 .
\]
The Hessian of $G$ on $(v_N,0)$ is the constrained Hessian on
$(Tv_N,0)$. Its gap off the finite-dimensional kernel gives
\[
 D_y^2G(0,0)[v_N,v_N]\ge
 c_1\operatorname{dist}((Tv_N,0),K_*)^2\ge c_1(1-o(1)).
\]
Continuity gives a common positive lower bound near zero for large $N$.
Analytic inversion yields $y_N(x,z)$ with $D_yG(x+y_N,z)=0$.
For $R_N=P(x+y_N,z)$, projection and the parametrization give
\[
 \|y-y_N\|_H\le\|P(x+y,z)-R_N\|_H\le C\|y-y_N\|_H.
\]
Taylor's formula gives \eqref{germ:convex}. The chosen columns
make $D_P(X_z,L_N)$ onto, with kernel tangent to the $y$ fiber.
Hence \eqref{germ:kkt} has unique analytic multipliers, with
$(\lambda_N,r_N)=((A,B),0)$ at zero by \eqref{reg:mult}.

Differentiate \eqref{germ:kkt} on the constraints,
\[
 dJ_N=\lambda_N D_P X_z(R_N)\,dR_N+r_N\,dx
     =r_N\,dx-(\lambda_N)_1\partial_z^2\mathcal F(R_N,z)\,dz .
\]
On a smaller box, bounded second derivatives give for $v=(x,z)$
and small fixed $\tau>0$
\[
 0\le J_N(v-\tau\nabla J_N(v))
 \le J_N(v)-\tfrac{\tau}{2}|\nabla J_N(v)|^2 .
\]

At $u=0$ the two equations give
\[
 P(0,z)-P_*=O_H(|z|^{2m}),\qquad
 t(0,z)=\big((2m+1)c z^{2m},0\big)+O(|z|^{2m+1}).
\]
Hence $G(0,z)=(2m+1)c A z^{2m}+O(|z|^{2m+1})$.
Let $g(z)=\nabla_u G(0,z)\in D_{\rm low}^\perp$. Since $g(0)=0$,
for small $|z|$ and fixed $\tau>0$ with $\tau\sup\|D_u^2G\|\le1$,
\[
 0\le G(-\tau g(z),z)
 \le G(0,z)-\tfrac{\tau}{2}\|g(z)\|_H^2
 \quad\Longrightarrow\quad \|g(z)\|_H=O(|z|^m).
\]
By real analyticity, for some $g_m\in D_{\rm low}^\perp$,
\[
 g(z)=z^m g_m+O_H(|z|^{m+1}),\qquad
 \epsilon_N=\|(1-\Pi_N)g_m\|_H\longrightarrow0 .
\]
Decreasing $c_0$ uniformly in $N$, strong convexity gives, for
$y_N=y_N(0,z)$,
\[
 J_N(0,z)=G(y_N,z)\ge G(0,z)+\langle g(z),y_N\rangle_H+c_0\|y_N\|_H^2 .
\]
Hence
\[
 \begin{aligned}
 0\le G(0,z)-J_N(0,z)
 &\le \sup_{y\in(1-\Pi_N)H}
       \big(-\langle g(z),y\rangle_H-c_0\|y\|_H^2\big)\\
 &\le C\|(1-\Pi_N)g(z)\|_H^2
 \le C(\epsilon_N+|z|)^2|z|^{2m}.
 \end{aligned}
\]
Analyticity now gives \eqref{germ:order}.

For the weighted norm, make the substitutions
\[
 L_N\mapsto L_NU_{-\theta},\qquad
 x\mapsto x+L_N(P_*-U_{-\theta}P_*)
\]
in \eqref{germ:kkt}. Only finitely many modes enter these substitutions.
Let $D=D_P(X_0,L_N)(P_*)$ and
$Q=D_P^2(I-(A,B)X_0)(P_*)$.
Surjectivity and coercivity give
\[
 DD^*\ge c_N\mathrm{Id},\qquad Q|_{\ker D}\ge c\,\mathrm{Id}
 \quad\Longrightarrow\quad
 \begin{pmatrix} Q &-D^*\\D&0\end{pmatrix}
 \ \text{is invertible}.
\]
Indeed solve the constraints by $D^*(DD^*)^{-1}$, the projected
equation on $\ker D$ by coercivity, then recover the multipliers.
The solution is analytic in $(\theta,x,z)$. For real parameters,
invariance, strong continuity of rotations and local uniqueness
identify the profile as $U_\theta R_N(x,z)$.

Complexify each real rotation block. Its $j$th derivative at zero
is $n^j$ times an isometry on mode $n$. Continuing each finite-mode
identity and applying Cauchy's estimate gives for nearby complex $(x,z)$,
\[
 \|(n^j(R_N)_n)_{n\ge2}\|_H\le C j!\delta^{-j},\qquad
 \|R_N\|_{H,\delta'}\le C\sum_{j\ge0}(\delta'/\delta)^j
 \quad(0<\delta'<\delta).
\]
For $0<\delta_H<\delta'$ the Taylor truncations converge locally uniformly,
\[
 \|(1-\Pi_k)R_N\|_{H,\delta_H}
 \le e^{-k(\delta'-\delta_H)}\|R_N\|_{H,\delta'} .
\]
This proves weighted analyticity. At energy $I_*$,
\eqref{germ:convex} forces $P=R_N(x,z)$. For $1<r<e^{\delta_H}$,
\[
 \sum_{n\ge2}|P_n|r^{n-2}\le\tfrac12\|P\|_{H,\delta_H}
 \left(\sum_{n\ge2} D_n e^{-2\delta_H n}r^{2n-4}\right)^{1/2}<\infty .\qedhere
\]
\end{proof}

The normalized inner maps are univalent on a common larger disk,
after shrinking the parameter box. Indeed solve
\[
 y_i''+\tfrac12 R_N y_i=0,\qquad y_1'y_2-y_1 y_2'=1,\qquad
 f_{R_N}=y_1/y_2
\]
with the prescribed normalization. At $P_*$ compactness and local
injectivity extend the embedding past $\T$. Continuous dependence
of the solutions in $C^1$ on a slightly smaller closed disk preserves
the embedding.

\subsubsection{Height sublevels and variation of the profile}

Let $h_1,\ldots,h_b$ be real analytic germs at $0\in\R^d$ with
values in a real Banach space $V$. Fix a separating family
$(l_i)_{i\in I}$ of continuous real linear functionals on $V$.

\begin{lemma}\label{germ:secants}
There exist a finite set $F\subset I$ and real analytic $V$-valued
germs $(v_i)_{i\in F}$ such that for $i,k\in F$ and $1\le j\le b$,
\[
 l_k(v_i)=\delta_{ki},\qquad
 h_j=\sum_{i\in F}l_i(h_j)v_i,\qquad
 \|h_j\|\le C\sum_{i\in F}|l_i(h_j)|.
\]
On a smaller neighborhood the normalized nonzero values of the
$h_j$ form a relatively compact set in $V$. The same conclusions
hold for differences $h_j(x)-h_j(y)$ in the two variables $(x,y)$.
\end{lemma}

Test profiles in the weighted space of Proposition~\ref{germ:high}
by real Taylor coordinates and covectors in $\mathcal B_0'$ by
polynomials. The covectors $D_P\mathcal F(R_N(x,z),z)$ and their
differences are analytic families by Lemma~\ref{germ:ana}.
For any such covector family $h$,
\begin{equation}\label{germ:tail}
 \sup_{h\ne0}\sup_{\substack{\Pi_jP=0\\\|P\|_{\rm B}\le1}}
 \frac{|h(P)|}{\|h\|_{\mathcal B_0'}}
 \ \longrightarrow\ 0\qquad(j\to\infty)
\end{equation}
locally. Indeed represent a unit covector $\ell$ via
$J_{\rm B}$ by a measure $\mu$ of norm one. For
$0<r<R<1$ and $\Pi_jP=0$, Cauchy's estimate gives
\[
 |\ell(P)|=\left|\Re\int J_{\rm B}P\,d\mu\right|
 \le \|P\|_{\rm B}
    \left(|\mu|(\{|w|>r\})+C_{r,R}(r/R)^{j-1}\right).
\]
Take $j\to\infty$ and then $r\uparrow1$. Lemma~\ref{germ:secants}
gives uniformity by compactness. Hahn--Banach identifies the
restriction norm with distance to the span of the retained tests.

On a small closed $(x,z)$ box let $K$ range over components
of $\{z:J_N(x,z)\le h\}$ for $h>0$. Constants may depend on $N$.

\begin{prop}\label{germ:osc}
For all sufficiently large $N$, on a sufficiently small box
each vertical sublevel has at most $2m+1$ components and
\begin{equation}\label{germ:oscbound}
 |K|\le C h^{1/(2m)},\qquad
 \int_K \|\partial_z R_N(x,z)\|_{H,\delta_H}\,dz\le C\sqrt h .
\end{equation}
The integral bound holds in particular in $H$ and in each
fixed $C^k(\overline\D)$ norm.
\end{prop}

\begin{proof}
It suffices to take $h\le1$, since the box is compact.
Choose $N_0$ with positive leading coefficient in \eqref{germ:order}.
On a small box $\partial_z^{2m}J_{N_0}>0$. By
Lemma~\ref{germ:secants}, for all sufficiently large $N\ge N_0$
and parameters $v,v'$ in a smaller box,
\[
 \|\Pi^\circ(R_{N_0}(v)-R_{N_0}(v'))\|_H
 \le C|L_N(R_{N_0}(v)-R_{N_0}(v'))| .
\]
By \eqref{germ:order} we may also take $\partial_z^{2m}J_N\ge c_1>0$
locally. Rolle's theorem bounds the number of components. On a
nontrivial component $K$ the $2m$-th forward difference at
$2m+1$ equally spaced points gives
\[
 c_1(|K|/(2m))^{2m}\le 2^{2m}h
\]
by $0\le J_N\le h$, approximating endpoints from inside if necessary.

Write $x_0=\Pi_{N_0} x$. At each $z\in K$ the profile $R_N(x,z)$
is feasible in the coarser problem, so \eqref{germ:convex} gives
\[
 0\le J_{N_0}(x_0,z)\le h,\qquad
 \|R_N(x,z)-R_{N_0}(x_0,z)\|_H\le C\sqrt h.
\]
Since $L_NR_N(x,z)$ is fixed on $K$, the choice of $N$ yields
\[
 \operatorname{osc}_K\Pi^\circ R_{N_0}
 \le C\operatorname{osc}_K L_N R_{N_0}\le C'\sqrt h .
\]
For any Banach-valued $C^m$ function $f$ on $K$ we have
\[
 \int_K\|f'\|\le C_m\big(\operatorname{osc}_K f+
                         |K|^m\sup_K\|f^{(m)}\|\big).
\]
Indeed rescale to the unit interval and subtract the Taylor
polynomial of order $m-1$. Its nonconstant coefficients are bounded
by the oscillation of the polynomial via interpolation.
Thus $\Pi^\circ R_{N_0}$ has total variation $O(\sqrt h)$ on $K$.
Along $R_{N_0}$ the two constraints imply
\[
 \binom{D_P\mathcal F}{DI}\partial_z R_{N_0}
 =\binom{0}{\partial_zJ_{N_0}},\qquad
 \int_K|\partial_z J_{N_0}|\,dz\le2mh ,
\]
since $\partial_zJ_{N_0}$ has at most $2m-1$ zeros on $K$.
At $(P_*,0)$ the two rows on $D_{\rm low}$ form the invertible matrix
\[
 \begin{pmatrix}0&1\\ A&B\end{pmatrix}DX_0(P_*)|_{D_{\rm low}},
 \qquad A>0 .
\]
The inverse stays bounded. Thus
\[
 \int_K \|(1-\Pi^\circ)\partial_zR_{N_0}\|_H
 \le C\int_K\!\big(|\partial_zJ_{N_0}|+
            \|\Pi^\circ\partial_z R_{N_0}\|_H\big)
 \le C'(h+\sqrt h).
\]
Compare $R_N$ with $R_{N_0}$ and apply Lemma~\ref{germ:secants}
to differences with real Taylor tests to get
\[
 \sup_{z,z'\in K}\|R_N(x,z)-R_N(x,z')\|_{H,\delta_H}
 \le C\sup_{z,z'\in K}\|R_N(x,z)-R_N(x,z')\|_H
 \le C'\sqrt h .
\]
Interpolation and the length bound give the integral estimate in
the weighted norm, hence in every fixed $C^k$ norm.
\end{proof}

\subsubsection{Transport of the two equations}\label{germ:move}

Retain the normalization of Section~\ref{germ:sec} and fix
$N$ as in Proposition~\ref{germ:osc}. Put $L=L_N$.
Write $D_0:\R^2\to H$ for the matrix of the two omitted polynomial
columns and $X'_z=D_P X_z$. For $0<h\le1$ let $K$ be a connected
component of $\{z:J_N(x,z)\le h\}$ in the box, $z_0\in K$,
and set
\[
 R=R_N(x,z_0),\quad M=X'_{z_0}(R),\qquad
 C_z=X'_z(R)D_0(MD_0)^{-1},\quad
 E_z=X'_z(R)-C_zM .
\]

For the random perturbation take $h=K_0\kappa$ with $K_0>0$ fixed
and a $\mathcal B_0$-valued random variable $U$ satisfying
$\|U\|_{\rm B}=O_{\Prob}(\sqrt{L_\kappa})$. Put $Q=R+\sqrt\kappa\,U$.
It lies in the chart with probability tending to one. Extend the
local tests by zero outside it.

\begin{lemma}\label{germ:transport}
Uniformly on $K$ we have
\begin{equation}\label{germ:transporteq}
 |X_z(R)|\le Ch,\qquad
 \|C_z-1\|\le C|z-z_0|,\qquad
 \|E_z\|_{\mathcal B_0\to\R^2}\le C\sqrt h .
\end{equation}
The family $E_z/\sqrt h$ is relatively compact in this operator
norm. For the random perturbation, uniformly on $K$,
\begin{equation}\label{germ:union}
 \frac{X_z(Q)}{\kappa}
 =\frac{X_z(R)}{\kappa}+C_z\frac{X_{z_0}(Q)}{\kappa}
   +\frac{E_z U}{\sqrt\kappa}+o_{\Prob}(1).
\end{equation}
\end{lemma}

By \eqref{germ:probes} in Appendix~\ref{ef:analytic}, for each
$\epsilon>0$ and $C<\infty$ there are linear maps $T_z$ using
a common finite set of Taylor coordinates such that
\[
 \sup_{\|\ell\|_{\mathcal B_0'}\le1}\|\ell U\|_{L^2}\le C
 \quad\Longrightarrow\quad
 \left\|\sup_{z\in K}|E_zU/\sqrt h-T_zU|\right\|_{L^2}<\epsilon .
\]
This also holds in a fixed interior gauge satisfying
\eqref{germ:kkt} and \eqref{germ:oscbound}. For additional analytic
parameters in a compact finite-dimensional set with nonsingular
columns, use a finite cover.

\subsection{The two volume exponents}\label{law:volume}\label{snap:vol}\label{entropy:sec}

At each minimizing profile take $N$ sufficiently large before
fixing the box. The threshold in Lemma~\ref{ef:quadratic} depends
only on the base data. Abbreviate
\[
 R=R_N,\qquad J=J_N,\qquad L=L_N,\qquad n=\dim LH .
\]
Keep an open margin around the closed box in $(x,z)$ and write
$Z=[-r_0,r_0]$ for its height interval. By \eqref{jet:low},
for $r_0>0$ small and $P$ sufficiently close to $P_*$,
\[
 \partial_z^{2m+1}\mathcal F(P,z)<0\quad(z\in Z),\qquad
 \mathcal F(P,-r_0)>0>\mathcal F(P,r_0).
\]
Shrink the $x$ box so that
\[
 J(x,z)=0\quad\Longrightarrow\quad
 |z|<r_0/3,\quad R(x,z)\ \text{lies in this profile neighborhood}.
\]
This follows from \eqref{germ:order} and compactness. The margins
persist at small cost and on nearby outputs. In Section~\ref{law:price}
keep the output supports in the interior of the $x$ box, except for
lower bounds on restricted sets.

Put $j(x)=\min_{z\in Z} J(x,z)$. With Lebesgue measure in the
indicated variables the two volumes are
\[
 V(h)=|\{x:j(x)\le h\}|,\qquad
 V_s(h)=|\{(x,z):z\in Z,\ J(x,z)\le h\}| .
\]
The three-dimensional orbit of the conformal frame gives a
lower bound for $V(h)$.

\begin{prop}\label{entropy:kernel}
For some $c>0$ and all sufficiently small $h>0$,
\[
 V(h)\ge c h^{(n-3)/2}.
\]
\end{prop}

\begin{proof}
Let $\alpha_\gamma$, $\gamma\in\R^3$, be a smooth local chart of
disk automorphisms with $\alpha_0=\id$. For the height $z_\gamma$
of the transported disk put
\[
 P_\gamma=\alpha_\gamma^*P_*,\qquad x_\gamma=L_N(P_\gamma-P_*).
\]
The orbit is smooth in $H$ as after Proposition~\ref{reg:thm}.
Pairing the height equation with the transported Jacobi field
as after Lemma~\ref{C:full} gives
\[
 X_{z_\gamma}(P_\gamma)=0,\qquad I(P_\gamma)=I_*,\qquad
 (P_\gamma,z_\gamma)|_{\gamma=0}=(P_*,0).
\]
Set $v_i=\partial_{\gamma_i}P_\gamma|_{\gamma=0}$ and
$K_{\rm fr}=\operatorname{span}\{v_1,v_2,v_3\}$. Lemma~\ref{B:l:frame} and
\eqref{jet:low} imply
\[
 \dim K_{\rm fr}=3,\qquad
 \partial_zX_z(P_*)|_{z=0}=0,\qquad DX_0(P_*)K_{\rm fr}=0.
\]
Since $DX_0(P_*)|_{D_{\rm low}}$ is invertible,
\[
 D_{\rm low}\cap E=\{0\},\qquad
 \ker(\Pi^\circ|_{K_{\rm fr}})=\{0\},\qquad
 \|(1-\Pi_N)\Pi^\circ|_{K_{\rm fr}}\|\longrightarrow0.
\]
Consequently $\operatorname{rank}D_\gamma x_\gamma|_{\gamma=0}=3$
for all sufficiently large $N$.

By \eqref{germ:convex} and \eqref{germ:grad},
\[
 0\le J_N(x_\gamma,z_\gamma)\le I(P_\gamma)-I_*=0,
 \qquad D_xJ_N(x_\gamma,z_\gamma)=0.
\]
Choose $B_0:\R^{n-3}\to\R^n$ with image complementary to the
range of $D_\gamma x_\gamma|_{\gamma=0}$. On a small product
box the inverse function theorem gives
\[
 \Phi(\gamma,v)=x_\gamma+B_0v,\qquad
 \Phi\ \text{injective},\qquad |\det D\Phi|\ge c_1>0 .
\]
Keep $(\Phi(\gamma,v),z_\gamma)$ in the interior. Taylor's formula gives
\[
 0\le j(\Phi(\gamma,v))
 \le J_N(x_\gamma+B_0v,z_\gamma)\le C|v|^2.
\]
For fixed small $a>0$ and $c_2>0$ with $Cc_2^2\le1$,
change of variables yields
\[
 V(h)\ge
 \int_{(-a,a)^3}\int_{|v|\le c_2\sqrt h}|\det D\Phi(\gamma,v)|\,dv\,d\gamma
 \ge c h^{(n-3)/2}.\qedhere
\]
\end{proof}

\subsubsection{Comparing the volumes in different charts}

By Proposition~\ref{germ:high}, every minimizing profile has an
inner map univalent past the circle. Lemma~\ref{A:allcenters} and
the centering argument of Proposition~\ref{nec:main} give a uniform
$D$ with strict margin. At a maximum $x$ of the Jacobi field choose
$\gamma\in\operatorname{Aut}(\D)$ so that
\[
 d(x,p_u(\gamma(0)))<D,\qquad \gamma^*(\Sf u)\in\mathcal P_D .
\]

Let constrained profiles $P_j$ converge locally uniformly to a
minimizer $P_0$ with $I(P_j)\to I_*$. All noncollapsed limits
have energy at most $I_*$ by lower semicontinuity and frame
invariance. In the frame at $P_0$, the proof of
Proposition~\ref{nec:compact} and Section~\ref{reg:regularity} give
\[
 \|B(P_j)-B(P_0)\|_{\rm HS}\to0
 \ \Longrightarrow\ P_j\to P_0\ \text{in }H
 \ \Longrightarrow\
 \|\mu_{W_j}\|_\infty+\sup_\xi d_{\rm sph}(W_j(\xi),\xi)\to0
\]
for the new lifts $W_j$, also after a fixed change of frame.

Write $S$ for the disk at $P_0$ and $S_j$ for the constrained
disks after target normalization. At escaping points of $S$, the
recentered extensions tend subsequentially to isometries and $S$
to a plane, as in the proof of Lemma~\ref{geo:lift}. Hence
\[
 E(W_j)^{-1}S_j=\operatorname{graph}_S v_j,\qquad
 \|v_j\|_{C_b^{2,\beta}}\to0 .
\]
Indeed the single-sheet convergence in Section~\ref{nec:sec}
gives exactly one transverse intersection on each short normal
fiber. The resulting graph is open and closed in the pulled-back
disk by transversality and properness in a smaller closed tube.

Normalize the Jacobi fields $Y_j$ on $S_j$ and choose $x_j$ with
\[
 \|Y_j\|_\infty=1,\qquad |Y_j(x_j)|\ge1/2 .
\]
The points $x_j$ stay bounded, since the limiting plane at infinity
has no nonzero bounded Jacobi field. After extraction,
\[
 x_j\to x,\quad Y_j\to a\phi\ \text{locally},\quad
 |a|\phi(x)\ge1/2,\qquad DZ(S_j)[Y_j]\to a\int_S\chi\phi\,dA_g=a .
\]
The normalized field $Y_j/DZ(S_j)[Y_j]$ solves the linearized
height equation with zero forcing. Thus by the augmented inverse,
\[
 z_j=Z(S_j)\to0,\qquad
 \mathcal F(P_j,z_j)=\partial_z\mathcal F(P_j,z_j)=0 .
\]

For each box centered at $P_0$ there are $r,\epsilon>0$ such that
every constrained profile with
\[
 \|P-P_0\|_H<r,\qquad I(P)\le I_*+\epsilon
\]
satisfies the constraints inside a smaller interior box. Otherwise
take $r,\epsilon\downarrow0$ in the preceding argument. In particular
at energy $I_*$, \eqref{germ:convex} gives $P=R_N(x,z)$ in the new chart.

\smallskip\noindent
\emph{Asymptotic orders.}
Cover $\mathcal P_D$ by finitely many such neighborhoods using
Proposition~\ref{nec:compact}. With each box's own dimension $n$
define as $h\downarrow0$
\begin{align}
 \sum_{\rm boxes}h^{-n/2} V(h)
 &\sim c_0 h^{-\nu}(\log(1/h))^b=c_0 A_h,\label{law:power}\\
 \sum_{\rm boxes}h^{-n/2} V_s(h)
 &\sim c_s^0 h^{-\nu_s}(\log(1/h))^{b_s}=c_s^0 A_h^s .
 \label{snap:power}
\end{align}
Here $c_0,c_s^0>0$, $\nu,\nu_s\in\mathbb Q$ and $b,b_s\in\mathbb Z_{\ge0}$.
For Theorem~\ref{main:windows} use
\[
 A_\kappa=\kappa^{-\nu}L_\kappa^b,\qquad
 A_\kappa^s=\kappa^{-\nu_s}L_\kappa^{b_s}.
\]
The same convention applies to individual boxes. The analytic
inequalities on closed boxes and their projections give globally
subanalytic sets. By \cite[Theorem 1.3]{CM} their volumes are
constructible and have the form
\[
 \sum_{i=0}^p f_i(h^{1/q})(\log h)^i
\]
near $0^+$, with $q\ge1$ integral and $f_i$ convergent Laurent series.
Indeed analytic curve selection and inversion of the first coordinate
give Puiseux expansions, using reciprocals for unbounded germs.
For positive germs use
\[
 \log(h^{a/q}b_0(h^{1/q}))=(a/q)\log h+\log b_0(h^{1/q}),
 \qquad b_0(0)>0 .
\]
Hence a constructible $O(A_\kappa)$ term has a limit after division
by $A_\kappa$. For approximations by such terms with error
$\delta A_\kappa+o_\delta(A_\kappa)$, the upper and lower limits
differ by at most $2\delta$. Let $\delta\downarrow0$.

\begin{prop}\label{law:comparison}
For any further fixed small box,
\begin{equation}\label{law:compare}
 h^{-n/2}V(h)\le C h^{-\nu}(\log(1/h))^b .
\end{equation}
\end{prop}

\begin{proof}
Choose a maximal $\sqrt h$-separated set of $M_h$ points in
$\{j\le h\}$. At minimizing heights, contractivity of $L$ gives
\[
 \|R(x,z)-R(y,w)\|_H\ge |x-y|\ge\sqrt h\qquad(x\ne y).
\]
The compact set of limiting profiles consists of minimizers.
By the preceding chart comparison, finitely many frame changes
$\gamma$ suffice to put these profiles, with a margin, in the
original neighborhoods. Write $i$ for the resulting box and
$P=\gamma^*R(x,z)$. For small $h$, \eqref{germ:convex} gives
\[
 J_i(x',z')\le I(P)-I_*\le h,\qquad
 \|P-R_i(x',z')\|_H\le C\sqrt h .
\]

Partition the $x'$ box into rectangles of side lengths in
$[\sqrt h/2,\sqrt h]$. For $y'$ in the same rectangle,
Taylor's formula and \eqref{germ:grad} give
\[
 J_i(y',z')\le h+C\sqrt h\,|y'-x'|+C|y'-x'|^2\le C'h .
\]
Hence at most $C h^{-n_i/2}V_i(C'h)$ rectangles occur.
At each center the height sublevel has at most $2m_i+1$
components by Proposition~\ref{germ:osc}. By \eqref{germ:oscbound}
and bounded $x'$ derivatives, each contributes a ball of radius
$C\sqrt h$ in $H$. Since
\[
 \|L(\gamma^{-1})^*U\|\le\|(\gamma^{-1})^*U\|_H=\|U\|_H ,
\]
each projected ball contains $O(1)$ separated points.
Maximality and summation give
\[
 h^{-n/2}V(h)\le C M_h\le C'\sum_i h^{-n_i/2}V_i(C'h).
\]
Apply \eqref{law:power}. Interchanging finite covers gives
independence of the projected exponents.
\end{proof}

\begin{prop}\label{snap:order}
The exponents in \eqref{law:power} and \eqref{snap:power} satisfy
\[
 \nu\ge\tfrac32,\qquad \nu-\tfrac12\le\nu_s<\nu.
\]
\end{prop}

\subsection{Proof of Proposition~\ref{snap:order}}\proofdestination{snap:order}

Proposition~\ref{entropy:kernel} and \eqref{law:compare} give
\[
 h^{-3/2}\lesssim h^{-n/2}V(h)
       \lesssim h^{-\nu}(\log(1/h))^b,
 \qquad\text{hence}\qquad \nu\ge\tfrac32.
\]

On a vertical sublevel the total length
is at most $Ch^{1/(2m)}$ by Proposition~\ref{germ:osc}. At a
minimizing height $z_0$ with $j(x)\le h$, \eqref{germ:grad} gives
\[
 J(x,z_0+v)\le h+C\sqrt h\,|v|+Cv^2.
\]
The endpoint margin ensures $[z_0-\sqrt h,z_0+\sqrt h]\subset Z$
for small $h$. Integration in $x$ gives
\[
 V_s(h)\le Ch^{1/(2m)}V(h),\qquad
 V_s(Ch)\ge c\sqrt h\,V(h).
\]
Let $m_{\max}$ be the largest $m$ among the base disks of the
finite cover. Summing with weights $h^{-n/2}$ and comparing
\eqref{law:power} with \eqref{snap:power} gives
\[
 \nu-\tfrac12\le\nu_s\le\nu-\frac{1}{2m_{\max}}<\nu,
 \qquad
 \frac{t_s(\kappa)-t_*(\kappa)}{L_\kappa}
     \longrightarrow \nu-\nu_s>0.\tag*{\qedsymbol}
\]

\section{The two critical windows}\label{ef:windows}

At depth $t$ the scale $\varepsilon_0=e^{-t}/\kappa$ gives
$\asymp\varepsilon_0^{-1}$ centers. Accounting for the two transverse
integrations, the normalizations in Section~\ref{ef:volume} give
\[
 \frac{\kappa e^{-I_*/\kappa}}{\varepsilon_0}
       (A_\kappa,A^s_\kappa)
       =(e^{t-t_*(\kappa)},e^{t-t_s(\kappa)}).
\]
For fixed $y\in\R$ put
\[
 p_{\kappa,*}(y)=\Prob\{T_\kappa>t_*+y\},\qquad
 p_{\kappa,s}(y)=\Prob\{n_\kappa(t_s+y)=1\}.
\]
Use $t=t_*+y$ and $t=t_s+y$, respectively, with the cover of
Section~\ref{ef:volume}. For $B,W>1$ rotate a grid of spacing
$\sim B\varepsilon_0$ independently of the welding and retain chart
sizes in $[\varepsilon_0/W,W\varepsilon_0]$.

\begin{prop}\label{law:result}
There are constants $0<c<C$ and $C_*(B,W),C_s(B,W)\in[c,C]$
such that, for all sufficiently large $B,W$ and every $y\in\R$,
\begin{equation}\label{law:actual}
 \limsup_{\kappa\downarrow0}
 \max\!\left\{
 |p_{\kappa,*}(y)-e^{-C_*(B,W)e^y}|,
 |p_{\kappa,s}(y)-e^{-C_s(B,W)e^y}|
 \right\}\le \frac4B+\frac{Ce^y}{W}.
\end{equation}
\end{prop}

\subsection{Sampled charts and Gaussian tests}\label{tight:sec}

Fix $c_0>0$. Take $m=\lfloor c_0/\varepsilon\rfloor$ equally spaced
points $\zeta_i$ on $\T$, allowing an independent common rotation.
In the coordinates of Section~\ref{geo:collar} put
\[
 \alpha_i=M_{\zeta_i,\varepsilon}L_0,\qquad
 P_i=\Sf(f\circ\alpha_i)=L_0^*P_i^{\U},\qquad P_{i,n}=[z^{n-2}]P_i,\quad n\ge2 .
\]
Let $I,J'$ be independent uniform indices, independent of
the rotation and welding. Let
$Z=(Z_n)_{n\ge2}$ have independent centered circular complex
Gaussian coordinates with $\E|Z_n|^2=D_n/2$, $D_n=n^3-n$.
Let $Z'$ be an independent copy.

\begin{lemma}\label{B:tangent}
As $\kappa,\varepsilon\downarrow0$, in finite-dimensional
distributions and uniformly in the rotation,
\[
 \kappa^{-1/2}(P_{i,n})_{n\ge2}\ \Longrightarrow\ Z,\qquad
 \kappa^{-1/2}(P_{I,n},P_{J',n})_{n\ge2}\ \Longrightarrow\ (Z,Z').
\]
For every $n\ge2$,
\begin{equation}\label{B:jetbound}
 \sup_{\alpha\in\operatorname{Aut}(\D)}
 \E|[z^{n-2}]\Sf(f\circ\alpha)|^2\le C\kappa n^4 .
\end{equation}
\end{lemma}

For fixed compactly supported fields on the line, the off-diagonal
responses on the same welding average to $O(m^{-1})$ by
Appendix~\ref{app:sampling}.

At radius $1-\varepsilon d$ in chart $\alpha_i$, $0\le\varepsilon d<1$, put
\[
 p_d=\alpha_i^{-1}\circ((1-\varepsilon d)\alpha_i),
 \qquad t=-\log(\varepsilon d)\quad(d>0).
\]
Recall $S_sP(w)=s^2P(sw)$. For a smooth template $R=\mathcal A_\psi(0)$
normalize $\psi$ by left M\"obius composition. Its angular lift satisfies
\[
 \widetilde\psi(x)=x+O(x^3)\quad(x\to0).
\]
Let $\varphi_u$ compose the two commuting flows of
Proposition~\ref{C:right}, supported away from $1$ in a fixed gauge.
Take smooth $\chi$ vanishing on $[-1,1]$ and equal to one off
$[-2,2]$. For $|x|\le\pi$ put
\[
 \delta_{\rm cut}=\kappa^4,\qquad
 \widetilde\psi_{\rm cut}(x)
       =x+\chi(x/\delta_{\rm cut})(\widetilde\psi(x)-x).
\]
Write $\omega$ for the welding and $\psi_{\rm cut}$ for the induced
circle map. Set
\[
 \gamma_u=\psi_{\rm cut}\circ\varphi_u,\qquad
 T_{i,u}\omega=\omega\circ\alpha_i\gamma_u\alpha_i^{-1},\qquad
 r_{i,u}=\frac{d(T_{i,u})_*\nu_\kappa}{d\nu_\kappa}.
\]
We use the continuous versions along the two flows constructed
in \eqref{motion:version}. Write the determinant in
\eqref{A:polarH} as
\[
 H_{\det}(G,P)=-\mathcal E(G)-24\log|\det(1-G^*B(P))|,
 \qquad \|G\|<1 ,
\]
for trace-class $G$. At exponentially small chart sizes, the
leading term of $\kappa\log r_{i,u}$ for $|u|=O(\sqrt\kappa)$
is $H_{\det}(B[\gamma_u],P_i)$ by \eqref{late:det}.

For $\kappa\log(1/\varepsilon)\to I_*$, deterministic $r_\kappa,\ell_\kappa
\uparrow1$ and $u=\sqrt\kappa h$ define
\[
 Z_i^{(r_\kappa)}=\kappa^{-1/2}S_{r_\kappa}P_i,\qquad
 W_{i,h}=S_{\ell_\kappa}D\mathcal A_{\gamma_u}(0)Z_i^{(r_\kappa)} .
\]
Here $h\in\R^2$. At each of $I,J'$ use one deterministic uncut
welding for all $h$. Let the two weldings converge smoothly to
possibly different limits $\psi_0,\psi'_0$.
Use the limiting fields
\[
 W_\infty=D\mathcal A_{\psi_0}(0)Z,\qquad
 W'_\infty=D\mathcal A_{\psi'_0}(0)Z'.
\]
Complete the tests from finite interior evaluations in $L^2$
for linear tests and in $L^1$ for bilinear tests.

\begin{lemma}\label{tests:completion}
For finitely many parameters $h$, continuous linear and bilinear
tests on $\mathcal B_0$ applied within each center to $(W_{I,h})_h$
and $(W_{J',h})_h$ converge jointly in law to the corresponding
tests of $(W_\infty)_h$ and $(W'_\infty)_h$. The tests may vary with $\kappa$
provided they converge in norm.
\end{lemma}

\subsection{The probability of a local event}\label{law:price}

Use $\alpha=M_{\zeta,\varepsilon}L_0$ with
$\kappa\log(1/\varepsilon)\to I_*$ and $p_d$ as in
Section~\ref{tight:sec} with $\alpha_i=\alpha$.
For $a'>I_*$ fix the common H\"older exponent $\eta_0$ of
Corollary~\ref{A:uniform} up to $a'/\kappa$, as in
Section~\ref{nec:sec}. For all precisions $0<N_{\rm err}\le10$ choose
\[
 L_1>22,\qquad M\ge5,\qquad M\eta_0>2L_1+1 .
\]
Write
\[
 P=\Sf(f\alpha),\quad s=1-\kappa^M,\quad s'=1-\kappa^{M+8},\quad
 Q=S_sP,\quad Q'=S_{s'}P,\qquad Y_d=p_d^*Q .
\]
In \eqref{late:near} the corresponding input radii are
\[
 1-\kappa^4(1-s)=1-\kappa^{M+4},\qquad
 1-\kappa^4(1-s')=1-\kappa^{M+12}.
\]
In the box at $P_*$ of Section~\ref{law:volume} require
$Q,Q'$ in a small fixed Bers neighborhood of $P_*$ and $0\le d\le d_*$
for small $d_*$. For fixed $C_1>0$ consider
\begin{equation}\label{price:test}
 |L(Q-P_*)-x|\le C_1\sqrt\kappa,\qquad
 |X_z(Y_d)|\le C_1\kappa .
\end{equation}
For fixed $x$ and integers $j,l\ge0$ restrict to
\[
 j\kappa\le d\le(j+1)\kappa,\qquad
 l\kappa\le J(x,z)\le(l+1)\kappa .
\]
Let $E_{jl}(x)$ require the neighborhoods and \eqref{price:test}
at some such $(d,z)$. For fixed $K\ge1$ and $j\le K$, the component
test replaces the $l$-shell by a single component $I$ of
$\{J(x,\cdot)\le K\kappa\}$. In Section~\ref{tight:sec} take
\[
 z_0\in I,\qquad R=R(x,z_0),\qquad
 T_h=T_{i,\sqrt\kappa h},\quad r_h=r_{i,\sqrt\kappa h},\quad |h|\le1 ,
\]
with the single chart $\alpha_i=\alpha$.

\begin{prop}\label{price:thm}
Uniformly in $x,j,l$,
\[
 \Prob(E_{jl}(x))\le C\kappa e^{-I_*/\kappa} e^{-c(j+l)}.
\]
For $0\le w\le1$ supported on the component test,
\begin{equation}\label{price:UI}
 \left\|\frac{e^{I_*/\kappa}}{\kappa}
   \int_{|h|\le1}[(w/r_h)\circ T_h]\,\frac{dh}{\pi}\right\|_2
     \le C_K .
\end{equation}
\end{prop}

\subsubsection{Quadratic estimates}

Put $\rho=1-\kappa^{M+4}$ and $Z_{\rm in}=S_\rho P/\sqrt\kappa$ on input.
By \eqref{D:pointtail}, \eqref{A:early} and measure representation,
for universal $c>0$ and some $C_M$,
\begin{equation}\label{price:subg}
 \sup_{\|\ell\|_{\mathcal B_0'}\le1}\E e^{c|\ell Z_{\rm in}|^2}\le C,\qquad
 \Prob\{\|Z_{\rm in}\|_{\rm B}>t\}\le C_M\kappa^{-C_M}e^{-ct^2}
 \quad(t\ge1).
\end{equation}
Indeed, uniformly in $w$, \eqref{D:pointtail} bounds the tail of
\[
 (1-|w|^2)^2|Z_{\rm in}(w)|
 \le\kappa^{-1/2}(1-\rho^2|w|^2)^2|P(\rho w)|.
\]
Apply Jensen to a representing measure for $\ell$, and
\eqref{A:early} at radius $\rho$ for the supremum.

For a positive measure $\mu$ of mass at most one write
$[U]_\mu^2=\int |J_{\rm B}U|^2\,d\mu$, using $J_{\rm B}U(w)=(1-|w|^2)^2U(w)$
as in Section~\ref{reg:regularity}. Put $R'=R(x,z)$ and
\[
 \mathcal Q=D_P^2H_{\det}(B(R'),R')
          -\lambda_N(x,z)D_P^2 X_z(R'),\qquad
 \|D\|_{\rm sm}=\sup_{a,b\ge1}(a+b)^5|D_{ab}|,
\]
where $B$ is the Grunsky map.

\begin{lemma}\label{ef:quadratic}
For each $\eta>0$, for all sufficiently large $N$ and on a
sufficiently small box, one measure $\mu$ as above satisfies
\begin{align}
 |\mathcal Q[V,V]|
 &\le C_\eta\big(|LV|^2+|X'_z(R')V|^2\big)
                 +\eta[V]_\mu^2,\label{price:compact}\\
 |D_GD_PH_{\det}(B(R'),R')[D,V]|
 &\le C\|D\|_{\rm sm}[V]_\mu .\notag
\end{align}
\end{lemma}

\subsubsection{Proof of Proposition~\ref{price:thm}}\proofdestination{price:thm}

Put $H_0=(l+1)\kappa$. On each component of $J\le H_0$,
\eqref{germ:oscbound} gives
\[
 \int\|\partial_z R(x,z)\|_{H,\delta_H}\,dz\le C\sqrt{H_0}.
\]
For small fixed $\gamma>0$ partition each component into intervals $I$ with
\[
 \#\{I\}\le C(1+\gamma^{-1}),\qquad
 \int_I\|\partial_z R(x,z)\|_{H,\delta_H}\,dz\le\gamma\sqrt{H_0}.
\]
For the component test use the full component with bound $C_K\sqrt\kappa$.
On each $I$ choose $z_0\in I$ and a weight $0\le w\le1$ supported on
its event. Use Lemma~\ref{late:lik} to insert
\[
 R=R(x,z_0),\qquad
 \sup_{z\in I}\|R(x,z)-R\|_{H,\delta_H}\le\gamma\sqrt{H_0}
\]
in the partitioned case, followed by the two flows at the base.
Let $\psi_R$ denote the uncut welding. Proposition~\ref{germ:high}
gives a common inner collar. For the exterior maps, normalized
quasiconformal compactness up to $\T$ and reflection across
a smaller collar yield
\[
 \{\psi_R\}\ \text{precompact in } C^k(\T),\qquad k\ge0 .
\]
Write $Q_h,Y_{d,h}$ for the
changed profiles and $G_h=B[\psi_R\circ\varphi_{\sqrt\kappa h}]$.
By \eqref{motion:matrix} and \eqref{late:det},
\[
 K_h=\kappa(\log r_h)\circ T_h=H_{\det}(G_h,Q_h)+O(\kappa),
 \qquad \|G_h-B(R')\|_{\rm sm}
       \le C(\sqrt\kappa+\gamma\sqrt{H_0}).
\]
For the last estimate use the mixed logarithm and the two flow
derivatives bounded as in Lemma~\ref{late:lik}. For the whole
component replace $\gamma\sqrt{H_0}$ by $C_K\sqrt\kappa$.
On the small output neighborhood, uniformly in $h$,
\begin{equation}\label{price:depth}
 H_{\det}(G_h,Q_h)\ge H_{\det}(G_h,Y_{d,h})+c_2 d .
\end{equation}
For $C_{p_d}$ acting by composition on the Dirichlet space
modulo constants, the mixed logarithm gives
\[
 B(p_d^*Q_h)=C_{p_d}B(Q_h)C_{p_d}^{\top},\qquad
 \det(1-G_h^*B(p_d^*Q_h))
 =\det(1-C_{p_d}^{\top}G_h^*C_{p_d} B(Q_h)).
\]
In time $-\log(1-\varepsilon d)/\varepsilon$, with
$q_\varepsilon=(2-\varepsilon)/(2+\varepsilon)$, the generator acts by
\[
 f\longmapsto
 \frac{\varepsilon(q_\varepsilon-w)(1-q_\varepsilon w)}
      {1-q_\varepsilon^2}\,f'(w).
\]
On $g_j(w)=w^j/\sqrt j$ it has only the modes $j-1,j,j+1$
modulo constants, with coefficients $O(1+j)$ uniformly in $\varepsilon$.
Integrating the coefficient equation twice gives
\[
 \|\partial_d^k C_{p_d}^* g_j\|+
 \|\partial_d^k C_{p_d}^{\top} g_j\|\le C(1+j)^k,\qquad k=1,2.
\]
Here the adjoint contractions are strongly continuous at zero by
weak convergence. With the smooth $G_h$ these estimates permit
differentiation in trace norm. At the base the depth derivative is
$-\alpha_{\rm loss}$ by \eqref{st:strict}. Continuity proves
\eqref{price:depth}, decreasing $c_2$ if necessary.

On $\sqrt\kappa\|Z_{\rm in}\|_{\rm B}\le\delta_0$ the buffer comparison
gives uniformly for $|h|\le1$
\begin{equation}\label{price:in}
 Q_h=R+\sqrt\kappa(W_h+\dot P_h)
           +O_{\rm B}\big(\kappa(1+\|Z_{\rm in}\|_{\rm B}^2)\big),
\end{equation}
where $\dot P_h$ is the uncut flat derivative in direction $h$
and $W_h=S_{s/\rho}D\mathcal A_{\gamma_{\sqrt\kappa h}}(0)Z_{\rm in}$
uses the cut insertion. The remainder includes smoothing and cutoff
errors. On a common Bers ball of radius $r_0$ the holomorphic actions
of Appendix~\ref{C:restrict} are bounded by $6$. Cauchy's estimate gives
\[
 \sup_{\gamma,\,0<l\le1}
 \|S_l D\mathcal A_\gamma(0)\|_{\rm B\to B}\le 6/r_0 .
\]
Let $e_1,e_2$ be the coordinate vectors of $\R^2$. For any
fixed positive measure $\mu$ of mass at most one put
\[
 D_\mu^2=\sum_{h=0,e_1,e_2}
       \int\sup_{0\le d\le d_*}|J_{\rm B}(p_d^*W_h)|^2\,d\mu .
\]
Write $r=1-|w|$, $b=b_w$ as in \eqref{motion:path}.
Cauchy's formula and \eqref{price:subg} give, as in
\eqref{motion:movemoment}, for $q\ge2$,
\[
 \left\|\sup_{0\le d\le d_*}|J_{\rm B}(p_d^*W_h)(w)|\right\|_q
 \le C\sqrt q\left[1+r^2\int_0^{d_*}
     \left(\frac{b}{(r+vb)^3}+\frac{1}{(r+vb)^2}\right)dv\right]
 \le C'\sqrt q .
\]
The two integral contributions are at most $1/2$ and $d_*$.
Minkowski's inequality in $L^{q/2}$ gives
\[
 \|D_\mu\|_q\le C\sqrt q,\qquad
 \sup_\mu\E\exp(cD_\mu^2)\le C .
\]

\smallskip\noindent\emph{The likelihood lower bound.}
Suppose \eqref{price:test} holds at $h_{\rm hit}$ for fixed $z,d$
in these ranges. Lemma~\ref{D:level} also applies to $LY_{d,h}$,
which uses only finitely many jets at $p_d(0)=O(d)$ by
\eqref{motion:path}. Shrinking $\delta_0,d_*$ and the neighborhoods gives
\[
 \|\partial_h^k X_z(Y_{d,h})\|+\|\partial_h^k LQ_h\|
     +\|\partial_h^k LY_{d,h}\|\le C\kappa^{k/2},\qquad k=1,2.
\]
For $h=0,e_1,e_2$ put $V=Y_{d,h}-R'$. Since $L(R'-P_*)=x$,
Cauchy's estimate for the finitely many jets gives
\[
 |L(Y_{d,h}-Q_h)|\le Cd,\qquad
 |L(Q_h-Q_{h_{\rm hit}})|+|X_z(Y_{d,h})-X_z(Y_{d,h_{\rm hit}})|\le C\sqrt\kappa .
\]
Using $X_z(R')=0$, Taylor's formula and \eqref{price:in} yield
\begin{align*}
 |LV|&\le C(\sqrt\kappa+d),\qquad
 |X'_z(R')V|\le C(\sqrt\kappa+\|V\|_{\rm B}^2),\\
 \|V\|_{\rm B}&\le C(\sqrt\kappa(1+\|Z_{\rm in}\|_{\rm B})+
                         \gamma\sqrt{H_0}+d),\\
 [V]_\mu&\le C(\sqrt\kappa(1+D_\mu)+\gamma\sqrt{H_0}
                         +d+\kappa\|Z_{\rm in}\|_{\rm B}^2).
\end{align*}

At $(B(R'),R')$ the stationary identities are
\[
 H_{\det}=I_*+J(x,z),\quad D_GH_{\det}=0,\quad
 D_PH_{\det}=\lambda_z X'_z(R')+r_z L,
\]
where $\lambda_z,r_z$ are the multipliers in \eqref{germ:kkt}.
The last identity extends by polynomial density. Set
\[
 B_h=K_h-\lambda_z X_z(Y_{d,h})-r_z L(Y_{d,h}-R'),
 \qquad \alpha_*=\alpha_{\rm loss}
\]
at the base for this $\varepsilon$.
By the trace-norm differentiation in \eqref{price:depth}, on small
enough neighborhoods for each $\delta_1>0$,
\[
 |H_{\det}(G_h,Q_h)-H_{\det}(G_h,Y_{d,h})-\alpha_*d|
 \le\delta_1 d,\qquad \alpha_*\ge c_2 .
\]
In the Taylor expansion at $(B(R'),R')$, \eqref{price:compact}
bounds the mixed term by $\eta[V]_\mu^2+C_\eta(\kappa+\gamma^2H_0)$.
Thus at the three vertices
\begin{align*}
 |B_h-I_*-J(x,z)-\alpha_*d|
 &\le \delta_1d+C_\eta(\kappa+d^2+\gamma^2H_0)
       +C\eta\kappa D_\mu^2\\
 &\quad+C_\eta\big(\kappa^{3/2}\|Z_{\rm in}\|_{\rm B}^3+
                               \kappa^2\|Z_{\rm in}\|_{\rm B}^4\big).
\end{align*}
By \eqref{motion:affine} and the second derivative bounds,
\[
 B_h=(1-h_1-h_2)B_0+h_1 B_{e_1}+h_2 B_{e_2}+O(\kappa),
 \qquad |h|\le1 .
\]
As $|1-h_1-h_2|+|h_1|+|h_2|\le1+2\sqrt2$, the estimate extends
to $h_{\rm hit}$ up to a fixed factor. By \eqref{germ:grad},
\[
 |K_{h_{\rm hit}}-B_{h_{\rm hit}}|
 \le C\kappa+C\sqrt{J(x,z)}(\sqrt\kappa+d)
 \le J(x,z)/4+C'(\kappa+d^2).
\]
Consequently
\begin{equation}\label{price:key}
 K_{h_{\rm hit}}\ge I_*+c_3(j+l)\kappa-C\kappa
          -\kappa\{\eta_1 D_\mu^2+
            C_\eta(\sqrt\kappa\|Z_{\rm in}\|_{\rm B}^3+\kappa\|Z_{\rm in}\|_{\rm B}^4)\}.
\end{equation}
The bound $6/r_0$ gives $\eta_1\le C\eta$ independently of $N$.
Choose $\eta$ small, then $N$ large, then
$\gamma,\delta_1,d_*,\delta_0$ and the neighborhoods small, so that
\[
 C_{\eta,N}(\gamma^2 H_0+d^2)+C\delta_1d
 \le (l+1)\kappa/4+c_2d/2 .
\]
For the component test absorb the $C_K\kappa$ error in the constant term.

\smallskip\noindent\emph{The area factor.}
On the same input event we prove
\begin{equation}\label{price:area}
 |X_{z_0}(Q_{h_{\rm hit}})|\le C\kappa(1+j+l)^C(1+D_{\mu_1}^2+
                          \sqrt\kappa\|Z_{\rm in}\|_{\rm B}^3)
\end{equation}
with $\mu_1$ independent of the witness $(z,d)$. As in
Lemma~\ref{ef:quadratic}, expand the families $H_i$ of
\eqref{germ:probes} and $D_P^2 X_z(R)$ in $v=(x,z_0,z)$.
After shrinking the box use
\[
 A(v)=\sum_\beta A_\beta v^\beta,\qquad
 a_\beta=\|A_\beta\|\sup_v|v^\beta|,\qquad \sum_\beta a_\beta<\infty .
\]
Averaging the coefficient measures with these weights and normalizing
gives one probability measure $\mu_1$ with
\[
 \sup_{v,i}|H_i(v)V|\le C[V]_{\mu_1},\qquad
 \sup_v|D_P^2 X_z(R)[V,V]|\le C[V]_{\mu_1}^2 .
\]
At $h=0,e_1,e_2$ expand
$X_z(Y_{d,h})-C_zX_{z_0}(Q_h)$ at $R$. The constant term is
$O(H_0+d)$ by Lemma~\ref{germ:transport}. In the linear term
\eqref{germ:probes} and Lemma~\ref{nec:trace} give
\[
 \begin{aligned}
 \sqrt\kappa\,|E_z(W_h+\dot P_h)|&\le C\sqrt{\kappa H_0}\,(1+D_{\mu_1}),\\
 \sqrt\kappa\,|X'_z(R)(p_d^*-1)(W_h+\dot P_h)|
 &\le C\sqrt\kappa\, d^{3/4}(1+\|Z_{\rm in}\|_{\rm B}).
 \end{aligned}
\]
Here $E_z$ is the operator of Lemma~\ref{germ:transport}.

Write $u=\|Z_{\rm in}\|_{\rm B}$ and let $R_h^{\rm err}$ be the
remainder in \eqref{price:in}. The same two linear estimates give
\[
 |(X'_z(R)p_d^*-C_z X'_{z_0}(R))R_h^{\rm err}|
 \le C(\sqrt{H_0}+d^{3/4})\,\kappa(1+u^2).
\]
For both quadratic terms use
\[
 [Q_h-R]_{\mu_1}^2+[Y_{d,h}-R]_{\mu_1}^2
 \le C\big(\kappa(1+D_{\mu_1}^2)+d^2+\kappa^2(1+u^4)\big).
\]
With $d\le(j+1)\kappa$ and $H_0=(l+1)\kappa$, use
\[
 \kappa^{1/4}u\le1+\sqrt\kappa\,u^3,\qquad
 \kappa^2u^4\le\delta_0\kappa^{3/2}u^3 .
\]
The second derivative bound gives $O(\kappa)$ interpolation error
for both pairs. Apply \eqref{price:test} and the uniform bound on
$C_z^{-1}$ to obtain \eqref{price:area}.
For $sp_0$, \eqref{price:in} and Lemma~\ref{D:level} keep $D_h X_{z_0}(Q_h)/\sqrt\kappa$
uniformly close to a fixed invertible matrix. Integrating along segments,
\[
 |X_{z_0}(Q_h)-X_{z_0}(Q_{h'})|\ge c\sqrt\kappa\,|h-h'|
                \qquad(|h|,|h'|\le1).
\]
Thus \eqref{price:area} gives
\[
 \big|\{h:\text{\eqref{price:test} holds in the given part}\}\big|
 \le C\kappa(1+j+l)^C
       (1+D_{\mu_1}^2+\sqrt\kappa\|Z_{\rm in}\|_{\rm B}^3)^2 .
\]
Integrating \eqref{price:subg} beyond $C_M'\sqrt{L_\kappa}$, with
$C_M'$ large, gives for each fixed $q\ge2$
\[
 \|u\|_q\le C_{M,q}\sqrt{L_\kappa},\qquad
 \|(1+D_{\mu_1}^2+\sqrt\kappa u^3)^2\|_q\le C_{M,q}.
\]
For $\sqrt\kappa u\le\delta_0$,
\[
 \sqrt\kappa u^3+\kappa u^4\le
 \begin{cases}
  2\kappa^{1/5},&u\le\kappa^{-1/10},\\
  (\delta_0+\delta_0^2)u^2,&u>\kappa^{-1/10}.
 \end{cases}
\]
Choose $8\eta_1$ below the exponential moment threshold of
$D_\mu^2$ and $8C_\eta(\delta_0+\delta_0^2)<c/2$ in \eqref{price:subg}.
For the expression $Z_1$ in braces in \eqref{price:key},
Cauchy--Schwarz and tail integration give
\[
 \E[e^{4Z_1}\one_{\{\sqrt\kappa u\le\delta_0\}}]
 \le C\big(1+C_M\kappa^{-C_M}e^{-c\kappa^{-1/5}/2}\big)^{1/2}.
\]

By continuity, on the whole output neighborhood
$K_h\ge I_*-\delta_2$ for arbitrarily small $\delta_2>0$ after
shrinking the boxes and output tolerances. On the omitted input set
\[
 \left\|e^{(I_*-K_h)/\kappa}(w\circ T_h)
     \one_{\{\sqrt\kappa\|Z_{\rm in}\|_{\rm B}>\delta_0\}}\right\|_2^2
 \le C_M\kappa^{-C_M}\exp\big((2\delta_2-c\delta_0^2)/\kappa\big).
\]
Take $2\delta_2<c\delta_0^2/2$ and then $d_*,\sup J$ small
to retain $e^{-c'(j+l)}$ on this set.
For each part of the shell, change variables and average
over $h$. The area bound \eqref{price:area}, the likelihood
bound \eqref{price:key} and H\"older's inequality with the two
fourth moments give
\[
 \left\|\int_{|h|\le 1}[(w/r_h)\circ T_h]\,\frac{dh}{\pi}
 \right\|_2
 \le C\kappa e^{-I_*/\kappa}(1+j+l)^C e^{-c_3'(j+l)} .
\]
The mean is $\E w$. Sum over the parts and decrease $c_3'$.
The $L^2$ estimate gives \eqref{price:UI}.
\qed

Keep the two profile restrictions and an interior margin for
$L(Q-P_*)$. Average in $x$ with a probability density satisfying
\[
 0\le f_Q(x)\le C\kappa^{-n/2}
                  \one_{\{|x-L(Q-P_*)|\le\sqrt\kappa\}} .
\]

\begin{cor}\label{price:sum}
Uniformly in $d_0\ge0$,
\begin{equation}\label{price:sumform}
 \Prob\{\exists\, d\in[d_0,d_*],\,z\text{ in the box}:
 |X_z(Y_d)|\le C_1\kappa\}
 \le C\kappa A_\kappa e^{-I_*/\kappa}e^{-c d_0/\kappa}.
\end{equation}
After averaging in $x$, the contribution with $J(x,z)>K\kappa$
or $d>K\kappa$ is at most $C\kappa A_\kappa e^{-I_*/\kappa-cK}$
for $K\ge2$.
\end{cor}
\begin{proof}
Average the indicator, enlarging $C_1$ for the first test in
\eqref{price:test}. The cost in $x$ on shell $l$ is
\[
 C\kappa^{-n/2}V((l+1)\kappa)\le C'(1+l)^C A_\kappa
\]
by \eqref{law:compare}, also when $(l+1)\kappa$ stays away from
zero. Sum Proposition~\ref{price:thm} for $j\ge d_0/\kappa-1$
and $l\ge0$, restricting to $\max(j,l)\ge K-1$ for the second bound.
\end{proof}

\subsubsection{Restriction to a bounded range of scales}

For fixed $y$ set $t=t_*+y$ and $\varepsilon_0=e^{-t}/\kappa$.
On $\{T_\kappa\le t\}$ use Proposition~\ref{nec:main} at $T_\kappa$
with $N_{\rm err}=4$ and $Q,Q'$ by \eqref{nec:upgrade}.
For the finite cover of $\mathcal P_D$ at dyadic size $\varepsilon$,
\[
 a=\varepsilon_0/\varepsilon,\qquad
 d\ge\kappa a,\qquad
 \frac C\varepsilon\,\kappa A_\kappa e^{-I_*/\kappa-ca}
       =C e^y a e^{-ca}.
\]
This bounds the cost by \eqref{price:sumform}, uniformly in
\eqref{nec:place}. Call a scale selected if used in Proposition~\ref{nec:main}
for a degenerate disk at $T_\kappa$ or a pair at a prescribed depth.
With $\Prob^*$ denoting outer probability, summation gives
\begin{align}
 \limsup_{\kappa\downarrow0}\Prob(T_\kappa\le t_*(\kappa)+y)
  &\le C e^y, \label{price:early}\\
 \limsup_{\kappa\downarrow0}\Prob^*\{T_\kappa\le t,\
    \text{no selected scale in }[\varepsilon_0/W,W\varepsilon_0]\}
  &\le C e^y(W^{-1}+e^{-c'W}) .\label{price:window}
\end{align}
Here the two tails of the geometric progression satisfy
\[
 \sum_{a<W^{-1}} a e^{-ca}\le C W^{-1},\qquad
 \sum_{a>W} a e^{-ca}\le C e^{-c'W}.
\]

\subsection{Assignment to a rotated grid}\label{block:sec}

With $D$ fixed before \eqref{law:power}, recentering at a Jacobi
maximum puts any minimizing profile in $\mathcal P_D$. By compactness
in $H$ choose
\[
 0<2\delta_c<\min_{P\in\mathcal P_D}\|P\|_{\rm B}.
\]
For a minimizing profile $P$ put
\[
 d\mu_P=(|J_{\rm B}P|-\delta_c)_+\,dA_{\rm hyp},\qquad
 c_\D(P)=\arg\min_{v\in\D}\int_\D d_{\rm hyp}(v,w)^2\,d\mu_P(w),
 \qquad c_\U(P)=L_0 c_\D(P).
\]
Uniform decay of $J_{\rm B}P$ gives common compact support on $\mathcal P_D$
and $\inf_{P\in\mathcal P_D}\mu_P(\D)>0$. Pullback preserves mass
and compactness of support. With $s=d_{\rm hyp}(v,w)$,
\[
 \operatorname{spec}\nabla_v^2(s^2/2)=\{1,s\coth s\}.
\]
Properness and strict convexity give a unique minimizer, continuous
under weak convergence with common compact support and positive
limiting mass. Since $|J_{\rm B}(\gamma^*P)|=|J_{\rm B}P|\circ\gamma$, area invariance gives
\begin{equation}\label{block:coords}
 c_\D(\gamma^*P)=\gamma^{-1}c_\D(P),
 \qquad \gamma\in\operatorname{Aut}(\D).
\end{equation}

For compact $K\subset\U$ the automorphisms that occur when
$c_\U(P)\in K$ and $\gamma^*P\in\mathcal P_D$ lie in the compact set
\[
 \{\gamma\in\operatorname{Aut}(\D):
       \gamma(c_\D(\mathcal P_D))\cap L_0^{-1}K\ne\varnothing\}.
\]
Pullbacks are isometries of $H$ by area invariance, strongly
continuous by polynomial approximation. Thus by \eqref{block:coords}
and Lemma~\ref{A:allcenters}, for some $D'$,
\[
 \{P\text{ minimizing}:c_\U(P)\in K\}
 \ \text{is compact in }H\text{ and contained in }\mathcal P_{D'} .
\]
Choose $\chi\ge0$ continuous with compact support and equal to one
on the common support disk. For raw profiles define $\widehat c(P)$
as the half-plane center for $\chi\mu_P$, taking $\mathrm i$ at
zero mass. Then
\[
 P_n\to P\text{ locally uniformly}\ \Longrightarrow\
 \chi\mu_{P_n}\rightharpoonup\chi\mu_P,\qquad
 \widehat c|_{\mathcal P_D}=c_\U|_{\mathcal P_D}.
\]
Thus $\widehat c$ is measurable and continuous at positive mass.

Let $\kappa t\to I_*$, $\varepsilon_0=e^{-t}/\kappa$ and $W>2$. Put
\[
 A_W=\{T_\kappa\le t,\ \text{some scale selected at }T_\kappa
                  \text{ lies in }[\varepsilon_0/W,W\varepsilon_0]\}.
\]
Fix any such chart before rotating.

Choose $H_0>1$ such that
$H_0^{-1}<\Im c_\U(P)<H_0$ on $\mathcal P_D$, and put $C_W=2WH_0$.
For fixed $B>6$ use
\[
 n_g=\left\lfloor\frac{2\pi}{B\varepsilon_0}\right\rfloor,\qquad
 \theta_i=\Theta+2\pi i/n_g,\qquad
 \alpha_i=M_{e^{\mathrm i\theta_i},\varepsilon_0}L_0 ,
\]
where $\Theta$ is uniform on $[0,2\pi)$ and independent of the
welding. In the half-plane use the two compact rectangles
\begin{align*}
 K_{\rm in}&=\{|\Re w|\le B/2-2,\quad
                  2/C_W\le\Im w\le C_W/2\},\\
 K_{\rm out}&=\{|\Re w|\le B/2-1,\quad
                  1/C_W\le\Im w\le C_W\}.
\end{align*}
Let $\mathcal P_{\rm in},\mathcal P_{\rm out}$ be the compact
sets of minimizing profiles with centers in these rectangles.
Two members of $\mathcal P_{\rm out}$ cannot be related by
pullback by $L_0^{-1}(L_0+kB)$ with $k$ a nonzero integer,
by \eqref{block:coords} and the strict width bound.

For $0<N_{\rm err}\le10$ use
\[
 Q_i=S_{1-\kappa^M}\Sf(f\alpha_i),\qquad
 Q_i'=S_{1-\kappa^{M+8}}\Sf(f\alpha_i),\qquad
 d=e^{-T_\kappa}/\varepsilon_0 .
\]
Use any fixed finite cover of $\mathcal P_{\rm in}$ by sufficiently
small gauges as in Section~\ref{nec:sec}, allowing moving triples.
In the proximity estimate one may include any fixed finite list
of additional truncations at radii $1-c\kappa^l$, $c>0$, $l\ge M$.
\begin{prop}\label{block:assign}
There are deterministic $\eta_\kappa\downarrow0$ such that on $A_W$,
apart from an event of outer probability at most $4/B+o(1)$,
some $i$ satisfies
\[
 \kappa\le d\le\eta_\kappa,\qquad
 \operatorname{dist}_{\rm B}(Q_i,\mathcal P_{\rm in})
     +\|Q_i'-Q_i\|_{\rm B}\le\eta_\kappa .
\]
In each applicable gauge there is a height $z$ with
\[
 |\mathcal J(p_d^*Q_i,z,z)|\le\kappa^{N_{\rm err}} .
\]
\end{prop}

\begin{proof}
Use the events of Proposition~\ref{nec:main} with an extra truncation
at exponent $M+16$ or any fixed larger exponent than all those used.
In the dyadic chart $\alpha=M_{e^{\mathrm i\theta},\varepsilon}L_0$
assign $\beta=\theta+\varepsilon\Re\widehat c(P_\alpha)$ to the
nearest grid point modulo $2\pi$. For fixed input and chart,
\[
 \Prob_\Theta\{\min_i|\beta-\theta_i|\le(B/2-2)\varepsilon_0\}
 =\frac{(B-4)\varepsilon_0 n_g}{2\pi}=1-\frac4B+o(1).
\]

For such an assignment let $\Delta=\theta-\theta_i$ reduced
to $[-\pi,\pi]$ and $a=\varepsilon/\varepsilon_0$. We have
$\Delta=O_{B,W}(\varepsilon_0)$, since the proxy stays bounded.
In half-plane coordinates the transition from the dyadic to
the grid chart is
\[
 L_0\alpha_i^{-1}\alpha L_0^{-1}(w)=
 \frac{aw+2\tan(\Delta/2)/\varepsilon_0}
      {1-(\varepsilon/2)\tan(\Delta/2)w}.
\]
Pass to subsequences with $P_\alpha\to P\in\mathcal P_D$ locally
uniformly, $a\to a_0$ and $\Delta/\varepsilon_0\to u_0$.
The transition tends to $w\mapsto a_0w+u_0$. By \eqref{block:coords}
the limiting grid profile has center $a_0 c_\U(P)+u_0\in K_{\rm in}$,
since
\[
 |a_0\Re c_\U(P)+u_0|\le B/2-2,\qquad
 (WH_0)^{-1}<a_0\Im c_\U(P)<WH_0 .
\]

In fact the convergence of all the indicated truncated grid
profiles is in Bers norm. Put $\gamma=\alpha^{-1}\alpha_i$
and let $r_1$ be the deeper dyadic truncation radius, $r_2$ one
of the grid truncation radii. Then
\[
 S_{r_2}\Sf(f\alpha_i)
   =\big(r_1^{-1}\gamma(r_2\,\cdot)\big)^* S_{r_1}P_\alpha .
\]
Since $\gamma$ ranges in a compact family,
\[
 1-|\gamma(r_2 w)|\ge c_{B,W}(1-r_2)>1-r_1\quad(|w|\le1),
 \qquad (1-r_1)/(1-r_2)\longrightarrow0 .
\]
These contractions converge strongly on the little Bers space
by smooth convergence and polynomial density. Apply \eqref{nec:upgrade}
to $S_{r_1}P_\alpha$.

By compactness of the transition maps and Lemma~\ref{A:allcenters},
for the Jacobi point $x$ we have
\[
 d_{\HH^3}(x,p_{f_{1-e^{-T_\kappa}}\alpha_i}(0))=O_{B,W}(1),
 \qquad \kappa\le d=a\, e^{-T_\kappa}/\varepsilon=o(1).
\]
Since $T_\kappa\le t$, the graph and inverse estimates in
Proposition~\ref{nec:main} give the scalar bounds uniformly on the cover.
The subsequence argument gives deterministic tolerances.

Let $F_g$ denote failure at every grid point. For each closed
subchart the test is measurable by continuity and compact projection
in height. Put
\[
 g(\omega)=\frac1{2\pi}\int_0^{2\pi}
       \one_{F_g}(\omega,\Theta)\,d\Theta,\qquad
 b_{\rm grid}=1-\frac{(B-4)\varepsilon_0 n_g}{2\pi}.
\]
On $A_W$ outside the initial exceptional event, any one dyadic
witness gives $g\le b_{\rm grid}$. Hence by Fubini
\[
 \Prob^*(A_W\cap F_g)
 \le o(1)+\E[g\one_{\{g\le b_{\rm grid}\}}]\le 4/B+o(1).\qedhere
\]
\end{proof}

\subsection{The density and the product over centers}

For a smooth template welding $\psi$ with $R=\mathcal A_\psi(0)$,
put $\mathcal L_\psi=D\mathcal A_\psi(0)$.

\begin{lemma}\label{block:isom}
The map $\mathcal L_\psi$ is an isomorphism of the real Hilbert
space $H$ of Section~\ref{reg:regularity}. Its norm and inverse
norm are bounded on compact smooth families.
\end{lemma}

Use the centers of Section~\ref{tight:sec}, $\varepsilon=o(\kappa^4)$.
For a compact smooth family with matching two-jets take the
changes $\gamma$ of Lemma~\ref{late:lik}. The final flows stay a
fixed distance from $1$, and
\[
 |u|\le C_0\sqrt{\kappa L_\kappa},\qquad
 \gamma(e^{ix})=e^{ix}\quad(|x|<\delta_{\rm cut}=\kappa^4).
\]
Write
\[
 T_{i,\gamma}\omega=\omega\circ\alpha_i\gamma\alpha_i^{-1},\quad
 r_{i,\gamma}=\frac{d(T_{i,\gamma})_*\nu_\kappa}{d\nu_\kappa},\quad
 Q_i=S_{1-\kappa^M}P_i,\quad M\ge5 .
\]

Let $\sigma_\kappa$ be a deterministic finite measure on the
parameter family and $I,J'$ the indices of Section~\ref{tight:sec}.
Define $e_{i,\gamma}$ by
\begin{equation}\label{block:markeq}
 \log r_{i,\gamma}(T_{i,\gamma}\omega)
   =\left(\kappa^{-1}+\tfrac{13}{24}\right)
       H_{\det}(B[\gamma],Q_i(T_{i,\gamma}\omega))
               +e_{i,\gamma}.
\end{equation}

\begin{lemma}\label{block:mark}
For each $i,\gamma$, $|e_{i,\gamma}|\le C$ almost surely, and
\[
 \max_{i\in\{I,J'\}}\|e_{i,\cdot}\|_{L^\infty(\sigma_\kappa)}
 \ \longrightarrow\ 0\quad\text{in probability}.
\]
\end{lemma}
When the determinant expression tends to $I_*$ the order-one
correction is $13I_*/24$.

Both proofs are in Appendix~\ref{ef:density}. We next use
the full insertion path to compare the probability of no
occurrence with the sum of the mean weights.

\subsubsection{Weights and insertions}

For $\kappa t\to I_*$ and fixed $B>1$ use $n_g$ equally spaced
centers, where
\[
 \varepsilon=e^{-t}/\kappa,\qquad
 n_g=\lfloor2\pi/(B\varepsilon)\rfloor,\qquad
 Q_i'=S_{1-\kappa^{M+8}}P_i .
\]
For deterministic mark $a$ take $R_a,T_{iah},r_{iah}$ as in
Lemma~\ref{block:mark} with final times $\sqrt\kappa h$,
using the same disk change at all centers.
Give the unit disk the probability measure $d\nu_{\rm d}(h)=dh/\pi$ and the marks a
deterministic finite positive measure $da$ with
\[
 m_\kappa=\int da\le C\kappa^{-C},\qquad
 n_g\kappa m_\kappa e^{-I_*/\kappa}=O(1).
\]

Suppose the templates range in a compact smooth family of nonzero
profiles. Require any two limiting profiles $R,\widehat R$,
possibly equal, to satisfy
\begin{equation}\label{block:separation}
 \widehat R\ne\tau_k^*R,\qquad
 \tau_k=L_0^{-1}\circ(w\mapsto w+kB)\circ L_0,\qquad
 k\in\mathbb Z\setminus\{0\}.
\end{equation}
It suffices that the templates lie in sufficiently small fixed
neighborhoods of such a family, retaining the uniform smooth
bounds. Take nonnegative weights
\[
 w_i=\int w_{ia}\,da\le1,\qquad 0\le w_{ia}\le C\kappa^{-C} .
\]
Take $w_{ia}$ jointly measurable, supported where $Q_i,Q'_i$ are within
a sufficiently small fixed Bers distance of $R_a$. Assume
$w_i$ is a function of $Q_i,Q'_i$ with Lipschitz constant
polynomial in $\kappa^{-1}$. Define
\[
 b_{iah}=(w_{ia}/r_{iah})\circ T_{iah},\qquad
 G_i=\int b_{iah}\,da\,d\nu_{\rm d}(h),\qquad
 \Lambda=\sum_i G_i,\qquad \lambda_\kappa=\sum_i\E w_i .
\]

We will use the following bounds for arbitrarily small fixed
$\epsilon>0$.
\begin{align}
 &\sum_i\int \E(b_{iah}-e^{-(I_*-\epsilon)/\kappa})_+
                            \,da\,d\nu_{\rm d}(h)=o(1),\notag\\
 &\lim_{C\to\infty}\limsup_{\kappa\downarrow0}
 \sum_i\int \E\left(\int b_{iah}\,d\nu_{\rm d}(h)
                    -C\kappa e^{-I_*/\kappa}\right)_+da=0 .
 \label{block:trunc}
\end{align}
\begin{prop}\label{block:void}
If \eqref{block:trunc} holds, $\lambda_\kappa=O(1)$ and
$\E|\Lambda-\lambda_\kappa|\to0$, then uniformly for $0\le \xi\le1$,
\begin{equation}\label{block:product}
 \E\prod_i(1-\xi w_i)=\exp(-\xi\lambda_\kappa)+o(1).
\end{equation}
\end{prop}

\subsubsection{Proof of Proposition~\ref{block:void}}\proofdestination{block:void}

Use the path of Section~\ref{late:section}. At time $q$ write
$T_{iah,q},r_{iah,q},v_{iah,q}$ for the change, density and
velocity $\dot\psi/\psi'$ in \eqref{A:field}. Define
\[
 U_i=\int\!\int_0^1 r_{iah,q}
           (b_{iah}\circ T_{iah,q}^{-1})v_{iah,q}\,dq\,da\,d\nu_{\rm d}(h).
\]
At fixed $\kappa$ the stress estimate bounds path densities
and their inverses uniformly. The $\widehat H$ norms of the
velocities are also bounded. For a smooth graph cylinder $F$,
the pairing of Proposition~\ref{A:mix} gives
\[
 \E\langle\Dh F,U_i\rangle_{\widehat H}
 =\int\E\!\left[b_{iah}\int_0^1
             \partial_q(F\circ T_{iah,q})\,dq\right]da\,d\nu_{\rm d}(h)
 =\E[F(w_i-G_i)],
\]
using $r_{iah}(b_{iah}\circ T_{iah}^{-1})=w_{ia}$. Hence
$U_i\in\operatorname{Dom}\del$, and for bounded measurable $F$
a change of variables yields
\begin{equation}\label{block:div}
 \del U_i=w_i-G_i,\qquad
 \E[F\del U_i]=\int\E[b_{iah}(F\circ T_{iah}-F)]\,da\,d\nu_{\rm d}(h).
\end{equation}
In particular $\E\Lambda=\lambda_\kappa$.
Set $\Phi(\xi)=\E\prod_j(1-\xi w_j)$. Pair \eqref{block:div} with
$\prod_{j\ne i}(1-\xi w_j)$ and sum to get
\[
 -\Phi'(\xi)=\sum_i\int \E\left[
          b_{iah}\prod_{j\ne i}(1-\xi w_j\circ T_{iah})\right]da\,d\nu_{\rm d}(h).
\]
By telescoping and boundedness of the products, the error in
replacing the product by $\prod_j(1-\xi w_j)$ is bounded by
\begin{equation}\label{block:error}
 \sum_i\int \E\left[b_{iah}
  \min\left\{1,w_i+\sum_{j\ne i}|w_j\circ T_{iah}-w_j|\right\}
                    \right]da\,d\nu_{\rm d}(h).
\end{equation}
Use $n_0=\lceil\kappa^{-b}\rceil$, $b>M+20$, for the neighbor
radius in cyclic index distance. In \eqref{block:error} we may
cap $b_{iah}$ at $e^{-(I_*-\epsilon)/\kappa}$ by the first truncation.
The term $w_i$ and all the old neighboring terms together cost
at most
\[
 C(2n_0+1)m_\kappa e^{-(I_*-\epsilon)/\kappa}\lambda_\kappa=o(1).
\]

\smallskip\noindent\emph{New neighboring terms.}
Let $F_i$ be the input flatness event of \eqref{late:flat}
at radius $1-\kappa^{2b+9}$. By \eqref{late:near}, uniformly
in the parameters,
\[
 \Prob(F_i^c)=O(\kappa^2),\qquad
 \|S_{r_f}P_i(T_{iah})-R_a\|_{\rm B}=o(1)\quad\text{on }F_i,
 \qquad r_f=1-\kappa^{2b+5}.
\]
Here $P_i(T_{iah})$ denotes the changed profile. We used the
common smooth bounds on the templates and the $O(\kappa^8)$
change of flat profiles under the arc cutoff. We claim
\[
 F_i\ \Longrightarrow\ w_j\circ T_{iah}=0
   \quad(1\le |i-j|_{n_g}\le n_0).
\]

For fixed signed difference $k\ne0$, along $R_a\to R$ the
fractional linear formula gives locally uniformly
\[
 \alpha_i^{-1}\alpha_j\to\tau_k,\qquad
 Q_j(T_{iah}),Q'_j(T_{iah})\to\tau_k^*R .
\]
For finitely many $k$, compactness and \eqref{block:separation}
exclude a fixed neighborhood of the templates.

For large differences choose finitely many interior points $w$
such that $\inf_R\max_w|J_{\rm B}R(w)|>c>0$ on the template family.
With $s_0=1-\kappa^M$, each $z=\alpha_i^{-1}\alpha_j(s_0w)$
satisfies
\[
 1-|z|^2=
 \frac{(1-|\alpha_i(0)|^2)(1-|\alpha_j(s_0w)|^2)}
 {|1-\overline{\alpha_i(0)}\alpha_j(s_0w)|^2}
 \asymp(1+B^2 |i-j|_{n_g}^2)^{-1}.
\]
Indeed both boundary distances are comparable to $\varepsilon$
and the angle difference in absolute value is
$2\pi |i-j|_{n_g}/n_g+O_w(\varepsilon)$. At the changed sample,
Schwarzian invariance under the transition gives
\[
 \begin{aligned}
 |J_{\rm B}(S_{s_0}P_j)(w)|
 &\le |J_{\rm B}P_i(z)|\\
 &=\frac{r_f^2(1-|z|^2)^2}{(r_f^2-|z|^2)^2}
       |J_{\rm B}(S_{r_f}P_i)(z/r_f)|.
 \end{aligned}
\]
Since $1-|z|\ge c_B\kappa^{2b}$, the prefactor is $1+O(\kappa^5)$.
For large index differences uniform little Bers decay bounds every
listed value by $c/2$, excluding the templates with a fixed margin.
The exceptional event $F_i^c$ is common to all marks and times. Thus
\begin{align*}
 \sum_i\E[G_i\one_{F_i^c}]
 &\le C\kappa m_\kappa e^{-I_*/\kappa}\sum_i\Prob(F_i^c)\\
 &\quad+\sum_i\int\E\left(\int b_{iah}\,d\nu_{\rm d}(h)
                   -C\kappa e^{-I_*/\kappa}\right)_+da .
\end{align*}
The first term is $O(C\kappa^2)$. For the second use
\eqref{block:trunc}, sending $C\to\infty$ last.

\smallskip\noindent\emph{Distant terms.}
Fix $j,a,h$ and use these same insertion parameters
at every distant center. We have
\begin{equation}\label{block:poly}
 \sum_{i:\,|i-j|_{n_g}>n_0}|w_j\circ T_{iah}-w_j|\le C\kappa^{-b'}
\end{equation}
for some $b'$. Greedy coloring gives a partition into classes $I_l$
with
\[
 \#\{I_l\}\le2n_0+1,\qquad
 |i-i'|_{n_g}>n_0 \quad(i\ne i',\ i,i'\in I_l) .
\]
In each $I_l\cup\{j\}$ apply \eqref{late:variance} with target $j$
at distance $\kappa^{M+8}$ from the boundary. Here
$b>M+20>(M+8)+10$. Sum over $l$ before integration.

For each $j$ there are comparison densities $r_{j,l}$ of the same
form, uniformly bounded in number, with
\[
 w_j>0\quad\Longrightarrow\quad
             \max_l\kappa\log r_{j,l}\ge 2c_0 .
\]
Indeed $H_{\det}(B(R),R)=I(R)>0$. A finite list of cutoff
insertions suffices by compactness, \eqref{late:det}, the radial
comparison and \eqref{motion:matrix}. Near minimizing profiles one
may take $2c_0=I_*/2$.

Outside an event of probability $O(e^{-M_0/\kappa})$ for any
prescribed $M_0$, the estimate \eqref{tight:small} gives
\[
 \sup_{i:\,|i-j|_{n_g}>n_0}\max_l
 |\kappa\log r_{j,l}\circ T_{iah}-\kappa\log r_{j,l}|
 \le c_0
\]
for almost every choice of insertion parameters. If any term
in \eqref{block:poly} is nonzero on this event of high probability,
then $\max_l\kappa\log r_{j,l}\ge c_0$. Hence
\begin{align*}
 \Prob\{\max_l\kappa\log r_{j,l}\ge c_0\}
 &\le e^{-c_0/\kappa}\sum_l\E r_{j,l}\le Ce^{-c_0/\kappa},\\
 \E\sum_{i:\,|i-j|_{n_g}>n_0}|w_j\circ T_{iah}-w_j|
 &\le C\kappa^{-b'}(e^{-c_0/\kappa}+e^{-M_0/\kappa}).
\end{align*}
Cap $b_{iah}$ as above, integrate in $a,h$ and sum in $j$.
The cost is at most
\[
 C n_g m_\kappa e^{-(I_*-\epsilon)/\kappa}\kappa^{-b'}
                (e^{-c_0/\kappa}+e^{-M_0/\kappa})=o(1)
\]
for $\epsilon<\min(c_0,M_0)$. Equivalence and Fubini at each
fixed $\kappa$ suffice in these estimates.

Write $P_\xi=\prod_j(1-\xi w_j)$. By \eqref{block:error}
the derivative satisfies
\[
 \sup_{0\le \xi\le1}|\Phi'(\xi)+\lambda_\kappa \Phi(\xi)|
 \le \sup_{0\le \xi\le1}|\E[(\Lambda-\lambda_\kappa)P_\xi]|+o(1)
 \le \E|\Lambda-\lambda_\kappa|+o(1)=o(1).
\]
Integration with factor $e^{\xi\lambda_\kappa}$ and $\Phi(0)=1$
gives \eqref{block:product}.
\qed

\subsection{First entrance and its intensity}\label{law:central}\label{law:entrance}

Fix $B,W$ in Proposition~\ref{block:assign}. Condition on the
grid rotation, with estimates uniform in that rotation. In finitely
many boxes indexed by $g$ and centered in $\mathcal P_{\rm in}$ take nonnegative
Lipschitz functions $\varphi_g(Q,Q')$ subordinate to the prescribed
neighborhoods, independent of $\kappa,y$, with
\[
 0\le\sum_g\varphi_g\le1,\qquad
 \sum_g\varphi_g=1\quad\text{near }
       \{(R,R):R\in\mathcal P_{\rm in}\}.
\]
Use piecewise linear cutoffs $\xi_g$ in distance, equal to one
on smaller balls covering the compact set. Take
\[
 \varphi_g=\frac{\xi_g}{\max(1,\sum_{g'}\xi_{g'})}.
\]
Keep margins to the $x$ and height boundaries for the necessary
test in every active gauge and to the translates in
\eqref{block:separation}, by compactness and uniform little
Bers decay.

\subsubsection{One weight per center}

In one box take a continuous piecewise linear probability density
$\eta$ supported in the unit ball in $\R^n$, positive near zero.
For each $x$ define the components $K_a$ in increasing order of
the closed set
\[
 \{z:J(x,z)\le K\kappa\},\qquad K\ge3 .
\]
Take $z_a=\min K_a$, $R_a=R(x,z_a)$ in this box at $x$.
Fix a common exponent $\delta_H>0$ as in Proposition~\ref{germ:high}.
By Lemma~\ref{germ:secants} finitely many real Taylor coordinates
$\Pi$ give $\|R-R'\|_{H,\delta_H}\le C|\Pi(R-R')|$ for all profiles in the box.
For $D>1$ and $0<\delta<1/4$ use
\[
 \chi_r(v)=(2-|v|/r)_+\wedge1,\qquad r=D,\delta .
\]

Let $v_b^*$ denote $v_b$ at the base for $\varepsilon=0$ in
Proposition~\ref{st:velocity}. For $C_{\rm sh}>0$ fixed below use
one shift per gauge,
\[
 v=0\qquad\text{or}\qquad
 v=\delta(C_{\rm sh},-4\operatorname{sgn} v_b^*).
\]
At a given center suppress the index on $Q,Q'$ and use
\begin{align}
 g_a(Q)&=\chi_D\big(\Pi(Q-R_a)/\sqrt\kappa\big)
    \max_{\substack{z\in K_a\\1\le w\le K}}
       \chi_\delta\big(X_z(Y_{\kappa w})/\kappa-v\big),
       \label{int:g}\\
 w_i&=\sum_g\varphi_g(Q,Q')
     \int\eta\left(\frac{L(Q-P_*)-x}{\sqrt\kappa}\right)
          \Big(1-\prod_a(1-g_a(Q))\Big)
                      \frac{dx}{\kappa^{n/2}} .\label{int:w}
\end{align}
Integrate over the $x$ box and extend by zero off the local
domains. The component endpoints have globally subanalytic graphs
on each set with a fixed number of components, by projection and
\[
 z,z'\in K_a\ \text{for some }a
 \quad\Longleftrightarrow\quad
 \max_{0\le t\le1}J(x,(1-t)z+tz')\le K\kappa .
\]
Thus the maxima are measurable in $(Q,x)$. For fixed $x$ their
domains are deterministic. By contractivity of pullbacks, bounded
local derivatives and the uniform component bound,
\[
 0\le w_i\le1,\qquad \operatorname{Lip}(w_i)\le C\kappa^{-C}.
\]

Use the exact decomposition
\[
 1-\prod_a(1-g_a)=\sum_a g_a\prod_{b'<a}(1-g_{b'}).
\]
Let $a$ in a mark integral include $g,x$ and the component
index. With counting measure in the discrete indices put
\[
 da=\kappa^{-n/2}dx,\qquad
 w_{ia}=\varphi_g(Q,Q')\eta\!\left(\frac{L(Q-P_*)-x}{\sqrt\kappa}\right)
       g_a\prod_{b'<a}(1-g_{b'}).
\]
Then $w_i=\int w_{ia}\,da$ and $m_\kappa=O_K(A_\kappa)$ by
\eqref{law:compare} and Proposition~\ref{germ:osc}. For each
mark, Proposition~\ref{price:thm} applies with fixed $K$ and
bounded depth shells to $w_{ia}/\max(1,\|\eta\|_\infty)$.
In particular \eqref{price:UI} holds uniformly.

\begin{prop}\label{int:main}
For $t=t_*(\kappa)+y$, fixed $y\in\R$, there is a finite
constant $c(v)\ge0$ depending on the construction but independent
of $y$ such that
\begin{equation}\label{int:limit}
 \sum_i\E w_i\longrightarrow c(v)e^y,\qquad
 \E\prod_i(1-w_i)\longrightarrow \exp(-c(v)e^y).
\end{equation}
For the two choices of $v$, with the other constants fixed,
\begin{equation}\label{int:compare}
 e^{-C\delta}c(0)\le c(v)\le e^{C\delta}c(0).
\end{equation}
Here $C$ may depend on the finite cover and $C_{\rm sh}$, but is
independent of $\delta$.
\end{prop}

\subsubsection{The Gaussian integral at a sampled center}

Set $R=R_a$, $M_1=X'_{z_a}(R)$ and let $\psi$ be its two-jet
normalized uncut welding. Denote the uncut flat derivatives along
the final flows by $h\mapsto(\dot P_h,\dot G_h)$.
With $D^2$ the Hessian in $(G,P)$, put
\begin{align*}
 \mathcal L&=D\mathcal A_\psi(0),\quad
 M_2 h=M_1\dot P_h,\qquad
 G=B(R),\quad (\lambda,r)=(\lambda_N,r_N)(x,z_a),\\
 q(h,U)&=\tfrac12 D^2\big(H_{\det}(G,P)-\lambda X_{z_a}(P)\big)
                \big|_{(G,R)}[(\dot G_h,U),(\dot G_h,U)] .
\end{align*}
By the two transverse flows of Proposition~\ref{C:right},
$M_2$ is uniformly invertible on a small box. For a standard
cylindrical Gaussian $Z^0$ on $H$ define
\[
 h_*=-M_2^{-1}M_1\mathcal L Z^0,\qquad
 U_*=\mathcal L Z^0+\dot P_{h_*}.
\]
Use Lemma~\ref{tests:completion} to evaluate $U_*$ in linear
and quadratic expressions. By Lemma~\ref{block:isom},
\[
 \mathcal L H=H,\qquad M_1\mathcal L H=\R^2,\qquad
 (1-\dot P M_2^{-1}M_1)\mathcal L H=H\cap\ker M_1 .
\]
The bounded right inverse gives
\[
 (M_2^{-1}M_1\mathcal L)\mathcal L^{-1}\dot P=\id,\qquad
 c\,\id\le\operatorname{Cov}(h_*)\le C\,\id .
\]
Polynomials corrected by the two omitted columns make
$H\cap\ker M_1$ dense in the little Bers kernel. Thus a continuous
linear test of $U_*$ has zero variance only if it vanishes on $\ker M_1$.

For all $z$ in the box put
\[
 C_z=X'_z(R)D_0(M_1D_0)^{-1},\quad E_z=X'_z(R)-C_zM_1,\qquad
 V_z=X'_z(R)\left.\partial_d p_d^*R\right|_{d=0,\ \varepsilon=0}.
\]
Define $\bar g_{b'}(y',U)$ by the expression
\[
 \chi_D\!\left(\Pi U+
            \frac{\Pi(R-R_{b'})}{\sqrt\kappa}\right)
 \max_{\substack{z\in K_{b'}\\ 1\le w\le K}}
 \chi_\delta\!\left(
   \frac{X_z(R)}{\kappa}+C_z y'
       +\frac{E_zU}{\sqrt\kappa}+w V_z-v\right)
\]
for $b'\le a$. For $M_{\rm cap}>1$ put $\rho_{M_{\rm cap}}(y')=(2-|y'|/M_{\rm cap})_+\wedge1$
and cap the exponential at $M_{\rm cap}$. Define
\begin{align}
 \mathcal I_{a,M_{\rm cap}}(v)
 &=\frac{\varphi_g(R,R)}{\pi|\det M_2|}
 \int_{\R^2}\rho_{M_{\rm cap}}(y')\,\E\bigg[
    \one_{\{|h_*|<1\}}\eta(LU_*)\,
    \bar g_a(y',U_*)\prod_{b'<a}(1-\bar g_{b'}(y',U_*))
       \notag\\
 &\quad\cdot\left(M_{\rm cap}\wedge
   \exp\left\{-\frac{13I_*}{24}-\frac{J(x,z_a)}{\kappa}
       -\lambda y'-\frac{r}{\sqrt\kappa}LU_*-q(h_*,U_*)\right\}
              \right)\bigg]\,dy'.\label{int:formula}
\end{align}
The quantities on the right, including $K_{b'}$, depend on
$\kappa$ and the mark. For each center $i$ and mark $a$ let
\[
 D_{ia}=\kappa^{-1}e^{I_*/\kappa}
        \int_{|h|\le1}[(w_{ia}/r_{iah})\circ T_{iah}]\,\frac{dh}{\pi}.
\]

Sample $I,J'$ independently and uniformly with replacement from
the $n_g$ centers, independently of the welding and rotation.
Use the same welding for both indices and fix $0<C<\infty$. For the next lemma it suffices that
$\kappa\log(1/\varepsilon)\to I_*$. We may also retain just
the first component at each $x$ and evaluate both maxima defining
$g_a,\bar g_a$ at $(z,w)=(z_a,1)$.

\begin{lemma}\label{int:approx}
For the sampled integrals, uniformly in the grid rotation,
\begin{align*}
 \lim_{M_{\rm cap}\to\infty}\limsup_{\kappa\downarrow0}
     \sup_a|\E D_{Ia}-\mathcal I_{a,M_{\rm cap}}(v)|&=0,\\
 \lim_{\kappa\downarrow0}\sup_{a,a'}
 |\operatorname{Cov}(D_{Ia}\wedge C,D_{J'a'}\wedge C)|&=0 .
\end{align*}
\end{lemma}

\subsubsection{Proof of Proposition~\ref{int:main}}\proofdestination{int:main}

With the inner sum over components at fixed $g,x$, we obtain
\begin{equation}\label{int:constant}
 c(v)=\frac{2\pi}{B}
       \lim_{M_{\rm cap}\to\infty}\lim_{\kappa\downarrow0}
       \frac{1}{A_\kappa}
       \sum_g\int\sum_a\mathcal I_{a,M_{\rm cap}}(v)
                            \frac{dx}{\kappa^{n/2}} .
\end{equation}
Since $m_\kappa/A_\kappa=O_K(1)$, Section~\ref{law:volume}
reduces the inner limit to uniform approximation by integrals of
globally subanalytic functions.

For $b'<a$ retain the earlier component only if
\[
 |\Pi(R-R_{b'})|\le T\sqrt\kappa,\qquad
 \frac{|X_{z_{b'}}(R)|}{\kappa}
      +\max_j\frac{|(E_{z_{b'}}p_j)_{i_j}|}{\sqrt\kappa}\le T' ,
\]
using $p_j,i_j$ of \eqref{germ:probes}.
Let $\mathcal I^{T,T'}_{a,M_{\rm cap}}$ omit the other factors $1-\bar g_{b'}$.
Failure of the first test with $\bar g_{b'}>0$ requires
$|\Pi U_*|\ge T-2D$. For fixed $T$ use the diverging translations in
the proof of Lemma~\ref{int:approx}. The covariance bound gives,
for $T>2D$,
\[
 \limsup_{T'\to\infty}\limsup_{\kappa\downarrow0}
 \sup_a\big|\mathcal I_{a,M_{\rm cap}}(v)-\mathcal I^{T,T'}_{a,M_{\rm cap}}(v)\big|
 \le \frac{C_{M_{\rm cap}}}{(T-2D)^2}\xrightarrow[T\to\infty]{}0 .
\]

The retained tests are subanalytic. By \eqref{int:cross} and
\eqref{germ:probes}, for $z$ in a retained component,
\[
 \frac{|X_z(R)|}{\kappa}
 +\frac{\|E_z\|}{\sqrt\kappa}\le C_{T,T'},\qquad
 \frac{E_z U_*}{\sqrt\kappa}
   =\sum_j\frac{(E_zp_j)_{i_j}}{\sqrt\kappa}H_j(x,z_a,z)U_* .
\]
The scalar coefficients, $C_z,J$, the multipliers and $\Pi R$ are
subanalytic. Approximate $V_z$ by polynomials and use the series
bound after \eqref{germ:probes} for the height supremum.

For $\psi_j\to\psi$ smoothly and $\ell\in\mathcal B_0'$, put
$\mathcal L_j=\mathcal L_{\psi_j}$. Appendix~\ref{exp:sec} gives
\[
 \|\ell(\mathcal L_j-\mathcal L_\psi)Z^0\|_2
 =\sup_{\|U\|_H\le1}|\ell((\mathcal L_j-\mathcal L_\psi)U)|\longrightarrow0 .
\]
The Hessians in $q$ vary in norm. For a bilinear error $A$,
Lemma~\ref{reg:factor} gives
\[
 \E|A[\mathcal L Z^0,\mathcal L Z^0]|
 \le C\|A\|\sup_w\E|J_{\rm B}(\mathcal L Z^0)(w)|^2\le C'\|A\|.
\]
Finite evaluations and Cauchy--Schwarz thus give $L^1$ continuity
of $q(h_*,U_*)$ on one Gaussian space. A finite partition of unity
gives polynomials $p_1,p_2$ in finitely many Gaussian coordinates,
with continuous coefficients and
\[
 \|\ell U_*-p_1\|_2+\|q(h_*,U_*)-p_2\|_1<\epsilon
\]
uniformly on the box. Apply the same approximation to $h_*$.
By \eqref{germ:grad}, $|r|/\sqrt\kappa\le C_K$. Use
\[
 \Prob\big\{\,\big||h_*|-1\big|\le u\,\big\}\le Cu,\qquad
 \operatorname{Lip}(s\mapsto M_{\rm cap}\wedge e^s)\le M_{\rm cap} .
\]
A piecewise linear cutoff of width $u$ costs $O_{M_{\rm cap}}(u+\epsilon/u)$.
Truncate the Gaussian integral to a large cube and approximate the
continuous coefficients, density and $\varphi_g(R,R)$ by polynomials.
With $M>\log M_{\rm cap}$ the remaining exponential error is bounded by
\[
 \sup_{s\in\R}|(M_{\rm cap}\wedge e^s)-(M_{\rm cap}\wedge e^{\max(-M,\min(s,M))})|
 \le e^{-M}.
\]
Maximization over compact fibers preserves subanalyticity, giving
the inner limit in \eqref{int:constant}.

For a uniform index $I$,
\[
 \sum_j\E w_j=n_g\kappa e^{-I_*/\kappa}\int\E D_{Ia}\,da,\qquad
 n_g\kappa A_\kappa e^{-I_*/\kappa}\to(2\pi/B)e^y .
\]
Lemma~\ref{int:approx} now gives the outer limit by the Cauchy
criterion and proves the mean assertion. For the input sum in
Proposition~\ref{block:void}, put
\[
 D^C_{ia}=D_{ia}\wedge C,\qquad
 \Lambda^C=\kappa e^{-I_*/\kappa}\sum_{i=1}^{n_g}\int D^C_{ia}\,da .
\]
For $I,J'$ as in Lemma~\ref{int:approx}, conditional on the rotation,
\begin{align*}
 \operatorname{Var}(\Lambda^C)
 &=(n_g\kappa e^{-I_*/\kappa})^2
   \iint \operatorname{Cov}(D^C_{Ia},D^C_{J'a'})\,da\,da'\\
 &\le O_K(1)\sup_{a,a'}
             |\operatorname{Cov}(D^C_{Ia},D^C_{J'a'})|
 \longrightarrow0 .
\end{align*}
By \eqref{price:UI},
\[
 \lim_{C\to\infty}\limsup_{\kappa\downarrow0}
 \E|\Lambda-\Lambda^C|
 \le \lim_{C\to\infty}\limsup_{\kappa\downarrow0}
    O_K(1)\sup_a\E(D_{Ia}-C)_+=0.
\]
Hence $\E|\Lambda-\E\Lambda|\to0$ and the second bound in
\eqref{block:trunc} holds. For the first, fix $\epsilon>0$ and put
\[
 E=\left\{\nu_{\rm d}\{h:b_{Iah}>e^{-(I_*-\epsilon)/\kappa}\}>0\right\}.
\]
On this event some contributing $h$ satisfies
$\exp((I_*-K_h)/\kappa)>e^{\epsilon/\kappa}/\max(1,\|\eta\|_\infty)$.
On bounded shells \eqref{price:key} and the input exception estimate give
$\Prob(E)=o(1)$ uniformly. By \eqref{price:UI},
\[
 \frac{e^{I_*/\kappa}}{\kappa}
 \int\E(b_{Iah}-e^{-(I_*-\epsilon)/\kappa})_+\,d\nu_{\rm d}(h)
 \le\E[D_{Ia}\one_E]=o(1).
\]
Since $n_g\kappa m_\kappa e^{-I_*/\kappa}=O(1)$, summation and
\eqref{block:product} give \eqref{int:limit}.

Translate $y'$ by $v$ in \eqref{int:formula}. On retained components
the common limiting height gives $C_z v=v+o(1)$ uniformly.
The cutoff limits therefore agree at fixed $\delta$.
For $M_{\rm cap}>\max(4,2|v|)$,
\[
 e^{-C\delta}\le e^{-\lambda v}\le e^{C\delta},\qquad
 \rho_{M_{\rm cap}/4}(y')\le\rho_{M_{\rm cap}}(y'+v)\le\rho_{4M_{\rm cap}}(y').
\]
The multiplicative bounds persist after capping.
In the lower and upper bounds replace the exponential cap by
$M_{\rm cap}/4$ and $4M_{\rm cap}$, respectively. Pass to the limits in
\eqref{int:constant}. This proves \eqref{int:compare}.
\qed

\subsubsection{Sufficiency of the shifted test}\label{int:sufficient}

Set $t=t_*(\kappa)+y$, $\varepsilon_0=e^{-t}/\kappa$.
For each positive summand in the shifted weights,
\[
 \|Q-R_a\|_{\rm B}+\|Q'-R_a\|_{\rm B}
       \le C\sqrt{\kappa L_\kappa},\qquad
 X_z(Y_{\kappa u})=X_z(Q)+\kappa u V_z+o(\kappa),
                \quad 1\le u\le K+1
\]
uniformly on its component outside an exceptional set $E_{ia}$
of outputs. Indeed the buffer estimate and \eqref{int:drift}
give deterministic tolerances uniformly in $|h|\le1$ on input
events $A_{ia}$ with $\sup_a\Prob(A_{Ia}^c)=o(1)$ for a uniform index $I$. By
\eqref{price:UI},
\[
 \sum_j\int\E[w_{ja}\one_{E_{ja}}]\,da
 \le n_g\kappa m_\kappa e^{-I_*/\kappa}
      \sup_a\E[D_{Ia}\one_{A_{Ia}^c}]=o(1).
\]

Shrink the boxes to keep $|(V_z)_2|\ge c>0$ by
Proposition~\ref{st:velocity}. At an active $z,w$ put
$\sigma=\operatorname{sgn}((V_z)_2)$ and $\Delta=8\delta/c$.
Choose $\delta<c/8$ and $C_{\rm sh}>4+8\sup|(V_z)_1|/c$. Then
\begin{align*}
 -6\delta\kappa&\le\sigma (X_z(Y_{\kappa w}))_2\le-2\delta\kappa,\\
 \sigma(X_z(Y_{\kappa(w+\Delta)}))_2
   &\ge 2\delta\kappa+o(\kappa),\\
 \inf_{w\le u\le w+\Delta}(X_z(Y_{\kappa u}))_1
   &\ge (C_{\rm sh}-2)\delta\kappa-\kappa\Delta\sup|(V_z)_1|+o(\kappa)
       >\delta\kappa .
\end{align*}
Thus for some $u_0\in[w,w+\Delta]$,
\[
 \mathcal F(Y_{\kappa u_0},z)=0,\qquad
 \partial_z\mathcal F(Y_{\kappa u_0},z)>\delta\kappa .
\]
For $\widehat s=1-\kappa^M/2$, contraction and smoothness give
\[
 \|S_{\widehat s/s'}Q'-R_a\|_{\rm B}
 \le C\big(\sqrt{\kappa L_\kappa}+\kappa^M\big),\qquad
 \sqrt{\kappa L_\kappa}\,L_\kappa\to0 .
\]
Take $d=\kappa u_0$ and let $g_{R_a}$ be the normalized inner map.
Lemma~\ref{dst:trunc} is uniform on this compact smooth family.
Since $p_d\to\id$ smoothly, the moving-triple adjustment tends to
$\id$. For $F=f\circ\alpha_i$ so normalized, that lemma and
\eqref{motion:boundary} on the common quasicircle event give
\[
 \|F(s p_d)-g_{R_a}\|_{C^1(\overline\D)}=o(1),\qquad
 \|F(p_d)-F(s p_d)\|_\infty=o(\kappa^3).
\]
Along any convergent subsequence of templates the limit supplies
$g_\circ$ in Proposition~\ref{dst:twodisks}. With $a_0=\delta$,
$\widetilde C=F(s p_d)|_{\T}$ and $\Lambda=F(p_d)|_{\T}$ it gives
\[
 n_\kappa(t-\log u_0)\ge2,\qquad T_\kappa\le t-\log u_0\le t .
\]
Consequently
\begin{equation}\label{int:up}
 \limsup_{\kappa\downarrow0}p_{\kappa,*}(y)\le \exp(-c(v)e^y).
\end{equation}
Indeed on $\{T_\kappa>t\}$ the product with shifted weights
is at least one minus the sum of the exceptional weights, off
an event of probability tending to zero.

\subsubsection{Necessity of the unshifted test}

By \eqref{price:window} and Proposition~\ref{block:assign},
except for their two errors and a vanishing probability,
$T_\kappa\le t$ gives a center with
\[
 \sum_g\varphi_g=1,\quad d\ge\kappa,\quad
 \min_z|X_z(Y_d)|\le\kappa^4\quad\text{in every active box}.
\]
All $x$ kernels have mass one there. At such a height,
if $d\le K\kappa$ and $J(x,z)\le K\kappa$, then $z\in K_a$
for some $a$. For fixed $\delta$ and small $\kappa$,
\[
 \chi_\delta(X_z(Y_d)/\kappa)=1,\qquad
 \prod_{b'}(1-g_{b'})\le 1-\chi_D\big(\Pi(Q-R_a)/\sqrt\kappa\big).
\]

The tail $d>K\kappa$ or $J>K\kappa$ costs at most
$C_{B,W}e^y e^{-c_{B,W}K}$ by Corollary~\ref{price:sum}
summed over centers and gauges. For the other components use
\eqref{price:test} with constant one and no $\Pi$ cutoff.
By \eqref{price:in} at zero and the jet derivative bound,
\[
 \sup_{|h|\le1}\frac{|\Pi(Q_h-R_a)|}{\sqrt\kappa}
 \le |\Pi W_0|+C+O_{\Prob}(\sqrt\kappa L_\kappa)=O_{\Prob}(1)
\]
uniformly in the marks. Denote the supremum by $Z_{ia}$.
For a component with $J\le K\kappa$ and $d\le K\kappa$ let $D^0_{ia}$
be the normalized integral in \eqref{price:UI} with its test indicator.
By \eqref{price:subg} and \eqref{price:UI},
\[
 \limsup_{\kappa\downarrow0}\sup_{i,a}\Prob\{Z_{ia}>D\}\le C D^{-2},
 \qquad \sup_{i,a}\|D^0_{ia}\|_2\le C_K .
\]
Under the insertion a loss from $\chi_D$ requires $Z_{ia}>D$.
By Cauchy--Schwarz its total expected cost is at most
\[
 C n_g\kappa m_\kappa e^{-I_*/\kappa}
       \sup_{i,a}\E[D^0_{ia}\one_{\{Z_{ia}>D\}}]
 \le C_{B,W,K}e^y/D+o(1).
\]
Both errors are independent of $\delta$.
Since $\prod_j(1-w_j)\le1-w_i$ for any one center,
\begin{align}
 \liminf_{\kappa\downarrow0} p_{\kappa,*}(y)
 &\ge \exp(-c(0)e^y)-4/B \notag\\
 &\quad -e^y\big\{C(W^{-1}+e^{-c'W})
       + C_{B,W}e^{-c_{B,W}K}+C_{B,W,K}/D\big\}.
 \label{int:lo}
\end{align}

\subsubsection{A positive intensity}

Use one original closed box of leading order in
\eqref{law:power}, chosen small enough at the outset for
Proposition~\ref{price:thm}. Take $B,W$ large enough that
\[
 J(x,z)=0\quad\Longrightarrow\quad
 c_\U(R(x,z))\in\operatorname{int} K_{\rm in}.
\]
Choose $\varphi_g=1$ near the diagonal pairs of these profiles.
Restrict the kernel integral in $x$ to the box, allowing mass
less than one at its sides.

For each $x$ with $\min J\le\kappa$ take the first component of
$J\le 3\kappa$ in \eqref{int:formula}, using $K=3$. At $z=z_a$,
\[
 X_z(R)=0,\quad E_z=0,\quad C_z=1,\qquad
 |y'-(v-V_z)|\le\delta/2\ \Longrightarrow\
 \chi_\delta(y'+V_z-v)=1.
\]
Put $Z_*=(h_*,LU_*,\Pi U_*)$ and let $G_*$ be standard normal in
the same dimension. By Lemmas~\ref{reg:factor} and~\ref{tests:completion},
\[
 Z_*\stackrel{\rm law}{=}\operatorname{Cov}(Z_*)^{1/2}G_*,
 \qquad \|\operatorname{Cov}(Z_*)\|+\E|q(h_*,U_*)|\le C .
\]
For small fixed $u>0$ and then large $T$,
\[
 \Prob\{|Z_*|\le u,\ |q(h_*,U_*)|\le T\}
 \ge\Prob\{|G_*|\le u/\sqrt C\}-C/T\ge p_u>0 .
\]
On this event $\eta(LU_*)\ge c>0$. Since $|r|\le C\sqrt\kappa$ by
\eqref{germ:grad}, integration over the indicated $y'$ ball gives,
uniformly for large $M_{\rm cap}$,
\begin{equation}\label{int:first}
 \mathcal I_{a,M_{\rm cap}}(v)\ge c\,p_u\delta^2 e^{-T}=:c_\delta>0 .
\end{equation}
Hence
\[
 c(v)\ge c\liminf_{\kappa\downarrow0}
       \frac{\kappa^{-n/2}V(\kappa)}{A_\kappa}>0.
\]
For this single box the separation and the sufficient test
give \eqref{int:up}, so $\limsup p_{\kappa,*}(0)<1$.

\subsection{Positive crossings at a fixed depth}\label{snap:price}

Use the gauge, neighborhoods and $M$ of
Section~\ref{law:price}. For deterministic $0\le d\le d_*$
write
\[
 \tau=\kappa^6,\qquad F(z)=\mathcal F(Y_d,z),\qquad
 a(z)=F'(z),\qquad Y_d=p_d^*Q .
\]
Work on small closed $(x,z)$ boxes with open margins.
Require both $Q,Q'$ in the prescribed neighborhoods and extend
integrands by zero outside. Uniformity is as in Section~\ref{law:price}.

Fix $(x,z)$ in the box and $1\le C_1<\infty$. Impose
\begin{equation}\label{snap:test}
 |L(Q-P_*)-x|\le C_1\sqrt\kappa,\qquad |F(z)|\le C_1\tau .
\end{equation}
Use the insertion $T_h$ of $R(x,z)$ with density $r_h$ as
in Proposition~\ref{price:thm}. For an interval $I$ let $E_I$
be the event \eqref{snap:test} with $a(z)\in I$. Put
\[
 I_j=[j\kappa,(j+1)\kappa]\quad(j=0,1,\ldots),\qquad
 I^\delta=[-\delta\kappa,\delta\kappa]\quad(0<\delta\le1).
\]
For either type of interval put $b=\operatorname{dist}(0,I)$
and take $0\le w\le\one_{E_I}$.

\begin{prop}\label{snap:fixed}
Uniformly in $j\ge0$ and $0<\delta\le1$,
\begin{equation}\label{snap:shell}
 \max\left\{\Prob(E_I),\left\|\int_{|h|\le1}
     [(w/r_h)\circ T_h]\,\frac{dh}{\pi}\right\|_2\right\}
 \le C\tau\frac{|I|}{\kappa}
       e^{-(I_*+c(d+J(x,z)+b))/\kappa}.
\end{equation}
At $d=\kappa$, for fixed $K$ and $J(x,z)\le K\kappa$,
\begin{equation}\label{snap:UI}
 \frac{e^{I_*/\kappa}}{\tau}
 \int_{|h|\le1}[(w/r_h)\circ T_h]\,\frac{dh}{\pi}
\end{equation}
is uniformly integrable over $(x,z)$ and $0\le w\le
\one_{E_{[0,K\kappa]}}$.
\end{prop}

\begin{proof}
Use the straightened versions of \eqref{motion:version}.
Given $T_{h_0}\omega\in E_I$, $|h_0|\le1$, run the commuting flows
from this point for times $\sqrt\kappa(h-h_0)$.
By contraction and smoothness of $P_*$ the initial profile is
close to $P_*$. On the supporting arcs,
\[
 1-|s p_d(e^{i\theta})|\asymp d+\kappa^M .
\]
Lemma~\ref{D:level} gives a map $\Psi$ on the ball via the
moving triple from interior jets. At admissible points,
\[
 \Psi(h)=\kappa^{-1/2}X_z(Y_{d,h}).
\]
For the base flow derivative $M_*$ let $\sigma_*>0$ be its least
singular value, by Proposition~\ref{C:right}. The derivative limit
gives, for small neighborhoods and $d_*$,
\[
 \|D\Psi(h_0)-M_*\|\le\sigma_*/4,\qquad
 \sup_{|h|\le1}\|D\Psi(h)-D\Psi(h_0)\|\le C\sqrt\kappa .
\]
Integrating along segments gives
$|\Psi(h)-\Psi(h')|\ge(\sigma_*/2)|h-h'|$. Thus without an input
flatness restriction the admissible area satisfies
\[
 |\{h:|h|\le1,\ T_h\omega\in E_I\}|
 \le C\tau |I|/\kappa
 \le \begin{cases} C\tau,&I=I_j,\\ C'\delta\tau,&I=I^\delta.\end{cases}
\]

Write $R=R(x,z)$ and $(\lambda,r)=(\lambda_N,r_N)(x,z)$.
In both cases $|a(z)-b|\le\kappa$. Use $D_\mu,K_h$ of the
proof of Proposition~\ref{price:thm}, and denote the input by
$Z_{\rm in}$. First suppose
$\sqrt\kappa\|Z_{\rm in}\|_{\rm B}\le\delta_0$.
If the tests hold at $h_{\rm hit}$, at $h=0,e_1,e_2$ the increment
$V=Y_{d,h}-R$ satisfies
\begin{align*}
 |LV|&\le C(\sqrt\kappa+d),\\
 |X'_z(R)V|&\le C(\sqrt\kappa+b+\|V\|_{\rm B}^2),\\
 \|V\|_{\rm B}&\le C(\sqrt\kappa(1+\|Z_{\rm in}\|_{\rm B})+d),\\
 [V]_\mu&\le C\big(\sqrt\kappa(1+D_\mu)+d+\kappa\|Z_{\rm in}\|_{\rm B}^2\big).
\end{align*}
These follow from \eqref{price:in} as before, now at a common
reference. The $O(\sqrt\kappa)$ parameter derivative transports
the slope from $h_{\rm hit}$ to the three points, giving the extra $b$.

For $B_h=K_h-\lambda X_z(Y_{d,h})-rL(Y_{d,h}-R)$,
\eqref{price:compact} and \eqref{price:depth} give
\begin{align*}
 |B_h-I_*-J(x,z)-\alpha_*d|
 &\le C_\eta(\kappa+d^2+b^2)+\delta_1 d+C\eta\kappa D_\mu^2\\
 &\quad+C_\eta\big(\kappa^{3/2}\|Z_{\rm in}\|_{\rm B}^3+
                   \kappa^2\|Z_{\rm in}\|_{\rm B}^4\big).
\end{align*}
The matrix increment is $O(\sqrt\kappa)$ in the smooth norm,
so only $O(b^2)$ is new. The affine estimate \eqref{motion:affine}
extends this bound to $h_{\rm hit}$ up to a fixed factor and $O(\kappa)$.
By $\lambda_1\ge A/2>0$ and \eqref{germ:grad},
\begin{align*}
 \lambda X_z(Y_{d,h_{\rm hit}}) &\ge A b/2-C\kappa,\\
 |rL(Y_{d,h_{\rm hit}}-R)|&\le C\sqrt{J(x,z)}(\sqrt\kappa+d)
       \le J(x,z)/4+C'(\kappa+d^2).
\end{align*}
Choose $\eta$ small and then $N$ large as in
Section~\ref{law:price}. Take $\delta_1,d_*$ small and shrink
the boxes and output neighborhoods. On nonempty events the
slope is then small enough that $C_\eta b^2\le A b/4$ including
the interpolation factor, uniformly in $j$. Thus
\begin{equation}\label{snap:key}
 \begin{aligned}
 K_{h_{\rm hit}}&\ge I_*+c(d+J(x,z)+b)-C\kappa-\kappa Z_1,\\
 Z_1&=\eta_1 D_\mu^2+
 C_\eta(\sqrt\kappa\|Z_{\rm in}\|_{\rm B}^3+\kappa\|Z_{\rm in}\|_{\rm B}^4).
 \end{aligned}
\end{equation}
As for \eqref{price:key}, choose $\eta_1$ and then $\delta_0$
small independently of $j$ to bound the fourth moment of $e^{Z_1}$
on this event. At admissible outputs $K_h\ge I_*-\delta_2$.
For $\delta_2$ small after $\delta_0$, \eqref{price:subg} gives
\[
 \left\|e^{\delta_2/\kappa}
  \one_{\{\sqrt\kappa\|Z_{\rm in}\|_{\rm B}>\delta_0\}}\right\|_2
 \le Ce^{-c_0/\kappa}\le Ce^{-c(d+J(x,z)+b)/\kappa}
\]
for some $c_0>0$ and smaller $c$, since $d+J(x,z)+b$ stays bounded
on nonempty events. Multiply by the area bounds for the $L^2$
assertion. Taking $w=\one_{E_I}$ and changing variables gives
the probabilities. A finite sum gives \eqref{snap:UI}.
\end{proof}

\subsubsection{Integration in height}

For $A^s_h$ in \eqref{snap:power} we use only
\begin{equation}\label{snap:volbound}
 h^{-n/2}|\{(x,z):J(x,z)\le h\}|\le C A_h^s
\end{equation}
on the product box. The volume includes the height.
Use a bounded probability density $\eta$ supported in the
unit ball of $\R^n$ and write
\[
 \begin{aligned}
 d\omega_Q(x)&=
  \eta\big((L(Q-P_*)-x)/\sqrt\kappa\big)\frac{dx}{\kappa^{n/2}},\\
 b_\kappa(d)&=\kappa A_\kappa^s e^{-I_*/\kappa-cd/\kappa}.
 \end{aligned}
\]
For existence require a fixed interior margin for $L(Q-P_*)$.
For integrals alone restrict $d\omega_Q$ to the box.
Take a probability bump $\rho_\tau\le C/\tau$ on $[-\tau,\tau]$.
Use the restrictions of \eqref{snap:test} with
$K\ge1$ and $\kappa^2\le\delta\le1$.

\begin{cor}\label{snap:sum}
Uniformly in $K,\delta$,
\begin{align*}
 \Prob\{\exists z: |F(z)|\le C_1\tau,\ a(z)\ge0\}
    &\le C b_\kappa(d),\\
 \Prob\{\exists z: |F(z)|\le C_1\tau,\ a(z)\ge K\kappa\}
    &\le C e^{-cK} b_\kappa(d),\\
 \Prob\{\exists z: |F(z)|\le C_1\tau,\ |a(z)|\le\delta\kappa\}
    &\le C\delta^2 b_\kappa(d).
\end{align*}
The expected crossing mass satisfies
\begin{equation}\label{snap:mass}
 \E\int d\omega_Q(x)\int
        \rho_\tau(F(z))\,a(z)_+\,dz\le C b_\kappa(d).
\end{equation}
In this integral the parts with $J(x,z)>K\kappa$ or
$a(z)>K\kappa$ cost at most $Ce^{-cK} b_\kappa(d)$, and
$0<a(z)\le\delta\kappa$ costs at most $C\delta^2 b_\kappa(d)$.
\end{cor}

\begin{proof}
By shells of width $\kappa$ and \eqref{snap:volbound}, for any
fixed $c_1>0$,
\[
 \int_{J>K\kappa} e^{-c_1J/\kappa}\frac{dx\,dz}{\kappa^{n/2}}
     \le C A_\kappa^s e^{-c_1K/2}\qquad(K\ge0),
\]
also for the full integral when $K=0$. Indeed the normalized
volume up to $(l+1)\kappa$ is at most
$C(1+l)^C A_\kappa^s$, by the power and logarithm form, using
bounded volume when $(l+1)\kappa$ stays away from zero.
Use Proposition~\ref{snap:fixed} in \eqref{snap:mass}. The
contributions of the slope intervals $I_j,I^\delta$ are at most
\[
 C\frac{(j+1)\kappa}{\tau}\,\tau e^{-cj}\frac{b_\kappa(d)}{\kappa},
 \qquad
 C\frac{\delta\kappa}{\tau}\,\delta\tau\frac{b_\kappa(d)}{\kappa},
\]
respectively. Summation proves the integral estimates.

If $z_0$ witnesses $|F|\le C_1\tau$, $a\in I_j$, use a one-sided
interval in the box of length $\ell_j=c_2\tau/((1+j)\kappa)$
starting at $z_0$. By $|F''|\le C$, for small $c_2$ on this interval
\[
 |F|\le(C_1+1)\tau,\qquad a/\kappa\in[j-1,j+2].
\]
At $j=0$ use $I^1$ for negative slopes. Averaging in $x$ and
using \eqref{snap:shell} for the adjacent slope intervals gives
\begin{align*}
 \Prob\{\exists z:|F(z)|\le C_1\tau,\ a(z)\in I_j\}
 &\le\ell_j^{-1}\E\int d\omega_Q\int
   \one_{\{|F|\le(C_1+1)\tau,\ a/\kappa\in[j-1,j+2]\}}\,dz\\
 &\le C(1+j)e^{-cj}b_\kappa(d).
\end{align*}
Sum in $j$ and decrease $c$ for the tail estimate.

For $I^\delta$ use length $\ell=c_2\tau/(\delta\kappa)$.
Since $\tau=\kappa^6\le(\delta\kappa)^2$, for $c_2$ sufficiently small,
\[
 |a|\le\delta\kappa+C\ell\le2\delta\kappa,\qquad
 |F|\le C_1\tau+2\delta\kappa\ell\le(C_1+1)\tau .
\]
For $\delta\le1/2$ the bound becomes
\[
 C\ell^{-1}\delta\tau\, b_\kappa(d)/\kappa\le C'\delta^2 b_\kappa(d).
\]
For $\delta>1/2$ use the length for $\delta=1$. The proof of
Proposition~\ref{snap:fixed} applies to $[-2\kappa,2\kappa]$
with $|a-b|\le2\kappa$ and area $O(\tau)$.
\end{proof}

\subsubsection{A necessary crossing for multiplicity}

Choose $Z=[z_-,z_+]$ as in Section~\ref{snap:vol}. After shrinking
neighborhoods and $d_*$, on fixed strips at the left and right
endpoints $F\ge c$ and $F\le-c$, respectively. By
\eqref{jet:low} and analyticity,
\[
 F^{(2m+1)}\le-c\quad\text{on } Z,\qquad
 \sup_y\#\{z\in Z:F(z)=y\}\le 2m+1 .
\]

At a level of multiplicity use Proposition~\ref{nec:main} with
$N_{\rm err}=10$ in the chart of the pair and any active gauge.
For its distinct heights $z_1,z_2$, \eqref{nec:two} gives
\[
 l(z)=F(z_1)+(z-z_1)\frac{F(z_2)-F(z_1)}{z_2-z_1},
 \qquad \|l\|_{C^1(Z)}=o(\kappa^8).
\]
On the joining interval $F-l$ has a zero with nonnegative
derivative. If both endpoint derivatives are negative, it
passes from negative to positive in the interior. Consequently
some $z_0$ satisfies
\begin{equation}\label{snap:necessary}
 |F(z_0)|\le\kappa^8,\qquad a(z_0)\ge-\kappa^8 .
\end{equation}
This applies after any recentering retaining the two-height error.

For $\kappa\le\delta\le1$, $|a(z_0)|>\delta\kappa$ implies
$a(z_0)>\delta\kappa$. Put $r=4\tau/(\delta\kappa)$.
Then $r/(\delta\kappa)\le4\kappa^2$, so the endpoint strips give
$[z_0-r,z_0+r]\subset Z$ and
\[
 \inf_{|z-z_0|\le r}a(z)\ge\delta\kappa-Cr\ge\delta\kappa/2,\qquad
 \pm F(z_0\pm r)>\tau,\qquad
 \int_{z_0-r}^{z_0+r}\rho_\tau(F)a_+\,dz=1 .
\]
Thus the truncated equation has a simple zero with positive slope.
After averaging in $x$, restricting the crossing integral to
$a,J\le K\kappa$ loses at most the two expected tails of
Corollary~\ref{snap:sum}.

\subsection{Multiplicity at a prescribed level}\label{snap:int}\label{snap:grid}

At $t=t_s(\kappa)+y$ condition on the grid rotation in
Section~\ref{block:sec}, with uniform estimates. At center $i$ write
$Q=Q_i$, $Q'=Q_i'$. In gauge $g$ use the box $B_g\times Z_g$
in $(x,z)$. For a Lipschitz
probability density $\rho$ supported on $[-1,1]$ put
\[
 Y=p_\kappa^*Q,\qquad f_0(z)=\mathcal F_g(Y,z),\qquad
 \tau=\kappa^6,\qquad \rho_\tau(v)=\rho(v/\tau)/\tau .
\]
Use the partition of
Section~\ref{law:central} and the measure $d\omega_Q$ of
Section~\ref{snap:price}. Set
\begin{equation}\label{snap:weight}
 \begin{aligned}
 S_{ig}&=\int_{Z_g}\rho_\tau(f_0(z))(f_0'(z))_+\,dz,\\
 w_i&=\sum_g\varphi_g(Q,Q')\min(1,S_{ig})\int_{B_g}d\omega_Q(x).
 \end{aligned}
\end{equation}
In one gauge write $S=S_{ig}$ and $Z=Z_g$. Splitting $Z$ at the finitely many zeros
of $f_0'$ and changing variables gives
\[
 S=\int_{-1}^1\rho(v)\#\{z\in Z:f_0(z)=\tau v,\ f_0'(z)>0\}\,dv
       \le 2m+1 .
\]
As in \eqref{int:w}, take the Lipschitz density $\eta$ supported
in the unit ball. On every active gauge of the interior cover,
\[
 \operatorname{dist}(L(Q-P_*),B_g^c)>\sqrt\kappa
 \quad\Longrightarrow\quad \int_{B_g}d\omega_Q(x)=1 .
\]
For a single box meeting $\{J=0\}$ use its $A_h^s,t_s$ and keep
$\varphi_g=1$ near all zero-cost diagonal pairs, including the sides.
In this case \eqref{snap:weight} retains the factor
$0\le\int_{B_g}d\omega_Q\le1$.
In both cases $0\le w_i\le1$ with Lipschitz constant polynomial
in $\kappa^{-1}$. Since $\min(1,S)=S/(1\vee S)$,
\[
 a=(g,x,z),\qquad da=\kappa^{-n/2}dx\,dz
 \ \text{with counting measure in }g,\qquad
 w_i=\int w_{ia}\,da ,
\]
where
\begin{equation}\label{snap:mark}
 w_{ia}=\varphi_g(Q,Q')\,
 \eta\!\left(\frac{L(Q-P_*)-x}{\sqrt\kappa}\right)
 \frac{\rho_\tau(f_0(z))(f_0'(z))_+}{1\vee S}.
\end{equation}
Here $(x,z)\in B_g\times Z_g$ and the finite family satisfies
\eqref{block:separation} and \eqref{snap:volbound}.
For $K>1$ and $0<\delta<1$ put
\[
 w_{ia}^{\rm ret}=w_{ia}\one_{\{\delta\kappa\le f_0'(z)\le K\kappa\}},
 \qquad w_i^{\rm ret}=\int_{J(x,z)\le K\kappa}w_{ia}^{\rm ret}\,da .
\]
Write $w_i^{\rm far}$ for the part of $w_i^{\rm ret}$ with
$\max(\|Q-R(x,z)\|_{\rm B},\|Q'-R(x,z)\|_{\rm B})
>C_K\sqrt{\kappa L_\kappa}$.

\begin{prop}\label{snap:mean}
For some finite $c_s\ge0$ independent of $y$,
\begin{equation}\label{snap:product}
 \sum_i\E w_i\longrightarrow c_s e^y,\qquad
 \E\prod_i(1-\xi w_i)\longrightarrow \exp(-\xi c_s e^y),
       \qquad 0\le \xi\le1 .
\end{equation}
For the single box, $c_s>0$. For fixed $K,\delta$ and large enough $C_K$,
\[
 \limsup_{\kappa\downarrow0}\sum_i\E(w_i-w_i^{\rm ret})
 \le C e^y(e^{-cK}+\delta^2),\qquad
 \sum_i\E w_i^{\rm far}=o(1).
\]
\end{prop}

\subsubsection{Integration in slope and level}

At every deterministic mark with $J(x,z)\le K\kappa$ insert $R=R(x,z)$.
As $w_{ia}^{\rm ret}\le C_K\kappa/\tau$, \eqref{snap:UI} gives
uniform integrability of
\[
 D_{ia}=\kappa^{-1}e^{I_*/\kappa}
      \int_{|h|\le1}[(w_{ia}^{\rm ret}/r_{iah})\circ T_{iah}]\,\frac{dh}{\pi}.
\]
Use $M_1=X'_z(R)$, $M_2,\mathcal L,G$,
$\lambda,r,h_*,U_*,q$ as in Section~\ref{law:central},
now based at $(x,z)$ itself. Put
\[
 V=X'_z(R)\left.\partial_d p_d^* R\right|_{d=0,\ \varepsilon=0},
 \qquad b(u)=(u,0)-V .
\]
Set $Y_h=p_\kappa^*Q_h$ and $\Psi_\kappa(h)=X_z(Y_h)/\sqrt\kappa$.
By \eqref{int:drift} and Lemma~\ref{D:level},
\[
 \max_{h=0,e_1,e_2}\left|\Psi_\kappa(h)-X_z(Q_h)/\sqrt\kappa\right|
   +\sup_{|h|\le1}\|D^2\Psi_\kappa(h)\|=O_{\Prob}(\sqrt\kappa).
\]
The segment estimate in the proof of Lemma~\ref{int:approx} gives
$\sup_{|h|\le1}\|D\Psi_\kappa(h)-M_2\|=o_{\Prob}(1)$. Thus
\[
 u=\partial_z\mathcal F(Y_h,z)/\kappa,\qquad
 v=\mathcal F(Y_h,z)/\tau,\qquad
 \frac{dh}{\pi}=(1+o_{\Prob}(1))
                 \frac{\tau\,du\,dv}{\pi|\det M_2|}.
\]
For $u\in[\delta,K]$, $|v|\le1$, invert at
$(\sqrt\kappa\,u,\tau v/\sqrt\kappa)$ and at the origin.
Set $\zeta_\kappa=-M_2^{-1}\Psi_\kappa(0)$. Along each convergent
mark sequence, with $h_*$ evaluated at the limit,
\[
 \zeta_\kappa\Longrightarrow h_*,\qquad
 \sup_{|h|\le1}|M_2^{-1}\Psi_\kappa(h)-(h-\zeta_\kappa)|=o_{\Prob}(1).
\]
Outside $\big||\zeta_\kappa|-1\big|\le\epsilon$, contraction for
$|\zeta_\kappa|<1-\epsilon$ and the last estimate for
$|\zeta_\kappa|>1+\epsilon$ give simultaneous inclusion or exclusion
of the rectangle and origin, up to probability $o(1)$. By the
covariance bounds,
\[
 \limsup_{\kappa\downarrow0}\Prob\{\big||\zeta_\kappa|-1\big|\le\epsilon\}
 \le C\epsilon .
\]
Let $E$ be the event that all inverses exist. Denote them by $h_0$
at zero and by $h(u,v)$ on the rectangle. On $E$, outside an event
of probability $o(1)$, the segment estimate gives
\[
 \sup_{|h|\le1}\|\id-M_2^{-1}D\Psi_\kappa(h)\|\le\tfrac12,\qquad
 \sup_{\delta\le u\le K,\ |v|\le1}|h(u,v)-h_0|\le C_K\sqrt\kappa .
\]
Let $E_{\rm inv}$ be the event that $h\mapsto X_z(Q_h)/\kappa$ admits
an inverse $h^Q$ on a fixed closed disk containing $b([\delta,K])$
in its interior. By the annulus bound and Appendix~\ref{ef:sample},
\[
 \zeta_\kappa+M_2^{-1}X_z(Q_0)/\sqrt\kappa=O_{\Prob}(\sqrt\kappa),
 \qquad \Prob(E\triangle E_{\rm inv})=o(1).
\]
On $E$, by \eqref{int:drift},
\[
 y'_\kappa(u,v):=X_z(Q_{h(u,v)})/\kappa,\qquad
 \sup_{u,v}|y'_\kappa(u,v)-b(u)|=o_{\Prob}(1).
\]
Thus on $E$, outside a set of probability $o(1)$,
\[
 h(u,v)=h^Q(y'_\kappa(u,v)).
\]
Apply the uniform numerator comparison in the proof of
Lemma~\ref{int:approx} at $y'_\kappa(u,v)$ with factor $\rho(v)u$.
It remains to evaluate the denominator.

\subsubsection{The number of crossings in the denominator}

Write $C_j(R,z)=\partial_z^j\mathcal F(R,z)/j!$.
Choose rational $0<\beta<1/2$ as in \eqref{snap:rootloc} and an
integer $n_0$ with $n_0\beta\ge2$. For the tests $H_i$
and coefficients $a_{ji}$ of Lemma~\ref{snap:basis} in
Appendix~\ref{snap:jets} put $TU=(H_iU)_{i=1}^{d_T}$.
For $t'\in\R^{d_T}$ set
\[
 q_{t'}(\ell)=\sum_{j=2}^{n_0}
     \frac{C_j(R,z)+\sqrt\kappa\sum_i a_{ji}t'_i}{\kappa}\ell^{j-1},
 \qquad p_{u,t'}(\ell)=u+q_{t'}(\ell).
\]
Let $\mathcal N_\kappa(u,t')$ count the zeros of $\ell p_{u,t'}(\ell)$
with positive derivative on $[-\kappa^\beta,\kappa^\beta]$.
The zero at $\ell=0$ is included since $u\ge\delta$. At an inverse
point write $S(Y_h)$ for the integral in \eqref{snap:weight}
for its gauge. Put
\[
 U_h^Y=(Y_h-R)/\sqrt\kappa,\qquad U^\circ=U_{h_0}^Y\quad\text{on }E .
\]
For a fixed cap $M_{\rm cap}>1$ define
\begin{align}
 \mathcal I^s_{a,M_{\rm cap}}
 &=\frac{\varphi_g(R,R)}{\pi|\det M_2|}
 \int_\delta^K u\,\E\bigg[
  \frac{\one_{\{|h_*|<1\}}\eta(LU_*)}
       {1\vee\mathcal N_\kappa(u,T U_*)} \notag\\
 &\qquad\cdot\left(M_{\rm cap}\wedge
    \exp\left\{-\tfrac{13}{24}I_*-\frac{J}{\kappa}
     -\lambda b(u)-\frac{r}{\sqrt\kappa}LU_*
                         -q(h_*,U_*)\right\}\right)\bigg]\,du .
 \label{snap:formula}
\end{align}

Take independent uniform indices $I,J'$ on the same welding
as in Lemma~\ref{int:approx}. Allow a fixed piecewise linear
factor $0\le\chi\le1$ on $[\delta,K]$, multiplying $w_{ia}^{\rm ret}$
by $\chi(f_0'(z)/\kappa)$ and the integrand in \eqref{snap:formula}
by $\chi(u)$.

\begin{lemma}\label{ef:count}
On $E$, outside an event of probability tending to zero, the identity
\[
 S(Y_h)=\mathcal N_\kappa(u,T U^\circ)
\]
holds uniformly for $|v|\le1$ outside a set of slopes $u$
of length $O(\kappa^{\beta/4})$. Uniformly in marks with $J\le K\kappa$,
\begin{align*}
 &\lim_{M_{\rm cap}\to\infty}\limsup_{\kappa\downarrow0}
    \sup_a|\E D_{Ia}-\mathcal I^s_{a,M_{\rm cap}}|=0,\\
 &\sup_{a,a'}|\operatorname{Cov}(D_{Ia}\wedge C,D_{J'a'}\wedge C)|
     \longrightarrow0 \qquad (0<C<\infty),\\
 &\lim_{\kappa\downarrow0}\frac{1}{A^s_\kappa}
   \int_{J\le K\kappa}\mathcal I^s_{a,M_{\rm cap}}\,da
    \quad\text{exists for fixed }K,\delta,M_{\rm cap}.
\end{align*}
\end{lemma}

At a nonzero multiple root,
\[
 u+q_{t'}(\ell)=\ell q_{t'}'(\ell)=0 .
\]
Lemma~\ref{snap:jetcount} bounds the exceptional set of slopes
uniformly in the coefficients.

\subsubsection{Proof of Proposition~\ref{snap:mean}}\proofdestination{snap:mean}

Corollary~\ref{snap:sum} gives the first tail bound since
$n_g b_\kappa(\kappa)=O(e^y)$. The marks with $J\le K\kappa$
have mass
\[
 m_\kappa=\sum_g\kappa^{-n/2}V_s(K\kappa)=O_K(A^s_\kappa),\qquad
 n_g\kappa A^s_\kappa e^{-I_*/\kappa}\longrightarrow(2\pi/B)e^y .
\]
By \eqref{late:flat} and \eqref{late:near} at both radii, for
large enough $C_K$ the events
\[
 E_{ia}=\left\{\sup_{|h|\le1}
    \max(\|Q_h-R\|_{\rm B},\|Q'_h-R\|_{\rm B})
          >C_K\sqrt{\kappa L_\kappa}\right\}
\]
satisfy $\sup_{i,a}\Prob(E_{ia})=o(1)$. The change of law and
uniform integrability of $D_{ia}$ give
\[
 \sum_i\E w_i^{\rm far}
 \le n_g\kappa m_\kappa e^{-I_*/\kappa}
       \sup_{i,a}\E[D_{ia}\one_{E_{ia}}]=o(1).
\]
For $K>4$ and $\delta<1/4$ choose a continuous piecewise linear
$\chi$ with $\one_{[2\delta,K/2]}\le\chi\le\one_{[\delta,K]}$. Put
\[
 w_{ia}^{K,\delta}=w_{ia}\chi(f'_0(z)/\kappa),\qquad
 w_i^{K,\delta}=\int_{J\le K\kappa}w_{ia}^{K,\delta}\,da .
\]
The weights remain polynomially Lipschitz since the cost restriction
is deterministic and $1\vee S$ is unchanged.
With the corresponding
$\mathcal I^s_{a,M_{\rm cap}}[\chi]$, Lemma~\ref{ef:count} and the cap
limit as in \eqref{int:constant} give
\[
 c_{K,\delta}=\frac{2\pi}{B}\lim_{M_{\rm cap}\to\infty}
   \lim_{\kappa\downarrow0}\frac1{A^s_\kappa}
   \int_{J\le K\kappa}\mathcal I^s_{a,M_{\rm cap}}[\chi]\,da,\qquad
 \sum_i\E w_i^{K,\delta}\longrightarrow c_{K,\delta}e^y .
\]
For the input sum $\Lambda$ and $D_{ia}$ use
$b_{iah}^{K,\delta}=(w_{ia}^{K,\delta}/r_{iah})\circ T_{iah}$
on $J\le K\kappa$. Set $D_{ia}^C=D_{ia}\wedge C$.
For independent uniform $I,J'$,
\[
 \E|\Lambda-\E\Lambda|
 \le O_K(1)\left\{\sup_a\E(D_{Ia}-C)_+
       +\sup_{a,a'}|\operatorname{Cov}(D^C_{Ia},D^C_{J'a'})|^{1/2}\right\}
 \longrightarrow0
\]
by first taking the upper limit in $\kappa$ and then $C\to\infty$.

For fixed $\epsilon>0$, the bound
$w_{ia}^{K,\delta}\le w_{ia}^{\rm ret}\le C_K\kappa/\tau$ gives
\[
 b_{iah}^{K,\delta}>e^{-(I_*-\epsilon)/\kappa}
 \quad\Longrightarrow\quad
 e^{(I_*-K_h)/\kappa}>\frac{\tau e^{\epsilon/\kappa}}{C_K\kappa}
 \longrightarrow\infty .
\]
As in the proof of Proposition~\ref{int:main}, \eqref{snap:key}
and \eqref{snap:UI} give the first bound in \eqref{block:trunc}.
The second follows from \eqref{snap:UI}. Apply
Proposition~\ref{block:void} and use, for $0\le\xi\le1$,
\begin{align*}
 0&\le\E\prod_i(1-\xi w_i^{K,\delta})-\E\prod_i(1-\xi w_i)
      \le\sum_i\E(w_i-w_i^{K,\delta}),\\
 \limsup_{\kappa\downarrow0}\sum_i\E(w_i-w_i^{K,\delta})
   &\le Ce^y(e^{-cK}+\delta^2).
\end{align*}
Let $K\to\infty$ and $\delta\downarrow0$ to obtain
\eqref{snap:product} with finite coefficient.

In the single box, $J\le\kappa$ places $(R,R)$ on the plateau by
compactness. For $1\le u\le2$,
\[
 \mathcal N_\kappa\le n_0,\qquad J/\kappa+|r|/\sqrt\kappa+|b(u)|\le C .
\]
The Gaussian small ball for $(h_*,LU_*)$ and the first moment of $q$
as in Section~\ref{law:entrance} give $\mathcal I^s_{a,M_{\rm cap}}\ge c>0$
uniformly for large $M_{\rm cap}$, also with $\chi$. Thus
\[
 c_s\ge c'\liminf_{\kappa\downarrow0}
       \frac{\kappa^{-n/2}V_s(\kappa)}{A^s_\kappa}>0
\]
by the single-box exponents.
\qed

\subsubsection{Localization at a prescribed level}

For deterministic $t$ with $\kappa t\to I_*$ put
\[
 \varepsilon_0=e^{-t}/\kappa,\qquad
 D_s(t)=\frac{\kappa A^s_\kappa e^{-I_*/\kappa}}{\varepsilon_0}
       =\exp(t-t_s(\kappa)).
\]
Use Proposition~\ref{nec:main} at $t$ with $N_{\rm err}=10$
and both truncations of Section~\ref{block:sec} by
\eqref{nec:upgrade}. Whenever $n_\kappa(t)\ge2$ the two
distinct heights of \eqref{nec:two} give \eqref{snap:necessary}
regardless of the first entrance.

At dyadic size $\varepsilon$ the cost over the original cover
and the $O(1/\varepsilon)$ angles is at most
\[
 \frac{C}{\varepsilon} b_\kappa(d)=C D_s(t)a e^{-ca},
 \qquad a=\varepsilon_0/\varepsilon,\quad d=\kappa a.
\]
Here Corollary~\ref{snap:sum} applies uniformly on the shrinking
band of \eqref{nec:place}, using $I^1$ for negative slopes
down to $-\kappa^8$. Summing the geometric progression gives
\begin{align}
 \Prob\{n_\kappa(t)\ge2\}
       &\le C D_s(t)+o(1),\label{snap:early}\\
 \Prob^*\{n_\kappa(t)\ge2,\
  \text{no selected scale in }[\varepsilon_0/W,W\varepsilon_0]\}
       &\le C D_s(t)(W^{-1}+e^{-c' W})+o(1)
                 \qquad(W>2).\label{snap:remote}
\end{align}
The error includes the exceptional events of
Proposition~\ref{nec:main}. In particular \eqref{snap:early} applies
along sequences with $D_s(t)\to0$.

\subsubsection{Sufficiency at a prescribed level}

For a fixed separated grid as in Proposition~\ref{snap:mean}
write
\[
 F_{ig}(z)=\mathcal F_g(p_\kappa^*Q_i,z),\qquad
 U_{ig}=\min(1,S_{ig}),\qquad
 w_i\le\sum_g\varphi_g(Q_i,Q_i')U_{ig},
\]
with equality for the interior cover by \eqref{snap:weight}. Since
$\varepsilon_0=e^{-t}/\kappa$, we have $d=\kappa$. On the
output neighborhoods, Section~\ref{snap:vol} gives
\[
 \|F_{ig}''\|_\infty\le C,\qquad
 |F_{ig}(z)|\le\tau\ \Longrightarrow\
 \operatorname{dist}(z,\partial Z_g)\ge c .
\]

Fix $0<\delta<1/4$. For a point $z$ with $|F_{ig}(z)|\le\tau$
and $F_{ig}'(z)\ge\delta\kappa$, Taylor's formula at
$z\pm c_0\delta\kappa$, for a sufficiently small fixed $c_0>0$,
gives
\begin{equation}\label{snap:signs}
 F_{ig}(z+c_0\delta\kappa)\ge c_1\delta^2\kappa^2,\qquad
 F_{ig}(z-c_0\delta\kappa)\le-c_1\delta^2\kappa^2
\end{equation}
for small $\kappa$. On the intervening interval the derivative
is at least $\delta\kappa/2$, so substitution gives
\[
 S_{ig}\ge\int_{-\tau}^{\tau}\rho_\tau(v)\,dv=1,\qquad U_{ig}=1 .
\]
An initial slope $\ge2\delta\kappa$ gives a zero with slope
$\ge\delta\kappa$ for small enough $c_0$.
With the fixed $x$ margin, let $E_{ig}$ require some $z\in Z_g$ with
\[
 |F_{ig}(z)|\le\tau,\qquad |F_{ig}'(z)|\le2\delta\kappa .
\]
For $t=t_s(\kappa)+y$ and any fixed finite family satisfying
\eqref{snap:volbound}, Corollary~\ref{snap:sum} gives
\[
 \limsup_{\kappa\downarrow0}\sum_{i,g}\Prob(E_{ig})
 \le C_{\rm grid} e^y\delta^2 .
\]

Retain the marks of Proposition~\ref{snap:mean} within its distance
bound, losing at most $Ce^y(e^{-cK}+\delta^2)$ in limiting mean.
This includes restricted kernels by \eqref{snap:mass}.
For each positive retained mark apply Section~\ref{law:entrance}
at $d=\kappa$. At $\widehat s=1-\kappa^M/2$,
\[
 \|S_{\widehat s/s'}Q'-R(x,z)\|_{\rm B}
       \le C_K\sqrt{\kappa L_\kappa}+O(\kappa^M),
 \qquad \sqrt{\kappa L_\kappa}\,L_\kappa\to0 .
\]
The actual boundary differs by $o(\kappa^3)$ in the same normalization
by \eqref{motion:boundary}. The signs in \eqref{snap:signs}
persist after the $O(\kappa^3)$ offsets at the two heights separated
by $2c_0\delta\kappa$. The overlap argument of
Proposition~\ref{dst:twodisks} gives $n_\kappa(t)\ge2$.

Let $c_{\rm grid}$ be the coefficient of Proposition~\ref{snap:mean}.
On the common event, with discarded weights $w_i^{\rm disc}$,
\[
 \one_{\{n_\kappa(t)=1\}}\le
 \prod_i(1-w_i)+\sum_i w_i^{\rm disc}.
\]
Take the upper limit in $\kappa$, then $K\to\infty$ and
$\delta\downarrow0$. The product is independent of both cutoffs,
so
\begin{equation}\label{snap:suff}
 \limsup_{\kappa\downarrow0}\Prob\{n_\kappa(t)=1\}
                \le \exp(-c_{\rm grid} e^y)
\end{equation}
at the indicated centering, including the single-box version.

\subsubsection{Independence of the cover}

For every further fixed admissible box we claim
\begin{equation}\label{snap:compare}
 h^{-n/2}V_s(h)=O(A^s_h).
\end{equation}
Otherwise \eqref{snap:power} gives a scale $\widetilde A_h$ with
\[
 h^{-n/2}V_s(h)\asymp\widetilde A_h,\qquad
 \widetilde A_h/A^s_h\to\infty .
\]
Use Proposition~\ref{snap:mean} on this box.
By Section~\ref{snap:vol} the zero-cost heights are interior, and
the cutoff includes the $x$ sides. Choose $B$ for separation by
\[
 B>2\sup_{J(x,z)=0}|\Re c_\U(R(x,z))|+2 .
\]
At the centering $\widetilde t_s$ of this box,
\[
 D_s(\widetilde t_s)=A^s_\kappa/\widetilde A_\kappa\to0 .
\]
Thus \eqref{snap:early} and \eqref{snap:suff} at $y=0$ give
\[
 1=\limsup_{\kappa\downarrow0}\Prob\{n_\kappa(\widetilde t_s)=1\}
       \le e^{-c_{\rm grid}}<1 .
\]
Thus \eqref{snap:compare} holds. Interchange finite interior covers
to obtain the same exponents. A leading box of the original cover gives
\begin{equation}\label{snap:positive}
 \limsup_{\kappa\downarrow0}\Prob\{n_\kappa(t_s(\kappa))=1\}<1 .
\end{equation}

\subsection{Proof of Proposition~\ref{law:result}}\proofdestination{law:result}

\noindent\emph{First entrance.}
For fixed $B,W$ choose $K$ and then $D$ so that the last two
terms in braces in \eqref{int:lo} have sum at most $1/W$.
The constants there are independent of the shift parameter
$\delta$. By \eqref{price:early} at a fixed $y_0<0$ with
$Ce^{y_0}<1/2$, \eqref{int:up} gives
\[
 \tfrac12\le\liminf_{\kappa\downarrow0}p_{\kappa,*}(y_0)
       \le \exp(-c(v)e^{y_0}),\qquad
 c(v)\le e^{-y_0}\log 2 .
\]
By \eqref{int:compare} we may now take $\delta$ so small that
$|c(v)-c(0)|\le1/W$. Since
\[
 |\exp(-c(v)e^y)-\exp(-c(0)e^y)|\le e^y/W ,
\]
\eqref{int:up} and \eqref{int:lo} give the first estimate in
\eqref{law:actual} with $C_*(B,W)=c(v)$.

\smallskip\noindent\emph{Multiplicity at a prescribed depth.}
At $t=t_s(\kappa)+y$ use the rotated grid of Section~\ref{block:sec}
and the partition of Section~\ref{law:central} on a separated
interior cover of $\mathcal P_{\rm in}$. By \eqref{snap:compare}
and Proposition~\ref{snap:mean}, for some $c_{B,W}\ge0$,
\[
 \sum_i\E w_i\to c_{B,W}e^y,\qquad
 \E\prod_i(1-w_i)\to\exp(-c_{B,W}e^y).
\]

On $\{n_\kappa(t)\ge2\}$ outside the event in \eqref{snap:remote},
choose a dyadic pair at $t$ with $\varepsilon/\varepsilon_0\in[1/W,W]$.
With the extra truncation at $1-\kappa^{M+16}$, the frame change
in the proof of Proposition~\ref{block:assign} gives, at the assigned
center $i$ and the point $x$ of half-maximal separation,
\[
 d_{\HH^3}(x,p_{f_{1-e^{-t}}\alpha_i}(0))=O_{B,W}(1),\qquad
 d=e^{-t}/\varepsilon_0=\kappa .
\]
In each active gauge Lemma~\ref{ef:gap} with $N_{\rm err}=10$
gives distinct heights $z_1,z_2\in Z_g$ with
\[
 |F_{ig}(z_1)|+
 \left|\frac{F_{ig}(z_2)-F_{ig}(z_1)}{z_2-z_1}\right|
 \le Ce^{-R_0/2}\le\kappa^{10}.
\]
By the partition and \eqref{snap:necessary},
\[
 \sum_g\varphi_g=1,\qquad
 \forall g\text{ active}\quad\exists z\in Z_g:\quad
 |F_{ig}(z)|\le\kappa^8,\quad F_{ig}'(z)\ge-\kappa^8 .
\]
This last test is measurable by compact projection over $Z_g$.
The angular estimate in the proof of Proposition~\ref{block:assign}
adds at most $4/B+o(1)$ to the exceptional outer probability.

Outside the events $E_{ig}$, of total upper probability
$C_{B,W}e^y\delta^2$, \eqref{snap:signs} gives
\[
 U_{ig}=1\quad\text{in every active gauge},\qquad
 w_i=1,\qquad \prod_j(1-w_j)=0 ,
\]
since the kernels have full mass. Use \eqref{snap:product}, send
$\delta$ to zero and combine with \eqref{snap:suff} to obtain
\begin{align}
 \exp(-c_{B,W}e^y)-4/B-Ce^y(W^{-1}+e^{-c' W})
       &\le\liminf_{\kappa\downarrow0}p_{\kappa,s}(y),
       \label{snap:lower}\\
 \limsup_{\kappa\downarrow0}p_{\kappa,s}(y)
       &\le\exp(-c_{B,W}e^y).\label{snap:upper}
\end{align}
With $C_s(B,W)=c_{B,W}$, \eqref{snap:lower}--\eqref{snap:upper} give
\eqref{law:actual}. The constant is uniform since
$e^{-c'W}\le C/W$ and \eqref{snap:remote} uses the original cover.

\smallskip\noindent\emph{Uniform bounds.}
By \eqref{price:early} and \eqref{snap:early}, then the single-box
argument in Section~\ref{law:entrance} and \eqref{snap:positive},
for some $y_0<0$ and $\epsilon>0$ independent of the grid,
\[
 \liminf_{\kappa\downarrow0}p_{\kappa,j}(y_0)\ge\tfrac12,\qquad
 \limsup_{\kappa\downarrow0}p_{\kappa,j}(0)\le1-\epsilon,
 \qquad j\in\{*,s\}.
\]
For $4/B+C/W<\epsilon/2$ use \eqref{law:actual} at $0$ and the
one-sided bounds \eqref{int:up} and \eqref{snap:upper} at $y_0$ to get
\[
 -\log(1-\epsilon/2)\le C_j(B,W)\le e^{-y_0}\log2,\qquad j\in\{*,s\}.\tag*{\qedsymbol}
\]

\section{The last depth of uniqueness}\label{ef:last}

At $t=t_s+\log L_\kappa+y$ the intensity in Section~\ref{snap:grid} is
\[
 D_s(t)=e^{t-t_s}=e^y L_\kappa .
\]
For the upper bound we test a mesh of polynomial size.
For the lower bound we average over depths with the random input sum in
the exponential.

\subsection{Multiplicity on a continuum of depths}\label{last:sec}

\begin{prop}\label{last:main}
For some fixed $C<\infty$,
\begin{equation}\label{last:above}
 \Prob\big\{[t_s(\kappa)+\log L_\kappa+C,\infty)
          \subseteq D_\kappa\big\}\longrightarrow1 .
\end{equation}
\end{prop}

Use the finite cover of \eqref{snap:power} with boxes and neighborhoods
small enough for the proof of Proposition~\ref{snap:fixed}.
Fix a leading closed box and choose $B$ large enough for its
zero-cost profiles to satisfy \eqref{block:separation}.
For $C$ to be chosen, set
\[
 t_0=t_s(\kappa)+\log L_\kappa+C,\qquad
 \varepsilon=e^{-t_0}/\kappa,\qquad
 n_g=\lfloor2\pi/(B\varepsilon)\rfloor .
\]
Take $a',\eta_0,L_1,M$ from Section~\ref{law:price}. At the $n_g$
equally spaced centers use the profiles of Section~\ref{snap:grid},
\[
 s=1-\kappa^M,\quad s'=1-\kappa^{M+8},\qquad
 Q_i=S_sP_i,\quad Q'_i=S_{s'}P_i .
\]
Restrict $da=\kappa^{-n/2}\,dx\,dz$ to the marks $a=(x,z)$ in
the box with $J(x,z)\le\kappa$.
The mark mass $m_\kappa$ satisfies
\begin{equation}\label{last:normal}
 m_\kappa\sim c_1 A^s_\kappa,\qquad
 n_g m_\kappa\kappa e^{-I_*/\kappa}
          \sim (2\pi c_1/B)e^C L_\kappa,\quad c_1>0.
\end{equation}
Only the smallness threshold for $\kappa$ may depend on $C$
in the input estimates. For $0\le d\le\kappa$ in the gauge set
\[
 F_d(z)=\mathcal F(p_d^*Q_i,z),\qquad \tau=\kappa^6,\qquad R=R(x,z).
\]
Take $\eta$ from Section~\ref{law:central} and $\rho_\tau$ as in
\eqref{snap:weight}. Choose a continuous piecewise linear $\beta$
with $\one_{[1,2]}\le\beta\le\one_{[1/2,3]}$. Put
\[
 \chi_{ia}=\left(2-\kappa^{-1/3}
       \big(\|Q_i-R\|_{\rm B}+\|Q'_i-R\|_{\rm B}\big)\right)_+\wedge1 .
\]
With the crossing bound $2m+1$ after \eqref{snap:weight} set
\begin{align}
 w_{ia}(d)&=\frac{\chi_{ia}}{2m+1}
  \eta\left(\frac{L(Q_i-P_*)-x}{\sqrt\kappa}\right)
  \rho_\tau(F_d(z))F'_d(z)\beta(F'_d(z)/\kappa),\notag\\
 w_i(d)&=\int w_{ia}(d)\,da .\label{last:weight}
\end{align}
Extend by zero outside the test domains. Integrating first in $x$ gives
\[
 0\le w_i(d)\le\frac1{2m+1}\int_Z\rho_\tau(F_d(z))F'_d(z)_+\,dz\le1 .
\]
The Lipschitz constants in $(Q_i,Q'_i)$ are polynomial in
$\kappa^{-1}$ uniformly in $d$.
For the insertions of Section~\ref{snap:int} use
\[
 d\nu_{\rm d}(h)=\one_{\{|h|\le1\}}\,dh/\pi,\qquad
 b_{iah}(d)=(w_{ia}(d)/r_{iah})\circ T_{iah}.
\]
We construct one input cutoff $g_{ia}$ for all $d$.

Take $b>M+20$ as in Proposition~\ref{block:void}. On the input set
\[
 Z_{\rm in}=\kappa^{-1/2} S_{1-\kappa^{M+4}}P_i,\qquad
 Z_f=\kappa^{-1/2}S_{1-\kappa^{2b+9}}P_i .
\]
For $W_h$ in \eqref{price:in} and the common measure $\mu$ preceding
\eqref{snap:key}, restrict the supremum defining $D_\mu$ to $0\le d\le r$,
\[
 D_\mu(r)^2=\sum_{h\in\{0,e_1,e_2\}}
    \int \sup_{0\le d\le r}|J_{\rm B}(p_d^* W_h)(w)|^2\,d\mu(w).
\]
For $M_1=X'_z(R)$ choose $\epsilon$ small and then $C_4,C_5$ large.
With $\vartheta_0(r)=(2-r)_+\wedge1$, set
\[
 g_{ia}=\vartheta_0\left(\frac{\|Z_f\|_{\rm B}}{C_4\sqrt{L_\kappa}}\right)
        \vartheta_0\left(\frac{|M_1W_0|+|LW_0|}{\epsilon}\right)
        \vartheta_0\left(\frac{D_\mu(\kappa)}{C_5}\right).
\]
Radial contraction from $Z_f$ to $Z_{\rm in}$, the operator bounds
for $W_h$ and the Bers Lipschitz bound for $D_\mu(\kappa)$ give
\[
 \operatorname{Lip}_{S_{1-\kappa^{2b+9}}P_i}g_{ia}\le C'\kappa^{-b_1}
 \quad(b_1<\infty).
\]
Average this common cutoff over centers and marks,
\[
 H_0=\frac1{n_g m_\kappa}\sum_i\int g_{ia}\,da .
\]
Use the versions in \eqref{motion:version}. The bounds hold almost
surely for each fixed $i,a,d$, $0\le d\le\kappa$, with uniform constants.
The pointwise bound holds for $\nu_{\rm d}$-almost every $h$.

\begin{lemma}\label{ef:input}
For some $c_2,c_3,C_2>0$, on $\{g_{ia}>0\}$,
\begin{equation}\label{last:input}
 \int b_{iah}(d)\,d\nu_{\rm d}(h)\ge c_2\kappa e^{-I_*/\kappa},
 \qquad b_{iah}(d)\le C_2\kappa^{-5}e^{-I_*/\kappa}.
\end{equation}
The common cutoff satisfies
\begin{equation}\label{last:mass}
 \Prob\{H_0\ge2c_3\}\longrightarrow1 .
\end{equation}
\end{lemma}

\subsubsection{Proof of Proposition~\ref{last:main}}\proofdestination{last:main}

Put $\vartheta(r)=((r-c_3)_+/c_3)\wedge1$ and $H=\vartheta(H_0)$.
For fixed $a,h$ write $\Delta_iG=G\circ T_{iah}-G$. We claim
\begin{equation}\label{last:change}
 \sum_i |\Delta_iH|\le C_8\kappa^{-b_2}
\end{equation}
for some finite $b_2$. At fixed $j,a'$ use $|\Delta_i g_{ja'}|\le1$
within cyclic distance $\kappa^{-(2b+30)}$. Beyond this distance
apply \eqref{block:poly} at the finer radius. For some finite $b'$,
\[
 \sum_i|\Delta_iH|
 \le\frac{\operatorname{Lip}(\vartheta)}{n_gm_\kappa}
   \sum_j\int\sum_i |\Delta_i g_{ja'}|\,da'
 \le C'\big(\kappa^{-(2b+30)}+\kappa^{-b'}\big).
\]

Fix $d$ and suppress it in the notation. For $0\le\xi\le1$ set
\[
 L_H(\xi)=\E\left[H\prod_i(1-\xi w_i)\right] .
\]
At fixed $\kappa$ the pairing \eqref{block:div} gives, for bounded $G$,
\[
 \E[w_i G]=\int\E[b_{iah}(G\circ T_{iah})]\,da\,d\nu_{\rm d}(h).
\]
Take $G=H\prod_{j\ne i}(1-\xi w_j)$ and use $0\le g_{ia}\le1$
on the input. Then
\[
 -L_H'(\xi)\ge\sum_i\int \E\left[
 g_{ia} b_{iah}(H\circ T_{iah})\prod_{j\ne i}(1-\xi w_j\circ T_{iah})
 \right]\,da\,d\nu_{\rm d}(h).
\]
By \eqref{last:change} and \eqref{last:input}, replacing
$H\circ T_{iah}$ by $H$ costs at most
$C'\kappa^{-5-b_2}m_\kappa e^{-I_*/\kappa}$.

For $\mathcal N_i=\{j:|i-j|_{n_g}\le\lceil\kappa^{-b}\rceil\}$,
the fine cutoff on $\{g_{ia}>0\}$ gives, as in
Proposition~\ref{block:void},
\[
 \|S_{1-\kappa^{2b+5}}P_i(T_{iah})-R\|_{\rm B}=o(1),
 \qquad w_j\circ T_{iah}=0\quad(j\in\mathcal N_i\setminus\{i\}).
\]
Hence
\[
 \prod_{j\ne i}(1-\xi w_j\circ T_{iah})
 \ge\prod_j(1-\xi w_j)
       -\sum_{j\notin\mathcal N_i}|\Delta_i w_j|.
\]
Use the expected variation estimate following \eqref{block:poly}.
The output cutoff $\chi_{ia}$ allows the same comparison densities
for all $d$. With \eqref{last:input}, for some $b_3<\infty$, $c_4>0$,
\[
 \sum_i\int\E\left[g_{ia} b_{iah}
       \sum_{j\notin\mathcal N_i}|\Delta_i w_j|\right]da\,d\nu_{\rm d}(h)
 \le C'\kappa^{-b_3} n_g m_\kappa e^{-I_*/\kappa}e^{-c_4/\kappa}.
\]

On $H>0$, \eqref{last:input} and \eqref{last:normal} now give
\[
 \sum_i\int g_{ia} b_{iah}\,da\,d\nu_{\rm d}(h)
 \ge c_2\kappa e^{-I_*/\kappa} n_g m_\kappa c_3
 \ge c_5 e^C L_\kappa .
\]
Hence for some $c_6>0$ and all sufficiently small $\kappa$,
\[
 -L_H'(\xi)\ge c_5 e^C L_\kappa L_H(\xi)-e^{-c_6/\kappa}.
\]
Integration gives, uniformly for $0\le d\le\kappa$,
\begin{equation}\label{last:void}
 \Prob\{H=1,\ \textstyle\sum_i w_i(d)=0\}
 \le L_H(1)\le L_H(0)\kappa^{c_5 e^C}+e^{-c_6/\kappa}.
\end{equation}

Choose $C$ with $c_5e^C>M+5$ and a mesh of $[0,\kappa]$
of step at most $\kappa^{M+5}$ with $O(\kappa^{-M-4})$ points.
By \eqref{last:void} and \eqref{last:mass} the probability of any
miss on the mesh is at most
\[
 \Prob\{H<1\}+O(\kappa^{-M-4})
       \big(\kappa^{c_5e^C}+e^{-c_6/\kappa}\big)=o(1).
\]

For $t_0\le t\le a'/\kappa$ put $d=e^{-t}/\varepsilon\in(0,\kappa]$.
At a nearest mesh point $d_0$ choose $i,a$ with $w_{ia}(d_0)>0$.
By the support of $\beta$ and $\rho_\tau$,
\[
 F'_{d_0}(z)\ge\kappa/2,\qquad |F_{d_0}(z)|\le\tau.
\]
The fractional linear formula and Schwarz--Pick give
\[
 \|\partial_d p_d\|_{C^1}\le C',\qquad
 1-|p_d(w)|\ge c(1-|w|)
\]
since $|p_d(0)|$ stays away from one. By Cauchy's bound
$|\partial_w Q_i(w)|\le C'(1-|w|+\kappa^M)^{-3}$,
\begin{align*}
 \|\partial_d(p_d^*Q_i)\|_{\rm B}
 &\le C'\sup_{0<r\le1}\frac{r^2}{(r+\kappa^M)^3}\le C''\kappa^{-M},\\
 \|F_d-F_{d_0}\|_{C^1(Z)}
 &\le C'\kappa^{-M}|d-d_0|\le C'\kappa^5 .
\end{align*}
Thus $F'_d(z)\ge\kappa/3$ and $|F_d(z)|=o(\kappa^2)$.

At $\widehat s=1-\kappa^M/2$ the second cutoff radius gives
\[
 \|S_{\widehat s/s'}Q'_i-R\|_{\rm B}\le2\kappa^{1/3}+O(\kappa^M),
 \qquad \kappa^{1/3}L_\kappa\to0 .
\]
Let $g_R$ be the normalized inner map and $G=f\circ\alpha_i$ in the
target coordinates of $G(s p_d)$. On the common event of
Corollary~\ref{A:uniform}, Lemma~\ref{dst:trunc} and
\eqref{motion:boundary} give, uniformly as in Section~\ref{law:entrance},
\[
 \|G(s p_d)-g_R\|_{C^1(\overline\D)}=o(1),\qquad
 \|G(p_d)-G(s p_d)\|_\infty=o(\kappa^3).
\]
Proposition~\ref{dst:twodisks} with $a_0=1/3$ gives multiplicity
up to $a'/\kappa$. Equation~\eqref{A:sharpbound} gives it thereafter.
\qed

\subsection{A lower bound for the last depth}\label{end:sec}

Take $A>0$ fixed for now and put
\[
 t_1=t_s(\kappa)+\log L_\kappa-A,\qquad
 \varepsilon_1=e^{-t_1}/\kappa,\qquad
 t(u)=t_1-\log u,\quad 1\le u\le2 .
\]
We seek a constant $C_0$ independent of $A$ such that
\begin{equation}\label{end:main}
 \limsup_{\kappa\downarrow0}
   \Prob\{U_\kappa<t_1-\log 2\}\le C_0 e^{-A}.
\end{equation}
It suffices to find $u$ with $t(u)\notin D_\kappa$. Apply
Proposition~\ref{nec:main} with $N_{\rm err}=10$ and
exponents $M,M+8$ at the common horizon
\[
 t_\kappa=t_s+\log L_\kappa\ge t(u),\qquad
 \kappa t_\kappa\to I_*,\qquad \Prob(\Omega_\kappa^c)\le\kappa^3 .
\]
For $0<t\le t_\kappa$ we claim
\begin{equation}\label{ef:localrate}
 \Prob\big(\Omega_\kappa\cap\{t\in D_\kappa\}\big)
  \le C e^{t-t_s}.
\end{equation}
The two heights in \eqref{nec:two} give \eqref{snap:necessary}
at a dyadic size $\varepsilon$ in \eqref{nec:place}, where
\[
 d=e^{-t}/\varepsilon\le d_*,\qquad \kappa^8\le\tau,\qquad
 e^{-t_s}=\kappa^2 A_\kappa^s e^{-I_*/\kappa}.
\]
Apply Corollary~\ref{snap:sum} at $\delta=1$ for $[-\kappa^8,0]$
and its first bound for nonnegative slopes,
\begin{align*}
 \Prob\big(\Omega_\kappa\cap\{t\in D_\kappa\}\big)
 &\le C\sum_{\varepsilon}\frac{b_\kappa(d)}{\varepsilon}\\
 &= C e^{t-t_s}\sum_{\varepsilon}\frac{d}{\kappa}e^{-cd/\kappa}
 \le C'e^{t-t_s}.
\end{align*}
The dyadic tails are summable uniformly in $t$.

\subsubsection{The range of depths in one chart}

Use the finite interior cover of \eqref{snap:power}. In a dyadic
chart of size $\varepsilon$, for fixed $K_0>0$ put
\[
 a_0=\varepsilon_1/\varepsilon,\qquad d=\kappa a_0u,\qquad
 F_d(z)=\mathcal F(p_d^*Q,z),\qquad \tau=\kappa^6 .
\]
At $0<a_0\le K_0 L_\kappa$ and sufficiently small $\kappa,\varepsilon$
test whether some $(x,z)$ in the box satisfies
\begin{equation}\label{end:tests}
 \begin{gathered}
 J(x,z)\le K_0\kappa L_\kappa,\qquad
 \|Q-R(x,z)\|_{\rm B}+\|Q'-R(x,z)\|_{\rm B}\le2\kappa^{1/3},\\
 |F_d(z)|\le\tau,\qquad |F'_d(z)|\le K_0\kappa L_\kappa .
 \end{gathered}
\end{equation}

\begin{lemma}\label{ef:length}
For some $\omega>0$ depending only on the cover,
\begin{equation}\label{end:length}
 \big|\{u\in[1,2]:\exists (x,z)\text{ satisfying }\eqref{end:tests}\}\big|
 \le C_{K_0}\kappa^\omega/a_0 .
\end{equation}
\end{lemma}

Appendix~\ref{ef:uniform} uses the second component in \eqref{end:move}
to pass from height to depth.

\subsubsection{Blocks of centers}

Choose $0<\gamma<\min(1,\omega/10)$ and fix $K$ large.
Retain dyadic scales and take equal angular blocks $D$ with
\[
 \kappa^\gamma\le a_0\le K L_\kappa,\qquad
 |D|\asymp\varepsilon_1\kappa^{-3\gamma}.
\]
Keep the centers fixed and rotate the partition uniformly,
independently of the loop. Discard centers within
$\varepsilon_1\kappa^{-2\gamma}$ of either end of their block. Then
\[
 \#\{i\in D\}\le C\sum_{a_0}(1+\kappa^{-3\gamma}a_0)
 \le C'\kappa^{-3\gamma}L_\kappa .
\]

For each gauge $g$ choose a Lipschitz cutoff $0\le\varphi_g\le1$
supported in its output neighborhood with an interior margin.
The sets $\{\varphi_g=1\}$ cover a neighborhood of the compact
diagonal of Proposition~\ref{nec:main}.

Take $\beta_\kappa$ continuous and linear on the two transition intervals,
\[
 \one_{[\kappa^\gamma,K L_\kappa]}\le\beta_\kappa
 \le\one_{[\kappa^\gamma/2,2K L_\kappa]} .
\]
Use the scale of $i$ for $Q_i,Q'_i,d,F_d$. In $d\omega_{Q_i}$ and
$\rho_\tau$ use the piecewise linear $\eta$ and Lipschitz $\rho$
of Section~\ref{last:sec}, respectively. With $a=(g,x,z)$ and
$\chi_{ia}$ as in \eqref{last:weight}, set
\begin{align*}
 S_{ig}(u)&=\int_Z\rho_\tau(F_d(z))F'_d(z)_+\,dz,\\
 w_{ig}(u)&=\frac{\varphi_g(Q_i,Q'_i)}{1\vee S_{ig}(u)}
   \int_{J(x,z)\le K\kappa L_\kappa}
       \chi_{ia}\,\beta_\kappa(F'_d(z)/\kappa)
       \rho_\tau(F_d(z))F'_d(z)_+\,d\omega_{Q_i}(x)\,dz .
\end{align*}
Extend by zero off the gauge. Then $0\le w_{ig}\le1$. Set
\[
 W_D(u)=1-\prod_{i\in D,\,g}(1-w_{ig}(u)),\qquad
 P_\xi(u)=\prod_D(1-\xi W_D(u)),\qquad 0\le\xi\le1 .
\]
Whenever $w_{ig}(u)>0$, \eqref{end:tests} holds with $K_0=2K$.
Lemma~\ref{ef:length} and $\gamma<\omega/10$ give, for $\sigma=\omega/2$,
\begin{equation}\label{end:duration}
 \int_1^2 W_D(u)\,du
 \le C'\kappa^{-3\gamma} L_\kappa \kappa^{\omega-\gamma}
 \le C''\kappa^\sigma
\end{equation}
for every sample and block. Write $\E$ for expectation at fixed partition
and $\E_{\rm rot}$ for the average over its rotation.

\begin{lemma}\label{ef:deficit}
For some $\sigma'>0$ and $C'$ independent of fixed $A$,
uniformly in $u\in[1,2]$,
\begin{align}
 \sum_D\E W_D(u)&\le C' e^{-A}L_\kappa,\label{end:upper}\\
 \E_{\rm rot}\E[\one_{\{t(u)\in D_\kappa\}}P_1(u)]
                         &\le C_A\kappa^{\sigma'} .\label{end:deficit}
\end{align}
\end{lemma}

\subsubsection{The input sum and the second moment}

Fix the partition. In each block order the pairs $(i,g)$
independently of the sample and levels. As in \eqref{snap:mark},
take $da=\kappa^{-n/2}\,dx\,dz$ with counting measure in $g$. Write
\[
 W_D(u)=\sum_{(i,g)\in D}w_{ig}(u)
       \prod_{(j,l)\prec(i,g)}(1-w_{jl}(u))
       =\sum_{i\in D}\int w_{ia}(u)\,da .
\]
The density $w_{ia}$ includes the preceding product. The mass
per center and the Lipschitz constants in the block's truncated
profiles grow at most polynomially in $\kappa^{-1}$.

Given $N>0$, take $B_0$ large. Use each $T_{iah}$ at its own scale and put
\begin{align*}
 b_{iah}(u)&=(w_{ia}(u)/r_{iah})\circ T_{iah},\\
 \bar b_{iah}(u)&=(w_{ia}(u)\circ T_{iah})
   \min\{1/(r_{iah}\circ T_{iah}),\kappa^{-B_0}e^{-I_*/\kappa}\},\\
 \Lambda_u&=\sum_i\int \bar b_{iah}(u)\,da\,d\nu_{\rm d}(h).
\end{align*}
Write $D(i)$ for the block of $i$ and $\Delta_{iah}G=G\circ T_{iah}-G$.
The following bounds are uniform in the partition. On the active set
$0<F'_d\le 2K\kappa L_\kappa$, hence
\[
 0\le\bar b_{iah}(u)\le C\kappa^{-B_0-5}L_\kappa e^{-I_*/\kappa}.
\]

\begin{lemma}\label{ef:transfer}
For $1\le u,v\le 2$,
\begin{equation}\label{end:truncate}
 \sum_i\int \E(b_{iah}(u)-\bar b_{iah}(u))\,da\,d\nu_{\rm d}(h)
                                    =O_A(\kappa^N).
\end{equation}
Also $\E\Lambda_u\le C'e^{-A}L_\kappa$. For each fixed insertion
scale, mark and $h$, almost surely
\begin{equation}\label{end:change}
 \sum_{i\text{ at this scale}}|\Delta_{iah}\Lambda_v|
                         \le C_A\kappa^{-B_1}
 \qquad(1\le v\le2)
\end{equation}
for some finite $B_1$. Moreover,
\begin{equation}\label{end:other}
 \sum_i\int\E\left[
 \bar b_{iah}(u)\min\left\{1,
       \sum_{D\ne D(i)}|\Delta_{iah} W_D(v)|\right\}\right]
                        \,da\,d\nu_{\rm d}(h)=O_A(\kappa^N).
\end{equation}
\end{lemma}

Take $N=5$ in Lemma~\ref{ef:transfer} and
$0<4\alpha<\min(\sigma,\sigma',1)$. To cancel the input sum from
differentiating $P_\xi$ put
\[
 H_u=\left(2-\frac{2\Lambda_u}{\alpha L_\kappa}\right)_+\wedge1,
 \qquad Z_\xi(u)=H_u e^{\xi\Lambda_u} P_\xi(u),\qquad 0\le\xi\le1 .
\]

\begin{prop}\label{end:second}
Uniformly over the partitions,
\begin{equation}\label{end:cancel}
 \E\left[\left(\int_1^2 (Z_1(u)-H_u)\,du\right)^2\right]=o(1).
\end{equation}
\end{prop}
\begin{proof}
For fixed $u,v$ put $B_\xi=H_u H_v e^{\xi(\Lambda_u+\Lambda_v)}$.
As a function of $(\Lambda_u,\Lambda_v)$ it satisfies
\[
 0\le B_\xi\le\kappa^{-2\alpha},\qquad
 \operatorname{Lip}(B_\xi)\le C\kappa^{-2\alpha},\qquad
 \partial_\xi B_\xi=(\Lambda_u+\Lambda_v)B_\xi .
\]
Let $P_\xi^D$ omit block $D$. At fixed $\kappa$ the products,
their $\xi$ derivatives and the mark densities are bounded.
Differentiation and \eqref{block:div} give
\begin{equation}\label{end:pairing}
 \begin{aligned}
 -\E[B_\xi P_\xi(v)\partial_\xi P_\xi(u)]
 &=\sum_D\E[W_D(u) B_\xi P_\xi^D(u)P_\xi(v)]\\
 &=\sum_i\int\E\left[b_{iah}(u)
   \left(B_\xi P_\xi^{D(i)}(u)P_\xi(v)\right)\circ T_{iah}\right]
                         \,da\,d\nu_{\rm d}(h).
 \end{aligned}
\end{equation}
By change of variables, removing $1-\xi W_{D(i)}(v)\circ T_{iah}$ costs at most
\[
 \kappa^{-2\alpha}\sum_i\int
  \E[b_{iah}(u)(W_{D(i)}(v)\circ T_{iah})]\,da\,d\nu_{\rm d}(h)
 =\kappa^{-2\alpha}\sum_D\E[W_D(u)W_D(v)] .
\]
Replacing $b$ by $\bar b$ costs $O_A(\kappa^{N-2\alpha})$ by
\eqref{end:truncate}. To return $B_\xi$ to the input, use
\[
 |\Delta_{iah}B_\xi|\le C\kappa^{-2\alpha}
     (|\Delta_{iah}\Lambda_u|+|\Delta_{iah}\Lambda_v|).
\]
Sum first at fixed insertion scale, mark and $h$ in \eqref{end:change}.
By the cap and polynomial parameter mass per scale, for some finite $b$,
\[
 \sum_i\int\E[\bar b_{iah}(u)|\Delta_{iah}B_\xi|]\,da\,d\nu_{\rm d}(h)
 \le C_A\kappa^{-b-2\alpha}e^{-I_*/\kappa}.
\]
For $r=u,v$ telescope outside $D(i)$,
\[
 |\Delta_{iah}P_\xi^{D(i)}(r)|\le
    \min\left\{1,\sum_{D\ne D(i)}|\Delta_{iah}W_D(r)|\right\}.
\]
By \eqref{end:other} this costs $O_A(\kappa^{N-2\alpha})$.
By the same cap, polynomial mass per block and \eqref{end:upper},
restoring the two original factors of $D(i)$ costs at most
\[
 C\kappa^{-b-2\alpha}e^{-I_*/\kappa}
 \sum_D\E[W_D(u)+W_D(v)]=O_A(e^{-I_*/(2\kappa)})
\]
after increasing $b$. The resulting term is
\[
 \sum_i\int\E[\bar b_{iah}(u) B_\xi P_\xi(u)P_\xi(v)]\,da\,d\nu_{\rm d}(h)
   =\E[\Lambda_u B_\xi P_\xi(u)P_\xi(v)] .
\]
By \eqref{end:duration} and \eqref{end:upper},
\begin{align*}
 \sum_D \E\!\left(\int_1^2 W_D(u)\,du\right)^2
 &\le C\kappa^\sigma \int_1^2\sum_D\E W_D(u)\,du\\
 &\le C_A\kappa^\sigma L_\kappa .
\end{align*}
Thus the remainder
$R_\xi(u,v)=\E[B_\xi P_\xi(v)(\partial_\xi P_\xi(u)+\Lambda_uP_\xi(u))]$
satisfies
\[
 \sup_{0\le\xi\le1}\iint_{[1,2]^2}|R_\xi(u,v)|\,du\,dv
 \le C_A(\kappa^{N-2\alpha}+\kappa^{\sigma-2\alpha}L_\kappa)=o(1).
\]
Put $J_\xi=\int_1^2 Z_\xi(u)\,du$. Since
$\partial_\xi B_\xi=(\Lambda_u+\Lambda_v)B_\xi$,
\[
 \frac{d}{d\xi}\E J_\xi^2
 =\iint_{[1,2]^2}\big(R_\xi(u,v)+R_\xi(v,u)\big)\,du\,dv=o(1).
\]
For the mixed moment replace $B_\xi$ by
$\widetilde B_\xi=H_uH_v e^{\xi\Lambda_u}$ and $P_\xi(v)$ by $1$.
The transformed $v$ factor disappears, so the preceding estimates give
\[
 \frac{d}{d\xi}\E[J_\xi J_0]
 =\iint_{[1,2]^2}\E\!\left[\widetilde B_\xi
       \big(\partial_\xi P_\xi(u)+\Lambda_u P_\xi(u)\big)\right]du\,dv=o(1).
\]
Both errors are uniform in $\xi$. Integrating,
\[
 \E[(J_1-J_0)^2]=\E J_1^2-2\E[J_1J_0]+\E J_0^2=o(1).
 \qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{main:windows}}\proofdestination{main:windows}

For $J_\xi=\int_1^2 Z_\xi(u)\,du$,
Lemma~\ref{ef:transfer} and the cutoff at $\alpha L_\kappa$ give
\[
 \E_{\rm rot}\E[1-J_0]
 \le \frac{2}{\alpha L_\kappa}\int_1^2\E_{\rm rot}\E\Lambda_u\,du
 \le C'e^{-A}/\alpha .
\]
Since $Z_1\le\kappa^{-\alpha}P_1$, \eqref{end:deficit} gives
\[
 \E_{\rm rot}\E\int_1^2 Z_1(u)\one_{\{t(u)\in D_\kappa\}}\,du
             \le C_A\kappa^{\sigma'-\alpha}=o(1).
\]
By Markov's inequality and Proposition~\ref{end:second},
outside an event of joint probability at most $2C'e^{-A}/\alpha+o_A(1)$,
\[
 J_0>\tfrac12,\qquad |J_1-J_0|<\tfrac14,\qquad
 \int_1^2 Z_1(u)\one_{\{t(u)\in D_\kappa\}}\,du<\tfrac18 .
\]
Since $|dt/du|\ge1/2$,
\[
 |[t_1-\log2,t_1]\setminus D_\kappa|
 \ge \frac{\kappa^\alpha}{2}
       \int_1^2 Z_1(u)\one_{\{t(u)\notin D_\kappa\}}\,du
 \ge \kappa^\alpha/16 .
\]
The event $U_\kappa\ge t_1-\log2$ depends only on the loop.
This proves \eqref{end:main} with $C_0=2C'/\alpha$.
Together with \eqref{last:above} this gives
\[
 \lim_{R\to\infty}\limsup_{\kappa\downarrow0}
 \Prob\{|U_\kappa-t_s-\log L_\kappa|>R\}=0.
\]

For the two probability limits take $(p_\kappa,a(B,W))$ to be
$(p_{\kappa,*},C_*(B,W))$ or $(p_{\kappa,s},C_s(B,W))$.
Applying \eqref{law:actual} at $y=0$ to two grids and using
$a(B,W)\in[c,C]$ gives
\[
 \begin{aligned}
 e^{-C}|a(B,W)-a(B',W')|
 &\le |e^{-a(B,W)}-e^{-a(B',W')}|\\
 &\le 4/B+4/B'+C/W+C/W'.
 \end{aligned}
\]
Thus the limit $a=\lim_{B,W\to\infty}a(B,W)$ belongs to $[c,C]$.
For fixed $y$,
\[
 \limsup_{\kappa\downarrow0}|p_\kappa(y)-\exp(-ae^y)|
 \le 4/B+Ce^y/W+e^y|a(B,W)-a|.
\]
Let $B,W\to\infty$ to obtain both limits with constants $C_*,C_s$.
Applying \eqref{law:compare} and \eqref{snap:compare} in both
directions gives cover independence. The exponent bounds follow
from Proposition~\ref{snap:order}.
\qed

\section{Finiteness and random bifurcations}\label{G:results}

Call $r$ a turning radius if some $S\in\mathcal D_r$ has $\lambda_0(S)=0$.
A positive radial derivative converts finite order at a fixed
boundary into a local bound on the number of turning radii.
Two welding variations then exclude higher contacts almost surely.

\subsection{Fixed ideal boundaries}

Coskunuzer \cite[Theorem~4.7]{Co04} proved finiteness of least area
planes for generic $C^{3,\mu}$ boundaries. For fixed genus and
$C^{3,\alpha}$ boundaries, the boundary map is Fredholm of index
zero \cite[Theorem~1.1]{AM}. For compactness in $\HH^3$ see also
Fine \cite{Fi}.

Yao \cite[Proposition~9.1]{Yao} considers stable fibers at regular
values for $C^{\ell,\alpha}$ boundaries, $\ell\ge2$.
Here the stable disks may be degenerate. Fix a finite-energy Jordan curve
$\Gamma$ or let $\Gamma$ vary in a compact $C^\infty$ family of smooth
Jordan curves. Use the Hausdorff distance $d_H$ of Section~\ref{A:meas}
and uniform H\"older norms in bounded geometry charts. For varying
traces use the identifications in Appendix~\ref{app:turns}.

\begin{lemma}\label{G:compact}
The pairs $(\Gamma,\overline S)$ with $S\in\mathcal D(\Gamma)$
form a compact set. If $(\Gamma_j,\overline S_j)\to(\Gamma,\overline S)$,
the identified disks are eventually normal graphs of heights
$v_j$ over $S$. For $k\ge0$ and $0<\beta<1$,
\[
 \|v_j\|_{C_b^{k,\beta}(S)}\to0,\qquad
 \lambda_0(S_j)\to\lambda_0(S).
\]
\end{lemma}

For $S\in\mathcal D(\Gamma)$ put $A=A_S$ and $L=L_S$. By
Section~\ref{A:minsec} strict stability gives local uniqueness.
At a degenerate $S$ take
$\phi,\chi,\ell_0$ and $(v,F_0)$ from \eqref{G:compactgauge}.
Put $k_0=\operatorname{ord}_0 F_0$, allowing $k_0=\infty$.
To continue a nonisolated solution into an analytic arc, we adapt
Tomi's argument \cite{To73,To77}, used for compact surfaces by
Anderson \cite[proof of Theorem~5.5]{An}.

\begin{prop}\label{G:order}
At every degenerate stable disk with finite-energy trace,
$2\le k_0<\infty$.
\end{prop}
\begin{proof}
Fix $\Gamma$. The accumulation set $\mathcal L_\Gamma$ of
$\mathcal D(\Gamma)$ is compact by Lemma~\ref{G:compact}.
Each $S\in\mathcal L_\Gamma$ is degenerate by local uniqueness
at strictly stable disks. Distinct disks converging to $S$ give
distinct heights by Lemma~\ref{G:compact} and \eqref{G:compactgauge}.
Analyticity yields
\[
 0\ne z_j\to0,\quad F_0(z_j)=0
 \quad\Longrightarrow\quad F_0\equiv0\ \text{near }0 .
\]

Conversely, suppose $F_0\equiv0$ near zero at a degenerate stable
disk $S$. With $n$ the graph normal along $S$, put
\[
 X(p,z)=\exp_p(v(z,p)n_p),\qquad S_z=X(S,z).
\]
By Lemma~\ref{A:end} and bounded displacement, the $S_z$ are
properly embedded minimal disks with trace $\Gamma$.
Extend $\chi$ constantly along short normal fibers to
$\chi_0\in C_c^\infty(\HH^3)$. By \eqref{A:graph-curvature} the
normal speed $Y_z$ satisfies
\[
 Y_z\circ X(\cdot,z)=\frac{v_z\det M_v}{J(v,\nabla v)},\qquad
 \|Y_z\|_\infty\le\|v_z\|_\infty,\qquad L_{S_z}Y_z=0 .
\]
The metrics and curvatures converge uniformly by $C_b^2$ convergence.
Since
\[
 \int_{S_z}\chi_0Y_z\,dA_z=\int_S\chi v_z\det M_v\,dA=1+o(1),
\]
\eqref{G:compare} and Lemma~\ref{A:spectral} give
\[
 \lambda_0(S_z)=0,\qquad Y_z>0 .
\]
The graphs are distinct and continuous
in the Hausdorff metric since
\[
 \ell_0(v(z)-v(z'))=z-z',\qquad
 d_H(\overline S_z,\overline S_{z'})
 \le C\|v(z)-v(z')\|_\infty .
\]
Hence the whole arc lies in $\mathcal L_\Gamma$.

Following Morgan \cite[p.~135]{Mo}, consider
\[
 U=\bigcup_{S\in\mathcal L_\Gamma} S .
\]
If $S_j\in\mathcal L_\Gamma$ and $p_j\in S_j$ with $p_j\to p\in\HH^3$,
compactness gives, along a subsequence,
\[
 S\in\mathcal L_\Gamma,\qquad
 d_H(\overline S_j,\overline S)\to0,\qquad
 p\in\overline S\cap\HH^3=S .
\]
Thus $U$ is closed in $\HH^3$. For each $S\in\mathcal L_\Gamma$
the arc above satisfies $X(p,z)\in U$ and, by \eqref{G:compactgauge},
\[
 D X_{(p,0)}(\xi,s)=\xi+s\phi(p)n_p,
 \qquad (\xi,s)\in T_pS\times\R .
\]
Since $\phi(p)>0$, $U$ is open by the inverse function theorem.
The complement of $\Gamma$ at infinity contains a round disk, so
the convex hull principle \cite[Lemma~2.2]{HLS} gives
\[
 U\subseteq C(\Gamma)\cap\HH^3\subsetneq\HH^3 .
\]
Connectedness gives $U=\varnothing$, hence $\mathcal L_\Gamma=\varnothing$.
This excludes $F_0\equiv0$ near zero. Analyticity and $F_0(0)=F_0'(0)=0$
give $2\le k_0<\infty$.
\end{proof}

\subsection{Local counts and the radial derivative}\label{G:charts}

For a normalized univalent $f$ and $0<r<1$ put
\[
 d=1-r,\qquad x=\log r=\log(1-e^{-t}),\qquad p(w)=f(rw),\qquad P=\Sf p .
\]
For $1<b_0<1/r$ use the real Banach space
\[
 A_{b_0}=\{u\in C(b_0\overline\D,\C):u\ \text{holomorphic on }b_0\D\},
 \qquad \|u\|_{A_{b_0}}=\sup_{|w|\le b_0}|u(w)|.
\]
At fixed $r$ the inputs $P$ form a compact set by normality.

For $\tilde P$ near $P$ fix the two-jet of $p$ at zero and solve
\[
 u_j''+\tfrac12\tilde P u_j=0,\quad j=1,2,\qquad
 p_{\tilde P}=u_1/u_2 ,
\]
with the initial data of $p(p')^{-1/2},(p')^{-1/2}$, respectively.
For $1<b'<b_0$, continuous dependence and Cauchy estimates give
\[
 \inf_{b'\overline\D}|u_2|\ge c>0,\qquad
 \|p_{\tilde P}-p\|_{C^j(\overline\D)}
       \le C_j\|\tilde P-P\|_{A_{b_0}}.
\]
This analytic family stays univalent near $\overline\D$.
For nearby $\tilde p=\tilde f(\tilde r\,\cdot)$ with $\tilde P=\Sf\tilde p$,
the fixed two-jet determines a M\"obius map $M$ with
\[
 p_{\tilde P}=M\circ\tilde p,\qquad M\to\id\quad\text{as }\tilde p\to p .
\]

At a degenerate $S\in\mathcal D_r$ orient $\nu$ toward the exterior
of $f(r\D)$ at infinity. Choose $\chi$ off the collar and extend it by
\[
 \chi_0\in C_c^\infty(\HH^3),\qquad
 \chi_0(\exp_a(t\nu))=\chi(a)\quad(a\in S,\ |t|<\tau)
\]
for small $\tau>0$. In upper half-space use the nearest planar foot
parameter $\theta$ on $\gamma(\theta)=p(e^{i\theta})$. Lift the trace by
\[
 b_{\rm tr}(\theta)=p_{\tilde P}(e^{i\theta})-\gamma(\theta),\qquad
 (w,y)\longmapsto\big(w+\chi_{\rm tr}(w,y)b_{\rm tr}(\theta),y\big).
\]
Use a smooth cutoff in signed planar normal distance and
$y/(d|\gamma'|)$ with
\[
 \chi_{\rm tr}=1\quad\text{near infinity on }S,\qquad
 \chi_{\rm tr}=0\quad\text{near }\supp\chi_0 .
\]
Small normal graphs before the lift preserve the trace by bounded
displacement. The lift preserves $y$, so in uniform charts its
pullback metric depends smoothly on $b_{\rm tr}$.

For the signed curvature $\mathcal H_{\tilde P}$ after lifting,
implicit inversion gives
\[
 \mathcal H_{\tilde P}(v)=F_0(\tilde P,z)\chi,\qquad \ell_0(v)=z,
\]
and on smaller balls, for each fixed $j\ge0$,
\[
 \|b_{\rm tr}\|_{C^j}\le C_j\|\tilde P-P\|_{A_{b_0}},\qquad
 \|D^j F_0(\tilde P,z)\|\le C_j .
\]
The same two-jet and cutoffs give compatible reductions for
different $b_0$. Write $F_0(f,x,z)$ for $F_0(\Sf(f(e^x\,\cdot)),z)$.
For each nearby stable disk $\widetilde S$ spanning $\tilde p(\T)$,
Lemma~\ref{G:compact} puts $M\widetilde S$ in this chart.

At a minimal root representing $S'$ the normal $z$-velocity $Y$
is bounded. The lift fixes $\supp\chi_0$, so
\begin{equation}\label{G:sign}
 L_{S'}Y=(F_0)_{z}\chi_0|_{S'},\qquad
 \int_{S'}\chi_0 Y\,dA_{S'}=1+o(1).
\end{equation}
The metric and curvature converge uniformly in the lifted chart,
so \eqref{G:compare} applies.

If $B(\{r\})=0$, invertibility isolates each disk and gives its
unique local continuation. By Lemma~\ref{G:compact} the fiber is
compact, hence finite. Write $\mathcal D_r=\{S_1,\ldots,S_k\}$ and denote
the continuations by $S_j(s)$.
The lifted metrics and potentials converge uniformly, so the Rayleigh
quotient comparison in the proof of that lemma gives
\[
 S_j(r)=S_j,\qquad
 \lambda_0(S_j(s))\longrightarrow\lambda_0(S_j)>0\qquad(s\to r).
\]
Compactness excludes further stable disks. Hence for $s$ near $r$,
\[
 \mathcal D_s=\{S_1(s),\ldots,S_k(s)\},\qquad N(s)=N(r).
\]
The initial interval $(0,r_{\rm in}]$ is regular by \eqref{A:round}.

\smallskip\noindent\emph{The radial derivative.}
For any smooth trace field $V$ use $b_{\rm tr}=tV\circ\gamma$
before fixing the two-jet. At $z=0$ the same inversion gives
\[
 \mathcal H_{tV}(v_t)=c_t\chi,\qquad \ell_0(v_t)=0,\qquad q(V)=\dot c_0 .
\]
Since the lift fixes $\supp\chi$, the normal speed $Y$ satisfies
\[
 LY=q(V)\chi,\qquad \ell_0(Y)=0 .
\]

Two lifts of $V$ differ by $O(y)$ in Euclidean coordinates and the
graph corrections are bounded. Allowing different tests with
$\int_S\chi_j\phi\,dA=1$, the speeds $Y_j$ and derivatives $q_j$ satisfy
\[
 u=Y_1-Y_2\in L^\infty,\quad Lu=q_1\chi_1-q_2\chi_2,\quad
 q_1-q_2=\langle Lu,\phi\rangle=0
\]
by \eqref{G:bounded}.

Write $\mathbf n$ for the outward planar unit normal and $\nu_E$
for the Euclidean surface normal. The scaled derivative bound in
Lemma~\ref{H:records} gives, for fixed $r$,
\[
 \nu_E=(\mathbf n,0)+O(y),\qquad
 y^{-1}\langle(V_{\rm tan},0),\nu_E\rangle=O(1)
\]
for tangential $V_{\rm tan}$. The lift of a M\"obius velocity differs in normal speed
from the Killing field by a bounded function. Pairing as above gives
\[
 q(V_{\rm tan})=q(V_{\text{M\"ob}})=0 .
\]
In particular fixing the two-jet preserves $q$.

For $V\cdot\mathbf n>0$ the same normal estimate gives
\[
 yY\longrightarrow V\cdot\mathbf n\quad\text{uniformly as }y\downarrow0,
 \qquad Y/\phi\longrightarrow+\infty.
\]
Thus $Y/\phi$ attains a minimum. Since
\[
 \operatorname{div}(\phi^2\nabla(Y/\phi))=q(V)\chi\phi,
\]
the strong minimum principle excludes $q(V)\le0$. For the radial
velocity and smooth real $a$ on $r\T$,
\[
 V_0(f(s))=sf'(s)=|sf'(s)|\,\mathbf n,\qquad
 0<q\big((\|a\|_\infty+\epsilon\pm a)V_0\big)\quad(\epsilon>0).
\]
Letting $\epsilon\downarrow0$ gives $|q(aV_0)|\le q(V_0)\|a\|_\infty$.
Removing the tangential part and applying the Riesz representation
theorem gives a probability measure $\mu$ on $r\T$ such that
\begin{equation}\label{G:mu}
 q_0=(F_0)_{x}=q(V_0)>0,\qquad
 q(V)=q_0\Re\int_{r\T}\frac{V(f(s))}{sf'(s)}\,d\mu(s).
\end{equation}

By \eqref{G:mu} the curve of solutions has an equation $x=g(f,z)$.
At the reference profile $P$, $F_0(P,z)=F_0(z)$ by \eqref{G:compactgauge}.

\begin{prop}\label{G:local}
For nearby $\tilde f$ and $x$ the local counts on a smaller chart satisfy
\[
 \#\{z:F_0(\tilde f,x,z)=0\}\le k_0,\qquad
 \#\{z:g_z(\tilde f,z)=0\}\le k_0-1 .
\]
At a root representing $S'$,
\begin{equation}\label{G:orientation}
 (F_0)_{z}=-(F_0)_{x} g_z,\qquad S'\text{ stable}\ \Longleftrightarrow\ g_z\ge0 .
\end{equation}
At $g_z=0$ the sign of $g_{zz}$ is intrinsic.
\end{prop}
\begin{proof}
Implicit differentiation at the center gives
\[
 g_z=\cdots=\partial_z^{k_0-1}g=0,\qquad
 \partial_z^{k_0} g=-\partial_z^{k_0} F_0/(F_0)_{x}\ne0 .
\]
Along the curve $(F_0)_{x}>0$ after shrinking the chart, so by
\eqref{G:sign} and \eqref{G:compare},
\[
 (F_0)_{x}g_z+(F_0)_{z}=0,\qquad
 \operatorname{sgn}\lambda_0(S')=-\operatorname{sgn}(F_0)_{z}
 =\operatorname{sgn}g_z .
\]
At a turn the two-jet adjustment satisfies $\partial_z M=(\partial_x M)g_z=0$.
For the bounded normal speed $Y$, \eqref{G:sign} gives
\[
 (F_0)_{z}=0,\qquad L_{S'}Y=0,\qquad \int_{S'}\chi_0 Y\,dA_{S'}>0 .
\]
Thus $S'$ is degenerate and $Y$ has one sign by Lemma~\ref{A:spectral}.
For another chart $x=\tilde g(f,\tilde z)$ pull $\tilde\chi$ back to $S'$.
Normal projection and area change give a positive factor $a$ with
\[
 \partial_z\tilde z=\pm\int_{S'}\tilde\chi\,aY\,dA_{S'}\ne0,\qquad
 g_{zz}=\tilde g_{\tilde z\tilde z}(\partial_z\tilde z)^2 .
\]
Thus the sign of $g_{zz}$ is intrinsic and agrees with that of
$r_{zz}=r g_{zz}$. Shrinking the chart gives, for some $c>0$,
\[
 |\partial_z^{k_0} F_0|\ge c,\qquad |\partial_z^{k_0} g|\ge c .
\]
Rolle's theorem gives both bounds.
\end{proof}

\smallskip\noindent\emph{Counting critical pairs.}
For $0<R<1$ let $f$ range over the normalized maps.
Lemma~\ref{G:compact} and continuity of the traces give the compact set
\[
 K_R=\{(f,r,\overline S):r_{\rm in}\le r\le R,\ S\in\mathcal D_r\}.
\]
For compact $I\subset(0,R]$ and $j\ge1$, the event $B(I)\ge j$
is the union over $l\ge1$ of compact projections onto $f$ of
\[
 \begin{aligned}
 (f,r_i,\overline S_i)\in K_R,\quad r_i\in I,\quad \lambda_0(S_i)&=0
                 &&(1\le i\le j),\\
 |r_i-r_k|+d_H(\overline S_i,\overline S_k)&\ge1/l
                 &&(1\le i<k\le j).
 \end{aligned}
\]
Cover the degenerate pairs by finitely many closed subcharts.
For $B_\pm(I)$ let $z_i$ be the height in the chosen chart and impose
\[
 \pm g_{zz}(f,z_i)\ge1/l .
\]
The height coordinate is continuous by normal projection on the
test support. For variable endpoints, use closed conditions such as
\[
 a<r_i\le b\quad\Longleftrightarrow\quad
 a+1/l\le r_i\le b\ \text{ for some }l\ge1 .
\]
Compact exhaustion gives joint measurability in $f$ and the endpoints
for all interval types.

\subsection{Boundary variations and the exterior kernel}\label{G:rank}\label{G:tworows}

At a degenerate $S\in\mathcal D_r$ use the outward normal and
$\|\phi\|_2=1$. For $M_v,J(v,\xi)$ in \eqref{A:graph-curvature},
$M_v^{-1}=\id+vA^\sharp+O(v^2)$ and $\det M_v$ is even. Hence
\[
 J(v,\xi)=1+\tfrac12\big(|\xi|^2+(2-|A|^2)v^2\big)
       +vA(\xi,\xi)+O((|v|+|\xi|)^4).
\]
The integrated Hessian gives the form of $Q_S=-L$.
The third variation along the kernel is
\begin{equation}\label{G:third}
 \mathcal C(S)=\int_S D^3J(0,0)[(\phi,\nabla\phi)^{\otimes3}]\,dA
          =6\int_S\phi\,A(\nabla\phi,\nabla\phi)\,dA .
\end{equation}
It changes sign under reversal of the normal.

For the second height use the same foot $\theta$. On $S$ choose
the cutoff in Section~\ref{G:charts} as a smooth function $\chi_\infty$
of $\rho$ with
\[
 \rho=\frac{y}{d|\gamma'(\theta)|},\qquad
 \chi_\infty=1\ \text{for }\rho\le\rho_0/2,\qquad
 \chi_\infty=0\ \text{for }\rho\ge\rho_0
\]
for small $\rho_0>0$. With $X_S$ the immersion, $\nu$ its normal
and $b\in C^6(\T,\R^2)$ a horizontal displacement, set
\begin{equation}\label{H:graph}
 X_{b,w}(a)=\exp_{X_S(a)}(w(a)\nu(a))
   +(\chi_\infty(\rho(a))b(\theta(a)),0).
\end{equation}
Evaluate $\theta,\rho$ on $S$ and use zero displacement off the collar.
Let $M(b,w)$ be the Euler derivative of area in $w$ relative to $dA_S$
on compact tests. By \eqref{A:graph-curvature},
\[
 M(0,w)=-(\det M_w)\mathcal H(w),\qquad D_w M(0,0)=-L .
\]
Use the $L^2$ height in the augmented equation
\begin{equation}\label{H:scalar}
 M(b,w)=-F_1(b,z)\phi,\qquad \langle w,\phi\rangle_{L^2(S)}=z .
\end{equation}
Identify $V$ with $V(\gamma(\theta))$ and extend $q$ by \eqref{G:mu}.
For a nearby Schwarzian use the fixed two-jet representative to
obtain $b$. In these coordinates write $F_1(P,z)$ and set
\[
 v_0(\zeta)=\partial_xP(\zeta)=2P(\zeta)+\zeta P'(\zeta).
\]
Use $A_{b_0}$ with $b_0>1$ sufficiently close to one.

\begin{lemma}\label{G:variations}
The system \eqref{H:scalar} has a unique small solution
$(w,F_1)\in H^3(S)\times\R$, real analytic in $(b,z)$ near zero.
At the center,
\begin{equation}\label{H:jet}
 F_1=(F_1)_z=0,\qquad w_z=\phi,\qquad
 (F_1)_{zz}=-\mathcal C(S),\qquad D_bF_1[V]=q(V).
\end{equation}
For some $a_1\in\R$ and a Schwarzian velocity $v_1$ holomorphic
near $\overline\D$,
\begin{align*}
 D_PF_1[v_0]&=(F_1)_x=q_0,\qquad D_PF_1[v_1]=0,\\
 D_P(F_1)_z[v_1]+a_1(F_1)_{zz}
     &=4\int_S(1+|A|^2/2)\phi^3\,dA .
\end{align*}
\end{lemma}

For the second direction take $\dot g=-2\phi g$ and $\dot A=0$
for the covariant second form. The Gauss equation linearizes to
$L\phi=0$. Conformal invariance preserves the trace-free Codazzi
equation and the Dirichlet term, while
\[
 \left.\frac d{dt}\right|_0\big[(2-|A|_{g_t}^2)dA_{g_t}\big]
       =-4(1+|A|^2/2)\phi\,dA_g .
\]
Appendix~\ref{app:turns} constructs this velocity and estimates
both directions as $r\uparrow1$.

At fixed trace let $F_0$ be the scalar in \eqref{G:compactgauge}.
Since $\mathcal H(0)=0$ and $D(\det M_w)|_{w=0}=0$,
\[
 D_w^2M(0,0)[\phi,\phi]=-D^2\mathcal H(0)[\phi,\phi].
\]
Pairing with $\phi$ in the twice differentiated \eqref{H:scalar}
and using \eqref{G:second} and \eqref{H:jet} gives
\begin{equation}\label{G:equaljets}
 F_0''(0)=-\langle\phi,D_w^2M(0,0)[\phi,\phi]\rangle
          =(F_1)_{zz}=-\mathcal C(S).
\end{equation}

\smallskip\noindent\emph{Right variations.}
For a real trigonometric polynomial $v$ choose $rb_0<r'<1$.
Let $\Psi_s$ be the flow of a smooth field $\xi$ with
\[
 v(w)=\sum_j v_jw^j,\quad \xi(w)=iwv(w)\quad\text{near }\T,\qquad
 \xi(w)=0\quad(|w|\le r').
\]
Straighten $f\circ\Psi_s$ by a sphere map $W_s$ fixing $\infty$ with
\[
 \mu_{W_s}=\mu_s(f)=\one_{f(\D)}f_*\mu_{\Psi_s^{-1}},\qquad
 f_s=W_s\circ f\circ\Psi_s,\qquad f_s(0)=0,\quad f_s'(0)=1 .
\]
On $|w|\le r'$, $f_s=W_s\circ f$. Reconstruction agrees almost
surely at each small $s$ by Section~\ref{A:actionsec} and \eqref{A:RN},
hence in product measure by Fubini.

Holomorphy near $\T$ confines $\mu_s(f)$ to the image of a compact
interior annulus. For fixed $j\ge0$,
\[
 f_n\to f\ \text{locally uniformly}
 \quad\Longrightarrow\quad
 \|\partial_s^j\mu_s(f_n)-\partial_s^j\mu_s(f)\|_\infty\to0 .
\]
Indeed $f_n$ and their inverses converge smoothly near the annulus
and its image. As in the proof of Lemma~\ref{G:flow}, local boundedness,
\cite[Theorem 11]{AB} on coefficient lines and Cauchy's estimates give
\[
 \partial_s^j f_{n,s}\longrightarrow\partial_s^j f_s
        \quad\text{locally uniformly on }r'\D ,
\]
where $f_{n,s}$ starts at $f_n$. For $j=0$ normality gives convergence
on all compact subsets of $\D$.

On $f(r'\D)$ the Cauchy transform gives, modulo a M\"obius velocity,
\[
 \dot\mu_0=-f_*\db\xi,\qquad
 V(y)=\dot W_0(y)=\frac1\pi\int_{\supp\db\xi}
       \frac{f'(w)^2\db\xi(w)}{f(w)-y}\,dA(w).
\]
For a unit vector $u\in\R^2$ put
\[
 X(P,z)=((F_1)_z,F_1)(P,z),\qquad
 \ell=u^tD_PX,\qquad \ell_\C(a)=\ell(a)-i\ell(ia)
\]
at the center.
For $p(w)=f(rw)$ and
$\zeta\notin p(b_0\overline\D)$ define
\begin{equation}\label{G:complex}
 K(\zeta)=\ell_{\C}\left(\frac{6p'^2}{(\zeta-p)^4}\right),
 \qquad H(w)=w^2 f'(w)^2 K(f(w)),\qquad rb_0<|w|<1 .
\end{equation}
Use the right derivative of Section~\ref{A:score} at fixed height.
The Schwarzian chain rule gives
\[
 D_vX=\left.\frac d{ds}X\big(\Sf(f_s(r\,\cdot)),z\big)\right|_{s=0}
      =D_PX[\dot P],\qquad \dot P=(V^{(3)}\circ p)p'^2 .
\]
Write $H(w)=\sum_{j\in\mathbb Z}c_jw^j$. The separated supports
permit integration under $\ell_\C$. For $\sigma<1$ close to one,
Cauchy--Green gives
\begin{align*}
 u^t D_v X&=\Re\ell_\C(\dot P)
     =\frac1\pi\Re\int_{\supp\db\xi} f'^2(K\circ f)\db\xi\,dA\\
 &=\Re\frac1{2\pi i}\int_{|w|=\sigma}H(w)\,iv(w)\,\frac{dw}{w}
      =-\Im\sum_j c_{-j}v_j .
\end{align*}
The formula is independent of the cutoff.

If $rb_0<\sigma<1$ and $V$ is holomorphic near $f(\sigma\overline\D)$,
Cauchy's formula gives
\begin{equation}\label{G:outer}
 \ell_{\C}((V'''\circ p)p'^2)
 =\frac{1}{2\pi i}\int_{|w|=\sigma}
          H(w)\frac{V(f(w))}{w^2f'(w)}\,dw .
\end{equation}

\smallskip\noindent\emph{The mode matrix.}
For integers $L\ge1$ form the $2\times 2L$ matrix
\[
 M_L=\big(D_{\cos(j\theta)}X,D_{\sin(j\theta)}X\big)_{j=1}^L,
 \qquad L(h)=\lceil h^{-2}\rceil .
\]
With $g=1/f$, the kernel at infinity satisfies
\begin{equation}\label{G:infinity}
 J_*(\zeta)=\zeta^{-4}K(1/\zeta)
   =\ell_\C\left(\frac{6p'^2}{(1-\zeta p)^4}\right),\qquad
 H=w^2g'^2 J_*(g) .
\end{equation}
Choose $rb_0<\rho_2<\rho_3<\rho_4<1$ and $\beta_*>0$ with
$\log(\rho_4/\rho_3)\ge\beta_*\log(1/\rho_3)$.
Suppose $D\ge2$ bounds the reciprocals of $\rho_2$, $\rho_3-\rho_2$
and $1-\rho_4$, and that
\begin{align*}
 |c_{-j}|&\le D\rho_2^j,\quad |c_j|\le D(1+j)^6\quad(j\ge0),\\
 \sup_{\rho_2\le |w|<1}\sum_{j=0}^2|J_*^{(j)}(g(w))|
       +\sup_{|w|=\rho_4}|g'(w)|&\le D,\qquad
 \sup_{|w|=\rho_4}|H(w)|\ge D^{-1}.
\end{align*}

\begin{lemma}\label{G:arc}
There exists $C=C(\beta_*)$ such that, for $0<h\le D^{-2C}$,
$|u^t M_{L(h)}|\le2h^{10}$ implies that some arc $J\subset\T$
of length $\eta=D^{-C}$ satisfies
\begin{equation}\label{G:sector}
  \sup_{\substack{w/|w|\in J\\1-\eta\le|w|\le1-h}}|\Sf f(w)|\le D^C .
\end{equation}
\end{lemma}

\subsection{Sector probabilities and mode flows}\label{G:projection}

For $0<h<\ell\le1/2$ and $M>0$, let $E(\ell,M,h)$ be the event
that some arc $J\subset\T$ of length $\ell$ satisfies
\[
 \sup_{\substack{w/|w|\in J\\h\le1-|w|\le\ell}}|\Sf f(w)|\le M .
\]
It is the projection of a compact set parametrized by $f$ and the
initial angle.
Fix $\gamma>0$ and assume $h\le c_\gamma\ell$, $Mh^2\le c_\gamma$
for a sufficiently small $c_\gamma>0$.

Take $u(z)=z+z^3/4$, univalent near $\overline\D$ since $\Re u'>0$
there. Write $B$ for its Grunsky matrix and $D_r=\operatorname{diag}(r^n)_{n\ge1}$.
For $P_r=\Sf(u\circ(r\,\id)\circ L_0^{-1})$,
\eqref{A:restriction} and \eqref{A:ttenergy} give
\[
 P_r(i)=-3r^2/8,\qquad
 \|D_rBD_r\|_{\rm HS}\le r^2\|B\|_{\rm HS},\qquad
 I(P_r)=\mathcal E(D_rBD_r)\longrightarrow0\quad(r\downarrow0).
\]
Fix $r$ with $I(P_r)<\gamma$ and $0<a<3r^2/8$. Then
\[
 \mathcal O=\{P\in\K:|P(i)|>a\},\qquad I_{\mathcal O}<\gamma .
\]
List at most $C/\ell$ arcs $J_0$ of length $\ell/4$ so that every
arc of length $\ell$ contains one. Use Proposition~\ref{A:many}
with $d=\gamma$ and $\eps=2h$. Take $c_\gamma<\min\{1/2,a/4,\eps_0\}$
small enough that each $J_0$ contains at least $c\ell/h$ centers.
For $\zeta_j\in J_0$,
\[
 M_j(i)=\zeta_j\frac{1-h}{1+h},\qquad
 h\le1-|M_j(i)|=\frac{2h}{1+h}\le\ell,\qquad
 |M_j'(i)|=\frac{2h}{(1+h)^2}.
\]
Write $Z_{J_0}$ for the count on this subfamily. The sector bound
over $J_0$ gives
\[
 \max_{\zeta_j\in J_0}|P_j^\U(i)|
 =\max_{\zeta_j\in J_0}|\Sf f(M_j(i))|\,|M_j'(i)|^2
 \le4Mh^2<a\quad\Longrightarrow\quad Z_{J_0}(\mathcal O)=0 .
\]
For $0<\kappa\le4$, \eqref{A:allnoise} now gives, decreasing $c_\gamma$
if necessary,
\begin{equation}\label{G:arctail}
 \Prob_\kappa(E(\ell,M,h))
 \le\sum_{J_0}\Prob_\kappa\{Z_{J_0}(\mathcal O)=0\}
 \le\frac{C_\gamma}{\ell}
     \exp\!\left(-c_\gamma\kappa e^{-\gamma/\kappa}\ell/h\right).
\end{equation}

Compose up to three mode flows of frequencies $\le L$ in fixed order
with common cutoff width $c_0/L$, $0<c_0<1/4$. Let $f_t$ denote the
normalized input at times $t$, where
\[
 |t|_\infty\le c/L,\qquad 2c_0/L\le\delta\le1/2 .
\]
The third flow differentiates a column at a changed input.
Fix an integer $k\ge0$.
\begin{lemma}\label{G:flow}
For pure and mixed time derivatives, uniformly over all normalized $f$,
\begin{equation}\label{G:flowmap}
 \|\partial_t^j f_t\|_{C^k(|w|\le1-\delta)}
           \le C_k\delta^{-k-2}L^j,\qquad j=0,1,2 .
\end{equation}
Each sine and cosine mode of frequency $\le L$ satisfies
$|\rho_v|\le CL^2/\kappa$.
\end{lemma}

\subsection{Proof of Theorem~\ref{G:finite}}\label{G:turns}\proofdestination{G:finite}
\noindent For a fixed finite-energy trace $\Gamma$ let $\mathcal L_\Gamma$
denote the accumulation set of $\mathcal D(\Gamma)$. By Lemma~\ref{G:compact}
and the proof of Proposition~\ref{G:order},
\[
 \mathcal D(\Gamma)\ \text{compact},\qquad \mathcal L_\Gamma=\varnothing
 \quad\Longrightarrow\quad \#\mathcal D(\Gamma)<\infty .
\]

For $0<R<1$ cover $K_R$ of Section~\ref{G:charts} by finitely
many regular charts and singular charts of orders $k_i$.
Count the initial interval $(0,r_{\rm in}]$ among the $J$ regular charts.
Proposition~\ref{G:local} gives
\[
 \sup_{0<r\le R}N(r)+B((0,R])
 \le J+\sum_i(2k_i-1)=:M_R .
\]

Fix $0<\kappa\le4$ and $0<R<1$. Take the exponent $a$ of
Proposition~\ref{H:claims}. For large dyadic $n$, $R\le1-1/(2n)$.
By the initial interval and \eqref{H:prob} proved in Section~\ref{H:right},
\begin{align*}
 &\Prob_\kappa\{\exists\,0<r\le R,\ S\in\mathcal D_r:
              \lambda_0(S)=0,\ \mathcal C(S)=0\}\\
 &\quad\le\Prob_\kappa\{\exists\,r\in[r_{\rm in},1-1/(2n)],\
       S\in\mathcal D_r:\lambda_0(S)=0,\ |\mathcal C(S)|\le e^{-n^a}\}
 \le e^{-n}.
\end{align*}
Let $n\to\infty$, then $R\uparrow1$ along a sequence.
By \eqref{G:mu} and \eqref{G:equaljets}, almost surely at every turn,
\[
 g_z=0,\qquad
 g_{zz}=-\frac{F_0''(0)}{q_0}
        =-\frac{(F_1)_{zz}}{(F_1)_x}=\frac{\mathcal C(S)}{q_0}\ne0
\]
in the chart centered at that turn.

Fix a turning radius $r_0$. Isolate its stable disks in disjoint
neighborhoods. Compactness excludes further disks nearby and strictly
stable disks continue uniquely. At a fold of height $z_0$,
\[
 x-\log r_0=\tfrac12g_{zz}(z_0)(z-z_0)^2+O(|z-z_0|^3).
\]
On the side $(r-r_0)g_{zz}(z_0)>0$ there are two roots.
Exactly one is stable by \eqref{G:orientation}. The disk at $r_0$
is stable, so even for simultaneous folds
\[
 N(r_0)-N(r_0-)=B_+(\{r_0\}),\qquad
 N(r_0)-N(r_0+)=B_-(\{r_0\}).
\]
Summing the finitely many jumps gives, simultaneously for all
$0<a<b<1$,
\begin{equation}\label{G:increment}
 N(b)-N(a)=B_+((a,b])-B_-([a,b)).
\end{equation}
Taking $a<\min(b,r_{\rm in})$ gives \eqref{H:balance}.
\qed

Local constancy between turns and $N(r)\ge\max\{N(r-),N(r+)\}$
make uniqueness open. By the initial interval and \eqref{A:growth},
almost surely
\[
 0<T_\kappa\le U_\kappa<\infty,\qquad T_\kappa,U_\kappa\in D_\kappa .
\]
Indeed $D_\kappa$ is relatively closed, and uniqueness at $U_\kappa$
would persist to its right.

\section{Repeated loss and recovery}\label{ef:returns}

For $t_-,t_+$ as in the introduction and fixed $\ell>0$ put
\[
 k_\kappa=\left\lfloor(t_+-t_-)/\ell\right\rfloor,\qquad
 \frac{k_\kappa}{L_\kappa}\longrightarrow\frac{\nu-\nu_s}{\ell}.
\]
Let $t_j=t_-+j\ell$ for $0\le j\le k_\kappa$ and
$J_{\kappa,j}=(t_{j-1},t_j)$ for $1\le j\le k_\kappa$. Define
\[
 E_\kappa=\{t_0,\ldots,t_{k_\kappa}\},\qquad
 M_\kappa=\#\{j:J_{\kappa,j}\cap\operatorname{int}(D_\kappa)
              \ne\varnothing\}.
\]
By relative closedness in Section~\ref{G:turns}, almost surely for
every open interval $J\subset(0,\infty)$,
\[
 J\cap\operatorname{int}(D_\kappa)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists\,p<q\ \text{in }J\cap\mathbb Q:\ [p,q]\cap\mathbb Q\subset D_\kappa .
\]
Thus $M_\kappa$ is measurable under the completed law.

\begin{prop}\label{exc:thm}
For each fixed $\ell>0$,
\[
 \Prob\{E_\kappa\cap D_\kappa=\varnothing\}
      \longrightarrow1,\qquad
 \frac{M_\kappa}{k_\kappa}\longrightarrow 1
       \quad\text{in probability}.
\]
\end{prop}

\subsection{Proof of Proposition~\ref{exc:thm}}\proofdestination{exc:thm}

\noindent For deterministic $t=t(\kappa)$ with $t-t_*(\kappa)\to+\infty$ and
$\kappa t\to I_*$ we first show
\begin{equation}\label{exc:hit}
 \Prob\{\operatorname{int}(D_\kappa)\cap(t-\ell,t)=\varnothing\}\to0.
\end{equation}
Use the box and $\varphi_g$ of \eqref{int:first}. Fix $D>1$, $B$
as in \eqref{block:separation} and the grid rotation. Put
\[
 \varepsilon=e^{-t}/\kappa,\qquad
 n_g=\lfloor 2\pi/(B\varepsilon)\rfloor,\qquad
 \kappa\log(1/\varepsilon)\to I_* .
\]
For $\min_z J(x,z)\le\kappa$ take only the first component of
$\{z:J(x,z)\le3\kappa\}$, with left endpoint $z_a$.
Use $c$ and the shift $v$ of Section~\ref{int:sufficient}.
In \eqref{int:w} take
\begin{gather*}
 0<\delta<1/4,\qquad \Delta=8\delta/c<\min(1,e^\ell-1),\\
 g_a(Q)=\chi_D\big(\Pi(Q-R_a)/\sqrt\kappa\big)
        \chi_\delta\big(X_{z_a}(Y_\kappa)/\kappa-v\big).
\end{gather*}
The integration domain is deterministic, so $0\le w_i\le1$ and
$\operatorname{Lip}(w_i)\le C\kappa^{-C}$ as in Section~\ref{law:entrance}.

For fixed $H>0$ use $q_\kappa\,da$ in Proposition~\ref{block:void},
where $da=\kappa^{-n/2}dx$ and $q_\kappa=H e^{t_*-t}\to0$.
By \eqref{law:power},
\[
 m_\kappa=\int da=\kappa^{-n/2}V(\kappa)\asymp A_\kappa,\qquad
 n_gq_\kappa\kappa A_\kappa e^{-I_*/\kappa}
   = n_g H\varepsilon\longrightarrow 2\pi H/B .
\]
For $w_i=\int w_{ia}\,da$ and $D_{ia}$ as in Lemma~\ref{int:approx}, put
\[
 \Lambda=q_\kappa\kappa e^{-I_*/\kappa}
              \sum_{i=1}^{n_g}\int D_{ia}\,da,\qquad
 \lambda_\kappa=\E\Lambda=q_\kappa\sum_i\E w_i .
\]
Sample $I,J'$ uniformly with replacement, independently of the welding.
By \eqref{int:first}, Lemma~\ref{int:approx} and \eqref{price:UI},
\[
 c_\delta/2\le \inf_a\E D_{Ia}\le\sup_a\E D_{Ia}\le C,\qquad
 c_\ell H\le\lambda_\kappa\le C_\ell H .
\]
Here $c_\ell,C_\ell$ are independent of $H$. For a cutoff $C\ge1$,
the variance identity in the proof of Proposition~\ref{int:main}
and \eqref{price:UI} give
\[
 \E|\Lambda-\lambda_\kappa|
 \le C_H\left(C^{-1}+\sup_{a,a'}
 \big|\operatorname{Cov}(D_{Ia}\wedge C,D_{J'a'}\wedge C)\big|^{1/2}\right).
\]
Let $\kappa\downarrow0$ and then $C\to\infty$. Lemma~\ref{int:approx}
gives $\E|\Lambda-\lambda_\kappa|=o(1)$. For $b_{iah}$ of
Proposition~\ref{block:void} and fixed $\epsilon>0$, use
\eqref{price:key} and \eqref{price:UI} as in Section~\ref{law:entrance},
\[
 \sup_a\frac{e^{I_*/\kappa}}{\kappa}\int
     \E(b_{Iah}-e^{-(I_*-\epsilon)/\kappa})_+\,d\nu_{\rm d}(h)=o(1),
 \qquad \sup_a\E(D_{Ia}-C)_+=O(C^{-1}).
\]
Multiplication by $n_gq_\kappa\kappa m_\kappa e^{-I_*/\kappa}=O_H(1)$
gives \eqref{block:trunc} for $q_\kappa\,da$. Since $q_\kappa\le1$
eventually, \eqref{block:product} yields
\[
 \E\prod_i(1-q_\kappa w_i)=e^{-\lambda_\kappa}+o(1)
                              \le e^{-c_\ell H}+o(1).
\]

For the output exceptions $E_{ia}$ and input events $A_{ia}$
of Section~\ref{int:sufficient}, \eqref{int:drift} and \eqref{price:UI} give
\[
 q_\kappa\sum_j\int\E[w_{ja}\one_{E_{ja}}]\,da
 \le C_H\sup_a\Prob(A_{ia}^c)^{1/2}=o(1).
\]
Off $E_{ia}$, if $w_{ia}>0$, put $z=z_a$ and $\sigma=\operatorname{sgn}v_b^*$.
At $w=1$ the sign estimates there give
\[
 \begin{aligned}
 \sigma(X_z(Y_\kappa))_2&\le -2\delta\kappa<0
                        <\sigma(X_z(Y_{\kappa(1+\Delta)}))_2,\\
 \inf_{1\le u\le1+\Delta}(X_z(Y_{\kappa u}))_1&>\delta\kappa .
 \end{aligned}
\]
By continuity, for some $1<u_0<1+\Delta<e^\ell$,
\[
 \mathcal F(Y_{\kappa u_0},z)=0,\qquad t-\ell<t-\log u_0<t .
\]
At $d=\kappa u_0$ fix the target M\"obius map $T$ as in
Section~\ref{int:sufficient}. Put
\[
 \widetilde f=T\circ f\circ\alpha_i,\qquad
 \widetilde C=\widetilde f(s p_d)|_\T,\qquad
 \Gamma(u)=\widetilde f(p_{\kappa u})|_\T .
\]
On the common event of Corollary~\ref{A:uniform} for $a'>I_*$,
Lemma~\ref{dst:trunc}, \eqref{motion:boundary} and the barriers
$C^\pm$ in the proof of Proposition~\ref{dst:twodisks} give
\[
 \|\Gamma(u_0)-\widetilde C\|_\infty=o(\kappa^3),\qquad
 \operatorname{dist}\big(\Gamma(u_0),C^-\cup C^+\big)\ge c\kappa^3 .
\]
With $C^\pm$ fixed, $\Gamma(u)$ retains its winding for $u$ near $u_0$.
Thus $t-\log u_0\in\operatorname{int}(D_\kappa)$.

Write $F$ for the event in \eqref{exc:hit}. On the common event,
\[
 \one_F\le\prod_i(1-q_\kappa w_i)
       +q_\kappa\sum_i\int w_{ia}\one_{E_{ia}}\,da .
\]
Hence $\limsup_{\kappa\downarrow0}\Prob(F)\le e^{-c_\ell H}$.
Let $H\to\infty$ to obtain \eqref{exc:hit}.

Use the same $\Omega_\kappa$ in \eqref{ef:localrate} at every endpoint.
Since $t_{k_\kappa}\le t_s-R_\kappa$,
\[
 \Prob\{E_\kappa\cap D_\kappa\ne\varnothing\}
 \le \Prob(\Omega_\kappa^c)+C\sum_{j=0}^{k_\kappa}e^{t_j-t_s}
 \le\kappa^3+\frac{Ce^{-R_\kappa}}{1-e^{-\ell}}\longrightarrow0 .
\]
Choose a maximizing index $j_\kappa$ in the bound below.
Since $t_{j_\kappa}-t_*\ge R_\kappa+\ell$ and
$\kappa t_{j_\kappa}\to I_*$, \eqref{exc:hit} gives
\[
 \E\left(1-\frac{M_\kappa}{k_\kappa}\right)
 \le\max_{1\le j\le k_\kappa}
 \Prob\{\operatorname{int}(D_\kappa)\cap
                      J_{\kappa,j}=\varnothing\}\longrightarrow0.
\]
Markov's inequality proves the assertion.
\qed

\subsection{Proof of Corollary~\ref{main:cor}}\proofdestination{main:cor}

\noindent By Section~\ref{A:meas}, Tonelli's theorem and \eqref{ef:localrate},
\begin{align*}
 \E|D_\kappa\cap(0,t_+]|
 &\le\int_0^{t_+} C e^{t-t_s}\,dt+
                 t_+\Prob(\Omega_\kappa^c)\\
 &\le C e^{-R_\kappa}+O(\kappa^2)\longrightarrow0 .
\end{align*}

On $\{E_\kappa\cap D_\kappa=\varnothing\}$ take
$t\in J_{\kappa,j}\cap\operatorname{int}(D_\kappa)$. Let $r_l,r_h$
be the endpoint radii and $r=1-e^{-t}$. Since $N(r_l)=N(r_h)=1$,
\eqref{G:increment} gives
\[
 \begin{aligned}
 B_+((r_l,r])&=N(r)-1+B_-([r_l,r))\ge1,\\
 B_-([r,r_h))&=N(r)-1+B_+((r,r_h])\ge1 .
 \end{aligned}
\]
Both counted intervals lie in $(r_l,r_h)\subset I_\kappa$.
These open intervals are disjoint for distinct $j$. Hence
\[
 \min\{B_+(I_\kappa),B_-(I_\kappa)\}\ge M_\kappa .
\]
For any $A>0$ choose $0<\ell<(\nu-\nu_s)/(2A)$.
Then $k_\kappa>2A L_\kappa$ eventually and Proposition~\ref{exc:thm} gives
\[
 \begin{aligned}
 &\Prob\{\min(B_+(I_\kappa),B_-(I_\kappa))\le A L_\kappa\}\\
 &\qquad\le\Prob\{E_\kappa\cap D_\kappa\ne\varnothing\}
    +\Prob\{M_\kappa\le k_\kappa/2\}\longrightarrow0.
 \end{aligned}\tag*{\qedsymbol}
\]

\section{Growth of multiplicity}\label{H:result}

Use $x=\log r$, $q_0=q_S(V_0)$ from \eqref{G:mu} and the third
variation $\mathcal C(S)$ from \eqref{G:third}.
Fix $0<\kappa\le4$. With the absolute radius $r_{\rm in}$ of
Section~\ref{A:score} use the nested intervals
\[
 I_n=[r_{\rm in},1-1/(2n)],\qquad n=2^j,\quad j\ge1 .
\]
For $0<s\le1$ let $B_{\ge s}(I_n)$ count the degenerate pairs over $I_n$
with $|\mathcal C(S)|\ge s$. For a positive integer $a$ set
$s_n=e^{-n^a}$.

\begin{prop}\label{H:claims}
For some absolute integer $a\ge1$ and all dyadic $n\ge n_0(\kappa)$,
\begin{equation}\label{H:prob}
 \Prob_\kappa\{\exists\,r\in I_n,\ S\in\mathcal D_r:
      \lambda_0(S)=0,\ |\mathcal C(S)|\le s_n\}\le e^{-n}.
\end{equation}
With the same $a$, for every normalized univalent map and every dyadic $n\ge2$,
\begin{equation}\label{H:count}
 \log(1+B_{\ge s_n}(I_n))\le Cn\log(en).
\end{equation}
\end{prop}

We estimate \eqref{H:prob} by the projection Jacobian \eqref{G:projectionjac}
and \eqref{H:count} by polynomial approximation in dimension $O(n)$.

\subsection{Uniform geometric estimates}

Take $r\in I_n$ and $S\in\mathcal D_r$ for a normalized univalent
$f$. Write $P(n)$ for a positive polynomial independent of $f,S,\kappa$
that may increase from line to line. With $d=1-r$ we have
\[
 r\ge r_{\rm in},\qquad d^{-1}\le2n,\qquad
 |\log I_n|\le\log(1/r_{\rm in}).
\]
Put
\[
 \gamma(\theta)=f(re^{i\theta}),\qquad
 a_0(\theta)=d|\gamma'(\theta)|,\qquad
 q=\theta/d,\qquad \rho=y/a_0(\theta).
\]
Here $y$ is the vertical height, $\theta$ the nearest planar foot
parameter and $\mathbf n$ the outward planar unit normal. Use the
scaled frame $\rho\partial_q,\rho\partial_\rho$ on the collar
and intrinsic Sobolev norms. For trace displacements put
\[
 \|b\|_*=\max_{0\le j\le6}\sup_\theta
        a_0(\theta)^{-1}|\partial_q^j b(\theta)|.
\]
For a small $\rho_0>0$ let $K,K^+$ be the cores cut at
$\rho_0,\rho_0/2$, respectively.
A record at precision $\eta$ describes the local graphs and their
neighbors as in Appendix~\ref{G:coding}. For $r,\tilde r\in I_n$
and traces $\gamma,\gamma+b$, put
\[
 \widetilde d=1-\tilde r,\qquad
 \Delta_{\rm tr}=\|b\|_*+|\widetilde d/d-1|.
\]

\begin{lemma}\label{H:records}
For an absolute $\rho_0>0$ the collar $0<\rho\le\rho_0$ is a single
graph $(\gamma+\xi\mathbf n,y)$ with
\[
 \xi/y=O(\rho),\qquad \Area(K)\le\Area(K^+)\le Cn .
\]
The first bound holds through each fixed order of scaled
derivatives. For small $\eta>0$,
\[
 \#\{\text{records at precision }\eta\text{ over }I_n\}
 \le \exp\big(C n[\log(en)+\log^3(e/\eta)]\big).
\]
For identical records with $\Delta_{\rm tr}\le\eta$, the second disk
has a parametrization \eqref{H:graph} over the first with
\begin{equation}\label{H:match}
 \begin{aligned}
 \|w\|_{C_b^3}&\le C\eta,\qquad \|w\|_{H^3}\le C\sqrt{n\eta},\\
 |\nabla^j w|&\le C\min(\eta,\rho)\quad
       (0\le j\le3)\quad\text{on the collar}.
 \end{aligned}
\end{equation}
\end{lemma}

For the Jacobi operator $Q=-L=-\Delta+2-|A|^2$ with form $Q[u]$, put
\[
 E=\one_{[0,1/2]}(Q)L^2(S),\qquad m=\dim E .
\]

\begin{lemma}\label{H:spec}
The low spectral subspace satisfies $m\le Cn$.
At a degenerate disk with positive unit kernel function $\phi$,
\[
 \inf_{K^+}\phi\ge e^{-Cn},\qquad
 \inf_{\substack{0\ne u\in H^1(S)\\u\perp\phi}}
              \frac{Q[u]}{\|u\|_{H^1}^2}\ge e^{-Cn}.
\]
\end{lemma}

Use $M$ of \eqref{H:graph}--\eqref{H:scalar} with the same collar and
fixed cutoffs. Complexify the two horizontal coordinates separately.
Take $w,w_0\in H^3\cap C_b^3$ with
$\|b\|_*+\|w\|_{C_b^3}+\|w_0\|_{C_b^3}$ sufficiently small.

\begin{lemma}\label{H:map}
The Euler derivative and its linearization satisfy
\[
 \|M(b,0)\|_{H^1}\le C\sqrt n\|b\|_*,
 \qquad
 \|D_wM(b,w)-Q\|_{H^3\to H^1}
               \le C(\|b\|_*+\|w\|_{C_b^3}).
\]
The difference $M(b,w_0+v)-M(b,w_0)$ is analytic in $(b,v)$ with
\[
 \sup_{\|b\|_*+\|v\|_{H^3}<c}
 \|M(b,w_0+v)-M(b,w_0)\|_{H^1}\le C .
\]
If $|\nabla^j w_0|\le C\rho$ on the end for $j\le3$, then
\[
 b\mapsto M(b,w_0)\ \text{is analytic into }H^1,\qquad
 \|D_bM(b,w_0)\|_{*\to H^1}\le C\sqrt n .
\]
\end{lemma}

For a minimal graph $S'$ over $S$ as in \eqref{H:match}, let $T$
carry a graph increment to its physical normal speed. Put
$B=D_wM$. At a degenerate $S'$ write $\phi_{S'}$ for the positive
unit kernel function and use $q_{S'}$ of \eqref{G:mu} in target
coordinates.

\begin{lemma}\label{H:pairings}
Both $T$ and $T^{-1}$ are uniformly bounded on $L^2,H^1,H^3$, and
\begin{equation}\label{H:tr}
 \langle Bv,u\rangle=Q_{S'}(Tv,Tu).
\end{equation}
If $S'$ is degenerate and $Tv=\alpha\phi_{S'}$, then
\[
 \langle v,D_w^2M[v,v]\rangle=\alpha^3\mathcal C(S'),\qquad
 \langle v,D_b M[\dot b]\rangle=-\alpha q_{S'}(\dot b).
\]
\end{lemma}

At a degenerate disk use $F=F_1$ from \eqref{H:scalar} and
$X=(F_z,F)$. Write $p(w)=f(rw)$ and $\mathcal P=\Sf p$.
Fix the two-jet of $p$. For sufficiently small absolute $0<c_*\le1/8$ set
\[
 b_0=1+c_*d,\qquad \rho_j=r(1+jc_*d)\quad(j=2,3,4).
\]
For each unit $u\in\R^2$ take $\ell=u^tD_{\mathcal P}X$ on
$A_{b_0}$ of Section~\ref{G:charts} and form $H,J_*$ by
\eqref{G:complex} and \eqref{G:infinity}.
Measure $(b,z)$ by $\|b\|_*+|z|$ and $(w,F)$ by $\|w\|_{H^3}+|F|$.

\begin{lemma}\label{H:uniform}
For some $R_*=R_*(n)\ge e^{-P(n)}$, \eqref{H:scalar} has a unique
solution of norm $\le R_*$ whenever $\|b\|_*+|z|\le R_*^2$.
For each fixed $j\ge1$,
\begin{equation}\label{H:rad}
 \sup_{\|b\|_*+|z|\le R_*^2/2}\|D_{(b,z)}^j(w,F)\|\le e^{P(n)},
 \qquad q_S(V_0)\ge e^{-P(n)}.
\end{equation}
There is an absolute polynomial $P_0$ such that at every center satisfying
\begin{equation}\label{H:pre}
                      |\mathcal C(S)|\le e^{-P_0(n)}
\end{equation}
the kernels satisfy, uniformly in $u$,
\begin{equation}\label{H:initial}
 \sup_{|w|=\rho_4}|H(w)|\ge e^{-P(n)},\qquad
 \sup_{\rho_2\le|w|<1}\sum_{j=0}^2|J_*^{(j)}(1/f(w))|
      \le e^{P(n)} .
\end{equation}
\end{lemma}

\subsection{Proof of Proposition~\ref{H:claims}}\label{H:right}\proofdestination{H:claims}

\paragraph{The two random directions.}
Take $h=e^{-n^{a_*}}$ and $L_h=\lceil h^{-2}\rceil$, with $a_*$ chosen
below. At a center satisfying \eqref{H:pre}, form the $2L_h$ right
columns of $M_{L_h}$ as in Section~\ref{G:tworows}.
Suppose some unit $u$ satisfies
\begin{equation}\label{H:small}
                     |u^t M_{L_h}|\le h^{10}.
\end{equation}
Since $-\log r\le d/r$, the radii in Lemma~\ref{G:arc} satisfy
\begin{align*}
 \rho_3-\rho_2&=rc_*d\ge r_{\rm in}c_*d,\qquad 1-\rho_4\ge d/2,\\
 \frac{\log(\rho_4/\rho_3)}{\log(1/\rho_3)}
 &\ge\frac{c_*d}{(1+4c_*d)(-\log r)}
 \ge\frac{c_*r_{\rm in}}{1+4c_*}=:\beta_* .
\end{align*}
For $g=1/f$ and $\rho_2\le R<1$, distortion gives
\[
 \inf_{|w|=R}|f(w)|\ge r_{\rm in}/4,\qquad
 \sup_{|w|=R}|g'(w)|\le C(1-R)^{-3}.
\]
For $j\ge0$ put $R_j=\max(\rho_2,1-1/(j+1))$.
Since $R_j^{-j}\le e$ and $(1-R_j)^{-1}\le C(n+j)$,
Cauchy's formula, \eqref{G:infinity} and \eqref{H:initial} give
\begin{align*}
 |c_{-j}|&\le \rho_2^j \sup_{|w|=\rho_2}|H(w)|
                 \le e^{P(n)}\rho_2^j,\\
 |c_j|&\le R_j^{-j}\sup_{|w|=R_j}|H(w)|
                 \le e^{P(n)}(1+j)^6 .
\end{align*}
Take $D=e^{P(n)}$ in Lemma~\ref{G:arc}, independently of $a_*$.
For $h\le D^{-2C}$ some angular
interval of length $\ell_n=e^{-P_2(n)}$ satisfies
\begin{equation}\label{H:arc}
       |\Sf f(w)|=|\Sf g(w)|\le e^{P_2(n)},\qquad
          h\le1-|w|\le \ell_n
\end{equation}
with $P_2$ independent of $a_*$. Choose $a_*$ so $n^{a_*}$ dominates
the preceding polynomials. For $E_n=E(\ell_n,e^{P_2(n)},h)$,
$h/\ell_n+h^2e^{P_2(n)}\to0$. By \eqref{G:arctail} with $\gamma=1$,
for fixed $\kappa$ and large $n$,
\begin{equation}\label{H:rare}
 \Prob_\kappa(E_n)\le C\exp\!\left\{
 P_2(n)-c\kappa\exp(n^{a_*}-P_2(n)-1/\kappa)\right\}\le e^{-2n}.
\end{equation}
Off $E_n$, \eqref{H:small} fails simultaneously at all centers
satisfying \eqref{H:pre} and for all unit combinations. Writing
$M_{L_h}^{\alpha\beta}$ for columns $\alpha,\beta$, Cauchy--Binet gives
\[
 \sum_{\alpha<\beta} |\det M_{L_h}^{\alpha\beta}|^2
        =\det(M_{L_h}M_{L_h}^t)>h^{40}.
\]
Since there are at most $2L_h^2$ pairs, a two-column submatrix
has absolute determinant at least $h^{20}/(\sqrt2 L_h)\ge ch^{22}$.
From now on the polynomials may depend on $a_*$.

\paragraph{Variations of the actual trace.}\label{H:smallcubic}
For a pair of modes let $T_t$ denote their composition in fixed
order at $t=(t_1,t_2)$ and $f_t$ the straightened input, with
$f_t(0)=0$, $f_t'(0)=1$. For small fixed $c>0$, \eqref{G:flowmap}
at $\delta=c/n$ gives
\begin{equation}\label{H:jets}
   \|\partial_t^j f_t\|_{C^8(|w|\le1-c/n)}
           \le n^C L_h^j
                  \qquad(0\le j\le2,\quad |t|_\infty\le c'/L_h).
\end{equation}
The estimate includes an appended third flow. Take $1-c/n\ge\rho_4$.
Distortion bounds $1/f_t'$ polynomially there. Thus by
\eqref{H:jets} and the two-jet estimate in Appendix~\ref{H:frame},
\[
 \|\partial_{t_i}\Sf(f_t(r\,\cdot))\|_{A_{b_0}}\le n^C L_h,\qquad
 \|D_{\mathcal P}X\|\le e^{P(n)} .
\]

Let $A_0$ be the selected columns in the two-jet normalization
and $A_1$ those for the actual trace in \eqref{H:scalar}.
Off $E_n$ the least singular value satisfies
\[
 \sigma_{\min}(A_0)\ge\frac{|\det A_0|}{\|A_0\|}
 \ge ch^{22} e^{-P(n)} .
\]
For $p_t=f_t(r\,\cdot)$ the representative with the two-jet of $p$ is
\[
 \widehat p_t=\frac{p_t}{1+c(t)p_t},\qquad
 c(t)=\frac{p_t''(0)-p''(0)}{2r^2},\qquad
 \widehat p_t''(0)=p''(0).
\]
In either time direction the difference is a Killing motion,
\[
 \dot p_0-\dot{\widehat p}_0=V\circ p,\qquad
 V(\zeta)=\dot c(0)\zeta^2,\qquad |\dot c(0)|\le n^C L_h .
\]
Subtract \eqref{H:col} with and without this motion. For the
height difference $\Delta a_1$, Appendix~\ref{H:frame} gives
\[
 D_bF[V]=0,\qquad D_bF_z[V]=-\Delta a_1 F_{zz},
 \qquad |\Delta a_1|\le e^{P(n)} .
\]
By \eqref{H:jet},
\[
 \|A_1-A_0\|\le e^{P(n)}|\mathcal C(S)| .
\]

Choose polynomials $P_3\ge P_0$ and $P_4$ so that off $E_n$
\[
 |\mathcal C(S)|\le e^{-P_3(n)}
 \ \Longrightarrow\quad
 \sigma_{\min}(A_1)\ge\tfrac12\sigma_{\min}(A_0)\ge e^{-P_4(n)}
\]
for the selected pair. Now fix any pair and $0<\epsilon\le e^{-P_3(n)}$.
With its actual columns at each center define
\[
 \mathcal E=\big\{\exists\,r\in I_n,\ S\in\mathcal D_r:
 \lambda_0(S)=0,\ |\mathcal C(S)|\le\epsilon,\
 \sigma_{\min}(A_1)\ge e^{-P_4(n)}\big\}.
\]
At fixed $n$ the degenerate incidence set is compact by
Lemma~\ref{G:compact}. For $0<\rho_*\le\rho_0$, \eqref{H:phidec}
and $dA\le C\,dq\,d\rho/\rho^2$ give
\[
 \int_{\rho<\rho_*}\phi^2\,dA\le Cn\rho_*^2,\qquad
 \int_{\rho<\rho_*}\phi\,|A|\,|\nabla\phi|^2\,dA\le Cn\rho_*^{7/2}.
\]
Hence local smooth limits are positive unit kernels, unique by
simplicity, and $\mathcal C$ is continuous by \eqref{G:third}.

Fix the cutoff in $\rho$. For a right flow of time $\tau$ the velocity
$V$ is continuous by Section~\ref{G:tworows}. At the center
\eqref{H:scalar} gives
\begin{align*}
 Qw_\tau+F_\tau\phi&=-D_bM[V],\\
 Qw_{\tau z}+F_{\tau z}\phi&=-D_bD_wM[V,\phi]-D_w^2M[w_\tau,\phi],
 \qquad w_\tau,w_{\tau z}\perp\phi .
\end{align*}
At fixed $n$ Lemma~\ref{H:uniform} bounds both solutions in $H^3$.
For either right hand side or solution $Y$,
\[
 \left|\int_{\rho<\rho_*}\phi Y\,dA\right|
 \le C\sqrt n\,\rho_*\|Y\|_2\le C_n\rho_* .
\]
Interior estimates and uniqueness identify the limits successively
in the two equations. The columns are therefore continuous.
Compact projection as in Section~\ref{G:charts} gives measurability
of $\mathcal E$ and, by separation of distinct pairs, of $B_{\ge s}(I_n)$.

Take $D=[-\delta,\delta]^2$ with $\delta=e^{-P_5(n)}$ and
$\delta L_h^2\to0$. For $r_t=d(T_t)_*\nu_\kappa/d\nu_\kappa$,
Lemma~\ref{G:flow} and \eqref{A:RN} give
\[
 \sup_{t\in D}\|\log r_t\|_\infty\le C\delta L_h^2/\kappa .
\]
Let $f^\omega$ be the map reconstructed from the welding $\omega$.
For fixed $\kappa$ and large $n$, at each $t\in D$,
\[
 r_t\ge1/2,\qquad f^{T_t\omega}=f_t\quad
 \nu_\kappa\text{-almost surely when }f=f^\omega
\]
by Section~\ref{G:tworows} and equivalence under each flow. Fubini gives
\begin{equation}\label{H:avg}
 \frac{|D|}2\Prob_\kappa(\mathcal E)
 \le\int_D \E_\kappa[r_t\one_{\mathcal E}(f)]\,dt
 =\E_\kappa\int_D\one_{\mathcal E}(f_t)\,dt .
\end{equation}

\paragraph{A chart centered at one occurrence.}
On a fixed orbit, group the triples witnessing $\mathcal E$ by
$x$ intervals and records of precision $\eta=e^{-P_6(n)}$.
Choose one triple $(t_0,x_*,S_*)$ in each nonempty group.
By \eqref{H:jets}, distortion and $a_0\ge cn^{-2}$,
\[
 \Delta_{\rm tr}\le Cn^C\big(L_h|t-t_0|+|x-x_*|\big).
\]
In the chart \eqref{H:scalar} on $S_*$ put
\[
 b(t,x)(\theta)=f_t(e^{x+i\theta})-f_{t_0}(e^{x_*+i\theta}),
 \qquad X(t,x,z)=(F_z,F)(b(t,x),z).
\]
Take $b_*=e^{-P_7(n)}\ge\delta$. On the enlarged box
\[
 |t|_\infty<2\delta,\qquad |x-x_*|<2b_*,\qquad |z|<2b_*,
\]
choose $P_7$ large enough that $e^x<1-c/n$ and
\[
 \|b(t,x)\|_*+|z|\le Cn^C(L_h\delta+b_*)\le R_*^2/2 .
\]
In this chart let $A(t)$ be the two columns at $(x_*,0)$ obtained
by appending each flow to $f_t$. Then
\[
 A(0)=D_tX(0,x_*,0),\qquad A_*=A(t_0),\qquad
 \sigma_{\min}(A_*)\ge e^{-P_4(n)} .
\]
Using the appended flow in \eqref{H:jets} and Lemma~\ref{H:uniform} gives
\begin{align*}
 \|DX\|+\|D^2X\|+\|D_t A\|&\le e^{P(n)},\\
 \|D_tX(t_0,x_*,0)-A_*\|
 &\le\|D_tX(t_0,x_*,0)-A(0)\|+\|A(t_0)-A(0)\|
 \le e^{P(n)}\delta,\\
 \sup\|D_t X-A_*\|&\le e^{P(n)}(b_*+\delta)
 \le\tfrac12 e^{-P_4(n)}\le\tfrac12\sigma_{\min}(A_*) .
\end{align*}
Here we enlarge $P_7$ if necessary. Choose $P_6$, then $P_5$
and the $x$ mesh $\Delta x\le b_*$, independently of $\epsilon$, with
\[
 C\sqrt{n\eta}\le\tfrac12\min(R_*,b_*),\qquad
 Cn^C(2\sqrt2 L_h\delta+\Delta x)\le\eta .
\]
We may take $\Delta x\ge e^{-P(n)}$. By Lemma~\ref{H:records},
\begin{align*}
 \#\{\text{groups}\}
 &\le (1+|\log I_n|/\Delta x)
       \exp\!\big(Cn[\log(en)+\log^3(e/\eta)]\big)\le e^{P(n)},\\
 \|w\|_{C_b^3}&\le C\eta,\qquad \|w\|_{H^3}\le C\sqrt{n\eta}.
\end{align*}

\paragraph{Area of the projection.}
For a represented degenerate pair $(x,S')$ put $\phi_*=\phi_{S_*}$
and $Q_*=Q_{S_*}$. At $z=\langle w,\phi_*\rangle$,
\[
 |z|\le\|w\|_{H^3}<\min(R_*,b_*),\qquad M(b,w)=0 .
\]
Uniqueness in \eqref{H:scalar} gives $F=0$. Differentiation in $z$ gives
\[
 B w_z=-F_z\phi_*,\qquad B=D_wM .
\]
Let $v$ be an $L^2$ unit generator of $\ker B$.
Project $Q_*v=(Q_*-B)v$ onto $\phi_*^\perp$.
Lemmas~\ref{H:spec} and~\ref{H:map} give
\[
 \|v-\langle v,\phi_*\rangle\phi_*\|_2
 \le e^{Cn}\|(Q_*-B)v\|_2
 \le C e^{Cn}\eta\|v\|_{H^3}.
\]
By Lemma~\ref{H:pairings}, $v$ is a normalized multiple of
$T^{-1}\phi_{S'}$, hence $\|v\|_{H^3}\le C$ by elliptic regularity.
Take $P_6$ large enough to make the error $<1/2$, giving
$|\langle v,\phi_*\rangle|\ge1/2$. Then
\[
 0=\langle Bv,w_z\rangle=-F_z\langle v,\phi_*\rangle
 \quad\Longrightarrow\quad
 F_z=0,\quad w_z=\frac{v}{\langle v,\phi_*\rangle}.
\]
Thus $Tw_z=\alpha\phi_{S'}$ with $|\alpha|\le C$. Differentiating
once more and pairing with $w_z$ gives, by Lemma~\ref{H:pairings},
\[
 |F_{zz}|=|\langle w_z,D_w^2 M[w_z,w_z]\rangle|
          =|\alpha|^3|\mathcal C(S')|\le C\epsilon .
\]

For fixed $(x,z)$ integrate the derivative along a segment in
the doubled square. With the same matrix $A_*$ throughout,
\[
 |X(t,x,z)-X(t',x,z)|
 \ge\big(\sigma_{\min}(A_*)-\sup\|D_tX-A_*\|\big)|t-t'|
 \ge \tfrac12 e^{-P_4(n)}|t-t'|.
\]
By the implicit function theorem the zeros in this box form a graph
$t=\tau(x,z)$ on an open set $U$. On this graph $F_z=F=0$ and
\begin{equation}\label{G:projectionjac}
 D\tau=-(D_tX)^{-1}
       \begin{pmatrix} F_{zx}&F_{zz}\\ F_x&0\end{pmatrix},
 \qquad |\det D\tau|=\frac{|F_xF_{zz}|}{|\det D_t X|}.
\end{equation}
Let $U_\epsilon$ be the subset where
$|F_{zz}(\tau(x,z),x,z)|\le C\epsilon$. The area formula gives
\[
 |\tau(U_\epsilon)|\le\int_{U_\epsilon}
 \frac{|F_xF_{zz}|}{|\det D_t X|}\,dx\,dz
 \le e^{P(n)}\epsilon |U|\le e^{P(n)}\epsilon .
\]
Every time in the group lies in $\tau(U_\epsilon)$.
Summing on the fixed orbit and using \eqref{H:avg} gives
\[
 \int_D\one_{\mathcal E}(f_t)\,dt\le e^{P(n)}\epsilon,\qquad
 \Prob_\kappa(\mathcal E)\le\frac{2e^{P(n)}}{|D|}\epsilon .
\]
Sum over at most $2L_h^2$ pairs. Since $L_h^2/|D|\le e^{P(n)}$,
\eqref{H:rare} gives
\[
 \Prob_\kappa\{\exists\,r\in I_n,\ S\in\mathcal D_r:
      \lambda_0(S)=0,\ |\mathcal C(S)|\le\epsilon\}
 \le e^{-2n}+e^{P_8(n)}\epsilon .
\]
Choose $a$ last, with $n^a$ dominating $P_3(n)+P_8(n)+2n$.
Taking $\epsilon=e^{-n^a}$ proves \eqref{H:prob}.

\paragraph{Reduction on a fixed complex ball.}\label{H:poly}
Fix $f$ and $0<s\le1$. Partition $\log I_n$ with mesh $cn^{-3/2}$
and group the pairs counted by $B_{\ge s}(I_n)$ by interval
and record at fixed small precision $\eta_0$. By Lemma~\ref{H:records},
\[
 \left\lceil c^{-1}n^{3/2}|\log I_n|\right\rceil\le Cn^{3/2},\qquad
 \#\{\text{classes}\}\le Cn^{3/2}\,\exp(Cn\log(en)).
\]
In each nonempty class choose a reference pair $(x_*,S)$ and put
\[
        u=n^{3/2}(x-x_*),\qquad
        b_u(\theta)=f(e^{x+i\theta})-f(e^{x_*+i\theta}),\qquad
        M_u(w)=M(b_u,w).
\]
Continue the two real components of $b_u$ analytically from
the real $u$ axis. By distortion on scale $d$,
\[
 \|\partial_u b_u\|_*\le C n^{-3/2}d^{-1}\le C n^{-1/2},
 \qquad \|b_u\|_*\le C|u|/\sqrt n
\]
on a fixed complex disk about zero. Within the class, $|u|\le c$ and
\[
 \Delta_{\rm tr}=\|b_u\|_*+
 \frac{e^{x_*}|e^{u n^{-3/2}}-1|}{1-e^{x_*}}
 \le C|u|/\sqrt n\le\eta_0
\]
if $c$ is small enough. Thus \eqref{H:match} gives
\[
       \|w\|_{C_b^3}\le C\eta_0,\quad
       \|w\|_{H^3}\le C\sqrt n,\quad
       |\nabla^j w|\le C\rho\quad(j\le3\text{ on the collar}).
\]

Let $\Pi$ be the orthogonal projection onto $E$ on $S$ and
$\Pi^\perp=1-\Pi$. Put $Q_\perp=Q|_{E^\perp}$. The spectral bound
and elliptic regularity give
\[
 \|y\|_{H^k}\le C_k\|y\|_2\quad(y\in E),\qquad
 \|Q_\perp^{-1}\|_{H^1\cap E^\perp\to H^3\cap E^\perp}\le C .
\]
For two represented solutions $(u,w),(u',w')$, integrate along
the segments in $u$ and $w$. By Lemma~\ref{H:map},
\begin{align*}
 \|\partial_u M_u(w')\|_{H^1}
   &\le C\sqrt n\|\partial_u b_u\|_*\le C ,\\
 \|Q(w-w')\|_{H^1}
   &\le C\eta_0\|w-w'\|_{H^3}+C|u-u'|.
\end{align*}
Inverting on $E^\perp$ and absorbing the first term gives, uniformly in the class,
\begin{equation}\label{H:low}
 \|w-w'\|_{H^3}\le C(\|\Pi(w-w')\|_2+|u-u'|).
\end{equation}

Cover $(u,\Pi w)$ by balls of a small fixed radius. A Euclidean
volume comparison in $\R\times E$ costs at most
$(C\sqrt n)^{m+1}$ balls. In an occupied ball take an actual
solution $(u_i,w_i)$. Write
\[
 w=w_i+y+v,\qquad y\in E,\quad v\in H^3\cap E^\perp .
\]
Set $\beta=|u-u_i|+\|y\|_2$ and
\[
 G_{u,y}(v)=v-Q_\perp^{-1}\Pi^\perp M_u(w_i+y+v).
\]
By Lemma~\ref{H:map} the increment in $y+v$ is uniformly bounded
on a fixed complex ball. Since $M_{u_i}(w_i)=0$ and
$\|\partial_u M_u(w_i)\|_{H^1}\le C$, Cauchy's estimates give
\begin{align*}
 \|G_{u,y}(0)\|_{H^3}&\le C\beta,\\
 \|D_vG_{u,y}(v)\|
 &\le\|Q_\perp^{-1}\Pi^\perp(D_wM_{u_i}(w_i)-Q)\|
             +C(\beta+\|v\|_{H^3})\\
 &\le C(\eta_0+\beta+\|v\|_{H^3}).
\end{align*}
Choose $\eta_0$ and $r_0>0$ small, then $r_1>0$ with
$Cr_1<r_0/2$. For $\beta<r_1$ the map contracts $\|v\|_{H^3}\le r_0$
with constant at most $1/2$. Its fixed point $v(u,y)$ and the
reduced map $R$ are analytic and uniformly bounded, with
\[
 R(u,y)=\Pi M_u(w_i+y+v(u,y))\in E,\qquad
 \Pi^\perp M_u(w_i+y+v(u,y))=0 .
\]
For a small fixed covering radius, \eqref{H:low} gives
$\beta<r_1/8$ and $\|\Pi^\perp(w-w_i)\|_{H^3}<r_0$.
Thus $v=\Pi^\perp(w-w_i)$ by uniqueness, and $(u,y)$ determines the graph.

\paragraph{The derivative at a turn.}
At a represented turn put $B=D_w M_u$ and $W=\id+D_yv:E\to H^3$.
Then $\Pi W=1$ and, with $W^*$ the $L^2$ adjoint,
\[
     \Pi^\perp BW=0,\qquad D_y R=W^* B W .
\]
By \eqref{H:tr} this matrix is symmetric and nonnegative.
Invertibility of $\Pi^\perp B$ on $E^\perp$ gives
\[
 Bv=0\quad\Longrightarrow\quad
 v-W\Pi v\in E^\perp\cap\ker(\Pi^\perp B)=\{0\},\qquad
 \ker B=W\ker D_yR .
\]
The map $T$ carries $\ker B$ onto the Jacobi line on $S'$.
For a unit generator $\zeta$ of $\ker D_yR$,
\[
 TW\zeta=\alpha\phi_{S'},\qquad c\le|\alpha|\le C
\]
by $\Pi W=1$ and the bounds on $W,T,T^{-1}$. For $m>1$,
Lemma~\ref{H:spec} on the codimension one subspace
$\langle TW y,\phi_{S'}\rangle=0$ gives
\[
 \langle D_yR\,y,y\rangle=Q_{S'}[TW y]\ge
 e^{-Cn}\|TW y\|_{H^1}^2\ge c e^{-Cn}\|y\|_2^2 .
\]
Thus all nonzero eigenvalues are at least $e^{-C'n}$ by min--max.

Differentiate $M_u(w_i+y+v)=R$ and pair with $W\zeta$.
Since $BW\zeta=0$, $\Pi W\zeta=\zeta$ and
$\partial_u b_u=n^{-3/2}V_0$ at the target, Lemma~\ref{H:pairings} gives
\begin{align*}
 \langle\zeta,R_u\rangle
 &=\langle W\zeta,D_bM[\partial_u b_u]+B\partial_u v\rangle
   =-\alpha n^{-3/2}q_{S'}(V_0),\\
 \langle\zeta,D_y^2R[\zeta,\zeta]\rangle
 &=\langle W\zeta,D_w^2M[W\zeta,W\zeta]+BD_y^2v[\zeta,\zeta]\rangle
   =\alpha^3\mathcal C(S').
\end{align*}
For each turn counted by $B_{\ge s}$, \eqref{H:rad} now gives
\begin{align}
 |\langle\zeta,R_u\rangle|&\ge e^{-P(n)},\label{H:unf}\\
 |\langle\zeta,D_y^2R[\zeta,\zeta]\rangle|&\ge c s .\label{H:cub}
\end{align}

\paragraph{Counting isolated zeros.}
Write $Z=(u,y)\in\R\times E$, $k=m+1$, and $A=D_yR$.
On $\beta<3r_1/4$ Cauchy's estimate gives $\|R\|+\|A\|\le C_0$,
with $C_0\ge1$ independent of $m$. Set
\[
 \Phi(Z)=C_0^{-m}\big(R(Z),\det A(Z)\big),\qquad
 |\det A|\le\|A\|^m,\qquad \|\Phi\|\le2 .
\]
At each counted turn $p$,
\[
 R(p)=0,\qquad \ker A(p)=\R\zeta,\qquad \Phi(p)=0 .
\]
Let $\Delta$ be the product of the nonzero
eigenvalues of $A(p)$, with empty product $1$. Since $m\le Cn$,
\[
 \Delta\ge e^{-Cn^2},\qquad
 \operatorname{adj}A(p)=\Delta\,\zeta\zeta^t,\qquad
 D_y(\det A)[\zeta]=\Delta\langle\zeta,D_y^2R[\zeta,\zeta]\rangle .
\]
In an orthonormal eigenbasis starting with $\zeta$, expand
\[
 D\Phi(p)=C_0^{-m}
 \begin{pmatrix}
 R_u & A\\
 \partial_u\det A & D_y\det A
 \end{pmatrix}_{\!p}
\]
along the column of $\zeta$ and then the first row of the minor.
By \eqref{H:unf} and \eqref{H:cub},
\[
 |\det D\Phi(p)|=C_0^{-mk}\Delta^2
 |\langle\zeta,R_u\rangle|\,
 |\langle\zeta,D_y^2R[\zeta,\zeta]\rangle|\ge s e^{-P(n)} .
\]
On $\beta<r_1/4$, Cauchy's estimates in unit directions give
$\|D\Phi\|+\|D^2\Phi\|\le C$. Hence
\[
 \|D\Phi(p)^{-1}\|\le
 \frac{\|D\Phi(p)\|^{k-1}}{|\det D\Phi(p)|}
 \le K_s,\qquad K_s=e^{P(n)}s^{-1}\ge2 .
\]
Distinct counted zeros $p,p'$ satisfy
\[
 K_s^{-1}\|p-p'\|\le\|D\Phi(p)(p'-p)\|\le C\|p-p'\|^2 .
\]
Let $\Phi_D$ be the Taylor polynomial of $\Phi$ at $(u_i,0)$
of degree $D=\lceil C\log K_s\rceil\ge2$.
Cauchy's estimate along complex lines, then in unit directions, gives
\[
 \sup_{\beta<r_1/3}\|\Phi-\Phi_D\|\le2\sum_{j>D}2^{-j},\qquad
 \|\Phi-\Phi_D\|_{C^1(\beta<r_1/4)}\le C'2^{-D}\le c_1K_s^{-2}.
\]

By separation choose $c_2>0$ so the balls $\|Z-p\|\le c_2/K_s$
are disjoint and lie in $\beta<r_1/4$.
Take $c_1<c_2/2$, increasing $D$ if needed.
On each ball put $G(Z)=Z-[D\Phi(p)]^{-1}\Phi_D(Z)$. Then
\[
 \|G(p)-p\|\le c_1/K_s,\qquad
 \|DG(Z)\|\le K_s(Cc_2/K_s+c_1/K_s^2)<1/2 .
\]
For $c_2$ sufficiently small,
\[
 \|G(Z)-p\|\le(c_1+c_2/2)/K_s<c_2/K_s,
\]
so $G$ has a real fixed point $p_D$ in each ball. Since
$D\Phi_D(p_D)=D\Phi(p)(\id-DG(p_D))$, these zeros are nonsingular.

Write $\Phi_D=(p_j)_{j=1}^k$. For small $\delta\ne0$, any fixed finite
list of nonsingular zeros persists under $p_j\mapsto p_j+\delta Z_j^{D+1}$.
In the quotient by the perturbed equations,
\[
 Z_j^{D+1}\equiv-\delta^{-1}p_j(Z),\qquad \deg p_j\le D .
\]
Each reduction lowers total degree, so
$\{Z^\alpha:0\le\alpha_j\le D\}$ spans the quotient.
For the distinct perturbed roots $x_1,\ldots,x_l$, the polynomials
\[
 L_i(Z)=\prod_{j\ne i}
       \frac{\langle Z-x_j,x_i-x_j\rangle}{\|x_i-x_j\|^2}
 \quad\text{satisfy}\quad L_i(x_j)=\delta_{ij}.
\]
Evaluation is onto $\R^l$, hence $l\le(D+1)^k$ for every finite list.
Multiplying the counts gives
\begin{align*}
 B_{\ge s}(I_n)
 &\le Cn^{3/2}e^{Cn\log(en)}
             (C\sqrt n)^{m+1}(D+1)^{m+1},\\
 \log(1+B_{\ge s}(I_n))
 &\le Cn\log(en)+Cn\log\big(2+P(n)+\log(e/s)\big).
\end{align*}
Here we take the maximal $m\le Cn$ and use
$D\le C(P(n)+\log(e/s))$. At $s=s_n$,
\[
 \log\big(2+P(n)+\log(e/s_n)\big)
 =\log\big(3+P(n)+n^a\big)\le C\log(en),
\]
proving \eqref{H:count}.
\qed

\subsection{Proof of Theorem~\ref{H:main}}\proofdestination{H:main}

\noindent Since $\sum_{j\ge1}e^{-2^j}<\infty$, Borel--Cantelli
and \eqref{H:prob}--\eqref{H:count} give, almost surely for all large
dyadic $n$,
\[
 B(I_n)=B_{\ge s_n}(I_n),\qquad
 \log(1+B(I_n))\le Cn\log(en).
\]
Take $n=2^{\lfloor t/\log 2\rfloor}$. For large $t$,
\[
 r_{\rm in}<1-e^{-t}\le1-1/(2n),\qquad B((0,r_{\rm in}])=0 .
\]
By \eqref{H:balance}, including at the turning radii,
\[
 \log n_\kappa(t)\le\log(1+B_\kappa(t))
 \le\log(1+B(I_n))\le Cn\log(en)\le C'(1+t)e^t .
\]

Put $c_\kappa=c_0e^{-L/\kappa}$. By continuity from above and
\eqref{A:growth},
\[
 \Prob_\kappa\!\left\{\log n_\kappa(t)<\frac{c_\kappa e^t}{1+t}
                \ \text{for arbitrarily large }t\right\}
 \le\lim_{u\to\infty} C_0\exp\!\left(-c_2\kappa e^{u-L/\kappa}\right)=0 .
\]
This proves \eqref{H:upper}. Taking another logarithm gives
\[
 t-\log(1+t)+\log c_\kappa
 \le \log\log n_\kappa(t)
 \le \log\log(1+B_\kappa(t))
 \le t+\log(1+t)+\log C.
\]
Division by $t$ gives \eqref{H:both}.
\qed

\appendix

\section{Analytic estimates for the response calculus}\label{A:app-analytical}

\subsection{Proof of Lemma~\ref{A:modes}}\proofdestination{A:modes}
\noindent Smooth right composition preserves removable weldings
\cite[Lemma~3.1]{RC}. Use their normalized pairs for differentiation
and the representatives of \cite[Appendix B.2.2]{RC} in expectations.

Extend $D_v,\rho_v$ complex linearly in $v$. Put
$e_n(x)=e^{inx}$, $\partial_n=D_{e_n}$ and $\rho_n=\rho_{e_n}$.
For $F$ in the algebra $\mathcal A_{\rm fl}$ of \cite[(4.13)--(4.14)]{RC},
the response identities \cite[(4.17), (5.27)--(5.29)]{RC} give
\[
 \E\partial_{\pm n}F=\E(F\rho_{\pm n}),\qquad
 \rho_n=i\overline{t_n},\quad \rho_{-n}=-it_n,\qquad n\ge2 .
\]
Take $F$ in the complex span of graph cylinders and extend
$J_{p,q}$ linearly in $p$. By \cite[Lemma~3.2]{RC},
\[
 \partial_n J_{p,q}=-J_{(p e_n)',q},\qquad
 \partial_n\partial_m J_{p,q}=J_{(e_n(p e_m)')',q}.
\]
Antisymmetrization and the chain rule give
\[
 [\partial_n,\partial_m]F=i(n-m)\partial_{n+m}F .
\]
The new coordinates are bounded, so a smooth cutoff keeps
$\partial_m F$ in the same span. For $a_j=[z^{j+1}]f$,
\cite[Lemma~4.1, (4.4)]{RC} gives
\[
 t_n\in\C[a_1,\ldots,a_n]\quad\Longrightarrow\quad
 F\rho_{\pm n}\in\mathcal A_{\rm fl}\qquad(n\ge2).
\]
For $|n|,|m|\ge2$ two integrations by parts give
\[
 \begin{aligned}
 \E\partial_n\partial_mF
   &=\E[(\partial_mF)\rho_n]=\E[F(\rho_m\rho_n-\partial_m\rho_n)],\\
 i(n-m)\E\partial_{n+m}F&=\E[F(\partial_n\rho_m-\partial_m\rho_n)] .
 \end{aligned}
\]
For $n\ge2$, substitute $\partial_n f=iz^{n+1}f'$
from \cite[(A.38)]{RC} into $A_f$. Coefficientwise,
\[
 \begin{aligned}
 \partial_n A_f&=i\{z^{n+1}A_f'+2(n+1)z^n A_f
                 +a_\kappa(n^3-n)z^{n-2}\},\\
 \partial_3t_2&=0,\qquad \partial_2t_3=5it_1,\qquad
 \partial_2t_2=i(4+6a_\kappa).
 \end{aligned}
\]
Take $(n,m)=(3,-2),(2,-2)$ and use
$\partial_{-n}\overline G=\overline{\partial_n G}$. Then
\[
 \begin{aligned}
 5i\E\partial_1F
 &=\E[F(-i\partial_3 t_2-i\overline{\partial_2t_3})]
 =-5\E[F\overline{t_1}],\\
 4i\E\partial_0F
 &=\E[F(-i\partial_2 t_2-i\overline{\partial_2t_2})]=0 .
 \end{aligned}
\]
Applying the first identity to $\overline F$ and conjugating, we obtain
\[
 \E\partial_jF=\E(F\rho_j)\quad(j=0,\pm1),\qquad
 \rho_0=0,\quad \rho_1=i\overline{t_1},\quad\rho_{-1}=-it_1 .
\]
On $|z|=1-1/(n+1)$ the Schwarzian bound and the quarter theorem
on $B(z,(1-|z|)/2)$ give, by Cauchy's formula,
\[
 |A_f(z)|+|t_n|\le Ca_\kappa(n+1)^2,\qquad
 \sum_{n\ge1}|v_n|\|t_n\|_\infty<\infty .
\]
Taking the Fourier partial sums of smooth $v$ gives \eqref{A:ibp}
by $C^1$ convergence of the fields and uniform convergence of the scores.

By \cite[(3.14)--(3.16)]{RC} and boundedness of the three new coordinates,
$\Dh F\in L^2(\nu_\kappa;\widehat H)$. For cylinders $F,G$ and
trigonometric polynomials $v$,
\[
 \E\langle\Dh F,Gv\rangle_{\widehat H}=\E[F(G\rho_v-D_vG)] .
\]
The span of $Gv$ is dense by \cite[Lemma~3.3]{RC}, proving closability.

For the isotopy in Lemma~\ref{A:modes} put
$\mu_s=(T_s)_*\nu_\kappa$ and $\sigma_s=\rho_{w_s}\circ T_s^{-1}$.
For a graph cylinder $F$, \eqref{A:velocities} and \eqref{A:ibp} give
\[
 \partial_s\mu_s(F)=\E D_{w_s}(F\circ T_s)=\mu_s(F\sigma_s).
\]
The coefficient bound above gives
$M=\sup_{s,h}|\sigma_s(h)|<\infty$, with $\sigma_s(h)$ jointly measurable.
Since graph cylinders generate the evaluation $\sigma$-field
\cite[(3.18)]{RC}, the monotone class theorem gives
\[
 \mu_s(F)-\nu_\kappa(F)=\int_0^s\mu_q(F\sigma_q)\,dq
\]
for every bounded measurable $F$. The exponential in \eqref{A:RN}
satisfies $\partial_s r_s=r_s\sigma_s$ almost everywhere.
For $\Delta_s=\mu_s-r_s\nu_\kappa$, subtraction and iteration give
\[
 \Delta_s(F)=\int_0^s\Delta_q(F\sigma_q)\,dq,\qquad
 |\Delta_s(F)|\le(1+e^M)\|F\|_\infty\frac{(Ms)^k}{k!}
       \xrightarrow[k\to\infty]{}0 .
\]
Hence \eqref{A:RN} holds and $\mu_s$ is equivalent to $\nu_\kappa$.
\qed

\subsection{Proof of Lemma~\ref{A:schw}}\proofdestination{A:schw}
\noindent Put $u=f\circ\alpha$. Integrating \eqref{D:pointtail} for
$\alpha\circ\beta_w$ gives, for some $c_1>0$,
\[
 \sup_{\alpha,w}\E_\kappa
     \exp\big(c_1 X_{u}(w)^2/\kappa\big)\le C .
\]
For $|z|\le r$ fix the factor $(1-|z|^2)^4$ in the subharmonic
function of $w$
\[
 w\longmapsto\exp\big(c(1-|z|^2)^4|\Sf u(w)|^2/\kappa\big).
\]
On $B(z,(1-|z|)/2)$ we have $1-|w|^2\asymp 1-|z|^2$.
With $R=(1+r)/2$, the submean inequality for sufficiently
small $c>0$ therefore yields
\[
 \exp\Big(\frac{c}{\kappa}\max_{|z|\le r}X_u(z)^2\Big)
  \le C\int_{|w|<R}\exp\big(c_1 X_u(w)^2/\kappa\big)
                  \frac{dA(w)}{(1-|w|^2)^2}.
\]
The expectation is at most $C R^2/(1-R^2)\le C'/(1-r)$.
Markov's inequality proves \eqref{A:early}.
\qed

\subsection{Proof of Lemma~\ref{A:cross}}\proofdestination{A:cross}
\noindent Let $\Psi_i$ extend $\psi_{i,1}$ in disk coordinates. Set
\[
 \beta_i=\mu_{\Psi_i^{-1}\circ f^{-1}}\one_{f(\D)},\qquad
 \max_i\|\beta_i\|_\infty\le q<1
\]
with $q>0$ fixed. The coefficients have disjoint supports.
The solution $W_i$ for $\beta_i$ fixing $0,1,\infty$ gives the conformal
pair $(W_i\circ f\circ\Psi_i,W_i\circ g_{\rm out})$ with welding $T_i h$.
For $j\ne i$ the interior map on $Q$ is $W_i\circ F_j$ up to scaling,
which leaves \eqref{A:stress} unchanged.

For $|\lambda_i|<1$, $i\ne j$, define $W_\lambda$ with the same
normalization. With $e_i$ the coordinate vectors,
\[
 \mu_{W_\lambda}=\sum_{i\ne j}\lambda_i\beta_i/q,\qquad
 W_0=\id,\qquad W_{qe_i}=W_i .
\]
Put $G_\lambda=W_\lambda\circ F_j$. At every test point $w=x+iy$,
$G_\lambda$ is univalent and omits zero on a ball $B(w,cy)\subset Q$. Thus
\[
 \left|\big(a_\kappa\Sf G_\lambda+(G_\lambda'/G_\lambda)^2\big)
       \db\eta(w)\right|\le Cy/\kappa .
\]
By \cite[Theorem~11]{AB} and Cauchy's formula, the complex integral
$P(\lambda)$ in \eqref{A:stress} is holomorphic with
$\|P\|_\infty\le C/\kappa$. Every bounded holomorphic $P$ on a
finite unit polydisk satisfies
\begin{equation}\label{A:poly}
 \sum_i |P(qe_i)-P(0)|\le \frac q{1-q}\|P\|_\infty.
\end{equation}
Indeed the degree-$n$ term $P_n$ has norm at most $\|P\|_\infty$
by integration over a common phase. For $n\ge1$ average over
independent uniform $n$th roots $\omega_i$ of unity. Writing
$c_\alpha$ for the Taylor coefficients,
\[
 \E_\omega P_n((\omega_i\lambda_i)_i)=\sum_i c_{ne_i}\lambda_i^n,
 \qquad \sum_i|c_{ne_i}|
   =\sup_\lambda\left|\sum_i c_{ne_i}\lambda_i^n\right|
   \le\|P\|_\infty .
\]
Summing with weights $q^n$ gives \eqref{A:poly}.

Write $w_{j,s}$ for the Eulerian field in chart $j$. Since
$T_i$ commutes with $T_{j,s}^{-1}$, equivalence and Fubini give
\[
 \sum_{i\ne j}|\log r_j(T_i h)-\log r_j(h)|
 \le\int_0^1\sum_{i\ne j}
   |(\rho_{w_{j,s}}\circ T_i-\rho_{w_{j,s}})(T_{j,s}^{-1}h)|\,ds
 \le C/\kappa .
\]
For \eqref{A:flow-diff} use only the Schwarzian integral or its
point evaluations, whose bounds are independent of $\kappa$.
For a time-$u$ flow the differentiated equation permits
$q=C|u|$ in \eqref{A:poly} when $0<|u|\ll1$. The Lipschitz bound
then gives the assertion for functions of finitely many evaluations.
\qed

\subsection{Proof of Lemma~\ref{A:increment}}\proofdestination{A:increment}
\noindent For $n\ge1$ put $p_n(t)=-\sqrt n[z^n]\log(1-tu(z))$.
Since $1/g_{\rm out}$ is bounded and univalent, $p_n(1/g_{\rm out})$
has finite exterior Dirichlet integral. On $\T$, modulo constants,
\[
 C_h\big(p_n(1/g_{\rm out})\big)(w)=p_n(1/u(w))
  =\frac{w^{-n}}{\sqrt n}+\sum_{m\ge1} B_{mn}\frac{w^m}{\sqrt m}.
\]
The negative components form the standard basis, so this proves
\eqref{A:graphmatrix}. Since $C_h^*J_{\pm}C_h=J_{\pm}$,
\[
 1-B[h]^*B[h]=\bar a_h^{-*}\bar a_h^{-1}\ge\|a_h\|^{-2}\mathrm{Id}.
\]

For an angular lift $\varphi$ of $h$,
\[
 (b_h)_{mn}=\sqrt{m/n}\int_0^{2\pi}
 e^{-i(mx+n\varphi(x))}\frac{dx}{2\pi}.
\]
For $\varphi'\ge c>0$ and bounded $C^3$ norm, two integrations
by parts give
\[
 |(b_h)_{mn}|\le C\sqrt{m/n}
   \left(\frac n{(m+n)^3}+\frac{n^2}{(m+n)^4}\right)
 \le C\frac{\sqrt{mn}}{(m+n)^3}.
\]
The block $b_{h,N}$ on $N\le m+n<2N$ has rank at most $2N$,
so its trace norm satisfies
\[
 \|b_{h,N}\|_1\le\sqrt{2N}\,\|b_{h,N}\|_{\rm HS}
              \le CN^{-1/2}.
\]
Dyadic summation gives $\|b_{h_j}-b_h\|_1\to0$.
The uniform bounds on $C_{h_j}^{\pm1}$, smooth approximation
and the inverse identity give strong convergence
\[
 C_{h_j}\to C_h,\qquad C_{h_j}^*=J_{\pm}C_{h_j^{-1}}J_{\pm}\to C_h^*,\qquad
 \bar a_{h_j}^{-*}\to\bar a_h^{-*}.
\]
By finite-rank approximation and \eqref{A:graphmatrix},
\[
 \|B[h_j]-B[h]\|_1
 \le \|b_{h_j}-b_h\|_1+
 \|(\bar a_{h_j}^{-*}-\bar a_h^{-*})b_h^*\|_1\longrightarrow0 .
\]

For another smooth circle diffeomorphism $\phi$ put
$B=B[h]=B(P)$, $A=B[\phi]$.
The identity $C_{h\circ\phi^{-1}}=C_\phi^{-1}C_h$ shows that the new
negative coordinate of the graph vector $(Bx,x)$ is $Dx$, where
\[
 D=\bar a_\phi^*-b_\phi^*B=\bar a_\phi^*(1-A^*B).
\]
Since $\|A^*B\|<1$, $D$ is invertible. Put $B'=B[h\circ\phi^{-1}]$
and $X=1-(B')^*B'$. Preservation of $J_{\pm}$ gives
\[
 \begin{aligned}
 1-B^*B&=D^*XD=(D^*D)(D^{-1}XD),\\
 D^*D&=(1-B^*A)(1-A^*A)^{-1}(1-A^*B).
 \end{aligned}
\]
Multiplicativity and similarity invariance give
\begin{align}
 \det(1-B^*B)&=\frac{|\det(1-A^*B)|^2}{\det(1-A^*A)}\,\det X,\notag\\
 \mathcal E(B')&=\mathcal E(B)+\mathcal E(A)
                   +24\log|\det(1-A^*B)|.
 \label{A:polarenergy}
\end{align}

Let $\phi_t$ be a smooth path from the identity with initial velocity
$v(x)=\sum v_k e^{ikx}$. Four integrations by parts in the
differentiated Fourier integral give
\[
 \left|\frac d{dt}(b_{\phi_t})_{mn}\right|
 \le C\frac{\sqrt{mn}}{(m+n)^4},\qquad
 (A_1)_{mn}:=\left.\frac d{dt}(b_{\phi_t})_{mn}\right|_{0}
 =-i\sqrt{mn}\,v_{m+n}.
\]
The bound is summable over $m,n$. Since $b_{\id}=0$, \eqref{A:graphmatrix} gives
\[
 \|t^{-1}B[\phi_t]-A_1\|_1
 \le \|t^{-1}b_{\phi_t}-A_1\|_1
    +\|(\bar a_{\phi_t}^{-*}-1)A_1^*\|_1\longrightarrow0 .
\]
Thus $\mathcal E(B[\phi_t])=O(t^2)$.
When $v$ is transported from a line field $V$ by $L_0^{-1}$, Cauchy--Green
as in \eqref{A:stress} and \eqref{A:grdiag} give
\[
 \ell_V(P)=4\Im\sum_{k\ge2}([z^{k-2}]\Sf u)\,v_{-k}
          =24\Re\operatorname{Tr}(A_1^* B).
\]
Here $\operatorname{Tr}(A_1^* B)=
-(i/6)\sum_{k\ge2}([z^{k-2}]\Sf u)v_{-k}$. Thus \eqref{A:polarenergy} gives
\[
 \left.\partial_t\mathcal E(B[h\circ\phi_t^{-1}])\right|_{t=0}
 =-24\Re\operatorname{Tr}(A_1^*B)=-\ell_V(P).
\]
For $\phi_s=L_0^{-1}\circ\psi_s\circ L_0$, uniqueness of quasicircle
welding and the composition law give
\[
 B(\mathcal A_{\psi_s^{-1}}P)=B[h\circ\phi_s^{-1}],\qquad
 h\circ\phi_{s+t}^{-1}=(h\circ\phi_s^{-1})\circ
                 (\phi_{s+t}\circ\phi_s^{-1})^{-1}.
\]
The velocity before inversion corresponds to $W_s$. Integrating
with $A=B[\phi_1]$ gives
\[
\begin{aligned}
 H_\psi(P)&=\mathcal E(B)-\mathcal E(B[h\circ\phi_1^{-1}])\\
          &=-\mathcal E(A)-24\log|\det(1-A^*B)|.
\end{aligned}
\]
For arbitrary $P$, replace $u$ by $u(r\,\cdot)$, $0<r<1$.
As $r\uparrow1$, $B_r=(r^{m+n}B_{mn})$ and its adjoint converge
strongly to $B$ and $B^*$. For any finite-rank $R$,
\[
 \|A^*(B_r-B)\|_1\le2\|A^*-R\|_1+\|R(B_r-B)\|_1,
 \qquad \|R(B_r-B)\|_1\longrightarrow0 .
\]
Approximate $A^*$ in trace norm and use continuity of $H_\psi$
and of the Fredholm determinant to obtain \eqref{A:polarH}.
\qed

\subsection{Proof of Lemma~\ref{H:orbit}}\proofdestination{H:orbit}
\noindent The orbit closure $K_0$ is compact and invariant under local
paths. Choose a maximizing representative $F$ normalized by
\[
 \Re(\Sf F)(i)=\max_{P_1\in K_0}\Re P_1(i),\qquad
 F(w)=(w-i)^{-1}+O(1).
\]
Extend a real test $V\in C_c^\infty(\R)$ to $\eta$ supported in
$0\le\Im w<1/2$ as in Section~\ref{A:changes}. By univalence,
\[
 F(\supp\eta\cap\U)\text{ is bounded},\qquad
 \int_{\supp\eta\cap\U}|F'|^2\,dA<\infty .
\]
For the flow $\Psi_s$ of $\eta$ take $\mu_{W_s}=F_*\mu_{\Psi_s^{-1}}$
and $W_s(z)=z+O(1/z)$ at infinity.
The linearized Beltrami equation and the Cauchy transform give
\[
 \db\dot W=-F_*\db\eta,\qquad
 \dot W(z)=-\frac1{\pi z}\int_{\U}F'(w)^2\db\eta(w)\,dA(w)+O(z^{-2}).
\]
Since $\Psi_s=\id$ near $i$ and $F'^2/F^4\to1$ there, maximality
for both signs of $s$ gives
\[
 0=\Re\left.\frac d{ds}\right|_0 \Sf(W_s\circ F)(i)
   =\lim_{w\to i}\Re\big(\dot W'''(F(w))F'(w)^2\big)
   =\frac6\pi\Re\int_{\U} F'(w)^2\db\eta(w)\,dA(w).
\]

On a rectangle of height less than $1/2$ above a bounded interval,
take $B'''=(F')^2$. Cauchy's estimate gives $(F')^2=O(y^{-2})$.
Vertical integration gives, locally uniformly along the base,
\[
 B''=O(y^{-1}),\qquad B'=O(1+|\log y|),\qquad
 B(x+iy)=B(x)+O(y(1+|\log y|)).
\]
For $V$ supported in the base, choose $\eta$ supported away from
the other three edges. Stokes' formula and three integrations by
parts give
\[
 2i\int_{y>\delta}(F')^2\db\eta\,dA
 =-\int B(x+i\delta)\partial_x^3\eta(x+i\delta)\,dx
 \longrightarrow-\int B(x)V'''(x)\,dx .
\]
Taking imaginary parts yields $\partial_x^3\Im B=0$ on the base.
Subtract an imaginary quadratic polynomial and reflect $B$.
At a real point $x_0$ where $B^{(3)}\ne0$, a local branch of
$\sqrt{B^{(3)}}$ extends $F'$. Hence $\Sf F$ is bounded near $x_0$.

For $0<\delta<1$ the affine map $m(w)=x_0+\delta w$ is the
time-one map of
\[
 A(w)=(\log\delta)\left(w+\frac{x_0}{\delta-1}\right).
\]
Cut off $A$ at scale $R$ and extend by Section~\ref{A:changes},
using a vertical cutoff at the same scale. For the extended field
$A_R$ and $Q_R=[-R,R]\times[0,R]$,
\[
 A_R|_{Q_R}=A,\qquad \supp A_R\subset Q_{2R},\qquad
 \|D^j A_R\|_\infty\le C_{A,j} R^{1-j}\quad(j\ge0).
\]
For $K\Subset\U$ the time-one maps $\Psi_R$ agree with $m$ near
$m^{-1}(K)$ for large $R$. Thus $\mu_{\Psi_R^{-1}}|_K=0$ eventually.
The uniform dilatation bound gives
\[
 \mu_R=F_*\mu_{\Psi_R^{-1}}\longrightarrow0\quad\text{a.e.},
 \qquad \sup_R\|\mu_R\|_\infty<1 .
\]
For solutions $W_R$ fixing $0,1,\infty$, quasiconformal compactness
and the area bound give on every compact $K\subset\C$
\[
 \sup_R\|\partial W_R\|_{L^2(K)}<\infty,\qquad
 \|\db W_R\|_{L^1(K)}
 \le\|\mu_R\|_{L^2(K)}\|\partial W_R\|_{L^2(K)}
 \longrightarrow0 .
\]
The only possible limit is conformal and fixes $0,1,\infty$.
Thus $W_R\to\id$ uniformly in spherical distance. Taking
Schwarzians on compact subsets, then using regularity at $x_0$,
gives
\[
 \delta^2(\Sf F)(x_0+\delta\,\cdot)\in K_0,\qquad
 \delta^2(\Sf F)(x_0+\delta\,\cdot)\longrightarrow0
 \quad\text{locally uniformly as }\delta\downarrow0 .\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{A:control}}\proofdestination{A:control}
\noindent Put $P_z=\Sf(f\circ\beta_z)$ with $\beta_z$ as in Section~\ref{A:score}.
For $a'<d<A$ and every open neighborhood $\mathcal V_1$ of
$\mathcal K_\D(A)$ one has, uniformly near $|z|=1$,
\[
 \Prob_\kappa\{P_z\notin\mathcal V_1\}\le C e^{-d/\kappa}.
\]
Indeed, for $\zeta=z/|z|$ and $\eps=2(1-|z|)/(1+|z|)$,
\[
 M_{\zeta,\eps}(L_0(w))
 =\zeta\,\frac{|z|-w}{1-|z|w}=\beta_z(-\zeta w).
\]
Apply \eqref{A:uppercost} to the rotation orbit of
$\K_\D\setminus\mathcal V_1$, compact and disjoint from $\mathcal K_\D(A)$.

For $z=e^{i\theta}\tanh s$, $s\ge0$, put $T_sh=h\circ\beta_z$
and $r_z=d(T_s)_*\nu_\kappa/d\nu_\kappa$. The angular velocity
$v(x)=-2\sin(x-\theta)$ and $a_1=[w^2]f$, $|a_1|\le2$, give
\[
 t_1=2a_1,\qquad |\rho_v|=4|\Re(e^{i\theta}a_1)|\le8,\qquad
 e^{-8s}\le r_z\le e^{8s}
\]
by \eqref{A:RN} along $u\mapsto T_{us}$, $0\le u\le1$.
For each fixed $z$ the normalized inner map at $T_sh$ satisfies
almost surely
\[
 f_{T_sh}=\frac{f\circ\beta_z-f(z)}{(1-|z|^2)f'(z)},\qquad
 \Sf f_{T_sh}=P_z .
\]
Fix $z_0$ in the boundary range and set $s_0=\operatorname{arctanh}|z_0|$.
On the remaining compact disk of centers, for every measurable
profile set $\mathcal C$,
\[
 \Prob_\kappa(P_z\in\mathcal C)
 =\E_\kappa[r_z\one_{\{\Sf f\in\mathcal C\}}]
 \le e^{8(s+s_0)}\Prob_\kappa(P_{z_0}\in\mathcal C).
\]

The M\"obius self-embeddings fixing $0$ form a compact family
after adjoining the zero map. By \eqref{A:restriction} choose
a neighborhood $\mathcal V_2$ of $\mathcal K_\D(A)$ with
\[
 q^*\mathcal V_2\subset\mathcal V,\qquad
 q(w)=\frac{cw}{1+bw},\quad |b|+|c|\le1 .
\]
As $d_\D(z,w)\to0$ every limit of
$\beta_z^{-1}\circ\beta_w$ is a rotation. Since
$P_w=(\beta_z^{-1}\circ\beta_w)^*P_z$, we can choose $\mathcal V_1$
and $\delta>0$ so that
\[
 P_z\in\mathcal V_1,\quad d_\D(z,w)\le\delta
 \quad\Longrightarrow\quad P_w\in\mathcal V_2.
\]
Hyperbolic area comparison gives a $\delta$-net $Z_\delta$ of $r_-\overline{\D}$
with $\# Z_\delta\le C_\delta e^{a'/\kappa}$. Thus
\[
 \Prob_\kappa\{\exists\,|w|\le r_-:P_w\notin\mathcal V_2\}
 \le\sum_{z\in Z_\delta}\Prob_\kappa\{P_z\notin\mathcal V_1\}
 \le C' e^{-(d-a')/\kappa}.
\]
For $p\in\mathcal P_-$ put $z=p(0)$ and $q=\beta_z^{-1}\circ p$. Then
\[
 |z|\le r_-,\qquad q(0)=0,\qquad
 \Sf(f\circ p)=q^*P_z\in\mathcal V\quad\text{if }P_z\in\mathcal V_2 .
\]
This proves \eqref{A:control-eq}. Exhaust $(0,r_-]\times\operatorname{Aut}(\D)$
by compact sets and include $r_-\overline{\D}$ for the second family.
On each compact parameter set, projecting the closed failure set
onto the space of normalized maps gives a closed set.
\qed

\section{Compactness and perturbations of minimal disks}\label{A:app-geometric}

\subsection{Proof of Lemma~\ref{A:mult}}\proofdestination{A:mult}
\noindent The solid containing the catenoid axis has the two closed
unit disks as ideal trace. In Figure~\ref{A:fig} the axis projections are
\[
 [-\sqrt{c^2-1},\sqrt{c^2-1}]\times\{y\},\qquad y=0,6 .
\]
Orient the axes to the right, close by the polygonal arcs and radial
segments, and push the loops $\gamma_A,\gamma_B$ slightly inward
near infinity. Both crossings have horizontal overstrand and upward
understrand. Thus
\[
 \big|\operatorname{lk}(\gamma_A,\gamma_B)\big|
       =\tfrac12|1+1|=1 .
\]

Enlarge the $k$ enclosing disks to round disks $R_j$ with disjoint
closures and choose one solid $W_j$ per pair. In the Klein model,
\[
 W_j\subset\operatorname{conv}(\partial_\infty W_j)
        \subset\operatorname{conv}(R_j).
\]
Any half-space separated from the first hull misses the catenoid
by convexity and lies outside $W_j$ near infinity. Hence the solids
are disjoint.

\smallskip\noindent
\emph{A comparison disk.}
Take a smooth closed disk neighborhood $K_j$ of each selected set
inside $R_j$ and its side of $\Gamma$. In the Klein ball put
$C_j=\operatorname{conv} K_j$. Strict convexity and Schoenflies give
\[
 C_j\cap S^2=K_j,\qquad
 C_j^*:=\partial C_j\setminus\operatorname{int}_{S^2}K_j\cong\overline\D .
\]
We have $C_j^*\cap\overline W_j=\varnothing$. Otherwise a supporting plane of
$C_j$ through a finite point of $W_j$ would touch an end disk by
convex combination. Tangency to $S^2$ inside $K_j$ excludes such a point.

In half-space $(w,z)$ put infinity off $\Gamma$ and all $R_j$.
Replacing the bounded-side $K_j$ by caps gives a disk $D$ with
\[
 \operatorname{dist}_{\rm Euc}\Big(D,\bigcup_j\overline W_j\Big)>0 .
\]
For a parametrization $Y:\overline\D\to D$, upward unit vector
$e_z$ and small $\delta>0$,
\[
 Y_\delta(w)=Y(w)+\delta(2-|w|^2)e_z,\qquad
 Y_\delta(\T)=\Gamma_\delta^{\,v}=\Gamma\times\{\delta\},\qquad
 Y_\delta(\D)\subset\{z>\delta\}.
\]
This gives a null homotopy avoiding the solids.

\smallskip\noindent
\emph{Finite Plateau problems.}
Choose a large closed half-ball $B^+$ whose hemisphere lies beyond
the solids and comparison disks. At common regular heights $\delta\downarrow0$,
let $\Omega_\delta$ be the component containing $Y_\delta(\overline\D)$ of
\[
 (B^+\cap\{z\ge\delta\})\setminus\bigcup_j\operatorname{int}W_j .
\]
On $z=\delta$ the outward normal $-z\partial_z$ has tangential
divergence $2$. The other faces are minimal and transverse edges
have interior angle below $\pi$.

For \cite[Sec.~1, conditions (1)--(2)]{MY}, triangulate along the edges.
For each closed triangle $T$ the complete supporting surface $X$
and its excluded side $U_X$ are given by
\[
 (X,U_X)=(\{z=\delta\},\{z<\delta\}),\quad
 (\partial_{\HH^3} B^+,\HH^3\setminus B^+),\quad
 \text{or}\quad (\partial W_j,\operatorname{int}W_j).
\]
Take a normal tube into $U_X$ of radius $\rho:X\to(0,1]$.
Choose $0\le\eta_i\in C_c^\infty(X\setminus T)$ and $a_i>0$ with
\[
 X\setminus T=\bigcup_{i\ge1}\{\eta_i>0\},\qquad
 \|a_i\eta_i\|_{C^i}\le2^{-i},\qquad
 a_i\eta_i\le2^{-i-1}\rho .
\]
Then $\eta=\sum_i a_i\eta_i$ is smooth, $\eta^{-1}(0)=T$ and $\eta<\rho$.
Bounded displacement from $X$ makes the normal graph proper.
It meets $\Omega_\delta$ exactly in $T$ since $U_X\cap\Omega_\delta=\varnothing$.

The null homotopy and \cite[Theorems 1--2]{MY} give an embedded
least-area disk as in \cite[proofs of Lemmas 3.2 and 5.6]{HLS},
\[
 \partial D_\delta=\Gamma_\delta^{\,v},\qquad
 \operatorname{int}D_\delta\subset\operatorname{int}\Omega_\delta .
\]
The strictly mean-convex face at $\Gamma_\delta^{\,v}$ excludes a
boundary disk. Interior variations give two-sided stability.

\smallskip\noindent
\emph{A single end.}
For $(w,z)\in D_\delta$ the hemisphere centered at $w$ gives
\[
 d=\operatorname{dist}_{\rm Euc}(w,\Gamma)\le z
\]
by convexity. At small $z$, a tangent disk on the side of $w$
with uniform radius $a_0$ gives
\[
 (a_0-d)^2+z^2\ge a_0^2
 \quad\Longrightarrow\quad d\le \frac{z^2}{2a_0-d}\le\frac{z^2}{a_0},
\]
uniformly in $\delta$.

Let $\pi_\Gamma$ be nearest-point projection. For $z_0$ small,
$(w,z)\mapsto(\pi_\Gamma(w),z)$ is locally diffeomorphic on the
band $\sqrt\delta\le z\le z_0$. Indeed there
\[
 d_{D_\delta}((w,z),\partial D_\delta)\ge\log(z/\delta)
 \ge\tfrac12\log(1/\delta).
\]
At a sequence of failures with $z\to0$, dilate by $1/z$ about
$\pi_\Gamma(w)$. Stability \cite[Theorem 2.3]{HLS} bounds curvature
on fixed balls. For the rescaled disk $\widetilde D_\delta$ and
vertical plane $P$ over the rescaled tangent to $\Gamma$, the
$O(z^2)$ estimate gives
\[
 \sup_{q\in\widetilde D_\delta\cap B_R((0,1))}
       d(q,P)=O_R(z).
\]
Uniform local graphs therefore converge in $C^1$ to this plane,
giving bounded Euclidean slopes.

If the disk missed $z_0$, $\pi_\Gamma$ would contract $\Gamma$
in itself. The proper local diffeomorphism of the closed band,
transverse at its boundary, is a finite cover. Ordering fibers by
signed normal distance splits it into graphs. On a minimal surface
\begin{equation}\label{A:buse}
 \Delta_{D_\delta}(-\log z)=2-|\nabla_{D_\delta}\log z|^2\ge1 .
\end{equation}
Thus $z$ has no interior minimum. Each regular low level circle
bounds a subdisk strictly above the level in its interior, excluding
nesting. Let $D'_\delta$ be the closure of any component above
$\sqrt\delta$. Since every graph reaches the lower level,
\[
 D'_\delta\cong\overline\D,\qquad
 \partial D'_\delta=D'_\delta\cap\{z=\sqrt\delta\}\cong\T,\qquad
 \#\pi_0(D'_\delta\cap\{z\le z_0\})=1 .
\]

\smallskip\noindent
\emph{Passage to infinity.}
For fixed $0<d_0<z_0$ and small $\delta$, the truncation
$M_\delta=D'_\delta\cap\{z\ge d_0\}$ is a disk. By \eqref{A:buse}
and the graph bound,
\[
 \Area(M_\delta)\le\int_{M_\delta}\Delta(-\log z)\,dA
 \le\operatorname{length}(\partial M_\delta)\le C/d_0 .
\]
On $\{z>1/n\}$ with $\sqrt\delta<1/n$, the area bound, genus zero
and \cite[Theorem 2.1]{Wh} give compactness. Curvature excludes
singularities. Diagonal extraction yields
\[
 D'_\delta\longrightarrow S
 \quad\text{smoothly on compact sets, initially with multiplicity}.
\]
The collar has one graph of multiplicity one. A component missing
it would be compact and boundaryless in the large hemisphere above
$z_0$, violating \eqref{A:buse}. Thus $S$ is connected with multiplicity one.

By smooth convergence transverse to $z=d_0$ and the collar bound,
\[
 S\cap\{z\ge d_0\}\ \text{is a disk},\qquad
 \overline S\cong\overline\D,\qquad \partial_\infty S=\Gamma .
\]
Stability passes to $S$. The maximum principle excludes contact
with the selected catenoids since their ideal traces differ.

\smallskip\noindent
\emph{Distinct choices.}
A common disk would miss both solids of one pair. The transformed
loops $\gamma_1,\gamma_2$ still miss the disk after a sufficiently
small push, since the closing arcs lie compactly in opposite ideal sides.

At low height a short normal segment across $\Gamma$ crosses the
collar once. Its ends therefore lie in opposite components $U,V$
and join the respective closing arcs along paths near infinity. Thus
\[
 \gamma_1\subset U,\qquad \gamma_2\subset V,\qquad
 |\operatorname{lk}(\gamma_1,\gamma_2)|=1 .
\]
Thicken the sides with overlap retracting to the disk. Mayer--Vietoris gives
\[
 H_1(U)\oplus H_1(V)\simeq H_1(\HH^3)=0,\qquad
 \gamma_1=\partial C,\quad C\subset U .
\]
Thus $C$ misses $\gamma_2$, contradicting the nonzero linking number.
\qed

\subsection{Proof of Lemma~\ref{A:collar}}\proofdestination{A:collar}
\noindent In common upper half-space coordinates the $C^2$ convergence
gives uniform tangent disk radii and a large hemisphere containing
all $S_j$ by the convex hull principle. As in Lemma~\ref{A:mult},
\[
 \operatorname{dist}(w,\Gamma_j)\le Cz^2
 \quad ((w,z)\in S_j,\ 0<z\le z_0),\qquad
 \sup_{S_j}|A_{S_j}|\le C
\]
by tangent disks and stability. Rescaling makes collar projection
locally invertible and proper over compact subannuli. Ordering the
heights gives one graph per end since the part above $z_0$ is compact.
There is only one end. For $0<d_0<z_0$ the truncation is a disk and
\eqref{A:buse} gives
\[
 \Area(S_j\cap\{z\ge d_0\})
 \le \operatorname{length}(S_j\cap\{z=d_0\})\le C/d_0 .
\]
Compactness as above gives a stable disk limit $S$ spanning $\Gamma$
with multiplicity one. In the closed ball the collars have distance
at most $C d_0$ from their traces. Thus
\[
 \limsup_j d_H(\overline S_j,\overline S)
 \le C d_0+\limsup_j d_H(\Gamma_j,\Gamma)=C d_0
 \quad(0<d_0<z_0).\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{A:allcenters}}\proofdestination{A:allcenters}
\noindent First, if $u$ extends to a $K$-quasiconformal sphere homeomorphism,
there are $a_K\ge1$, $b_K\ge0$ for which
\[
 a_K^{-1}d_{\D}(x,y)-b_K\le d(p_u(x),p_u(y))
 \le a_Kd_{\D}(x,y)+b_K .
\]
Move $x$ to zero and normalize three ideal values. Quasiconformal
compactness controls interior two-jets in sphere charts, hence the
distance for $d_\D(x,y)\le1$. Subdivide for the upper bound.

For the lower bound rotate the second argument to $r\in(0,1)$
before normalizing. For $\beta_r(w)=(w+r)/(1+rw)$ the uniform
H\"older estimate gives, with $\alpha=\alpha(K)>0$,
\[
 \operatorname{diam}_{\rm sph}u(\beta_r\{1,i,-i\})\le C(1-r)^\alpha .
\]
Normalizing this triple instead gives a uniform bound on the
distance from its incenter to $p_u(r)$ by compactness at zero.
A triple of diameter $\delta$ lies in a cap of radius $C\delta$,
whose hull has distance at least $\log(1/\delta)-C$ from the origin.
Since $p_u(0)$ stays bounded,
\[
 d(p_u(0),p_u(r))\ge\alpha\log(1/(1-r))-C
 \ge\alpha d_\D(0,r)-C'.
\]
The shrinking caps also identify the ideal trace with $u|_\T$.

By Proposition~\ref{A:energy}, \cite[Proposition 2.9]{RW} and reflection,
maps realizing the limiting Schwarzians have a common quasiconformal
extension bound. With constants
independent of $R$, for $j\ge j(R)$ and $d_\D(x,y)\le R$,
\[
 c\,d_\D(x,y)-C\le d(p_{u_j}(x),p_{u_j}(y))
                     \le C\,d_\D(x,y)+C .
\]
Otherwise recenter a violating pair at $x=0$ and normalize three
interior values. Compactness of profiles gives local spherical
convergence along a subsequence. Convergence of the two-jets on
$\overline B_{h_\D}(0,R)$ transfers the bounds with one unit of slack.

Let $x_k$ be the images under $p_{u_j}$ of points spaced $L$ apart
on a geodesic. Put $(x|y)_z=(d(x,z)+d(y,z)-d(x,y))/2$.
On segments of length $2L$ the Morse lemma \cite[III.H.1.7]{BH} gives
\[
 (x_{k-1}|x_{k+1})_{x_k}\le D
\]
with $D$ independent of $L$. For the hyperbolic Gromov product constant
$\delta$, choose $L$ so that $cL-C>2(D+\delta)+1$.
Inductively, for $k\ge2$,
\[
\begin{aligned}
 (x_0|x_{k-1})_{x_k}
 &=d(x_{k-1},x_k)-(x_0|x_k)_{x_{k-1}}>D+\delta,\\
 \min\{(x_0|x_{k-1})_{x_k},(x_0|x_{k+1})_{x_k}\}
 &\le (x_{k-1}|x_{k+1})_{x_k}+\delta\le D+\delta .
\end{aligned}
\]
Thus $(x_0|x_{k+1})_{x_k}\le D+\delta$ and
\[
 d(x_0,x_{k+1})\ge d(x_0,x_k)+d(x_k,x_{k+1})-2(D+\delta)
                 \ge d(x_0,x_k)+1.
\]
With $L$ fixed and $j\ge j(2L)$, split the geodesic from $x$ to
$y$ into $k$ full intervals and a remainder of length at most $L$. Then
\[
 k=\lfloor d_\D(x,y)/L\rfloor,\qquad
 k-C_L\le d(p_{u_j}(x),p_{u_j}(y))\le C_L(k+1).
\]
The finitely many remaining maps extend quasiconformally by analyticity.

For cyclic $(a,b,c,d)$ on $\T$ move the image under $p_{u_j}$ of
the intersection of the geodesic diagonals to the origin. The
two-jet formula gives $p_{u_j}|_\T=u_j|_\T$. Denote the normalized
images by $a',b',c',d'$ and chordal distance by $[\,\cdot,\cdot\,]$.
Both target diagonals meet a fixed ball by the Morse lemma. Hence
\[
 \min\{[a',c'],[b',d']\}\ge c_0>0,\qquad
 \frac{[a',b'][c',d']+[a',d'][b',c']}{[a',c'][b',d']}\le C .
\]
The ratio is M\"obius invariant. Sending $d'$ to infinity gives
the three-point bound of \cite[Theorem~1]{Ah}, hence uniform quasicircles.

For a noncollapsed limit $\Lambda=\lim_k M_k u_{j_k}(\T)$, use
$\alpha_k\in\operatorname{Aut}(\D)$ to fix the preimages of a uniformly
separated cyclic triple. By reflection and compactness, along a subsequence
\[
 u_k^*:=M_k\circ u_{j_k}\circ\alpha_k\longrightarrow u
 \quad\text{uniformly on }\overline\D,\qquad u(\T)=\Lambda .
\]
By M\"obius invariance and the hypothesis,
\[
 \Sf(u_{j_k}\circ\alpha_k)=\Sf u_k^*\longrightarrow\Sf u
 \quad\text{locally uniformly},\qquad
 I^L(\Lambda)=I(\Sf u)\le A_0 .\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{A:end}}\proofdestination{A:end}
\noindent\emph{The reference end.}
Let $u$ map $\D$ conformally onto one side and put $h=h_\D$.
Write $B$ for its Grunsky matrix and put
\[
 a(z)=(1-|z|^2)(\sqrt n\,z^{n-1})_{n\ge1},\qquad
 \|a(z)\|_2^2=(1-|z|^2)^2\sum_{n\ge1}n|z|^{2n-2}=1 .
\]
As $|z|\to1$, $a(z)\rightharpoonup0$ in $\ell^2$.
By \eqref{A:ttenergy}, $B$ is Hilbert--Schmidt. Thus \eqref{A:grdiag} gives
\begin{equation}\label{A:end-vanish}
 X_u(z)=6|a(z)^\top B a(z)|\le6\|Ba(z)\|_2\longrightarrow0 .
\end{equation}

Recenter at $z_j\to\T$ and normalize $u\circ\beta_{z_j}$ by the
inverse osculating M\"obius map at zero. The resulting $U$ have
identity two-jet there and, for each fixed $R$,
\[
 \sup_{B_h(0,R)} X_U=\sup_{B_h(z_j,R)} X_u\longrightarrow0 .
\]
Write $U=y_1/y_2$, with
$y_1^0(z)=z$, $y_2^0(z)=1$. Then
\[
 y_i''+\tfrac12(\Sf U)y_i=0,\qquad
 y_i(z)=y_i^0(z)-\tfrac12\int_0^z(z-w)(\Sf U)(w)y_i(w)\,dw .
\]
Thus $U\to\id$ locally, fixing three distinct limiting interior
values. Quasiconformal compactness gives
\[
 U\to\id\quad\text{in } C^\infty_{\rm loc}(\D)
         \cap C^0(\overline\D),\qquad
 \operatorname{conv} U(\T)\to\operatorname{conv}\T
\]
in the Klein ball for the closed hulls. Smooth dependence on the
two-jet gives, for each $k$ and $R$,
\[
 \|p_U-\iota\|_{C^k(B_h(0,R))}\longrightarrow0 .
\]
Thus $p_u$ immerses near infinity. Reflection gives the distance
estimates in the proof of Lemma~\ref{A:allcenters}.

By Carath\'eodory each hull point lies in an ideal simplex with at
most four vertices. Thin triangles place it near an edge tracked by
$p_u$ by the Morse lemma. For escaping $x_j$ in the hull choose
$z_j$ with
\[
 d(x_j,p_u(z_j))\le C,\qquad |z_j|\to1 .
\]
After recentering, all limits of $x_j$ lie on the plane. Since
$p_U\to\iota$ on fixed balls,
\[
 d(x_j,p_u(\D))\to0 .
\]
Smooth convergence gives uniform local tubes. Quasi-isometry keeps
any competing preimages at bounded distance, contradicting local
injectivity after recentering. Thus the end has a uniform tube.

\smallskip\noindent
\emph{Curvature on the end.}
By \cite[Lemma~2.2]{HLS}, $S\subset C(\Gamma)$. For escaping
$x_j\in S$ choose $z_j$ with
$d(x_j,p_u(z_j))\to0$. In normalized Klein coordinates,
\[
 x_j\to0,\qquad C(\Gamma)\to\operatorname{conv}\T .
\]
Moving a plane parallel to the equator just beyond the hull gives
a disjoint geodesic plane $P_j$ with $d(x_j,P_j)=o(1)$.

Take regular radii $s_j\in(s,2s)$ with $2s$ below the radius of
\cite[Theorem 7]{MR}. The component of $S\cap\overline B(x_j,s_j)$
through $x_j$ is a compact disk. Each simple closed curve in its
interior bounds a disk in $S$ staying in the ball by
\[
 \Delta_S\cosh d(x_j,\cdot)=2\cosh d(x_j,\cdot).
\]
This component and $P_j\cap\overline B(x_j,s_j)$ are disjoint
embedded minimal disks with boundaries on the sphere. For $\lambda$
from \cite[Theorem 7]{MR},
\[
 d(x_j,P_j)=o(1)<\lambda s_j
 \quad\Longrightarrow\quad
 |A_S(x_j)|^2\le C/s^2
\]
by the two-disk estimate. Properness handles compact sets.

\smallskip\noindent
\emph{Projection and separation.}
Curvature gives uniform graphical patches in recentered balls.
The shrinking slab and interior estimates give smooth convergence
to the plane. Normal projection onto the reference end is locally
invertible on remote sheets with heights $v$ satisfying
\[
 \|v\|_{C^k(B_h(z,1))}\to0\quad (|z|\to1,\ k\ge0).
\]
In a reference tube of radius $\sigma$ write $(z,v)$ for normal
coordinates. The distance bound and recentering give, for $a$ near $1$,
\[
 S_a=S\cap\{|z|>a,\ |v|<\sigma\}
 \subset\{|v|<\sigma/2\},\qquad S\setminus S_a\ \text{compact}.
\]
Thus projection onto $a<|z|<1$ is proper, with nonempty open and
closed image. Ordering heights splits the finite cover. Restricting
to a smaller end gives
\[
 \#\{\text{graphs}\}=\#\{\text{ends of }S\}=1,\qquad
 |\nabla^k A_S|\longrightarrow0 .
\]
For escaping hull points $x_j$, choose $z_j\to\T$ as above with
$d(x_j,p_u(z_j))\to0$. This proves \eqref{A:eq:thin-hull} since
\[
 d(x_j,S)\le d(x_j,p_u(z_j))+|v(z_j)|\longrightarrow0.
\]
Single-sheet convergence on the end and proper embeddedness on
compact sets give a uniform tube. The graph caps a compact subdisk
with trace $u|_\T$. Doubling across the ideal sphere gives
\[
 \overline S\cong\overline\D,\qquad
 \operatorname{double}(\overline S)\cong S^2 .
\]
Reflection fixes the ideal sides, hence preserves both complementary
components. In each, a path to a reflected point meets the ideal
sphere. Folding paths into the closed ball and pushing off its
boundary gives one region per side,
\[
 \partial_\infty\overline{O_D(S)}=\overline D .
\]

Finally, send a point of $\widehat{\C}\setminus\Gamma$ to infinity. By the Gauss
equation and Bishop's theorem \cite[Theorem~1.6(4)]{Bi},
\[
 \int_S |A_S|^2\,dA=2\int_S|K_g+1|\,dA<\infty ,
\]
where $K_g$ is the intrinsic Gauss curvature of $S$.
\qed

\subsection{Proof of Lemma~\ref{A:spectral}}\proofdestination{A:spectral}
\noindent First take any minimal disk $S$ with finite-energy trace.
By Lemma~\ref{A:end} and the Gauss equation,
\[
 V=|A_S|^2\in C_0(S)\cap L^2(S),\qquad
 -C\le K_g=-1-V/2\le-1 .
\]
Local Sobolev estimates in bounded geometry give $H^2(S)\hookrightarrow C_0(S)$.
By coercivity and global elliptic estimates,
\[
 -\Delta_S+2:H^2(S)\xrightarrow{\ \sim\ } L^2(S).
\]
For $u\in L^\infty(S)$ with $L_Su\in L^2(S)$ put
\[
 v=(-\Delta_S+2)^{-1}(Vu-L_Su)\in H^2(S),\qquad
 (-\Delta_S+2)(u-v)=0 .
\]
Elliptic regularity and Omori--Yau applied to $\pm(u-v)$ give
$u=v\in H^2(S)$. With $L_Su=0$ this and the global $L^2$ estimate give
\[
 \ker_{L^\infty}Q_S\subset\ker_{L^2}Q_S\subset H^2(S)\subset L^\infty(S).
\]
For $\phi$ in this common kernel, bounded derivatives of $V$ give
\[
 \|\phi\|_{H^4}\le C\|V\phi\|_{H^2}\le C'\|\phi\|_{H^2}.
\]

Now assume stability. By local Rellich compactness and
\[
 \|V\one_{S\setminus K}\|_{H^2\to L^2}
 \le\sup_{S\setminus K}V\longrightarrow0\qquad(K\uparrow S),
\]
$V:H^2\to L^2$ is compact. Since $-\Delta_S+2\ge2$, zero, if in the
spectrum of $Q_S$, is an isolated eigenvalue of finite multiplicity.
At spectral bottom zero, $|\phi|$ also minimizes the form, hence
solves the equation weakly and then smoothly. Harnack gives
$|\phi|>0$ for every nonzero mode. Two independent modes would
have a nontrivial combination vanishing at a point. Thus for a
positive unit mode $\phi$,
\[
 \ker_{L^2}Q_S=\R\phi,\qquad
 \inf\operatorname{spec}(Q_S|_{\phi^\perp})>0 .
\]

In the strictly positive case let $u=Q_S^{-1}V$. Testing with
$u_-=\max(-u,0)$ gives
\[
 0\le\langle V,u_-\rangle
   =-\langle Q_S u_-,u_-\rangle_{\rm form}
   \le-\lambda_0(S)\|u_-\|_2^2 .
\]
Hence $w=1+u\ge1$, $Q_Sw=2$ and $u\to0$ at infinity.
Uniform interior estimates give the derivative assertions.
\qed

\subsection{Proof of Lemma~\ref{A:gauss-tail}}\proofdestination{A:gauss-tail}
\noindent\emph{Escape and the boundary trace.}
Metric comparison gives completeness and $K_{I_j}\le-1/2$ gives
global polar coordinates by Cartan--Hadamard. For fixed $o\in\HH^3$ set
\[
 s=d_{I_j}(0,z),\qquad r=d(o,F_j(z)).
\]
Choose $s_*$ so that for all $j$ the end $s\ge s_*$ is minimal
with $\lambda_j\le1/4$. Along an intrinsic unit speed ray there,
the ambient acceleration $Y$ satisfies $|Y|\le\lambda_j$. Where $r>0$,
\begin{equation}\label{A:gauss-radial}
 r''=\coth r\, (1-(r')^2)+\langle\nabla r,Y\rangle
 \ge \coth r\, (1-(r')^2)-1/4 .
\end{equation}
Along each intrinsic ray of $F_0$, properness gives $r\to\infty$.
By \eqref{A:gauss-radial},
\[
 |r'|\le1/2\ \Longrightarrow\ r''\ge1/2,\qquad
 r'(s_0)>1/2\ \Longrightarrow\ r'(s)>1/2\quad(s\ge s_0\ge s_*).
\]
Thus $r>1$, $r'>1/2$ eventually on each ray. Compactness of initial
directions gives a common time $s_1>s_*$. Smooth dependence of
geodesics on compact sets transfers both strict bounds at $s_1$ to
large $j$. By comparison,
\[
 r\ge c\,d_\D(0,z)-C,\qquad
 |\langle N_j,\nabla r\rangle|\le\sqrt{3}/2 \quad (s\ge s_1),
\]
where $N_j$ is the oriented unit normal and $\nabla r$ the ambient
radial field. In particular the maps are uniformly proper.
Let $\omega_j(t)$ be the visual direction along any $h_\D$-radial
ray at distance $t$. By metric comparison and the polar metric
about $o$, for large $t$ and $t'\ge t$,
\[
 |\omega_j'(t)|\le C/\sinh r\le Ce^{-ct},\qquad
 d_{\rm sph}(\omega_j(t),\omega_j(t'))\le C'e^{-ct}.
\]
Truncation at fixed $t$ gives continuous traces $\gamma_j$ and
uniform convergence on $\overline\D$, with $\gamma_0(\T)=\Gamma^{(0)}$.
Keep $j=0$ and the large indices with these estimates.

\smallskip\noindent
\emph{Injectivity at infinity.}
By metric comparison and the Morse lemma
\cite[Theorem III.H.1.7]{BH}, intrinsic geodesics satisfy
\[
 d_H^{h_\D}([x,y]_{I_j},[x,y]_{h_\D})\le C .
\]
For ideal endpoints approximate along $[x,y]_{h_\D}$. The bound keeps
segments meeting a fixed compact set and identifies both limiting ends.
Near each ideal point choose a half-plane $P$ so that, by convexity,
\[
 x,y\in\overline P\ \Longrightarrow\
 [x,y]_{I_j}\cap\D\subset\{d_\D(\cdot,P)\le C\}
 \subset\{\lambda_j\le1/4\}.
\]
On a finite subsegment $[x,y]_{I_j}$ measure $r$ from $F_j(x)$.
Since $r'(0+)=1$, \eqref{A:gauss-radial} gives $r'>1/2$, hence
\[
 \tfrac12 d_{I_j}(x,y)\le d(F_j(x),F_j(y))\le d_{I_j}(x,y).
\]
Distinct ideal images of each such line follow by the Morse lemma.
Thus $\gamma_j$ is locally injective and $\gamma_0$ finitely covers
$\Gamma^{(0)}$. For $a,b$ on opposite sides, the visual directions
of $F_0$ omit them on an outer annulus. For a large sphere of radius
$R$, monotonicity in $s$ gives
\[
 F_0^{-1}(\partial B_R(o))=\{s=s_R(\theta)\}
\]
in intrinsic polar coordinates. This preimage winds once around
$0$. Its visual image $J$ is Jordan by embeddedness. Homotopy through
the annulus gives in $H_1(S^2\setminus\{a,b\})$
\[
 \pm\deg(\gamma_0)[\Gamma^{(0)}]=[J]\in\{0,\pm[\Gamma^{(0)}]\}.
\]
The degree is nonzero, so $|\deg(\gamma_0)|=1$ and the compactified
$F_0$ is injective.

By uniform convergence and injectivity of $F_0$, after extraction,
\[
 x_j\ne y_j,\quad F_j(x_j)=F_j(y_j)
 \quad\Longrightarrow\quad x_j,y_j\to x\in\overline\D .
\]
Local $C^1$ convergence after tangent projection excludes interior
collisions. At $\T$ use the geodesic bounds for finite pairs and
the Morse lemma for ideal pairs. Mixed pairs cannot coincide.

\smallskip\noindent
\emph{The Gauss maps on a common annulus.}
At $o=(1,0,0,0)$ in the hyperboloid model, write $[\,\cdot\,]$ for
the future null endpoint and set
\[
 F_j=(\cosh r,\sinh r\,\omega),\qquad G_j^\pm=[F_j\pm N_j].
\]
Radial decomposition gives
\[
 (F_j\pm N_j)_0=\cosh r\pm\sinh r\,\langle N_j,\nabla r\rangle
 \ge c e^r,\qquad |G_j^\pm-\omega|\le Ce^{-r}.
\]
Both maps extend with trace $\gamma_j$, uniformly at infinity.

Joint injectivity on two copies of a common collar can fail only
if, for a fixed index or along $j\to\infty$, distinct pairs
$(x_j,\sigma_j),(y_j,\tau_j)\in\D\times\{+,-\}$ satisfy
\[
 G_j^{\sigma_j}(x_j)=G_j^{\tau_j}(y_j),\qquad |x_j|,|y_j|\to1 .
\]
Trace injectivity gives a common ideal limit after extraction.
For $x_j\ne y_j$ the joining geodesic stays in $\{\lambda_j\le1/4\}$.
At the common normal endpoint $\xi$, use the Busemann function with
$\operatorname{Hess} b_\xi=g_{\HH^3}-db_\xi\otimes db_\xi$.
Normality gives $b_\xi'=0$ at both ends of the image arc, yet
\[
 b_\xi''\ge1-(b_\xi')^2-1/4,\qquad
 b_\xi'=0\ \Longrightarrow\ b_\xi''\ge3/4 .
\]
Thus $b_\xi'$ cannot vanish at both ends. At the same finite
parameter the two normal endpoints are distinct.

Write $B_j$ for the shape operator and $\sigma_{\max},\sigma_{\min}$
for extreme singular values. Then
\[
 d(F_j\pm N_j)=dF_j(\mathrm{Id}\mp B_j),\qquad
 \frac{\sigma_{\max}(dG_j^\pm)}{\sigma_{\min}(dG_j^\pm)}
 =\frac{1+\lambda_j}{1-\lambda_j}.
\]
Time normalization divides lengths by the time coordinate.
Both maps are local diffeomorphisms. If a finite collar point
mapped to $\gamma_j(\T)$, its local inverse would give a second
preimage for values approaching it from infinity.

Move a collar point to $o$ by an orientation-preserving isometry.
Its antipodal endpoints have opposite tangent orientations.
Choose $G_j^+$ orientation preserving. For $a_0<1$ in the collar
invariance of domain gives an embedding
\[
 U_j(z)=
 \begin{cases}
 G_j^+(z),&a_0<|z|<1,\\
 \gamma_j(z),&|z|=1,\\
 G_j^-(1/\bar z),&1<|z|<1/a_0
 \end{cases}
 \quad\text{on }a_0<|z|<1/a_0 .
\]
On either side $A$ the singular value ratio is at most $5/3$.
In the spherical metric,
\[
 \int_A |dU_j|^2\,dA \le 3\,\Area(U_j(A))<\infty .
\]
Sobolev gluing across the common trace gives quasiconformality.

\smallskip\noindent
\emph{The welding and its energy.}
For $a_0<a<1$ fill the caps of $U_0$ by smooth Schoenflies with
the prescribed parametrizations. On the cut circles in $S^2\subset\R^3$,
\[
 X_j(y)=U_j\circ U_0^{-1}(y)-y\to0\quad\text{in }C^1
 \quad\text{on }U_0(a\T\cup a^{-1}\T).
\]
Extend $X_j$ constantly along normals with cutoffs in disjoint tubes.
The sphere diffeomorphisms $\Phi_j$ and cap extensions are
\[
 \Phi_j(y)=\frac{y+X_j(y)}{|y+X_j(y)|}\to y\ \text{in }C^1,\qquad
 U_j:=\Phi_j\circ U_0\quad\text{on } |z|\le a\ \text{or } |z|\ge 1/a .
\]
The caps are on the prescribed sides by $C^1$ convergence at the cuts.
Gluing gives quasiconformal sphere maps. Their Beltrami coefficients
$\mu_j$ converge in $L^\infty\cap L^2$ on compact sets off $\T$.
Identify the exterior with $\D$ by $z\mapsto1/\bar z$. On either collar,
\[
 |\mu_j|=\lambda_j,\qquad
 \|\mu_j-\mu_0\|_{L^\infty\cap L^2(E_R,dA_{h_\D})}
 \le 2\sup_k\|\lambda_k\|_{L^\infty\cap L^2(E_R,dA_{h_\D})}
 \longrightarrow0\quad(R\to\infty).
\]
Thus $\mu_j\to\mu_0$ in both norms on each full disk.
Solve for the interior and exterior self-maps $H_j^+$ and $H_j^-$
fixing three common boundary points with
\[
 \mu_{H_j^\pm}=\mu_j,\qquad U_j\circ(H_j^\pm)^{-1}
                   \ \text{conformal}.
\]
Conjugation by $z\mapsto1/\bar z$ on the exterior preserves traces
and both coefficient norms. Each boundary factor converges in
$2$-integrable Teichm\"uller space. By
\cite[Definition 4.1 and Propositions 4.2, 4.4]{Mat},
\[
 \left.H_j^-\circ(H_j^+)^{-1}\right|_{\T}
 \longrightarrow \left.H_0^-\circ(H_0^+)^{-1}\right|_{\T}
 \quad\text{in the Weil--Petersson topology}.
\]
By \cite[Theorems~G and~8.1]{W}, the universal Liouville action
is continuous in this topology and equals $\pi I^L$ after
M\"obius normalization.
\qed

\subsection{Proof of Lemma~\ref{B:t:family}}\label{B:sec:family}\proofdestination{B:t:family}

\noindent Put $\lambda^2=|A_S|^2/2$. Since $K_g=-1-\lambda^2$,
Ahlfors--Schwarz on arbitrarily large disks excludes conformal type
$\C$. Stability bounds curvature, so on $\D$ the Schwarz estimates
\cite{Y} give
\[
 C^{-1}h_\D\le g\le h_\D .
\]
Lemma~\ref{A:end} supplies the reference tails in Lemma~\ref{A:gauss-tail}.
Commuting derivatives in trace-free Codazzi gives
$\nabla^i\nabla_i A_S=2K_g A_S$. On a bounded overlap cover,
interior estimates and Lemma~\ref{A:end} give
\[
 \|A_S\|_{H^2}\le C(\|K_g A_S\|_2+\|A_S\|_2)<\infty,\qquad
 \lambda^2\in H^2
\]
by Sobolev multiplication.
Prescribe the metric and second fundamental form by
\[
 g'=e^{2u}g,\qquad A'=\sigma A_S+T+\tfrac12 \tau\chi\, g' .
\]
For a one-form $X$ put
$(C X)_{ij}=\nabla_i X_j+\nabla_j X_i-(\operatorname{div}X)g_{ij}$.
Set $T=C X$ where
\[
 \operatorname{div}_g C X=(\nabla^i\nabla_i+K_g)X
             =\tfrac12 \tau e^{2u}d\chi .
\]
The negative of $\operatorname{div}_g C$ is coercive since
$K_g\le-1$. Elliptic estimates bound its inverse $H^k\to H^{k+2}$.
Thus $T$ is analytic from $H^4\times\R$ to $H^5$, vanishing at
$\tau=0$. In dimension two the Codazzi equation follows from
\[
 \operatorname{div}_{g'} A'
 =e^{-2u}\operatorname{div}_g(\sigma A_S+T)+\tfrac12\tau\,d\chi
 =d(\tau\chi).
\]
The Gauss equation becomes
\[
 -\Delta_g u+e^{2u}(1-\tau^2\chi^2/4)-1+
       \tfrac12 e^{-2u}|\sigma A_S+T|_g^2-\lambda^2=0 .
\]
Write $u=-s\phi+u^\perp$. At $(s,\tau,u^\perp,\sigma)=(0,0,0,1)$
the derivative in the last two variables is
\[
 (H^4\cap\phi^\perp)\times\R\longrightarrow H^2,\qquad
 (\xi,r)\longmapsto Q_S\xi+2r\lambda^2 .
\]
A plane has no zero mode, so $\langle\lambda^2,\phi\rangle>0$.
By Lemma~\ref{A:spectral} and elliptic regularity the bounded
inverse at $f\in H^2$ is
\[
 r=\frac{\langle f,\phi\rangle}{2\langle\lambda^2,\phi\rangle},
 \qquad
 \xi=(Q_S|_{\phi^\perp})^{-1}(f-2r\lambda^2).
\]
Analytic inversion gives $(u,\sigma)$ analytic in $(s,\tau)$.
Since $Q_S\phi=0$,
\[
 \partial_s u(0,0)=-\phi,\qquad \partial_s\sigma(0,0)=0 .
\]
The formulas for the forms give an analytic map
\[
 (s,\tau)\longmapsto
 \big((e^{2u}-1)g,\;(\sigma-1)A_S+T+\tfrac12\tau\chi g'\big)
 \in H^4(S)\times H^2(S).
\]
Iterating the Codazzi estimate gives $A_S\in H^k$ for all $k$.
For $k\ge4$ the two elliptic equations give
\[
 u\in H^k\ \Longrightarrow\ T\in H^{k+1}
 \ \Longrightarrow\ (-\Delta_g+2)u\in H^k
 \ \Longrightarrow\ u\in H^{k+2}
\]
with analytic dependence at each step. Integrating the frame equations
on the simply connected disk with fixed base frame gives immersions
smooth in $(s,\tau)$ on compact sets, with trace mean curvature $\tau\chi$.

\smallskip\noindent
\emph{Embeddedness and ends.}
The metrics remain uniformly comparable to $h_\D$, with
$K_{g'}\le -1+\tau^2\chi^2/4\le-1/2$ by the Gauss equation.
Outside $\supp\chi$ the surfaces are minimal, and there
\[
 \lambda_{s,\tau}
 =2^{-1/2}e^{-2u}|\sigma A_S+T|_g
 \le C(\lambda+|T|_g).
\]
On a small closed parameter disk $D_0$, the tensors $T$ range over
a compact subset of $H^5\hookrightarrow C_0$. Hence by Lemma~\ref{A:end},
\[
 \lim_{R\to\infty}\sup_{(s,\tau)\in D_0}
 \|\lambda+|T|_g\|_{L^\infty\cap L^2(E_R,dA_{h_\D})}=0 .
\]
Along every $(s_j,\tau_j)\to0$, Lemma~\ref{A:gauss-tail} gives
embeddedness and convergence of boundaries and energies. Its proof
gives uniform properness and excludes collisions with both preimages
tending to $\T$. Thus the two Gauss maps are jointly injective on a
fixed collar for small parameters.
\qed

\subsection{Proof of Lemma~\ref{A:lem:enclosure}}\proofdestination{A:lem:enclosure}
\noindent Suppose $K$ meets an opposite half-space $H$.
Its signed plane distance $r$, positive in $H$, attains a positive
maximum on $K$ by separation at infinity. At a touching constituent
$K_i$ the outer normal equals $\nabla r$, so its trace curvature vector
$\mathbf H$ satisfies
\[
 0\ge\Delta_{\partial K_i}r
   =2\tanh r+\langle\mathbf H,\nabla r\rangle>0,
\]
a contradiction. Thus $K$ misses $H$.

Fix $o\in\HH^3$, put $B_j=B_j(o)$ and exhaust $D$ by nested
smooth domains $D_\ell\Subset D$. Write $\xi_o(p)$ for the ideal
endpoint of the ray from $o$ through $p$. Put
\[
 E_0=K\cup\bigcup_{\ell\ge1}
   \{p:\ell-1<d(p,o)<\ell,\ \xi_o(p)\in D_\ell\}.
\]
The set $E_0$ has locally finite perimeter. Compactness and lower
semicontinuity give a minimizer $E_n$ of
\[
 \inf\{P(F;B_{n+1}):F\supset K,\quad F=E_0\text{ off }B_n\}.
\]
For $B_R(p)\Subset B_n$, comparison with $E_n\cup B_R(p)$ and
slicing give, for almost every $R$,
\[
 P(E_n;B_R(p))\le
 \int_{\partial B_R(p)}(1-\one_{E_n})\,d\Area
 \le \Area(\partial B_R(p)).
\]
Approximate from below for every such ball.

Far out in a half-space $H$ the endpoints $\xi_o(p)$ approach its
closed ideal disk. By construction and exclusion of $K$ on the
opposite side, for large $n$,
\[
 E_0\cap(H\setminus B_n)=
 \begin{cases}
 H\setminus B_n,&H\text{ on side }D,\\
 \varnothing,&H\text{ on the opposite side}
 \end{cases}
 \quad\text{a.e.}
\]
Thus $E_n\cup H$ and $E_n\setminus H$, respectively, are admissible
with changes supported in $\overline B_n$. Use submodularity
\begin{equation}\label{A:eq:submodular}
 P(F\cup G;V)+P(F\cap G;V)\le P(F;V)+P(G;V),
\end{equation}
with $F=E_n$, $V=B_{n+1}$ and respectively
\[
 (G,G')=(H,E_n\cap H)\quad\text{or}\quad
 (G,G')=(H^c,E_n\cup H^c).
\]
Then $G'\triangle G\Subset V$. For signed distance $d$ positive
outside $G$, $\nabla d$ is unit, outward on the plane, with divergence
$2\tanh d$. Minimality and Gauss--Green yield
\[
 \begin{aligned}
 0\ge P(G';V)-P(G;V)
 &\ge 2\int_V(\one_{G'}-\one_G)\tanh d\,d\operatorname{vol}\\
 &=2\int_{G'\triangle G}|\tanh d|\,d\operatorname{vol}\ge0 .
 \end{aligned}
\]
Hence $G'=G$ a.e., giving inclusion or exclusion of $H$.

For each incident constituent $G$ near a point of $\partial K$, a
transverse Killing field foliates a common small ball $V$ by isometric
translates of the patch. Extend the outward unit normal $X$ along
this foliation. For $G'\subset G$ with $G\setminus G'\Subset V$,
\[
 \operatorname{div}X=-\langle\mathbf H,X\rangle\le0,\qquad
 P(G';V)-P(G;V)\ge-\int_{G\setminus G'}\operatorname{div}X\,d\operatorname{vol}
 \ge0 .
\]
For large $n$ take any $F$ with $F\triangle E_n\Subset V$.
Adjoin each $G$ in turn. Since $F\cap G=G$ near $\partial V$,
\eqref{A:eq:submodular} gives
\[
 P(F\cup G;V)-P(F;V)\le P(G;V)-P(F\cap G;V)\le0 .
\]
The final set is admissible, proving local minimality of $E_n$.
Off $\partial K$ this is immediate.

By the ball bounds, after extraction,
\[
 \one_{E_n}\to\one_E\quad \text{a.e. and in }L^1_{\rm loc},
 \qquad E\supset K\quad\text{a.e.}
\]
For $F\supset E$ with compact difference take a surrounding spherical
collar where $F=E$. Extract with summable $L^1$ errors there.
Coarea gives a ball $B$ enclosing the change, with boundary in
the collar charging no relevant perimeter and
\[
 \int_{\partial B}|\one_{E_n}-\one_E|\,d\Area=o(1)
\]
in the trace sense. Paste $E_n\cup F$ inside $B$ to $E_n$ outside.
The seam costs at most this error. By minimality and
\eqref{A:eq:submodular},
\[
 P(E_n;B)\le P(E_n\cup F;B)+o(1),\qquad
 P(E_n\cap F;B)\le P(F;B)+o(1).
\]
Since $E_n\cap F\to E$ in $L^1(B)$, for $F\setminus E\Subset V$,
\[
 P(E;V)-P(F;V)=P(E;B)-P(F;B)
 \le \liminf_n P(E_n\cap F;B)-P(F;B)\le0 .
\]
For arbitrary changes compactly supported in a fixed small ball,
paste $F$ itself across an intermediate sphere $\partial B$ as
above. Local minimality of $E_n$ gives
\[
 P(E;B)\le\liminf_n P(E_n;B)\le P(F;B).
\]

In a smaller ball $B$ whose sphere carries no perimeter of $E$,
extend a zero-trace BV variation $v$ by zero. The levels
$\{\one_E+v>t\}$ agree with $E$ off $\overline B$ for $0<t<1$.
Local minimality and coarea without a jump at $\partial B$ give
\[
 P(E;B)\le\int_0^1 P(\{\one_E+v>t\};B)\,dt
 \le |D(\one_E+v)|(B).
\]
At a density-one point $x$ put $m(r)=\operatorname{vol}(B_r(x)\setminus E)$.
Isoperimetry and comparison with $E\cup B_r(x)$ give for a.e. small $r$
\[
 m(r)^{2/3}\le C\big(P(E;B_r(x))+m'(r)\big)\le 2C m'(r).
\]
If $m>0$ at all small radii, then
\[
 (m^{1/3})'\ge(6C)^{-1}\ \text{a.e.}
 \quad\Longrightarrow\quad
 \liminf_{r\downarrow0}m(r)/r^3\ge(6C)^{-3},
\]
contrary to density one. Thus the density-one representative is open.
Its boundary is smooth and minimal by \cite[Theorem~A.5]{Ba}, and proper
by closedness. For $v\in C_c^\infty(\partial E)$ use outward normal
speeds $v_\eps=\sqrt{v^2+\eps^2}-\eps$. Outward minimization gives
\[
 v_\eps\to|v|\ \text{in }H^1,\qquad
 0\le\lim_{\eps\downarrow0}\langle Q_{\partial E}v_\eps,v_\eps\rangle
    =\langle Q_{\partial E}|v|,|v|\rangle_{\rm form}
    =\langle Q_{\partial E}v,v\rangle .
\]
Half-space conditions pass to the limit a.e., then everywhere on
open half-spaces by smoothness. Strict separation in the Klein ball gives
\[
 \partial E\subset C(\Lambda),\qquad
 \partial_\infty(\partial E)\subset\Lambda .
\]
Each Euclidean ball about a point of $\Lambda$ meets half-spaces
on both sides and hence $\partial E$. Filling balls as above gives
\eqref{A:eq:envelope-area}.
\qed

\subsection{Proof of Lemma~\ref{A:component}}\proofdestination{A:component}
\noindent By \cite[Theorem~2.6]{HLS} choose $S\in\mathcal D(\Lambda)$.
Take a normal tube of radius $\sigma$ by Lemma~\ref{A:end}.
For each component $\Sigma$,
\eqref{A:eq:thin-hull} gives
\[
 d(x,S)\to0\quad(x\to\infty\text{ in }\Sigma).
\]
Thus $\Sigma$ eventually lies in the $\sigma/2$ tube. At escaping
feet on $S$, recentering as in the proof of Lemma~\ref{A:end} gives
a single sheet converging to a plane. Stability and slab confinement
give the same limiting tangent plane for $\Sigma$.

Normal projection is locally invertible and proper over compact
subannuli. The component $\Sigma$ is proper and cannot be compact
by \eqref{A:buse}. Its projected image on the outer annulus is
therefore nonempty, open and closed. Thus $\partial_\infty\Sigma=\Lambda$.
\qed

\subsection{Proof of Lemma~\ref{G:signlemma}}\proofdestination{G:signlemma}
\noindent Write $Q'=Q_{S'}$ and use the corresponding forms on $H^1$.
By \eqref{G:bounded}, $Y\in H^2(S')$. The pullbacks satisfy
\[
 \|\ell'-\ell_0\|_{(L^2)^*}=o(1),\qquad
 \sup_{\|u\|_{H^1}\le1}|Q'(u,u)-Q_S(u,u)|=o(1) .
\]
For $u=b\phi+u^\perp\in\ker\ell'$ with $u^\perp\perp\phi$,
\[
 |b|=\frac{|\ell'(u^\perp)|}{|\ell'(\phi)|}\le C\|u^\perp\|_2,
 \qquad Q_S(u,u)=Q_S(u^\perp,u^\perp)\ge c\|u\|_{H^1}^2
\]
by Lemma~\ref{A:spectral} and the bounded potential. Thus $Q'$ is
coercive on $\ker\ell'$. Since $\ell'(Y)>0$, every test is
$tY+u$ with $\ell'(u)=0$, and
\[
 Q'(Y,u)=-\sigma\ell'(u)=0,\qquad
 Q'(tY+u,tY+u)=-t^2\sigma\ell'(Y)+Q'(u,u).
\]
For $\sigma<0$ this bounds $c_{S'}(t^2+\|u\|_{H^1}^2)$ from below
with $c_{S'}>0$, giving strict stability. Otherwise
\[
 \begin{aligned}
 \sigma=0&\quad\Longrightarrow\quad Q'\ge0,\quad 0\ne Y\in\ker Q',\\
 \sigma>0&\quad\Longrightarrow\quad Q'(Y,Y)=-\sigma\ell'(Y)<0 .
 \end{aligned}
\]
Approximation in $H^1$ by compact tests gives \eqref{G:compare}.
\qed

\subsection{Proof of Lemma~\ref{A:realize}}\proofdestination{A:realize}
\noindent By Proposition~\ref{A:min} choose a robust boundary of
energy below $a'$ and a conformal map $F:\U\to\Omega$ onto one side.
Put $P=\Sf F$, $\widehat\R=\R\cup\{\infty\}$. For a robustness radius
$\delta$ of $F|_{\widehat\R}$, uniform continuity gives $d_0>0$ with
\[
 \sup_{d\in[d_0,2d_0]}\sup_{x\in\widehat\R}
 d_{\rm sph}(F(x+id),F(x))\le\delta/3 .
\]

If no neighborhood of $P$ sufficed, we could take
\[
 \eps_j\downarrow0,\quad d_j\to d\ \text{in }[d_0,2d_0],\qquad
 F_j=f_j\circ M_{\zeta_j,\eps_j},\qquad \Sf F_j\to P
\]
with $K_0$-quasicircle outputs spanning only one stable disk each.
Postcompose by M\"obius maps so that $F_j\to F$ locally uniformly
in spherical distance, preserving stability and multiplicity.
The transformed inner domains have parametrizations
\[
 w\longmapsto F_j(p_j(w)),\qquad
 p_j=M_{\zeta_j,\eps_j}^{-1}\circ
       ((1-d_j\eps_j)M_{\zeta_j,\eps_j}).
\]
Direct substitution gives, on compact subsets of $\U$,
\[
 p_j(w)=\frac{(2-d_j\eps_j)w+2i d_j}{2-d_j\eps_j-i d_j\eps_j^2w/2}
 \longrightarrow w+id .
\]
The $K_0$ bound gives uniform quasiconformal extensions.
Three distinct limiting interior values exclude collapse. Hence
along a subsequence $F_j\circ p_j\to F(\,\cdot+id)$ uniformly on
the compactified half-plane, so
\[
 \limsup_j\sup_{x\in\widehat\R}d_{\rm sph}(F_j(p_j(x)),F(x))
 \le\sup_{x\in\widehat\R}d_{\rm sph}(F(x+id),F(x))\le\delta/3 .
\]
This contradicts robustness. The resulting neighborhood $\mathcal O$
of $P$ satisfies
\[
 I_{\mathcal O}\le I(P)=I^L(\partial\Omega)<a' .
\]
\qed

\subsection{Proof of Lemma~\ref{A:neck}}\proofdestination{A:neck}
\noindent Join disjoint smooth closed disk neighborhoods $K_A,K_B$
of $A,B$ along a simple exterior arc by a corridor with a straight
$\ell\times\delta$ rectangle and smooth ends. For the resulting
domain $\Omega_\delta$ take Riemann maps with a common zero in
$\operatorname{int}K_A$,
\[
 g_\delta:\Omega_\delta\longrightarrow\D,\qquad
 h:\operatorname{int}K_A\longrightarrow\D .
\]
Schwarz's lemma for $g_\delta\circ h^{-1}$ gives
\[
 \sup_A|g_\delta|\le\sup_A|h|=:q<1 .
\]
For the image length $L(x)$ of a cross section, Cauchy--Schwarz gives
\[
 \int_0^\ell L(x)^2\,dx\le\delta\int_{\Omega_\delta}|g_\delta'|^2dA
 =\pi\delta .
\]
The crosscut separates $B$ from the base point. Choose $x$ with
$L(x)\le\sqrt{\pi\delta/\ell}$ and rotate one image endpoint to $-1$.
For small $\delta$,
\[
 \D\setminus\overline B(-1,L(x))\ \text{is connected and contains }0
 \quad\Longrightarrow\quad g_\delta(B)\subset\overline B(-1,L(x)).
\]
Thus
\[
 \Im\frac{i(1+w)}{1-w}=\frac{1-|w|^2}{|1-w|^2}
 \begin{cases}
 \ge(1-q)/(1+q),&w\in g_\delta(A),\\
 =O(\sqrt\delta),&w\in g_\delta(B).
 \end{cases}
\]
Choose $b>3(1+q)/(1-q)$ and then $\delta$ sufficiently small.
The required map is given by
\[
 F^{-1}=b\,L_0\circ g_\delta .\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{A:insert}}\proofdestination{A:insert}
\noindent For $F$ of Lemma~\ref{A:neck}, choose a M\"obius map $T$
so that $G=T\circ F_j$ agrees with $F$ at three fixed interior
points. By normal families, boundedness of $F$ and local inversion
on a finite cover,
\[
 P_j^{\U}=\Sf G\to\Sf F\quad\Longrightarrow\quad
 G\to F\text{ locally uniformly},\qquad
 G^{-1}\to F^{-1}\text{ uniformly on }A\cup B .
\]
Hence for some open neighborhood $\mathcal O$ of $\Sf F$ and
compact $K\Subset\U$, every $P_j^{\U}\in\mathcal O$ gives
\[
 G^{-1}(A)\subset K\cap\{\Im w>2\},\qquad
 G^{-1}(B)\subset K\cap\{\Im w<1/3\}.
\]
Thus $A_j=T^{-1}(A)$ and $B_j=T^{-1}(B)$ lie in $F_j(K)$.
Uniformly on $K$,
\begin{equation}\label{A:level}
 \frac{1-|M_j(w)|}{\eps}
 =\frac{2\Im w}{(1+|M_j(w)|)|1-i\eps w/2|^2}
 =\Im w+O_K(\eps).
\end{equation}
For small $\eps$, \eqref{A:level} gives
\[
 w\in G^{-1}(A)\ \Longrightarrow\ |M_j(w)|<1-\eps,\qquad
 w\in G^{-1}(B)\ \Longrightarrow\ |M_j(w)|>1-\eps/2 .
\]
Injectivity of $f$ gives both containments.
\qed

\subsection{Proof of Lemma~\ref{A:pack}}\proofdestination{A:pack}
\noindent Assume $Z>0$. By the choice of $Q$, it contains $K$
and a fixed disk about $i$. Put $a_j=F_j(i)$ and $b_j=|F_j'(i)|$. Distortion
on $K$ and Koebe's quarter theorem on the disk about $i$ give
\[
 F_j(K)\subset B(a_j,C b_j),\qquad
 B(a_j,c b_j)\subset f(M_j(Q\cap\U)).
\]
Injectivity gives disjoint smaller disks. By distortion,
\[
 1-|M_j(i)|\asymp |M_j'(i)|\asymp\eps,\qquad
 c\eps^2\le b_j\le C\eps^{-2}.
\]
Some dyadic class $b\le b_j<2b$ contains at least
$c_1 Z/(1+|\log\eps|)$ counted charts. Intersecting enlarged
closed disks have centers at distance at most $4Cb$. By disjointness,
\[
 \#\{i:b\le b_i<2b,\ |a_i-a_j|\le4Cb\}
 \le \frac{\pi(4C+c)^2 b^2}{\pi c^2 b^2}.
\]
Greedy selection therefore retains a fixed fraction of the class.
\qed

\section{Normal graphs and boundary variations}\label{app:geometry}

\subsection{Proof of Lemma~\ref{C:decay}}\proofdestination{C:decay}

\noindent For $v=-u$ the Gauss equation gives
\[
 (-\Delta_{h_0}+c(v))v=e^{-2v}\lambda^2,\qquad
 c(v)=(1-e^{-2v})/v\ge c_0>0
\]
with $c(0)=2$. By the bounded maximum principle and the heat kernel,
\[
 0\le v\le (-\Delta_{h_0}+c_0)^{-1}\lambda^2
 =\int_0^\infty e^{-c_0 t} e^{t\Delta_{h_0}}\lambda^2\,dt
 \in L^1\cap C_0 .
\]
Consequently
\[
 (-\Delta_{h_0}+2)\eta=W\eta-e^{2u}P,\qquad
 W=2(1-e^{2u})+2e^{2u}\lambda^2\in L^1\cap C_0.
\]
For $l>0$ set
\[
 G(l)=\frac{\cosh l\log\coth(l/2)-1}{2\pi}.
\]
This is the radial Green kernel of $-\Delta_{h_0}+2$, since
\[
 G''+\coth l\,G'-2G=0,\qquad
 \lim_{l\downarrow0}2\pi\sinh l\,G'(l)=-1,\qquad G(l)=O(e^{-2l})\quad(l\ge1).
\]
Write $G$ also for the inverse and set
$\|f\|_{\infty,a}=\sup e^{a\rho}|f|$ for $a=0,2$. For $W_R=W\one_{\{\rho>R\}}$,
\[
 \|G(W_R f)\|_{\infty,a}
 \le C(\|W_R\|_{L^1}+\|W_R\|_\infty)\|f\|_{\infty,a} .
\]
Use $\rho(x)-\rho(y)\le l=d_{h_0}(x,y)$ outside the unit ball
and integrate the logarithmic singularity inside. Since
$e^{2\rho}P\in L^1\cap L^\infty$, we have
\[
 f_R=G((W-W_R)\eta-e^{2u}P),\qquad \|f_R\|_{\infty,2}<\infty .
\]
Bounded uniqueness gives $\eta=G(W_R\eta)+f_R$. For large $R$,
\[
 \eta=\sum_{n\ge0}(GW_R)^n f_R
 \qquad\text{in }\|\cdot\|_{\infty,0}\ \text{and }\|\cdot\|_{\infty,2}.
\]
Unit-ball interior estimates give the derivatives. For $\phi$ use
Lemma~\ref{A:spectral} and $P=0$.
\qed

\subsection{Proof of Lemma~\ref{C:extension}}\proofdestination{C:extension}

\noindent Recenter by a source isometry $A$ and normalize
$W\circ A$ by a target isometry $B$ so that $B\circ W\circ A$
fixes three prescribed ideal points. By conformal naturality,
\[
 \mu_{B\circ W\circ A}=(\mu_W\circ A)\frac{\overline{A'}}{A'},\qquad
 E(B\circ W\circ A)^*g_{\HH^3}=A^*E(W)^*g_{\HH^3}.
\]
Thus $B$ may vary with the parameters. For normalized $W_\mu$ use
bounded target charts on a finite cover. On a common small coefficient
ball, \cite[Theorem 11]{AB} and Cauchy estimates give
\[
 W_\mu\to\id\quad(\|\mu\|_\infty\to0),\qquad
 \|D^kW_\mu[\nu_1,\ldots,\nu_k]\|_\infty
       \le C_k\prod_{i=1}^k\|\nu_i\|_\infty .
\]

In the ball let $u_y(\xi)$ be the unit vector at $y$ towards $\xi$.
For the visual probability measure $\nu_x$ at $x$, the barycenter
equation of \cite[Section~11]{DE} reads
\[
 \int u_{E(W)(x)}(W(\xi))\,d\nu_x(\xi)=0,\qquad
 d\nu_x(\xi)=\frac{(1-|x|^2)^2}{|x-\xi|^4}\,d\nu_0(\xi).
\]
Source derivatives act on the density. At the identity,
\[
 \left.\nabla_y\int u_y(\xi)\,d\nu_0(\xi)\right|_{y=0}
 =\int(-\mathrm{Id}+u_0\otimes u_0)\,d\nu_0
 =-\tfrac23\mathrm{Id}.
\]
Implicit inversion on a fixed ball gives convergence of the local jets.
The pullback identity gives the uniform metric bounds, in particular
\[
 E(W)^*g_{\HH^3}=(1+o(1))g_{\HH^3}
\]
as quadratic forms. The pullback metric is complete, so this local
isometry is a covering, hence a diffeomorphism by simple connectivity.
\qed

\subsection{Proof of Lemma~\ref{geo:lift}}\proofdestination{geo:lift}

\noindent Suppose the assertion fails along pairs $W_{1,j},W_{2,j}$
tending to the identity in displacement and dilatation, with
$z_j\to0$. The transitions
\[
 T_j=E(W_{2,j})^{-1}E(W_{1,j}),\qquad
 \partial_\infty T_j=W_{2,j}^{-1}W_{1,j}
\]
preserve $\Gamma$ and its ideal sides and tend locally smoothly to $\id$.
For $x_j\in S$ recenter the extensions at $x_j,T_jx_j$ with common
target center $E(W_{1,j})x_j$. The recentered boundary maps $V_{i,j}$ satisfy
\[
 E(V_{i,j})(0)=0,\qquad \int u_0(V_{i,j}(\xi))\,d\nu_0(\xi)=0 .
\]
This excludes collapse off one point. Quasiconformal compactness
and Lemma~\ref{C:extension} give subsequential rotations $R_i$ with
\[
 V_{i,j}\to R_i|_{S^2}\ \text{uniformly},\qquad
 E(V_{2,j})^{-1}E(V_{1,j})\to R_2^{-1}R_1
       \quad\text{in }C^\infty_{\rm loc}.
\]
For escaping $x_j$, $T_jx_j$ escapes by convergence of the inverses.
At $x_j$ the recentered $\Gamma,S$ converge to a circle and its
plane with one sheet as in the proof of Lemma~\ref{A:end}. The rotation carries
this circle to one whose plane contains zero. Thus
\[
 d(T_jx_j,C(\Gamma))\to0
 \quad\Longrightarrow\quad d(T_jx_j,S)\to0
\]
by Klein hull convergence and \eqref{A:eq:thin-hull}. Near $T_jx_j$,
$S$ and $T_jS$ have the same smooth plane limit.

Implicit inversion gives $v_j\to0$ in $C_b^{2,\beta}$ for the first
lifts. For $X_j$ parametrizing $T_j(\operatorname{graph}_S v_j)$
these limits and compact convergence give uniformly
\[
 d(X_j(x),S)=o(1),\qquad
 \angle(T_{X_j(x)}X_j(S),T_{\pi X_j(x)} S)=o(1)
\]
after normal parallel transport. Since $X_j$ is proper and closed
normal segments over compact sets form compact tubes, $\pi X_j$ is
a proper local diffeomorphism, hence global by simple connectivity.
With $h_S$ from Section~\ref{geo:gauge},
\[
 \tilde v_j=(h_S\circ X_j)\circ(\pi X_j)^{-1},\qquad
 \|\tilde v_j\|_{C_b^{2,\beta}}\le C\|v_j\|_{C_b^{2,\beta}}+o(1).
\]
Indeed the recentered transitions converge in $C^3$ and the
local inverses of $\pi X_j$ are bounded in $C^{2,\beta}$.
Curvature and height in \eqref{C:augeq} are unchanged, contradicting
uniqueness in the second chart.
\qed

\subsection{Proof of Lemma~\ref{C:full}}\label{B:lifts}\proofdestination{C:full}

\noindent Write $F_{s,\tau}$ for the immersions of Lemma~\ref{B:t:family}.
Glue their Gauss maps to obtain $U_{s,\tau}$ as in the proof
of Lemma~\ref{A:gauss-tail}. For the coefficient computation use
the normal making $G^+$ orientation preserving. On the common end
the shape operator $B'$ is symmetric and trace free, so
\[
 B'v=\beta_B\bar v,\qquad
 d(F_{s,\tau}\pm N)=dF_{s,\tau}(\mathrm{Id}\mp B')
\]
in conformal coordinates and the hyperboloid model, with $N$ the
chosen normal. After exterior reflection the collar coefficients are
\[
 \mu_{U_{s,\tau}}(w)=
 \begin{cases}
 -\beta_B(w), & |w|<1,\\
 (w/\bar w)^2\,\overline{\beta_B(1/\bar w)},& |w|>1.
 \end{cases}
\]
These depend analytically on $(s,\tau)$ in $L^\infty$ by
Appendix~\ref{B:sec:family}. The frame equations and cutoff extension
on the caps depend smoothly in $C^1$. The cuts have area zero.

Thus $\mu_{U_{s,\tau}}$ is $C^2$ in $L^\infty$, as is the coefficient
of $W_{s,\tau}=U_{s,\tau}\circ U_{0,0}^{-1}$, since
\[
 \mu_{W_{s,\tau}}\circ U_{0,0}
 =\frac{\partial U_{0,0}}{\overline{\partial U_{0,0}}}\,
   \frac{\mu_{U_{s,\tau}}-\mu_{U_{0,0}}}
        {1-\overline{\mu_{U_{0,0}}}\mu_{U_{s,\tau}}},
 \qquad \|\mu_{W_{s,\tau}}\|_\infty=O(|s|+|\tau|).
\]
Three marked images in the caps depend smoothly on $(s,\tau)$.
For a center $x$ far out on the end let $A_x,A'_x$ carry the
standard frame to the conformal frames with normals at
$F_{0,0}(x),F_{s,\tau}(x)$. In these coordinates
\[
 W_x=(A'_x)^{-1}W_{s,\tau}A_x,\qquad
 W_x(\xi_\pm)=\xi_\pm
\]
for the normal endpoints $\xi_\pm$. For $\xi_3$ take the original
positive Gauss image at a fixed small offset in a uniform chart.
The derivative $\mathrm{Id}-B'$ up to conformal factors and the
frame equations along this segment give
\[
 \min_\pm d_{\rm sph}(\xi_3,\xi_\pm)\ge c>0,\qquad
 d_{\rm sph}(W_x(\xi_3),\xi_3)=o(1)
\]
uniformly in $x$, since $\|B'\|\le1/4$ and the fundamental forms
converge in uniform charts. Quasiconformal compactness and
Lemma~\ref{C:extension} give
\[
 W_x\to\id\quad\text{uniformly},\qquad
 A_x^{-1} E(W_{s,\tau})^{-1} A'_x=E(W_x)^{-1}\to\id
       \quad\text{locally smoothly}.
\]
The aligned immersions converge to each other on fixed chart balls
by the frame equations. On the compact remainder use ordinary local
convergence. Projection as in Lemma~\ref{geo:lift} gives
\[
 E(W_{s,\tau})^{-1}S_{s,\tau}
 =\operatorname{graph}_S v_{s,\tau},\qquad
 \|v_{s,\tau}\|_{C_b^{2,\beta}}=o(1).
\]

Smooth dependence on compact sets gives differentiable heights
$Z(S_{s,\tau})=O(|s|+|\tau|)$. Uniform properness gives a common
compact support in
\[
 (H_{S_{0,\tau}}-\tau\chi_0)\circ F_{0,\tau}
 =\tau(\chi-\chi_0\circ F_{0,\tau})=o(\tau)
      \quad\text{in }C^{0,\beta}.
\]
Use the bounded inverse in \eqref{C:augeq} at the given height
and minimality at $\tau=0$ to obtain
\[
 \begin{aligned}
 |\mathcal F(C_{0,\tau},Z(S_{0,\tau}))-\tau|
   &\le C|\tau|\|\chi-\chi_0\circ F_{0,\tau}\|_{C^{0,\beta}}=o(|\tau|),\\
 \mathcal F(C_{s,0},Z(S_{s,0}))&=0 .
 \end{aligned}
\]
Since $\mathcal F_z(\Gamma,0)=0$, differentiation gives
$\partial_\tau b=1$ and $\partial_s b=0$.

Set $z_s=Z(S_{s,0})$. Pull the Jacobi operator $L_s$ and the
normal speed $Y_s$ of the height variation back by $F_{s,0}$.
By \eqref{C:augeq} and Section~\ref{geo:gauge},
\[
 L_sY_s=\mathcal F_z(C_{s,0},z_s)\,\chi_0|_{S_{s,0}},\qquad
 \sup_s\|Y_s\|_{C^1}<\infty,\qquad Y_s\to\phi\ \text{locally}.
\]
By Lemma~\ref{B:t:family}, $g_{s,0}=e^{2u_s}g$, $A_{s,0}=\sigma_s A_S$
with $u_0=0$, $\dot u_0=-\phi$, $\dot\sigma_0=0$. Boundedness of
$u_s/s$ and integrability of $\phi$ give in $L^1(g)$
\[
 \frac{e^{2u_s}L_s\phi}{s}
 =\frac{2\{\lambda^2(\sigma_s^2e^{-2u_s}-1)-(e^{2u_s}-1)\}\phi}{s}
 \longrightarrow4(1+\lambda^2)\phi^2 .
\]
Pair with $\phi$ in the moving measure and integrate by parts using
Lemma~\ref{C:decay}. Local convergence and boundedness of $Y_s$ give
\[
 \frac{\mathcal F_z(C_{s,0},z_s)}s
 =\frac{\int_S Y_s e^{2u_s} L_s\phi\,dA_g/s}
        {\int_S\phi\,(\chi_0|_{S_{s,0}})e^{2u_s}\,dA_g}
 \longrightarrow4\int_S(1+\lambda^2)\phi^3\,dA_g .
\]
By Section~\ref{geo:gauge}, $\mathcal F_{zz}(\Gamma,0)=0$. Hence
\[
 |a(C_{s,0})-\mathcal F_z(C_{s,0},z_s)|
 \le |z_s|\sup_{|z|\le |z_s|}|\mathcal F_{zz}(C_{s,0},z)|=o(s).\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{C:flux}}\proofdestination{C:flux}

\noindent Let $W_t$ be a smooth sphere motion through $\id$ of
initial velocity $V$. Extend its time-dependent velocity smoothly
to the compactified ball, tangent to the boundary. Near $\Gamma$
take the extension horizontal and independent of $y$. On a smaller collar,
\[
 \widetilde W_t(w,y)=(W_t(w),y),\qquad
 \widetilde W_t^*g_{\HH^3}=y^{-2}(|dW_t|^2+dy^2).
\]
For any smooth boundary defining function $r$ the ratio
$(r\circ\widetilde W_t)/r$ is smooth and positive up to the boundary.
Hence for every $k$ and $j\ge1$,
\[
 \|\widetilde W_t^*g_{\HH^3}-g_{\HH^3}\|_{C_b^k}\le C_k|t|,
 \qquad \|\partial_t^j(\widetilde W_t^*g_{\HH^3})\|_{C_b^k}\le C_{k,j}.
\]

For $t_j\to0$ and escaping $(w_j,y_j)\in S$ recenter by the
half-space isometries
\[
 A_j(w,y)=(w_j+y_j w,y_j y),\qquad
 B_j(w,y)=(W_{t_j}(w_j)+y_j w,y_j y).
\]
On bounded plane sets the recentered boundary maps satisfy
\[
 V_j(w)=(B_j^{-1} W_{t_j} A_j)(w)
 =\frac{W_{t_j}(w_j+y_j w)-W_{t_j}(w_j)}{y_j}
 \longrightarrow w\quad\text{locally smoothly}.
\]
Quasiconformal compactness gives uniform convergence on the sphere.
Since $B_j^{-1}\widetilde W_{t_j} A_j(w,y)=(V_j(w),y)$ on
fixed compact sets for large $j$, Lemma~\ref{C:extension} gives
\[
 A_j^{-1}E(W_{t_j})^{-1}\widetilde W_{t_j}A_j
   =E(V_j)^{-1}B_j^{-1}\widetilde W_{t_j}A_j
   \longrightarrow\id\quad\text{locally smoothly}.
\]
Projection as in Lemma~\ref{geo:lift} therefore identifies the
solutions of \eqref{C:augeq} in these two extensions.

Let $v(t,z)$ be the graph in the moving tube, $h(t,z)$ its local
height in the original tube. In normal coordinates $(x,\nu)$ write
$Y=\partial_t\widetilde W_t|_{t=0}=(Y^\parallel,Y^\perp)$.
For $v=v(0,z)$,
\[
 \partial_t h(0,z)=\partial_t v(0,z)+Y^\perp(x,v)-dv\,Y^\parallel(x,v).
\]
At $(0,0)$ put $H=h_t$, $H_z=h_{tz}$. Since $v_z(0,0)=\phi$,
\[
 H=v_t+Y^\perp(x,0),\qquad
 H_z=v_{tz}+\partial_\nu Y^\perp(x,0)\phi-d\phi\,Y^\parallel(x,0).
\]
For fixed $o\in\HH^3$, $g\le h_0$ gives
$d(o,(w,y))\le\rho+C$ on $S$, hence $y^{-1}\le Ce^\rho$.
The graph derivatives are uniformly bounded. By Lemma~\ref{C:decay},
\[
 |\nabla^kY|+|\nabla^kH|\le C_{k,V} e^\rho,\qquad
 \|H_z\|_{C_b^1}\le C_V .
\]

Since $\chi_0$ is constant along short normal fibers,
differentiation of \eqref{C:augeq} gives
\[
 LH=Db[V]\chi,\qquad
 LH_z+D^2\mathcal H(0)[\phi,H]=Da[V]\chi .
\]
Take $\xi_R=\xi(\rho-R)$ with $\xi$ smooth, equal to one up to
$0$ and zero after $1$. Use $dA_g$ and write
$[L,\xi_R]u=L(\xi_R u)-\xi_R Lu$. On the transition annulus,
\[
 |[L,\xi_R]\phi|+|[L,\xi_R]\eta|\le Ce^{-2R},
 \qquad dA_g\le Ce^R\,d\rho\,d\theta .
\]
The pairing with $\xi_R\phi$ and the definition of $p_\phi$ give
\[
 \begin{aligned}
 \left|\int_S\xi_R\phi LH_z\right|
 &=\left|\int_S H_z[L,\xi_R]\phi\right|\le C_V e^{-R},\\
 \left|\int_S\xi_R\phi D^2\mathcal H(0)[\phi,H]
         -\int_S \xi_R H p_\phi\right|
 &\le C_V e^R e^{-4R} e^R .
 \end{aligned}
\]
In the second line a derivative hits $\xi_R$ in
$D^2\mathcal H(0)[\phi,\xi_R H]$.
Since $L\eta=p_\phi$ and $\int_S\chi\eta=0$,
\begin{equation}\label{C:comm}
 Db[V]=\lim_{R\to\infty}\int_S H[L,\xi_R]\phi,\qquad
 Da[V]=-\lim_{R\to\infty}\int_S H[L,\xi_R]\eta .
\end{equation}

Write $U=U_{0,0}$ and $H_-(\zeta)=e^{i\vartheta(\theta)}$ for
$\zeta=e^{i\theta}$. By Section~\ref{geo:full}, $H_-^{\pm1}$ are
absolutely continuous and $\Gamma$ is rectifiable \cite{Bi}. Thus
\[
 \gamma=U|_\T=g_-\circ H_-,\qquad
 \dot\gamma=\partial_\theta\gamma(\zeta)
    =i H_-(\zeta)g_-'(H_-(\zeta))\vartheta'(\theta)\ne0
        \quad\text{a.e.}
\]
At such a point and for $\tau>0$ put
\[
 U_\tau(Z)=
 \frac{U(\zeta(1+i\tau Z))-\gamma(\zeta)}{\tau\dot\gamma},\qquad
 Z_{m,\tau}=\frac{e^{im\tau}-1}{i\tau}\qquad(m=0,\pm1).
\]
On either collar $|\mu_U|=\lambda$ up to reflection. Since
$\lambda\to0$ at $\T$, quasiconformal compactness gives as $\tau\downarrow0$,
\[
 Z_{m,\tau}\to m,\quad U_\tau(Z_{m,\tau})\to m,\quad
 \mu_{U_\tau}\to0\ \text{in }L^\infty_{\rm loc}(\C)
 \quad\Longrightarrow\quad U_\tau\to\id
     \quad\text{locally uniformly}.
\]
Set $r_0=\tanh(\rho/2)$ and $\tau=1-r_0$. The points $r_0\zeta,\zeta/r_0$
correspond to $i,-i/r_0$. For the Euclidean unit normal $(N_h,N_y)$
at $(w,y)$ the two endpoints $w\pm yN_h/(1\mp N_y)$ tend to
$\gamma(\zeta)\in\C$. Hence $|N_h|>0$ eventually and
\[
 \pm\frac{2yN_h}{|N_h|^2}=U(r_0\zeta)-U(\zeta/r_0)
 =2i\tau\dot\gamma+o(\tau).
\]
Since $w\to\gamma(\zeta)$ and $N_h/|N_h|\to\pm n(\gamma)$,
the bound $y^{-1}\le Ce^\rho$ gives
\[
 H=\frac{\Re(\overline{N_h}V(w))}{y}+O_V(1),\qquad
 \limsup_{\rho\to\infty}e^{-\rho}|H|
 \le C\big|\Re(\overline{n(\gamma)}V(\gamma))\big|
 \quad\text{a.e.}
\]
Use $e^{-\rho}|H|\le C_V$ on the translated unit annulus.
Reverse Fatou in \eqref{C:comm} gives \eqref{C:trace}.
\qed

\subsection{Proof of Lemma~\ref{B:l:frame}}\proofdestination{B:l:frame}

\noindent By \eqref{A:end-vanish}, $X_u=(1-|w|^2)^2|P(w)|\in C_0(\D)$.
For the closed stabilizer $G$ of $P$, invariance of the hyperbolic
metric gives, at any $w$ with $X_u(w)>0$,
\[
 X_u(\alpha w)=(1-|w|^2)^2|(\alpha^*P)(w)|=X_u(w)
 \quad(\alpha\in G),\qquad
 Gw\subset\{X_u\ge X_u(w)\}\Subset\D .
\]
Properness makes $G$ compact. Move the fixed circumcenter of an
orbit to zero and use the transformed $P$. An infinite closed
subgroup of rotations contains every rotation, so
\[
 e^{2i\theta}P(e^{i\theta}w)=P(w)
 \quad\Longrightarrow\quad (e^{in\theta}-1)P_n=0
 \quad(n\ge2,\ \theta\in\R),
\]
contrary to $P\ne0$. For a one-parameter group $\alpha_t$,
\[
 \frac{d}{dt}\alpha_t^*P
 =\alpha_t^*\left(\left.\frac{d}{ds}\alpha_s^*P\right|_{s=0}\right).
\]
Thus a zero orbit derivative forces $\alpha_t\in G$, hence $\alpha_t=\id$.
\qed

\subsection{Proof of Lemma~\ref{reg:factor}}\proofdestination{reg:factor}

\noindent A bounded left inverse of $J_{\rm B}$ on $C_0(\D)$ is
\[
 Tf(z)=\frac3\pi\int_\D \frac{f(w)}{(1-z\bar w)^4}\,dA(w).
\]
Compactly supported inputs give little Bers functions, and
\[
 \int_\D |1-z\bar w|^{-4}\,dA(w)=\pi(1-|z|^2)^{-2}
 \quad\Longrightarrow\quad
 \|Tf\|_{\rm B}\le3\|f\|_\infty .
\]
On monomials,
\[
 TJ_{\rm B}(w^n)=3\binom{n+3}{3} z^n\int_0^1 t^n(1-t)^2\,dt=z^n.
\]
Radial approximation and Taylor truncation give $TJ_{\rm B}=\mathrm{Id}$
on $\mathcal B_0$.

On the one-point compactification of $\D$ put $f_0=f-f(\infty)$.
For $a,b\in\{1,i\}$ apply Grothendieck's inequality
\cite[Theorem 2.1]{Pi} to the real bilinear forms
\[
 (f,g)\longmapsto Q(T(af_0),T(bg_0)),\qquad
 f,g\in C(\D\cup\{\infty\},\R).
\]
For the resulting pairs of probability measures $(\lambda_{ab},\nu_{ab})$
put
\[
 \mu=\tfrac18\sum_{a,b}(\lambda_{ab}+\nu_{ab})|_\D .
\]
Take $f,g$ to be the real and imaginary components of $J_{\rm B}U,J_{\rm B}V$.
Summing the four bounds gives the asserted inequality.
For $H$ viewed as a real Hilbert space,
\[
 \|J_{\rm B}:H\to L^2(\mu)\|_{\rm HS}^2
 =2\int_\D(1-|w|^2)^4\sum_{n\ge2}\frac{D_n}{4}|w|^{2n-4}\,d\mu(w)
 =3\mu(\D).
\]
The induced form on $\overline{J_{\rm B}H}\subset L^2(\mu)$ is bounded.
For its operator $A$ the restriction to $H$ has trace-class
operator $J_{\rm B}^*AJ_{\rm B}$.
\qed

\subsection{Proof of Lemma~\ref{st:flux}}\proofdestination{st:flux}

\noindent Write $(N_h,N_y)$ for the Euclidean unit normal at $(w,y)\in S$.
Along any escaping sequence $(w_j,y_j)$ the convex hull bound gives
\[
 y_j\to0,\qquad |w_j-a_j|=\operatorname{dist}(w_j,\Gamma)\le y_j
\]
for a nearest $a_j\in\Gamma$. Rotate the tangent at $a_j$ to the real
axis by $\omega_j$. Smoothness of $\Gamma$ gives spherical Hausdorff
convergence
\[
 \omega_j(\Gamma-a_j)/y_j\longrightarrow\R\cup\{\infty\}.
\]
The rescaled hulls converge locally to the vertical plane.
Curvature bounds give tangent convergence, and the end is connected.
Thus for one $\sigma\in\{-1,1\}$,
\[
 N_h(w,y)=\sigma\mathbf n(a)+o(1)\qquad(y\downarrow0)
\]
uniformly for nearest $a\in\Gamma$.

Extend $V$ smoothly to the plane with compact support. The horizontal
lift in the proof of Lemma~\ref{C:flux} gives the normal speed $H$ at
height zero. By \eqref{C:augeq} and boundedness of the graph derivative,
\[
 LH=Db[V]\chi,\qquad
 yH=\Re(\overline{N_h}V(w))+O_V(y)
     =\sigma V(a)\cdot\mathbf n(a)+o(1).
\]
Two extensions of the same trace velocity differ by $O(y)$ on $S$.
For their speeds $H_i$ and scalar derivatives $d_i$, \eqref{G:bounded} gives
\[
 H_1-H_2\in L^\infty,\quad L(H_1-H_2)=(d_1-d_2)\chi,\quad
 d_1-d_2=\langle H_1-H_2,L\phi\rangle=0 .
\]
For $V\cdot\mathbf n>0$ put $u=\sigma H/\phi$. Lemma~\ref{C:decay} gives
\[
 u\longrightarrow+\infty,\qquad
 \operatorname{div}_g(\phi^2\nabla_g u)
 =\sigma(\phi LH-HL\phi)=\sigma Db[V]\chi\phi .
\]
If $\sigma Db[V]\le0$, the interior minimum forces $u$ to be constant
by the strong minimum principle. Hence $\sigma Db[V]>0$.
Apply this also to $V_0$ to obtain \eqref{st:formula}.
\qed

\subsection{Proof of Lemma~\ref{C:collar}}\proofdestination{C:collar}

\noindent Near $\T$ use inward depth $y$ and write
\[
 \Psi_t((1-y)e^{i\theta})
 =(1-yA_t(\theta,y))e^{i\Theta_t(\theta,y)},\qquad A_0=1,\quad
 \Theta_0(\theta,y)=\theta .
\]
Here $A_t$ is smooth and positive since $\Psi_t$ preserves $\T$.
For the new depth $D_t$ put $\vartheta_t(\theta)=\Theta_t(\theta,D(\theta))$.
On $\overline J$,
\[
 \vartheta_t'=1+O(|t|),\qquad
 D_t(\vartheta_t(\theta))=D(\theta)A_t(\theta,D(\theta)).
\]
The angle is fixed near $\partial J$. Inversion gives, for
$k\ge0$ and $|\nu|\ge1$,
\[
 \|D_t-D\|_{C^k}\le C_k d|t|,\qquad
 \|\partial_t^\nu D_t\|_{C^k}\le C_{k,\nu}d .
\]
Take $\xi\in C_c^\infty((-1,1))$ with $\xi(0)=1$. In $K$ set
\[
 B_t(\theta,y)=\left(\theta,y+(D_t-D)(\theta)
       \xi\!\left(\frac{y-D(\theta)}{c_3d}\right)\right)
\]
and extend by the identity. The radial derivative is $1+O(|t|)$.
Each spatial derivative of first order costs at most $C/d$ on
the cutoff, giving both bounds.
\qed

\section{Gaussian limits and estimates for insertions}\label{app:sampling}

\subsection{Proof of Lemma~\ref{B:tangent}}\proofdestination{B:tangent}

\noindent Fix $\kappa$ and the flow $T_t$ of a smooth field $v$.
By \eqref{A:RN}, $e^{-C|t|}\le r_t\le e^{C|t|}$. Approximation by
bounded continuous functions yields, for $1\le p<\infty$,
\[
 \rho_v\circ T_{-t}\to\rho_v,\qquad
 \frac{r_t-1}{t}=\frac1t\int_0^t \rho_v\circ T_{-s}\,ds+O(|t|)
                   \to\rho_v \quad\text{in }L^p.
\]
Thus change of variables gives, for bounded $\Phi$,
\[
 t^{-1}(\Phi\circ T_t-\Phi)\longrightarrow D_v\Phi\ \text{in }L^1
 \quad\Longrightarrow\quad \E D_v\Phi=\E(\Phi\rho_v).
\]

For a disk profile $P$ put $P_n=[z^{n-2}]P$ and, for a real angular
field $v$ with Fourier coefficients $v_n$, put
\[
 \ell_v(P)=4\Im\sum_{n\ge2}P_n\overline{v_n},\quad
 G(v,w)=4\Re\sum_{n\ge2}D_n v_n\overline{w_n}.
\]
Call $v$ compact in line coordinates if its support avoids
$L_0^{-1}(\infty)=1$. For such a field the proof of
Lemma~\ref{A:increment} gives
\[
 V=(L_0)_*v,\qquad
 \ell_v(P)=\ell_V((L_0^{-1})^*P).
\]
Let $D_{i,v},\rho_{i,v}$ denote the derivative and score of $(\alpha_i)_*v$.
For a fixed field compact in line coordinates,
\begin{equation}\label{B:score}
 \kappa\rho_{i,v}=\ell_v(P_i)+O(\kappa)
\end{equation}
uniformly by \eqref{A:stress}.

\smallskip\noindent\emph{Derivatives of the coefficients.}
For the flow $\varphi_t^v$ let $a_t,b_t$ be the blocks in
Section~\ref{A:grunskysec}. Set $B=B(P)$ and
$B(t)=B(\mathcal A_{\varphi_t^v}P)$. Transport of the negative
frequency graph gives for smooth weldings
\[
 B(t)(\bar b_t B+\bar a_t)=a_tB+b_t .
\]
For general profiles use radial approximation and the continuity
in Section~\ref{A:actionsec}. The contractions converge weakly
by entries. Compactness of $\bar b_t$ gives weak convergence of
the product. Entrywise differentiation yields
\begin{equation}\label{B:db}
 \begin{aligned}
 D_v B&=K_vB+A_v-B\bar K_v-B\bar A_vB,\\
 (K_v)_{mn}&=i\sqrt{mn}\,v_{m-n},\qquad
 (A_v)_{mn}=-i\sqrt{mn}\,v_{m+n}.
 \end{aligned}
\end{equation}
Indeed, before taking quotients write
\[
 B(t)-B=(a_t-1)B+b_t-B(t)(\bar a_t-1)-B(t)\bar b_tB .
\]
Differentiate $e^{inx}/\sqrt n$ after composition in $H^1$.
For the coordinate vector $e_n$, use the inverse identity of
Section~\ref{A:grunskysec} for rows as well as columns,
\[
 \begin{gathered}
 C_{\varphi_t^v}^*=J_{\pm}C_{(\varphi_t^v)^{-1}}J_{\pm},\\
 \|(a_t-1)e_n\|+\|(a_t^*-1)e_n\|\le C_v |t| n^{3/2}.
 \end{gathered}
\]
By the proof of Lemma~\ref{A:increment}, $b_t/t\to A_v$
in trace norm. Together with $B(t)\rightharpoonup B$ this gives
\eqref{B:db}. In \eqref{A:grdiag} we obtain
\[
 |P_n(t)-P_n|\le C_v |t| n^4,\qquad
 \left.D_v P_n\right|_{P=0}=6i v_n\sum_{j+k=n}jk=iD_n v_n ,
\]
where $P_n(t)$ denotes the transformed coefficient.
Hence $D_v\ell_w$ is bounded
and continuous in $P$, with $D_v\ell_w(0)=G(v,w)$.
At each fixed time the transformed profile agrees almost surely
with reconstruction. Dominated convergence gives the strong derivatives.

\smallskip\noindent\emph{The marked point.}
For $\alpha\in\operatorname{Aut}(\D)$ put $F=f\circ\alpha$ and
$a=\alpha^{-1}(0)$. For a real trigonometric polynomial $v$, set
\[
 c_a=\begin{cases}0,&|a|\le3/4,\\ v(\arg a),&|a|>3/4,\end{cases}
 \qquad \tilde v=v-c_a,\qquad \ell_{\tilde v}=\ell_v .
\]
Extend $iz(\sum_n v_n z^n-c_a)$ with a radial cutoff vanishing
near zero and equal to one near $\T$. Take this extension $\eta$ with
\[
 \supp\db\eta\subset
 \begin{cases}
  \{7/8<|z|<15/16\},&|a|\le3/4,\\
  \{1/4<|z|<1/2\},&|a|>3/4.
 \end{cases}
\]
Write $A_F=a_\kappa\Sf F+(F'/F)^2$. Apply Cauchy--Green as in
\eqref{A:stress} to $f(r\alpha)$ and let $r\uparrow1$.
Since $\Sf\alpha=0$ and $\eta$ is holomorphic near the mark,
\[
 \begin{aligned}
 \rho_{\alpha_*\tilde v}
 &=-\frac2\pi\Re\left(\int_\D A_F\,\db\eta\,dA
                   +\pi\operatorname{Res}_{z=a}(\eta A_F)\right),\\
 -\frac4\pi\Re\int_\D \Sf F\,\db\eta\,dA&=\ell_{\tilde v}(\Sf F).
 \end{aligned}
\]
Koebe's quarter theorem bounds $|F'/F|$ on $\supp\db\eta$.
The residue vanishes for $|a|\le3/4$. Otherwise distortion and
$\eta(a)=O_v(1-|a|)$ give
\[
 \operatorname{Res}_{z=a}(\eta A_F)
   =\eta'(a)+\eta(a)F''(a)/F'(a)=O_v(1).
\]
For $X=\ell_v(\Sf F)$ and $D=D_{\alpha_*\tilde v}$,
\eqref{B:db} and conjugation thus give uniformly in $\alpha$
\[
 \kappa\rho_{\alpha_*\tilde v}=X+O_v(\kappa),\qquad
 DX=(D_{\tilde v}\ell_v)(\Sf F)=O_v(1).
\]
For $v=\cos 2x,\sin 2x$ respectively, $X=2\Im\Sf F(0),2\Re\Sf F(0)$.
Apply the directional identity to $e^{uX}$, bounded for $u\in\R$ fixed.
Then
\[
 \left|\E[Xe^{uX}]-\kappa u\E[(DX)e^{uX}]\right|\le C\kappa\E e^{uX}
 \quad\Longrightarrow\quad
 \log\E e^{uX}\le C\kappa(|u|+u^2).
\]
Use $u=\pm c_0 x/\kappa$ for small $c_0>0$ and enlarge the
prefactor when $x=O(\kappa)$. Markov's inequality gives
\begin{equation}\label{D:pointtail}
 \sup_{\alpha\in\operatorname{Aut}(\D)}
 \Prob_\kappa\{|\Sf(f\circ\alpha)(0)|>x\}
       \le C e^{-cx^2/\kappa},\qquad x\ge0,\quad 0<\kappa\le4 .
\end{equation}
Recentering at $z$ and integrating the tail gives
\[
 \E |(\Sf F)(z)|^2\le C\kappa(1-|z|^2)^{-4}.
\]
Cauchy's formula at radius $1-1/n$ proves \eqref{B:jetbound}.
In particular for $r<1$,
\[
 \sup_\alpha\E\sup_{|z|\le r}|\Sf(f\circ\alpha)(z)|
      \le C\sqrt\kappa\sum_{n\ge2}n^2r^{n-2}=o(1).
\]

\smallskip\noindent\emph{One and two sampled centers.}
For smooth fields $v$, put $X_{i,v}=\ell_v(P_i)/\sqrt\kappa$.
By \eqref{B:jetbound},
\[
 \sup_\alpha\|\ell_v(\Sf(f\circ\alpha))/\sqrt\kappa\|_2
       \le C\sum_{n\ge2}n^2|v_n|<\infty .
\]
Take finitely many fields compact in line coordinates. For a
bounded smooth $\Phi=\Phi((X_{i,w})_w)$ with bounded first
derivatives, \eqref{B:score} gives
\[
 \E X_{i,v}\Phi
 =\sqrt\kappa\,\E D_{i,v}\Phi+O(\sqrt\kappa)
 =\sum_w \E[(D_v\ell_w)(P_i)\,\partial_w\Phi]+O(\sqrt\kappa).
\]
The coefficients converge in $L^1$ to $G(v,w)$ uniformly in $i$
since $P_i\to0$ locally in probability.

For a test of two blocks put
\[
 \Phi_{ij}=\Phi\big((X_{i,w})_w,(X_{j,w})_w\big),\qquad
 |i-j|_m=\min\{|i-j|,m-|i-j|\}.
\]
Fix the rotation. For a large fixed integer $a$,
\[
 \frac{1}{m^2}\sum_{|i-j|_m\le a}\E|X_{i,v}\Phi_{ij}|
     \le\frac{2a+1}{m}\|\Phi\|_\infty\sup_i\|X_{i,v}\|_2 .
\]
For fixed $j$, split the remaining $i$ into a bounded number
of subgrids with disjoint support boxes also missing the test box
at $j$. Pass to $L^1$ directional quotients in \eqref{A:flow-diff}.
Then
\[
 \sum_{i:\,|i-j|_m>a}|D_{i,v}\ell_w(P_j)|\le C,\qquad
 \frac1{m^2}\sum_j\sum_{i:\,|i-j|_m>a}
       \E|D_{i,v}\ell_w(P_j)|\le C/m .
\]
Writing $\partial_{1,w}$ for differentiation in the first block,
the chain rule gives
\[
 \E[X_{I,v}\Phi_{IJ'}]=
 \sum_w \E[(D_v\ell_w)(P_I)(\partial_{1,w}\Phi)_{IJ'}]
             +O(\sqrt\kappa+m^{-1}),
\]
and likewise for $J'$ in the second block.
The second moment bounds give tightness and uniform integrability
of first moments. For one and two centers respectively, set
\[
 \Sigma_1=(G(v,w))_{v,w},\qquad
 \Sigma_2=\operatorname{diag}(\Sigma_1,\Sigma_1).
\]
For the characteristic function $\phi$ of any subsequential limit,
exponential tests give
\[
 \nabla\phi(\xi)=-\Sigma_j\xi\,\phi(\xi),\quad \phi(0)=1
 \quad\Longrightarrow\quad \phi(\xi)=e^{-\xi^\top\Sigma_j\xi/2}
 \qquad(j=1,2).
\]

For any trigonometric polynomial $v$, the marked-point estimate gives
\[
 \kappa^{-1}\E\ell_v(\Sf F)^2
   =\E (D_{\tilde v}\ell_v)(\Sf F)+O_v(\sqrt\kappa)
   =G(v,v)+o(1)
\]
uniformly in $\alpha$. Indeed $c_a$ stays bounded and
$G(1,v)=0$. The $L^2$ bound for the Fourier tails extends this
limit to each smooth $v$.

Subtract the M\"obius field matching the two-jet at zero,
\[
 b(x)=v(0)+v'(0)\sin x+v''(0)(1-\cos x),\qquad
 v_\delta(x)=\chi(x/\delta)(v(x)-b(x))
\]
with the cutoff of Section~\ref{tight:sec}. Since $v-b=O(|x|^3)$,
\[
 \begin{aligned}
 \|v-b-v_\delta\|_{W^{2,2}(\T)}&\le C_v\delta^{3/2},\\
 \lim_{\kappa\downarrow0}\sup_\alpha
 \kappa^{-1}\E\ell_{v-v_\delta}(\Sf(f\circ\alpha))^2
 &=G(v-b-v_\delta,v-b-v_\delta)\longrightarrow0
 \qquad(\delta\downarrow0).
 \end{aligned}
\]
This extends both limits to all smooth fields.
For $v^{\rm c}(x)=\cos(nx)$ and
$v^{\rm s}(x)=\sin(nx)$,
\[
 (\ell_{v^{\rm c}},\ell_{v^{\rm s}})(P)=2(\Im P_n,\Re P_n),\qquad
 \big(G(v^j,v^k)\big)_{j,k\in\{{\rm c},{\rm s}\}}=D_n\id .
\]
Distinct modes are orthogonal. Thus each real component has limiting
variance $D_n/4$ after division by $\sqrt\kappa$.
\qed

\subsection{Proof of Lemma~\ref{dst:trunc}}\proofdestination{dst:trunc}

\noindent Put $P=\Sf(G(\widehat s\,\cdot))$, $P_0=\Sf g_\circ$ and $q=s/\widehat s$.
Take solutions
\[
 y_2^0=(g_\circ')^{-1/2},\quad y_1^0=g_\circ y_2^0,\qquad
 (y_i^0)''+P_0 y_i^0/2=0,\quad y_i''+P y_i/2=0
\]
with matching data at zero. Then $y_1/y_2$ is a M\"obius
postcomposition of $G(\widehat s\,\cdot)$. Variation of constants gives
\[
 y_i(z)=y_i^0(z)-\tfrac12\int_0^z
 K(z,w)(P-P_0)(w)y_i(w)\,dw,\qquad
 K(z,w)=y_1^0(z)y_2^0(w)-y_2^0(z)y_1^0(w).
\]
The Wronskian $(y_1^0)'y_2^0-y_1^0(y_2^0)'$ equals one.
Compactness of the smooth family gives $|K(z,w)|\le C|z-w|$
and $\inf|y_2^0|>0$ uniformly. On $|z|\le q$, the integral
operator has supremum norm at most
\[
 C\delta_\kappa\sup_{R\le q}\int_0^R\frac{R-t}{(1-t)^2}\,dt
 \le C\delta_\kappa\log\frac1{1-q}=o(1).
\]
Here $1-q=\kappa^N/(2\widehat s)$ and $\delta_\kappa L_\kappa\to0$.
Inverting by a geometric series gives uniformly on $q\overline\D$
\[
 y_i-y_i^0=o(1),\qquad |y_2|\ge c>0,\qquad
 (y_1/y_2)'=1/y_2^2=g_\circ'+o(1).
\]
Thus $\|(y_1/y_2)(q\,\cdot)-g_\circ\|_{C^1}\to0$. Convergence
at the uniformly separated triple gives the same limit after
the remaining M\"obius normalization.
\qed

\subsection{Directional scores and common versions along the flows}\label{motion:joint}\label{early:joint}

Let $v_i$ be the two commuting fields of Proposition~\ref{C:right}
in a chart $\alpha=M_{\zeta,\varepsilon}L_0$, $0<\varepsilon\le1$. Write
$D_i,\rho_i$ for the derivatives and scores of $w_i=\alpha_* v_i$.
We allow the $v_i$ to range over a compact smooth family with
supports uniformly separated from $1$.

\begin{lemma}\label{C:scores}
Uniformly in these charts and fields,
\[
 \|\rho_i\|_\infty+\|D_j\rho_i\|_\infty\le C/\kappa .
\]
\end{lemma}
\begin{proof}
Use the order-$20$ Taylor extension in logarithmic coordinates,
pushed to a field $\eta_i$ supported off $[0,1]$ in the disk.
Then $\db\eta_i=O(y^{20})$ for $y=1-|z|$.
Normalize $F=f\circ\alpha$ affinely by $F(0)=0$, $F'(0)=1$.
For $a_0=\alpha^{-1}(0)\in[0,1]$ set $U=F-F(a_0)$. By \eqref{A:stress},
\[
 \rho_i=-\frac2\pi\Re\int_\D
 \left(a_\kappa\Sf F+(F'/U)^2\right)\db\eta_i\,dA .
\]
Koebe and the Schwarzian bound give $|\rho_i|\le C/\kappa$.
Let $V$ be the Cauchy transform of $\beta=F_*(-\db\eta_j)$
extended by zero. Distortion and splitting the kernel at radius
one give
\[
 |F'|\le Cy^{-3},\quad \|\beta\|_1\le C\int_\D y^{20-6}\,dA,
 \qquad \|V\|_\infty\le C(\|\beta\|_\infty+\|\beta\|_1)\le C .
\]
The straightening velocity fixing infinity differs from $V$ by
an affine field, which drops out of both terms. Since $\eta_j(a_0)=0$,
modulo infinitesimal scaling we have
\[
 D_j U=V(F)-V(F(a_0))+F'\eta_j,\qquad
 \db(D_j U)=-F'\db\eta_j+F'\db\eta_j=0.
\]
Thus Cauchy's formula, Koebe and distortion give on $\supp\db\eta_i$
\[
 \begin{gathered}
 |\partial_z^k D_j U|\le C y^{-3-k}\quad(0\le k\le3),\qquad
 |U|\ge cy|F'|\ge c'y^2 ,\\
 |F^{(l+1)}/F'|\le C y^{-l},\qquad
 |D_j(F^{(l+1)}/F')|\le C y^{-5-l}\quad(l=1,2).
 \end{gathered}
\]
Consequently
\[
 |D_j[(F'/U)^2]|+|D_j\Sf F|\le C y^{-7},\qquad
 |D_j\rho_i|\le (C/\kappa)\int_\D y^{20-7}\,dA .
\]
The same estimates along the flow give strong directional derivatives.
\end{proof}

\smallskip\noindent\emph{Versions along both flows.}
For insertions $T_a$ of Section~\ref{tight:sec}, composition
and the score series in \eqref{A:RN} give jointly measurable densities
$r_a$ before completion. For any finite deterministic parameter
measure $\sigma$ and measurable $H\ge0$,
\[
 \iint H(T_a\omega,a)\,d\nu_\kappa(\omega)\,d\sigma(a)
 =\iint H(\omega,a)r_a(\omega)\,d\nu_\kappa(\omega)\,d\sigma(a).
\]
Since $r_a>0$ almost everywhere, equivalence extends this identity
to the completion, also at each fixed grid rotation.

Fix the initial insertion $T_0$ at a center. Write $\Phi_t$ for
the right action of the two commuting flows, with $t=(t_1,t_2)$
in a compact box about zero. Set
\[
 T_t=\Phi_t T_0,\qquad Y_t=T_t\omega,\qquad
 K(t)=\kappa\log r_t(Y_t),\qquad w(t)=t_1w_1+t_2w_2 .
\]
Evaluate scores on the straightened pairs along the orbit.

\begin{lemma}\label{motion:versions}
A continuous version of $K$ is
\begin{equation}\label{motion:version}
 \overline K(t)=K(0)+\kappa\int_0^1\rho_{w(t)}(Y_{\theta t})\,d\theta .
\end{equation}
Almost surely, simultaneously for $t,t'$ in the box,
\begin{equation}\label{motion:affine}
 \left|\overline K(t)-\overline K(t')
     -\kappa\sum_j (t_j-t_j')\rho_{w_j}(Y_{t'})\right|
     \le C|t-t'|^2 .
\end{equation}
\end{lemma}

\begin{proof}
For successive disk changes $\Psi_1,\Psi_2$ with straightenings
$W_1,W_2$ and initial map $F$, the composition rule gives
\[
 \mu_{W_2\circ W_1}=F_*\mu_{(\Psi_1\circ\Psi_2)^{-1}},\qquad
 \db(W_2 W_1 F\Psi_1\Psi_2)=0 .
\]
Use the commuting extensions of Section~\ref{geo:thin}.
The jets vary continuously by \cite{AB}, and the scores by uniform
summation in Appendix~\ref{A:app-analytical}. At fixed times both
agree almost surely with reconstruction.

Write $d_v$ for the density of $\Phi_v$. For fixed $t,t'$ put
$v=t-t'$. By the cocycle and \eqref{A:RN},
\[
 \begin{aligned}
 r_t&=d_v\,(r_{t'}\circ\Phi_{-v}),\\
 K(t)-K(t')&=\kappa\log d_v(Y_t)
   =\kappa\int_0^1 \rho_{w(v)}(Y_{t'+s v})\,ds
       \qquad\text{almost surely}.
 \end{aligned}
\]
Here $\Phi_{-\theta v}Y_t=Y_{t'+(1-\theta)v}$, and equivalence
and Fubini allow straightened pairs inside the integral.
Taking $t'=0$ proves \eqref{motion:version}. Apply the increment
formula on a countable dense set of pairs, then use continuity.
Lemma~\ref{C:scores} gives uniformly in the initial insertion
\[
 \kappa|\rho_{w(v)}(Y_{t'+s v})
              -\rho_{w(v)}(Y_{t'})|\le C s |v|^2 ,
\]
which yields \eqref{motion:affine}.
\end{proof}

Use $K$ for this version. At a fixed output apply the same argument
to the inverse paths in \eqref{A:RN}, using
\[
 r_t(\omega)=d_t(\omega)\,r_0(\Phi_{-t}\omega).
\]
Restricted profiles vary continuously in Bers norm. For unrestricted
profiles use local uniform convergence and finite determinant
compressions. For any continuous orbit test $H$ and countable
dense set $D$ in the time box,
\[
 H(t)=\lim_{s\to t,\ s\in D}H(s),\qquad
 \sup_t H(t)=\sup_{s\in D}H(s).
\]
These versions are jointly measurable by approximation on $D$.
For additional parameters the almost sure statements hold for
$\nu_\kappa\otimes\sigma$-almost every input and parameter pair.

\subsection{Radial restriction and the actual level}\label{C:restrict}

\noindent Lift an input near zero by a holomorphic exterior Bers
section with coefficient $\mu$. For a fixed exterior extension
$\Theta$ of $\psi$ put $\tau=\overline{\Theta_z}/\Theta_z$.
Right composition gives the coefficient
\[
 \frac{\mu_\Theta+(\mu\circ\Theta)\tau}
      {1+\overline{\mu_\Theta}(\mu\circ\Theta)\tau}.
\]
Its Bers projection is $\mathcal A_\psi$ since the exterior
self-map has boundary values $g_{\rm out}^{-1}f$ up to a left
M\"obius factor. Holomorphy, the bound $6$ and Cauchy's estimate
give on a smaller ball about zero
\[
 \sup_\psi\|\mathcal A_\psi(P)-\mathcal A_\psi(Q)\|_{\rm B}
 \le C\|P-Q\|_{\rm B}.
\]
For smooth $\psi$, radial approximation preserves the little Bers space.

Take $0<r<R<1$ with $(1-R)/(1-r)$ small, $P=\Sf F$ and
$l=r/R$. Write $P_R=S_RP$ and $P_{\rm out}=S_r\mathcal A_\psi(P)$.
Suppose the disk extensions $\Psi$ of $\psi$ and their inverses
are conformal on $\T$ with common $C^2$ and dilatation bounds.

\begin{lemma}\label{D:buffer}
Uniformly over all univalent $F$ and these changes,
\begin{equation}\label{C:buffer}
 \|P_{\rm out}-S_l\mathcal A_\psi(P_R)\|_{\rm B}
       \le C(1-R)/(1-r).
\end{equation}
\end{lemma}

\begin{proof}
Choose a radial cutoff $\chi$ equal to one on $|z|\le l$,
zero near $\T$, with $|\nabla\chi|\le C/(1-l)$. Set
\[
 \Psi_R(z)=\Psi(z)+\chi(z)\big(R^{-1}\Psi(Rz)-\Psi(z)\big),
 \qquad R\Psi_R(lz)=\Psi(rz).
\]
The parenthesis is $O(1-R)$ in $C^1$. Thus $\Psi_R$ is a
diffeomorphism and, by inverse differentiation,
\[
 \|\Psi_R-\Psi\|_{C^1}+\|\Psi_R^{-1}-\Psi^{-1}\|_{C^1}
 \le C(1-R)/(1-r).
\]
For the two straightening coefficients extended by zero,
\[
 \beta=F_*\mu_{\Psi^{-1}},\qquad
 \beta_R=(F(R\,\cdot))_*\mu_{\Psi_R^{-1}},
\]
we have
\[
 \begin{aligned}
 |(\beta_R-\beta)(F(z))|
 &=|\mu_{\Psi_R^{-1}}(z/R)-\mu_{\Psi^{-1}}(z)|
    \le C(1-R)/(1-r) &&(|z|<R),\\
 |\beta(F(z))|&\le C(1-R) &&(R\le|z|<1)
 \end{aligned}
\]
since $\mu_{\Psi^{-1}}|_{\T}=0$.
For the corresponding sphere solutions $W,W_R$, let
$g=W F\Psi(r\,\cdot)$ and $V=W_R\circ W^{-1}$. Then
\[
 Vg=W_R F(R\Psi_R(l\,\cdot)),\qquad
 \Sf(Vg)=S_l\mathcal A_\psi(P_R),\qquad
 \eta:=\|\mu_V\|_\infty\le C\|\beta_R-\beta\|_\infty .
\]
Both $g$ and $Vg$ are conformal. For $\eta>0$ use normalized
solutions $V_\lambda$ with $\mu_{V_\lambda}=\lambda\mu_V/\eta$.
On $|\lambda|<1$ the holomorphic map $\lambda\mapsto\Sf(V_\lambda g)$
has Bers norm at most $6$. Schwarz's lemma gives
\[
 \|\Sf(Vg)-\Sf g\|_{\rm B}\le12\eta .\qedhere
\]
\end{proof}

\subsubsection{Moments and the expansion in depth}\label{C:moment}

For any automorphism $\alpha$ and $0<R<1$, set
$Z=S_R\Sf(f\circ\alpha)/\sqrt\kappa$, where
$S_RP(w)=R^2P(Rw)$. Applying \eqref{B:jetbound} at the origin
after recentering at $Rw$, and using
$R(1-|w|^2)\le 1-R^2|w|^2$, gives
\begin{equation}\label{D:dualbound}
 \sup_{w\in\D}\E |J_{\rm B}Z(w)|^2\le C .
\end{equation}
For continuous real linear and bilinear tests on $\mathcal B_0$,
Hahn--Banach on $C_0(\D)$ and Lemma~\ref{reg:factor} give
\[
 \E|\ell Z|^2\le C\|\ell\|^2,\qquad \E|A[Z,Z]|\le C\|A\| .
\]

For $0<\varepsilon\le1$ use the embedding $p_d$ of
Section~\ref{tight:sec}. With $q=(2-\varepsilon)/(2+\varepsilon)$,
$r=1-\varepsilon d$ and $D_w=1-q^2+\varepsilon d q(q-w)$,
\begin{align*}
 p_d(w)-w&=\frac{\varepsilon d(q-w)(1-qw)}{D_w},\\
 1-|p_d(w)|^2&=\frac{(1-q^2)
 \{r^2(1-q^2)(1-|w|^2)+(1-r^2)|1-qw|^2\}}{|D_w|^2}.
\end{align*}
For small fixed $d_*$ we have $|D_w|\asymp\varepsilon$
on $0\le d\le d_*$, $w\in\D$. Put
$r_w=1-|w|$, $b_w=|1-w|^2+\varepsilon^2$.
Since $|1-qw|^2\asymp b_w$ and $|q-w|\le|1-qw|$,
the same formulas give
\begin{equation}\label{motion:path}
 \begin{aligned}
 1-|p_d(w)|&\asymp r_w+d b_w,&
 |\partial_d p_d(w)|&\le C b_w,\\
 |p_d'(w)|+|\partial_d p_d'(w)|&\le C,&
 \|p_d-\id\|_{C^1(\overline\D)}&\le C d.
 \end{aligned}
\end{equation}

Fix $D>0$ and a random little Bers function $W_\kappa$ with
$\sup_w\E|J_{\rm B}W_\kappa(w)|^2\le C$. Then
\begin{equation}\label{motion:movemoment}
 \left\|\sup_{0\le d\le D\kappa}
  |J_{\rm B}((p_d^*-1)W_\kappa)(w)|\right\|_{L^2(\Prob)}
 \le C_D\min\{1,\kappa/r_w\}.
\end{equation}
Indeed $\|W_\kappa'(\zeta)\|_{L^2(\Prob)}\le C(1-|\zeta|)^{-3}$
by Cauchy's formula. Differentiating $W_\kappa(p_v(w))p_v'(w)^2$
and applying Minkowski's inequality bounds the left side by
\[
 C r_w^2\int_0^{D\kappa}
 \left(\frac{b_w}{(r_w+vb_w)^3}+
       \frac{1}{(r_w+vb_w)^2}\right)\,dv .
\]
The first integral including $r_w^2$ is at most both $1/2$
and $C_D\kappa/r_w$. The second is $O_D(\kappa)$.

Let $R$ vary in a deterministic compact smooth family in a gauge of
Lemma~\ref{nec:trace}. Write $X_z=(\partial_z\mathcal F,\mathcal F)$
and $X'_z=D_P X_z$. Take random $Q$ in $\mathcal B_0$ with
\[
 Q=R+\sqrt\kappa W_\kappa+O_{\Prob}(\kappa L_\kappa),\qquad
 \|W_\kappa\|_{\rm B}=O_{\Prob}(\sqrt{L_\kappa}),
\]
where the remainder is in Bers norm. The velocity is given by
\begin{align*}
 \dot p_0(w)&=\left.\partial_d p_d(w)\right|_{d=0}
     =\frac{\varepsilon(q-w)(1-qw)}{1-q^2}
       \xrightarrow[\varepsilon\to0]{}\frac{(1-w)^2}{2},\\
 \dot R&=\left.\partial_d(p_d^* R)\right|_{d=0}
       =\dot p_0 R'+2\dot p_0'R .
\end{align*}
By Schwarz--Pick, the profiles are in the gauge simultaneously
with probability tending to one. Extend the tests by zero outside.

\begin{lemma}\label{D:drift}
On a fixed small closed height interval $Z_0$,
\begin{equation}\label{motion:drift}
 \sup_{z\in Z_0,\,0\le d\le D\kappa}
 \left|X_z(p_d^*Q)-X_z(Q)-dX'_z(R)\dot R\right|
       =o_{\Prob}(\kappa).
\end{equation}
\end{lemma}

\begin{proof}
Put $W=W_\kappa$, $W_d=p_d^*W$ and $A_z=D_P^2X_z(R)$.
Smoothness and Lemma~\ref{nec:trace} with $\xi=3/4$ give uniformly
\[
 p_d^*R=R+d\dot R+O_{\rm B}(d^2),\qquad
 |X'_z(R)(p_d^*-1)(Q-R)|
   =O_{\Prob}(\kappa^{3/4}\sqrt{\kappa L_\kappa}).
\]
For a bilinear test $A$ put $B_d(A)=A[W_d,W_d]-A[W,W]$.
Taylor's formula at $R$ gives
\[
 X_z(p_d^*Q)-X_z(Q)-dX'_z(R)\dot R
 =\tfrac\kappa2 B_d(A_z)+o_{\Prob}(\kappa),
\]
since the quadratic cross terms and cubic remainders are
$O_{\Prob}(\kappa^{3/2}L_\kappa^{3/2})$.

For fixed $A$ take the measure $\mu$ of Lemma~\ref{reg:factor}.
By \eqref{motion:movemoment} and dominated convergence,
\[
 \E\int_\D\sup_d|J_{\rm B}(W_d-W)|^2\,d\mu=o(1),\qquad
 \E\int_\D\sup_d|J_{\rm B}W_d|^2\,d\mu\le C .
\]
Subtracting in each slot and applying Cauchy--Schwarz gives
\[
 b_\kappa(A):=\E\sup_d|B_d(A)|
 \le C\|A\|\left(\E\int_\D\sup_d|J_{\rm B}(W_d-W)|^2\,d\mu\right)^{1/2}
 =o(1).
\]
Since $b_\kappa(A)\le C\|A\|$, convergence is uniform on compact
families, including $A_z,\partial_z A_z$ componentwise. For $z_0\in Z_0$,
\[
 \E\sup_{z,d}|B_d(A_z)|\le
 b_\kappa(A_{z_0})+\int_{Z_0}b_\kappa(\partial_z A_z)\,dz=o(1).\qedhere
\]
\end{proof}

\subsubsection{The circle after restriction}\label{d:comparison}

In the chart of Section~\ref{tight:sec} take
\[
 F=f\circ\alpha,\quad s=1-\kappa^M,\quad M\ge4,\quad
 0\le d\le d_*,\quad p=s p_d,\qquad
 \|\Sf(Fp)-P_*\|_{\rm B}\le\delta
\]
for small $\delta,d_*$. Straighten the two flows of
Section~\ref{geo:collar} at times $u$. Restrict the inner map
by $p$ and normalize by the fixed triple to obtain $g_u$.

Let $G(u)$ be a test of either form, with order $k$ fixed,
\[
 \partial_w^k\Sf g_u(w),\qquad
 \partial_z^k X_z\ \text{on the curve of }g_u
         \text{ in the moving normalization}.
\]
Here $w$ lies in a fixed compact interior disk, $|z|$ is small,
and $X_z$ uses \eqref{C:augeq} in the gauge of Section~\ref{germ:sec}.
On the profile chart it equals $X_z(\Sf g_u)$.
Starting at any time $\sqrt\kappa h_0$ with the same proximity
condition, use $u=\sqrt\kappa(h-h_0)$ by commutation.

\begin{lemma}\label{D:level}
Uniformly for small $u$ and $j=1,2$,
\[
 \|D_u^j G(u)\|\le C_j,\qquad
 \|D_h^j[G(\sqrt\kappa(h-h_0))]\|\le C_j\kappa^{j/2}.
\]
For $G=X_z$ the derivatives satisfy
\[
 \|\Sf(Fp)-P_*\|_{\rm B}+d+\kappa+|z|\to0
 \quad\Longrightarrow\quad
 \partial_{u_i}G(0)\to T(v_i)\qquad(i=1,2).
\]
\end{lemma}

\begin{proof}
By \eqref{motion:path} and the fractional linear formula,
$\|p-\id\|_{C^k}\le C_k(d+\kappa^M)$ for each fixed $k$.
For the radial depths $D_p,D_{p_d}$ of $p\T,p_d\T$ we have
\[
 D_p=\kappa^M+s D_{p_d},\qquad
 \|D_p\|_{C^k(\T)}\le C_k(d+\kappa^M),\quad
 D_p\asymp d+\kappa^M\quad\text{on }\overline J ,
\]
where $J$ is the union of enlarged supporting arcs in
Lemma~\ref{C:collar}. Indeed the angular projection has derivative
$1+O(d)$ and $b_w$ is bounded below there.

Apply Lemma~\ref{C:collar} with thickness $d+\kappa^M$.
In \eqref{C:move} take the extensions $\Psi_u,B_u$ supported
off the image under $p$ of a slightly larger fixed interior disk
containing $0,w,w_1,w_2,w_3$. Normalize by
\[
 W_u F(p(w_l))=F(p(w_l))=f_*(w_l)\qquad(1\le l\le3).
\]
On this interior disk the sphere map $Y_u$ of \eqref{C:move} satisfies
\[
 g_u=W_u F\Psi_u p=Y_u g_0,\qquad
 g_u(\T)=Y_u(g_0(\T)).
\]
Here the boundary identity uses $B_u(p\T)=\Psi_u(p\T)$.
By the proof of Proposition~\ref{C:main} and Cauchy's formula,
at the indicated limit, locally uniformly on the interior disk,
\[
 \partial_w^k\big(\left.\partial_{u_i}g_u\right|_{u=0}\big)
      =\partial_w^k(\dot Y\circ g_0)
      \longrightarrow\partial_w^k(\dot Y_*\circ f_*).
\]
On a fixed small neighborhood the normalization, \cite{AB}
and Cauchy's estimates bound the first two parameter derivatives
of the interior jets. The denominator $g_u'$ stays away from
zero there.

The moving source triple $w_l(u)$ uses finitely many of the
Schwarzian coefficients. Choose $m_u$ by
\[
 m_u g_u(w_l(u))=f_*(w_l),\qquad
 \sup_{|u|\ll1}\|D_u^j m_u\|\le C_j\quad(j=1,2)
\]
in local M\"obius coordinates, by separation of the triples.
Use $m_uY_u$ in the proof of Proposition~\ref{C:main}.
The augmented inverse gives the bounds also after fixed height
derivatives. At the base the infinitesimal target adjustment
contributes zero by Section~\ref{geo:full}, so \eqref{C:matrixlimit}
gives the asserted limit.
\end{proof}

\smallskip\noindent\emph{The actual level.}
For $d>0$ use the same target normalization for $F p_d$ as for
$F(s p_d)$. Since $|\alpha(0)|=(2-\varepsilon)/(2+\varepsilon)
<1-\varepsilon d$, the round disk $p_d\D$ contains zero. Thus
\[
 \tau_{s,d}=p_d^{-1}(s\,\id)p_d,\qquad
 \tau_{s,d}(\D)\subset\D,\qquad
 \|\tau_{s,d}-\id\|_{C^1(\overline\D)}\le C\kappa^M .
\]
It takes the truncated triple to a uniformly separated triple
for the actual map with the same target values.
Use $M\eta_0>3$ as in Section~\ref{law:price}. On the event of
Corollary~\ref{A:uniform}, reflection gives for
$-\log(\varepsilon d)\le a'/\kappa$
\begin{equation}\label{motion:boundary}
 \sup_{w\in\overline\D}d_{\rm sph}
       \big(F(p_d(w)),F(s p_d(w))\big)
    \le C\|\tau_{s,d}-\id\|_\infty^{\eta_0}
    \le C'\kappa^{M\eta_0}=o(\kappa^3).
\end{equation}

\subsection{Likelihood estimates for one or several insertions}\label{late:section}

For $b,q>0$ and $R=1-\kappa^b$, \eqref{A:early} gives
\begin{equation}\label{late:flat}
 \sup_{\alpha\in\operatorname{Aut}(\D)}
 \Prob\{\|S_R\Sf(f\circ\alpha)\|_{\rm B}>C_{b,q}\sqrt{\kappa L_\kappa}\}
       \le \kappa^{q+1}.
\end{equation}
Indeed $R(1-|w|^2)\le1-|Rw|^2$, and the right side of
\eqref{A:early} is $C\kappa^{-b+c C_{b,q}^2}$.

\subsubsection{The likelihood at the output}

At a single center of Section~\ref{tight:sec} suppress $i$ and put
\[
 P_0=\mathcal A_\psi(0),\qquad G_0^\circ=B(P_0),\qquad
 G_u=B[\gamma_u],\qquad\widehat\gamma_u=\psi\circ\varphi_u .
\]
Take a compact smooth family of uncut templates,
$|u|\le C_0\sqrt{\kappa L_\kappa}$ with $C_0$ fixed, and
$\varepsilon=o(\delta_{\rm cut})$. Third-order vanishing of the
displacement at $1$ gives uniform $C^3$ bounds for the changes
and their inverses. Use Lemma~\ref{motion:versions} for the last
two flows. Write $\|\cdot\|_1$ for trace norm and set at the output
\[
 P=\Sf(f\circ\alpha),\qquad Q=S_sP,\qquad s=1-\kappa^M,\quad M\ge4 .
\]

\begin{lemma}\label{late:lik}
At each chart, almost surely for all $u$, with uniform constants
and $V=P,Q$,
\begin{equation}\label{late:det}
 \kappa\log r_u=H_{\det}(G_u,V)+O(\kappa).
\end{equation}
The cutoff error satisfies
\begin{equation}\label{motion:matrix}
 \|G_u-B[\widehat\gamma_u]\|_1=O(\kappa^{3/2}) .
\end{equation}
\end{lemma}
\begin{proof}
Use the angular lift of $\gamma_u$ and the interpolation
\[
 \gamma_{u,\theta}=\id+\theta(\gamma_u-\id),\qquad
 V_\theta=(\gamma_u-\id)\circ\gamma_{u,\theta}^{-1},\qquad
 0\le\theta\le1.
\]
We have $\|V_\theta\|_{C^3}\le C$ and $V_\theta=0$ on
$|x|<\delta_{\rm cut}$. In the logarithmic collar $x+iy$
use a fixed depth cutoff on
\[
 \eta=V_\theta+iyV_\theta'-y^2V_\theta''/2,\qquad
 \|\eta\|_{C^1}\le C,\qquad |\db\eta|\le Cy^2 .
\]
The flow $\Psi$ and its inverse have bounded first derivatives
and dilatations. By Section~\ref{A:changes},
\[
 |\mu_{\Psi^{\pm1}}|\le Cy^2,\qquad
 \supp(\Psi^{\pm1}-\id)\subset
 \{|1-z|\ge c\delta_{\rm cut},\ |L_0(z)|\le C/\delta_{\rm cut}\}.
\]
Since $|1-\alpha^{-1}(0)|=o(\delta_{\rm cut})$, disks of radius
$cy$ at test points miss the mark. For each intermediate map
$F$ with $F(\alpha^{-1}(0))=0$, Koebe and the Schwarzian bound give
\[
 (|\Sf F|+|F'/F|^2)|\db\eta|\le C y^{-2}y^2\le C .
\]
By Section~\ref{A:actionsec} this extension gives the same action
and stress integral. Thus \eqref{A:RN}, \eqref{A:stress} and
\eqref{A:polarH} give, at fixed $u$,
\[
 \begin{aligned}
 \kappa\log r_u
 &=\frac{\kappa a_\kappa}{2}\int_0^1
    \ell_{V_\theta}(\mathcal A_{\gamma_{u,\theta}^{-1}}P)\,d\theta
         +O(\kappa)\\
 &=\frac{\kappa a_\kappa}{2}H_{\det}(G_u,P)+O(\kappa)
   =H_{\det}(G_u,P)+O(\kappa).
 \end{aligned}
\]
The integral is uniformly bounded and $\kappa a_\kappa/2=1+O(\kappa)$.
Pass from a countable dense set of $u$ by continuity of the versions
and trace norm continuity in Lemma~\ref{A:increment}.

The dyadic estimate in the proof of Lemma~\ref{A:increment} gives
\[
 \|(1-\pi_N)G_u\|_1+\|G_u(1-\pi_N)\|_1\le C N^{-1/2},
\]
where $\pi_N$ keeps the first $N$ modes. For the row bound apply
the estimate to $b_{\gamma_u}$ before multiplication by
$\bar a_{\gamma_u}^{-1}$, and for the column bound use symmetry.
For $D_s=\operatorname{diag}(s^j)$ take $N=\lceil\kappa^{-2}\rceil$.
Using $\|\pi_N(1-D_s)\|\le N(1-s)$ and $\sup_u\|G_u\|_1<\infty$,
\[
 \|G_u-D_sG_uD_s\|_1\le C(N(1-s)+N^{-1/2})=O(\kappa),\qquad
 B(Q)=D_s B(P)D_s .
\]
The composition bounds of Section~\ref{A:grunskysec} give
$\sup_u\|G_u\|\le q<1$. Since
\[
 \det(1-G_u^*B(Q))=\det(1-D_sG_u^*D_s B(P)),
\]
logarithmic differentiation on the segment to $D_sG_uD_s$ gives
\[
 |H_{\det}(G_u,P)-H_{\det}(G_u,Q)|
 \le\frac{24}{1-q}\|G_u-D_sG_uD_s\|_1=O(\kappa).
\]

The cubic vanishing at the cut gives
\[
 \|\widehat\gamma_u^{-1}\circ\gamma_u-\id\|_{C^1}
       \le C\delta_{\rm cut}^2 .
\]
Extend this displacement with a fixed exterior collar cutoff.
Composing on the right of the smooth uncut extension changes its
coefficient by $O(\delta_{\rm cut}^2)$ in $L^\infty$. Put
\[
 T=G_u-B[\widehat\gamma_u],\qquad N=\lceil\kappa^{-3}\rceil .
\]
In a common coefficient ball of radius less than one,
holomorphy and contraction tested on finite unit vectors give
\[
 \begin{aligned}
 \|T\|&\le C\delta_{\rm cut}^2,\\
 \|T\|_1&\le\|\pi_N T\pi_N\|_1+CN^{-1/2}
       \le CN\delta_{\rm cut}^2+CN^{-1/2}
       \le C'(\kappa^5+\kappa^{3/2}).
 \end{aligned}
\]
This proves \eqref{motion:matrix}.

For the uncut family take the exterior Taylor extensions of
Section~\ref{A:changes} through order $k+4$. For fixed $k\ge1$
their coefficients extended by zero satisfy
\[
 \max_{0\le j\le2}\|D_u^j\mu\|_{C^{k+1}}\le C_k .
\]
Differentiating the Beltrami equation and using elliptic estimates
gives the same bounds for the normalized inner maps $f_u$ in $C^{k+1}$,
with $\inf|f_u'|>0$ by compactness. Fourier integration by parts in
the mixed logarithm gives, for $j=0,1,2$,
\[
 |D_u^j B[\widehat\gamma_u]_{mn}|\le C_k\sqrt{mn}\,(m+n)^{-k},
 \qquad \|B[\widehat\gamma_u]-G_0^\circ\|_1\le C|u| .
\]

On a ball of radius $r$ in the Bers domain each entry of
$B(P)$ is holomorphic by the Schwarzian equation and the
mixed logarithm. On the concentric half ball, $\|B\|\le1$
and Cauchy's estimate on finitely supported unit vectors $x,y$
give, for $j\ge1$,
\[
 \left|\left.\frac{d^j}{dt^j}
    \langle B(P+tV)x,y\rangle\right|_{t=0}\right|
 \le j!(2/r)^j\|V\|_{\rm B}^j .
\]
By density and polarization the Taylor series converges locally
in operator norm. Hence the determinant series gives smoothness
of $H_{\det}$ in trace and Bers norms near each $(G,P_0)$
with $G=B(P_0)$. There
\[
 H_{\det}(G,P_0)=I(P_0),\qquad D_GH_{\det}(G,P_0)=0,
\]
\[
 D_PH_{\det}(G,P_0)[V]
    =24\Re\operatorname{Tr}((1-G^*G)^{-1}G^*DB(P_0)[V]).
\]
Indeed the two $G$ derivatives in direction $T$ are
$-24\Re\operatorname{Tr}((1-G^*G)^{-1}T^*G)$ and its opposite.
The profile derivative agrees with $DI(P_0)$ on $H$ and is
bounded on $\mathcal B_0$ since $G$ is trace class.
\end{proof}

\smallskip\noindent\emph{Restricted profiles.}
For $s=1-\kappa^M$, $R=1-\kappa^{M+4}$ and
$Q_{i,u}=S_s(P_i\circ T_{i,u})$, uniformly on a sufficiently
small fixed input ball $\|S_RP_i\|_{\rm B}\le c$, we have
\begin{equation}\label{late:near}
 \|Q_{i,u}-P_0\|_{\rm B}
    \le C\big(\|S_RP_i\|_{\rm B}+|u|+\kappa^4\big).
\end{equation}
For \eqref{C:buffer} extend the angular velocity by
$V_\theta+iy V_\theta'$ with a fixed collar cutoff.
This gives uniform $C^2$ bounds for extensions and inverses,
and the same action by Section~\ref{A:actionsec}. Put $l=s/R$.
By Lemma~\ref{D:buffer},
\[
 \begin{aligned}
 \|Q_{i,u}-P_0\|_{\rm B}
 &\le C\frac{1-R}{1-s}
    +\|\mathcal A_{\gamma_u}(S_RP_i)-\mathcal A_{\gamma_u}(0)\|_{\rm B}\\
 &\quad+\|\mathcal A_{\gamma_u}(0)-P_0\|_{\rm B}
       +\|S_l P_0-P_0\|_{\rm B}\\
 &\le C\big(\kappa^4+\|S_RP_i\|_{\rm B}+|u|+\delta_{\rm cut}^2+1-l\big).
 \end{aligned}
\]
Use the Lipschitz bound of Section~\ref{C:restrict}, the exterior
extension in Lemma~\ref{late:lik} and smoothness of $P_0$.

\subsubsection{Summed variations on separated classes}\label{late:varsec}

Write $T_i,r_i$ for the insertions and densities of
Lemma~\ref{late:lik}, with parameters suppressed. Set
\[
 \Delta_i F=F\circ T_i-F,\qquad
 R=1-\kappa^m,\quad m\ge4,\quad b_0>m+10,\quad
 \kappa\log(1/\varepsilon)\to I_* .
\]
First use centers separated by at least $\varepsilon\kappa^{-b_0}$.
At $j$ let $0\le F_j\le1$ depend on profiles at radii $\le R$,
before or after the change at $j$, with Lipschitz constant polynomial
in $\kappa^{-1}$ for the supremum Bers norm.

\begin{lemma}\label{D:separated}
At fixed parameters, almost surely for each target $j$,
\begin{equation}\label{late:variance}
 \sum_{i\ne j}\big(|\Delta_i\log r_j|+|\Delta_iF_j|\big)
       \le C\kappa^{-b_2}
\end{equation}
for $C,b_2$ independent of the parameters.
\end{lemma}

\begin{proof}
Set $R'=(1+R)/2$. On the support collars, the disk $|w|\le R'$
and their enlargements by disks of radius $c(1-|w|)$,
\[
 |L_0(w)|\le C(\delta_{\rm cut}^{-1}+(1-R)^{-1})=o(\kappa^{-b_0}).
\]
Thus the images under $\alpha_i$ are disjoint across centers
and omit zero. On the polydisk in the proof of Lemma~\ref{A:cross}
the stress bound of Lemma~\ref{late:lik} is $C/\kappa$.
Apply \eqref{A:poly} before integrating over the inverse path at $j$,
as for \eqref{A:diff}. For the profiles, the same argument gives
\[
 \sum_{i\ne j}|\Delta_i\log r_j|\le C/\kappa,\qquad
 \sum_{i\ne j}|\Delta_i P_j(w)|\le C(1-|w|)^{-2}
                                      \quad(|w|\le R').
\]
For $0<r\le R$ put $\tau=(1-r)/4$.
Submean on disks of radius $\tau$ gives
\begin{equation}\label{late:profiles}
 \begin{aligned}
 \sum_{i\ne j}\|\Delta_i(S_rP_j)\|_{\rm B}
 &\le\sum_{i\ne j}\sup_{|w|\le r}|\Delta_i P_j(w)|\\
 &\le \frac C{\tau^2}\int_{|w|\le r+\tau}\sum_{i\ne j}
                 |\Delta_i P_j(w)|\,dA(w)
 \le C(1-r)^{-4}.
 \end{aligned}
\end{equation}
For unequal chart sizes, let the pairwise disjoint insertion
supports miss $\alpha_j((r+2\tau)\overline\D)$. Then
\[
 |w|\le r+\tau
 \quad\Longrightarrow\quad
 B(w,\tau)\subset (r+2\tau)\D,\qquad
 \sum_{i\ne j}|\Delta_iP_j(w)|\le C\tau^{-2}
\]
by the same Schwarzian and polydisk bounds. Thus
\eqref{late:profiles} still holds.
Commutation and equivalence give the same bounds after the
change or its inverse at $j$. Apply the Lipschitz bound at $r=R$
and contract to all smaller radii.
\end{proof}

For $n_g$ equally spaced centers of spacing $\sim B\varepsilon$,
$B>0$ fixed, call $i$ distant from $j$ if
\[
 |i-j|_{n_g}>n_{\rm near}=\lceil\kappa^{-b}\rceil,\qquad b>m+10 .
\]
Fix $\eta,M_0>0$ and any deterministic finite measure $\sigma$
on the insertion parameters.

\begin{lemma}\label{D:distant}
For all sufficiently small $\kappa$, outside an event of probability
$O(e^{-M_0/\kappa})$, for $\sigma$-almost every parameter choice,
\begin{equation}\label{tight:small}
 \sup_{j}\sup_{i\ {\rm distant\ from}\ j}
       |\kappa\Delta_i\log r_j|\le\eta .
\end{equation}
\end{lemma}

\begin{proof}
Apply Corollary~\ref{A:uniform} with
\[
 \rho=1-e^{-(I_*+1)/\kappa},\qquad
 (1-\rho)/\varepsilon\to0 .
\]
Write $f_j$ for $f\circ\alpha_j$ normalized by an interior triple.
The round disks $\alpha_j^{-1}(\rho\D)$ contain every fixed compact
subset of $\D$ eventually. The images are uniform quasidisks.
Reflection gives uniformly quasiconformal extensions, equicontinuous
on the sphere after normalization.

Let $E_i$ be the global support of the disk change and its inverse.
For a distant pair the fractional linear formula gives
\[
 E_i\subset B(\zeta_i,C\varepsilon/\delta_{\rm cut}),\qquad
 |\zeta_i-\zeta_j|\ge c\varepsilon n_{\rm near}
 \quad\Longrightarrow\quad
 \alpha_j^{-1}E_i\subset B(1,C'/n_{\rm near}).
\]
Write $E_i^0=E_i\cap\alpha_i((1-\kappa)\overline\D)$.
For $|w|\le1-\kappa$ and $q=(2-\varepsilon)/(2+\varepsilon)$,
\[
 1-|\alpha_i(w)|^2
  =\frac{(1-q^2)(1-|w|^2)}{|1-qw|^2}
  \ge c\varepsilon\kappa\gg 1-\rho .
\]
Hence $E_i^0\subset\rho\D$. For the straightening $W_i$ in
the normalized coordinates, equicontinuity and the collar estimate
of Lemma~\ref{late:lik} give
\[
 K_{ij}=f_j(\alpha_j^{-1}E_i^0),\qquad
 \operatorname{diam}_{\rm sph} K_{ij}\to0,\qquad
 \|\mu_{W_i}\|_{L^\infty(K_{ij}^c)}\le C\kappa .
\]
Fix the three target values by $W_i$. Every subsequential limit
is conformal off at most one point, hence equals $\id$. The source
change is eventually trivial on compacta in chart $j$. Thus
\[
 P_j\circ T_i-P_j\longrightarrow0\quad\text{locally uniformly}.
\]
This argument applies along every sequence of distant pairs and
parameter choices. In \eqref{late:det} compression to $N$ modes
costs $O(N^{-1/2})$ and uses only finitely many profile entries.
Take $\kappa\to0$ at fixed $N$, then $N\to\infty$.
Use equivalence for the finite grid and Fubini for $\sigma$.
\end{proof}

\subsection{Proof of Lemma~\ref{tests:completion}}\label{exp:sec}\proofdestination{tests:completion}

\noindent Write $Z_i$ for $Z_i^{(r_\kappa)}$ in this proof.
Lemma~\ref{B:tangent} gives independent Gaussian limits for finite
lists of coefficients of $Z_I,Z_{J'}$ since $r_\kappa^n\to1$
for each mode.
Writing $Z_{i,n}=[z^{n-2}]Z_i$, \eqref{B:jetbound} gives for $r<1$
\[
 \left\|\sup_{|w|\le r}\left| Z_i(w)-\sum_{n=2}^N Z_{i,n}w^{n-2}
                \right|\right\|_{L^2(\Prob)}
 \le C\sum_{n>N} n^2r^{n-2}\xrightarrow[N\to\infty]{}0 .
\]
Thus evaluations converge jointly, including at varying points
in compact subsets converging to fixed limits.

At the first center put
\[
 \mathcal L_\kappa=S_{\ell_\kappa}D\mathcal A_{\gamma_u}(0),
 \qquad \mathcal L=D\mathcal A_{\psi_0}(0).
\]
The operators are uniformly bounded on $\mathcal B_0$ by Cauchy's
formula in a common Bers ball. For fixed $w\in\D$ we have
\begin{equation}\label{D:point}
 \sup_{\|U\|_{\rm B}\le1}
 |[(\mathcal L_\kappa-\mathcal L)U](w)|\longrightarrow0 .
\end{equation}
Indeed, pass to a locally convergent subsequence $U_j$ in the unit ball.
The extensions in \eqref{late:near} converge in $C^1$ with inverse
coefficients $O(y)$ in the collar. The cutoff argument of
Section~\ref{A:actionsec} gives, for small complex $z$,
\[
 [\mathcal A_{\gamma_{u_j}}(zU_j)-\mathcal A_{\psi_0}(zU_j)](w)\to0 .
\]
Apply Cauchy's formula in $z$ at zero and on a larger disk in $w$
for the restriction error $O(1-\ell_\kappa)$. This also proves
\eqref{D:point} without restriction and at the second center.

Represent $\ell\in\mathcal B_0'$ by a finite measure through $J_{\rm B}$.
Truncation and equicontinuity on compacta give finite evaluation
sums $\ell_m$ with $\|\ell_m-\ell\|\to0$. Thus
\[
 \limsup_{\kappa\to0}\|\ell(\mathcal L_\kappa-\mathcal L)\|
 \le C\|\ell_m-\ell\|\xrightarrow[m\to\infty]{}0 .
\]
For $q\in\mathcal B_0'$ and $e_n(w)=w^{n-2}$, \eqref{D:dualbound}
and Lemma~\ref{B:tangent} give
\[
 \sup_{\kappa,i}\E|q Z_i|^2\le C\|q\|^2,\qquad
 \E|q Z|^2=\sum_{n\ge2}\frac{D_n}{4}
       \big(q(e_n)^2+q(ie_n)^2\big)=\|q|_H\|_{H'}^2 .
\]
Approximate $q=\ell\mathcal L$ in norm by evaluation sums.
This gives joint convergence for linear tests to
$\ell W_\infty=(\ell\mathcal L)Z$ and its independent counterpart.

For a bilinear form $A$ use $\mu$ from Lemma~\ref{reg:factor}.
Write $W,V$ for any two fields at one center.
The linear bound gives $\sup_{w\in\D}\E|J_{\rm B}W(w)|^2\le C$.
Sample $J_{\rm B}W$ on cells of diameter $\le\delta$ in $r\overline\D$,
extending by zero. For this step function $U_{r,\delta}$,
Cauchy's estimate gives
\[
 \E\|J_{\rm B}W-U_{r,\delta}\|_{L^2(\mu)}^2
 \le C\mu(\D\setminus r\overline\D)+C_r\delta^2 .
\]
Extend the factored form by orthogonal projection onto the closure
of the range. Substitution in each slot gives a finite test
$A_{r,\delta}$ with
\[
 \sup_\kappa\E|(A-A_{r,\delta})[W,V]|\le C\|A\|
       \big(\mu(\D\setminus r\overline\D)^{1/2}+C_r\delta\big).
\]
Choose $r_j$ near one and then $\delta_j$ small to make this
bound $\le2^{-j}$. Write $Y_{j,\kappa}=A_{r_j,\delta_j}[W,V]$
and $Y_{j,0}$ for the corresponding Gaussian test. Joint convergence gives
\[
 \E|Y_{j,0}-Y_{k,0}|\le\liminf_{\kappa\to0}
 \E|Y_{j,\kappa}-Y_{k,\kappa}|\le2^{-j}+2^{-k}.
\]
This gives $L^1$ completion and joint convergence with independent
Gaussian inputs at the two centers. For norm-converging tests use
\[
 \E|(q_\kappa-q)W|^2\le C\|q_\kappa-q\|^2,
 \qquad
 \E|(A_\kappa-A)[W,V]|\le C\|A_\kappa-A\| .
 \tag*{\qed}
\]

\section{Local integrals and crossing counts}\label{ef:appendix}
\subsection{Localization at the critical disk}\label{ef:local}

\subsubsection{Proof of Lemma~\ref{ef:gap}}\proofdestination{ef:gap}

Use the gauge at $P_0$ with disk $S$ and ideal curve $\Gamma$.
In the selected chart of Section~\ref{nec:sec} the point $x$
already satisfies $d_{\HH^3}(x,p_{f_r\alpha}(0))\le D$.
Normalize both maps
\[
 G=(f\alpha)p_d,\qquad \widetilde G=(f\alpha)((1-\kappa^M)\id)p_d
\]
by the target triple of the second. With the common H\"older
exponent $\eta_0$ of Section~\ref{nec:sec}, \eqref{motion:boundary} gives
\[
 \sup_{\T} d_{\rm sph}(G,\widetilde G)\le C\kappa^{M\eta_0}.
\]

Put $P=p_d^*Q_\alpha$. It is close to $P_0$ in Bers norm by
contraction and smoothness of $P_0$. Use the small lift $W$ for
$P$ in Section~\ref{reg:regularity} and the ambient extension
$E(W)$ of Section~\ref{geo:gauge}. Let
\[
 R_0=L_1\log(1/\kappa),\qquad L_1>2N_{\rm err}+2,\qquad
 M\eta_0>2L_1+1 .
\]
Pull back the degenerate disk or the two enclosing boundaries
by $E(W)$. In a fixed small tube over $\rho\le R_0+3$ each is a
single normal graph $v$. For any fixed $k$ we claim
\[
 \|v\|_{C^k_b(\rho\le R_0+3)}\to0
 \qquad\text{as }\|Q_\alpha-P_0\|_{\rm B}+d+\kappa\to0 .
\]
On compact sets use single-sheet convergence and $E(W)\to\id$.
For escaping $q_0\in S$ in this ball, let $A,B$ recenter $E(W)q_0,q_0$,
respectively. Since $g\le h_0$ and $\|DE(W)\|\le2$ by Lemma~\ref{C:extension},
\[
 \operatorname{Lip}_{\rm sph}(A)\le C e^{2R_0},\qquad
 \sup_{\T}d_{\rm sph}(AG,A\widetilde G)
 \le C e^{2R_0}\kappa^{M\eta_0}=o(1).
\]
The proofs of Lemmas~\ref{geo:lift} and~\ref{A:end} give, along a subsequence,
an isometry $U$ and a plane $S_\infty$ with
\[
 AE(W)B^{-1}\to U,\quad BS\to S_\infty\quad(C^\infty_{\rm loc}),
 \qquad d_H(B\Gamma,\partial_\infty S_\infty)\to0 .
\]
Since $AWB^{-1}\to\partial_\infty U$ uniformly and
$A\widetilde G(\T)=(AWB^{-1})(B\Gamma)$, both boundaries tend to
$\partial_\infty U(S_\infty)$ in $d_H$. Section~\ref{nec:sec} gives one transverse intersection per short fiber.

\smallskip\noindent\emph{The normalized differences.}
Let $V_{\rm new}$ be the fiber velocity after $E(W)$ and $n$
the oriented unit normal. For a disk with graph $v$ use its positive
Jacobi field $\phi_j$. For two graphs use their original height $u_j$.
Set, respectively,
\[
 w=\frac{\phi_j}{\|\phi_j\|_\infty\langle V_{\rm new},n\rangle},
 \qquad\text{or}\qquad
 h_j=\|u_j\|_\infty,\quad w=\frac{v_2-v_1}{h_j}.
\]
Uniform transversality on larger patches gives $|w|\le C$.
For the graph mean curvature
$H_W$ in the pulled-back metric we have, respectively,
\[
 DH_W(v)w=0,\qquad
 \int_0^1 DH_W(v_1+s(v_2-v_1))w\,ds=0 .
\]
Interior estimates bound $w$ in all required local smooth norms
on $\rho\le R_0+2$. Along the interpolating graphs project the
fiber velocities $V_{\rm old},V_{\rm new}$ onto the common unit
normal $n$. At corresponding points,
\[
 \dot v_{\rm new}=
 \frac{\langle V_{\rm old},n\rangle}{\langle V_{\rm new},n\rangle}
       \dot v_{\rm old}.
\]
Orient the tubes consistently. On compact sets the quotient tends
to one and the base change tends to $\id$. The half-supremum point
stays bounded. Thus, after extraction as in Section~\ref{nec:sec},
\[
 w\longrightarrow c\phi\ \text{ locally smoothly},
 \qquad |c|\ge (2\|\phi\|_\infty)^{-1}.
\]
For the physical compact height $Z_W$ after $E(W)$, put
$v_s=v$ or $v_s=v_1+s(v_2-v_1)$. Then
\[
 \int_0^1 DZ_W(v_s)w\,ds\longrightarrow\int_S\chi c\phi\,dA_g=c.
\]
Shrinking the chart and then taking $\kappa$ small gives heights
of modulus $<z_0$ and, respectively,
\begin{equation}\label{nec:gap}
 |DZ_W(v)w|\ge c_0>0,\qquad
 |Z_W(v_2)-Z_W(v_1)|\ge c_0 h_j .
\end{equation}

\smallskip\noindent\emph{Exponential attenuation of the cutoff error.}
For a smooth radius function $\rho_0$ equal to $\rho$ outside
a fixed ball and a fixed $0<a<1$ use norms
\[
 \|v\|_{k,a}=\|e^{-a\rho_0}v\|_{C_b^{k,\beta}} .
\]
The augmented inverse of Section~\ref{geo:gauge} is bounded also from the
weighted space of order $k$ times $\R$ to that of order $k+2$
times $\R$. To verify this first invert $-\Delta_g+2$.
For large $\rho$ one has
\[
 e^{-a\rho}(-\Delta_g+2)(e^{a\rho})
     =2-e^{-2u}(a^2+a\coth\rho)\longrightarrow 2-a^2-a>0 ,
\]
where $u$ is the conformal factor of Section~\ref{geo:gauge} and
$u\to0$ by the proof of Lemma~\ref{C:decay}.
Thus for some $C,c>0$,
\[
 (-\Delta_g+2)(C+e^{a\rho_0})\ge c e^{a\rho_0}.
\]
Dirichlet exhaustion and local estimates give the weighted bound.
For $Lv=0$ in the weighted space fix $a<a'<1$.
Since $|A_S|^2\to0$, for $R$ large and $\epsilon>0$,
\[
 C=\max_{\rho=R}|v|,\qquad -L(C+\epsilon e^{a'\rho})\ge0
       \quad(\rho\ge R).
\]
For $T$ large, comparison gives
\[
 |v|_{\rho=T}\le C_v e^{aT}\le\epsilon e^{a'T}
 \quad\Longrightarrow\quad
 |v|\le C+\epsilon e^{a'\rho}\quad(R\le\rho\le T).
\]
Let $T\to\infty$, then $\epsilon\downarrow0$.
For $(-\Delta_g+2)v=0$ the global barrier with exponent $a'$
likewise gives $v=0$. Truncating $|A_S|^2$ makes the potential
compact between the two orders.
By Lemma~\ref{C:decay} the shell error in pairing with $\phi$ is
\[
 O(e^\rho e^{-2\rho}e^{a\rho})=o(1),
 \qquad\text{so}\qquad \langle Lv,\phi\rangle=0 .
\]
The kernel and cokernel argument of Section~\ref{geo:gauge}
now gives the augmented inverse.

Write
\[
 \mathcal D_W(v,c)
 =\big(H_W(v)-c\,\chi_W(v),\ Z_W(v)\big)
\]
for the augmented operator, with curvature and the restriction
of $\chi_0$ pulled back to the graph coordinates.
Write $\mathcal T=D\mathcal D_{\id}(0,0)$ and use the product
norm $\|(v,c)\|_{k,a}=\|v\|_{k,a}+|c|$. For small lifts and
small unweighted graphs and scalars, uniformly in $U=(v,c)$,
\begin{align*}
 \|(D\mathcal D_W(U)-\mathcal T)V\|_{k,a}
     &\le \epsilon\|V\|_{k+2,a},\\
 \|D^2\mathcal D_W(U)[V,V']\|_{k,a}
     &\le C\|V\|_{k+2,a}\|V'\|_{k+2,0}.
\end{align*}
For arbitrarily small $\epsilon$ use Lemma~\ref{C:extension},
local products and the compact projection in Section~\ref{geo:gauge}.
Conjugation preserves smallness since all positive order derivatives
of $\rho_0$ are bounded. For $[U_1,U_2]$ in the small unweighted
ball and $\epsilon\|\mathcal T^{-1}\|\le1/2$,
\[
 A=\int_0^1D\mathcal D_W((1-t)U_1+tU_2)\,dt,\qquad
 \|A^{-1}\|\le\frac{\|\mathcal T^{-1}\|}
                     {1-\epsilon\|\mathcal T^{-1}\|}
             \le 2\|\mathcal T^{-1}\|
\]
in the weighted spaces. Set $a=1/2$ and write $\|\cdot\|_{k,*}$
for the weighted norms. Cut each graph off smoothly on
$[R_0,R_0+1]$ with uniformly bounded cutoff derivatives.
For the resulting graph $\bar v$ set $z=Z_W(\bar v)$. Then
\[
 \mathcal D_W(\bar v,0)=(e,z),\qquad
 \|e\|_{k,*}\le C e^{-R_0/2}.
\]
The error vanishes inside and is bounded outside. For two graphs
the error difference is supported on the cutoff annulus, with
\[
 \|e_2-e_1\|_{k,*}\le C e^{-R_0/2}\|\bar v_2-\bar v_1\|_{k+2,0}
                 \le Ch_j e^{-R_0/2}.
\]
For a degenerate disk cut $w$ off likewise. The Jacobi equation gives
\[
 b_0=DZ_W(v)w,\qquad
 \|D\mathcal D_W(\bar v,0)(\bar w,0)-(0,b_0)\|_{k,*}
       \le C e^{-R_0/2}.
\]
For $\bar U=(\bar v,0)$ and $U(z)=(v(z),\mathcal F(P,z))$ solving
$\mathcal D_W(U(z))=(0,z)$ the averaged inverse gives
\[
 \|U(z)-\bar U\|_{k+2,*}\le C e^{-R_0/2}.
\]
For a degenerate disk let $\bar V=(\bar w,0)$. At $U=U(z)$,
\begin{align*}
 D\mathcal D_W(U)(b_0 U'(z)-\bar V)
   &=(0,b_0)-D\mathcal D_W(\bar U)\bar V\\
   &\quad +(D\mathcal D_W(\bar U)-D\mathcal D_W(U))\bar V .
\end{align*}
The mixed derivative bound and the unweighted bound on $\bar V$
give $|b_0\mathcal F_z(P,z)|\le C e^{-R_0/2}$.

For two graphs average $D\mathcal D_W$ along the segments joining
the $U(z_i)$ and the $\bar U_i$ to get $A,\bar A$, respectively.
With $\Delta U=(U(z_2)-U(z_1))/h_j$ and
$\Delta\bar U=(\bar U_2-\bar U_1)/h_j$,
\[
 A(\Delta U-\Delta\bar U)
 =((e_1-e_2)/h_j,0)+(\bar A-A)\Delta\bar U .
\]
The segments differ by $O(e^{-R_0/2})$ in weighted norm and
$\Delta\bar U$ is bounded in unweighted norm. Hence
\[
 |\mathcal F(P,z_2)-\mathcal F(P,z_1)|/h_j\le C e^{-R_0/2}.
\]
Divide by the height gap using \eqref{nec:gap}. In the
degenerate case $|b_0|\ge c_0$ gives the derivative bound.
\qed

\subsubsection{Proof of Lemma~\ref{nec:trace}}\proofdestination{nec:trace}

For $0<d<1$ take a polynomial $U$ of Bers norm at most one, put
$U_d=(p_d^*-1)U$ and $g=g_R$. Then
\[
 |U_d(w)|\le C(1-|w|)^{-2}\min\{1,d/(1-|w|)\}.
\]
Indeed the bound with $1$ follows by contraction, and for
$1-|w|>2\|p_d-\id\|_\infty$ use Cauchy's estimate on the
joining segment. The interior velocity
\[
 V(g(w))=\tfrac12\int_0^w
 \frac{(g(w)-g(\zeta))^2}{g'(\zeta)}U_d(\zeta)\,d\zeta
\]
satisfies $V'''(g)(g')^2=U_d$. Radial integration gives
\[
 \|V\|_\infty\le C\int_0^1\min(1,d/s)\,ds=C\delta,\qquad
 \delta=d\log(e/d).
\]
For a moving source triple $w_i$ prescribe the velocity
$-g'(w_i)\dot w_i$ at $g(w_i)$, zero for a fixed triple.
Each $\dot w_i=O(d)$ by the compact Cauchy bounds on $U_d$.
The required quadratic correction is $O(\delta)$ on the bounded
chart. Differentiating twice in the target gives
\[
 |V''(g(w))|\le C\int_0^{|w|}(1-s)^{-2}\,ds+C\delta
                  \le C'/(1-|w|).
\]

In the outer collar reflect $x$ to $x'$ along Euclidean normals.
Extend the velocity by
\[
 V(x)=V(x')+V'(x')(x-x'),\qquad
 \bar\partial V(x)=V''(x')(x-x')\bar\partial x',
\]
then cut off smoothly in this collar. The extension is $C^1$
across the boundary for the smooth inputs. The compact embedding
hypothesis gives a uniform collar and uniform comparison between
$1-|w|$ and the interior boundary distance. By Cauchy's formula
and the bound on $V''$,
\[
 \|V\|_\infty\le C\delta,\qquad \|\bar\partial V\|_\infty\le C .
\]
For each input $V_t=\id+tV$ is a sphere diffeomorphism for small
$|t|$ with inner Schwarzian velocity $U_d$. The triple is fixed
to first order. For the small lift $W$ at $R$ put
\[
 g_t=E(V_tW)^*g_{\HH^3},\qquad
 \left\|\left.\partial_t\mu_{V_tW}\right|_{t=0}\right\|_\infty
       \le C\|\bar\partial V\|_\infty\le C .
\]
The composition rule gives this bound. By Lemma~\ref{C:extension},
at each tube point $q$,
\[
 \|\dot g_0\|_{C^k(B(q,1))}\le C_k .
\]
Recenter at $q$ and $E(W)q$ by fixed isometries. The target
isometry has spherical Lipschitz constant $\le e^{d_{\HH^3}(o,E(W)q)}$
for fixed origin $o$. Differentiate the barycenter equation in
$t$ and the visual density in the source variables to get
\[
 \|\dot g_0\|_{C^k(B(q,1/2))}
       \le C_k\delta\exp(d_{\HH^3}(o,E(W)q)).
\]
Here the barycenter differential has uniformly bounded inverse.
The compact gauge and forcing variations are $O(\delta)$. Since
$g_S\le h_0$ and $\|DE(W)\|\le1+\eta$ for any small fixed $\eta>0$
after shrinking, the two bounds give at radius $\rho$
\[
 C\min\{1,\delta e^{(1+\eta)\rho}\}
      \le C\delta^\theta e^{a\rho},
 \qquad \xi<\theta<1,\qquad (1+\eta)\theta<a<1 .
\]

Let $\mathcal D_t$ be the augmented operator for $V_tW$ and
$A_t(z)$ its solution with right-hand side $(0,z)$. By the
weighted inverse in the proof of Lemma~\ref{ef:gap},
\[
 \dot A_0=-(D\mathcal D_0(A_0))^{-1}\dot{\mathcal D}_0(A_0),
 \qquad \|\dot A_0\|_{k+2,a}\le C\delta^\theta .
\]
Each differentiated forcing term has one velocity factor and
bounded unweighted pure height factors. Inducting on the height
order from sufficiently high spatial order gives
\[
 \max_{0\le j\le k}|D_P\partial_z^j \mathcal F(R,z)U_d|
 \le C\delta^\theta\le C' d^\xi .
\]
Use polynomial density and the integral formula for the divided
difference.
\qed

\subsection{Analytic dependence and transport in height}\label{ef:analytic}

\subsubsection{Proof of Lemma~\ref{germ:ana}}\proofdestination{germ:ana}

Use $W_P$ from Section~\ref{reg:regularity}. In the frames of
the proof of Lemma~\ref{C:extension}, let $W^\mu$ denote the
solution with fixed triple and coefficient $\mu$. On coefficient
lines, \cite[Theorem 11]{AB} and Cauchy's estimate give
\[
 \frac1{j!}\left\|\left.\partial_\lambda^jW^{\lambda\mu}\right|_{\lambda=0}
      \right\|_\infty\le C r^{-j}\|\mu\|_\infty^j
\]
in the same target charts. The radius $r>0$ is uniform since
source isometries preserve $\|\mu_{W_P}\|_\infty$. On compact
patches the prescribed analytic triple also works.

Use the unit directions $u_y$ and visual measures $\nu_x$ from
that proof. Their uniform analytic expansions near $x=y=0$ give
in normalized frames the real analytic map
\[
 A(P,x,y)=\int u_y(W_P(\xi))\,d\nu_x(\xi),\qquad
 D_y A(P_*,0,0)=-\tfrac23\id .
\]
Analytic inversion gives a common complex neighborhood with
uniform bounds. Target isometries cancel in the pulled-back metric.
In recentered hyperboloid coordinates write
\[
 X(q,t)=q\cosh t+n_q\sinh t
\]
and let $g(P,t)$ be the metric in these tube coordinates.
Bounded geometry controls spatial derivatives of $q,n_q$.
Cauchy estimates and polarization, using one extra derivative
for the H\"older seminorm, give
\[
 \left\|\frac{1}{j!}D^j_{(P,t)}g(P_*,0)\right\|_{C^{k,\beta}_b}
 \le C_k R_k^{-j}
\]
in multilinear norm, decreasing $R_k>0$ if necessary.

Choose a fixed smooth $\xi=0$ near $\supp\chi_0$, equal to one
off a larger compact set and constant on short fibers. Replace the
extension on the compact patch by
\[
 X\longmapsto \exp_X\left(\xi(X)\exp_X^{-1}\big(E(W_P)(X)\big)\right).
\]
By $C^1$ smallness this is a diffeomorphism analytic in $(P,t)$
on the smaller tube. The graph there is physical over $\supp\chi$.
For its mean curvature operator $H_P$ the equation becomes
\[
 \left(H_P(v)-c\,\chi,\ \int_S\chi v\,dA_g\right)=(0,z).
\]
Compact reparametrization and local uniqueness preserve the solutions.
Substitute $t=v(q)$ in the series with one metric derivative for
the connection. The Banach algebra bounds and invertible linearization
of Section~\ref{geo:gauge} permit analytic implicit inversion.
\qed

\subsubsection{Proof of Lemma~\ref{germ:secants}}\proofdestination{germ:secants}

Complexify the germs and set $f(z)e_j=h_j^{\C}(z)$ on the standard
basis of $\C^b$. Lempert \cite[Lemma~5.1(a)]{Le} gives a holomorphic
$q$ and a fixed finite-dimensional subspace $E\subset V_{\C}$ with
\[
 q(z)\in\operatorname{GL}(V_{\C}),\qquad
 q(z)f(z)\C^b\subset E .
\]
Put $B(z)=q(z)^{-1}|_E$. The complexified tests separate $B(0)E$.
Choose a basis of its dual from their restrictions, indexed by $F$.
Then $L=(l_i^{\C})_{i\in F}$ makes $LB(z):E\to\C^F$ invertible near zero.
Since $f(z)\C^b\subset B(z)E$, put $W=B(LB)^{-1}$. Then
\[
 LW=\id,\qquad f=WLf,\qquad v_i(x)=\Re[W(x)e_i]\quad(x\in\R^d).
\]
Taking real parts gives
\[
 l_k(v_i(x))=\delta_{ki},\qquad
 h_j(x)=\sum_{i\in F}l_i(h_j(x))v_i(x).
\]
On a smaller closed box the common coefficient vectors have compact
image and $|l_i(h_j)|\le\|l_i\|\|h_j\|$. This gives the bound and
relative compactness. Apply the same argument to $h_j(x)-h_j(y)$.
\qed

\subsubsection{Proof of Lemma~\ref{germ:transport}}\proofdestination{germ:transport}

For $P=R_N(x,z)$ the derivative of $I$ extends to a covector
$\Lambda(P)$ on $\mathcal B_0$ by
\[
 \Lambda(P)V=24\Re\operatorname{Tr}\big(
 (1-B(P)^*B(P))^{-1}B(P)^* DB(P)[V]\big).
\]
By the proof of Lemma~\ref{late:lik},
$\Lambda(P)=D_2H_{\det}(B(P),P)$.
The last estimate in the proof of Proposition~\ref{germ:high} and
the Schwarzian equation preserve univalence on a common larger
disk for small perturbations in $\|\cdot\|_{H,\delta_H}$.
Cauchy's bounds on the mixed logarithm give, for some $s'>1$,
\[
 |DB(P)[V]_{mn}|\le C\sqrt{mn}\,(s')^{-m-n}\|V\|_{H,\delta_H}.
\]
Thus $B$ is analytic in trace norm there. In operator norm $DB$
is bounded and locally Lipschitz in Bers norm by
Appendix~\ref{late:section}. Hence
\[
 \|\Lambda(P)\|_{\mathcal B_0'}\le C,\qquad
 \|\Lambda(P)-\Lambda(R)\|_{\mathcal B_0'}
 \le C\|P-R\|_{H,\delta_H}\le C'\sqrt h
\]
by the proof of \eqref{germ:oscbound}.

Write $\lambda_z=\lambda_N(x,z)$ and
$\Pi_M=1-D_0(MD_0)^{-1}M$. Since $L(R-P)=0$ and
$\|R-P\|_H=O(\sqrt h)$, Taylor expansion and \eqref{germ:kkt} give
\[
 \lambda_z X_z(R)=DI(P)(R-P)+O(h)
               =I(R)-I(P)+O(h)=O(h).
\]
The multiplier identity extends to $\mathcal B_0$ by polynomial
density. Write $r_z=r_N(x,z)$. By \eqref{germ:grad},
\begin{align*}
 \lambda_z X'_z(R)-\lambda_{z_0}M
 &=\lambda_z(X'_z(R)-X'_z(P))+\Lambda(P)-\Lambda(R)
                    +(r_{z_0}-r_z)L\\
 &=O_{\mathcal B_0'}(\sqrt h).
\end{align*}
For $f(z)=\mathcal F(R,z)$ and $g(z)=D_P\mathcal F(R,z)\Pi_M$,
put $\beta(z)=(\lambda_z)_2/(\lambda_z)_1$. The first multiplier
is bounded below by a positive constant, so
\[
 f'+\beta f=O(h),\qquad
 g'+\beta g=O_{\mathcal B_0'}(\sqrt h),\qquad f(z_0)=g(z_0)=0 .
\]
Integration with factor $\exp(\int_{z_0}^z\beta)$ yields
\[
 |X_z(R)|=|(f',f)|\le Ch,\qquad
 \|E_z\|=\|(g',g)\|\le C\sqrt h .
\]
Smoothness gives $\|C_z-1\|\le C|z-z_0|$ and, on $[R,Q]$,
\[
 \|D_P^2X_z-C_zD_P^2X_{z_0}\|=O(|z-z_0|).
\]
Thus the scaled error in \eqref{germ:union} is
$O_{\Prob}(h^{1/(2m)}L_\kappa)=o_{\Prob}(1)$.

Apply Lemma~\ref{germ:secants} to $E_z$, analytic in $v=(x,z_0,z)$
with values in $\mathcal L(\mathcal B_0,\R^2)$. This gives
\begin{equation}\label{germ:probes}
 E_z=\sum_{j=1}^b e_j(v) H_j(v),\qquad
 e_j(v)=(E_z p_j)_{i_j},\quad |e_j(v)|\le C\sqrt h,
\end{equation}
with fixed polynomials $p_j$, $i_j\in\{1,2\}$ and analytic
operator-valued $H_j$. This gives the compactness on a smaller
closed box.

Assume $\|\ell U\|_{L^2(\Prob)}\le C\|\ell\|$ on $\mathcal B_0'$.
For $H_j(v)=\sum_\alpha H_{j,\alpha}v^\alpha$ on a smaller box,
Minkowski gives
\[
 \left\|\sup_v\left|\sum_{|\alpha|>l}H_{j,\alpha}U\,v^\alpha\right|
      \right\|_2
 \le C\sum_{|\alpha|>l}\|H_{j,\alpha}\|\sup_v|v^\alpha|\to0 .
\]
Approximate the retained covectors by real Taylor tests as in
\eqref{germ:tail}. Summing with bounded factors $e_j/\sqrt h$
gives uniform approximation of $E_zU/\sqrt h$. An additional
$o_{\Prob}(1)$ in $U$ in Bers norm contributes $o_{\Prob}(1)$
to this expression.
\qed

\subsection{Quadratic estimates and the marked density}\label{ef:density}

\subsubsection{Proof of Lemma~\ref{ef:quadratic}}\proofdestination{ef:quadratic}

At the base write $\mathcal Q_*$ for the form and
$M_*=X'_0(P_*)$. By Lemma~\ref{reg:factor},
$|\mathcal Q_*[V,V]|\le C[V]_{\mu_0}^2$. For a fixed $r<1$ and
the Taylor coefficient functionals $\ell_n$,
\[
 t_j=\sum_{n>j}r^{n-2}\|\ell_n\|\to0,\qquad
 \sup_{|w|\le r}|J_{\rm B}(V-\Pi_j V)(w)|^2
 \le C t_j^2[V]_{\mu_j}^2 .
\]
For the second estimate represent each $\ell_n$ by a measure
through $J_{\rm B}$ and apply Jensen with weights $r^{n-2}\|\ell_n\|/t_j$.
Choose $r$ with $\mu_0\{|w|>r\}$ small and then $j$ large.
Indeed,
\[
 [V]_{\mu_0}^2\le C_j|\Pi_jV|^2+Ct_j^2[V]_{\mu_j}^2
           +\int_{|w|>r}|J_{\rm B}V(w)|^2\,d\mu_0(w).
\]
Averaging $\mu_j$ with the normalized tail gives, for any $\eta'>0$,
\[
 |\mathcal Q_*[V,V]|\le C_j|\Pi_j V|^2+\eta'[V]_{\mu_1}^2 .
\]

Recover the two omitted columns by
\[
 (1-\Pi^\circ)V
   =D_0(M_*D_0)^{-1}(M_*V-M_*\Pi^\circ V).
\]
By \eqref{germ:tail} approximate $M_*\Pi^\circ$ by finite Taylor
tests on the remaining coordinates with dual error $\epsilon$.
Choose $\epsilon$ so that
$C_j\|D_0(M_*D_0)^{-1}\|^2\epsilon^2\le\eta'/100$,
decreasing it for fixed dimension constants. Represent the error
by measures as above. Taking $N$ to contain both finite lists gives
\[
 |\mathcal Q_*[V,V]|\le
 C_{\eta'}\big(|LV|^2+|M_*V|^2\big)+C\eta'[V]_{\mu_2}^2 .
\]

For this $N$ the two differences below are norm analytic in the
finite parameters by Section~\ref{germ:move} and operator holomorphy.
Shrink the box to make the sum of coefficient norms times monomial
suprema arbitrarily small. Factor termwise and average the measures
with these weights to obtain
\[
 |(\mathcal Q-\mathcal Q_*)[V,V]|+
 C_{\eta'}|(X'_z(R')-M_*)V|^2\le\eta'[V]_{\mu_3}^2 .
\]

For the mixed derivative use the same expansion on matrix units
$E_{ab}$ and $\mathrm i E_{ab}$ of trace norm one. Denote the
averaged measure for each pair by $\mu_{ab}$. The covector bounds
are uniform in $a,b$, so Cauchy--Schwarz gives
\[
 |D_GD_PH_{\det}[D,V]|
 \le C\sum_{a,b}|D_{ab}|[V]_{\mu_{ab}}
 \le C'\|D\|_{\rm sm}
       \left(\sum_{a,b}(a+b)^{-5}[V]_{\mu_{ab}}^2\right)^{1/2}.
\]
Average the normalized sum of these measures with $\mu_2,\mu_3$
and take $\eta'$ small compared with $\eta$ to obtain
\eqref{price:compact}.
\qed

\subsubsection{Proof of Lemma~\ref{block:isom}}\proofdestination{block:isom}

Write $B=B(P)$ and use the blocks of $C_\psi$ in
Section~\ref{A:grunskysec}. By the proof of \eqref{A:polarenergy}
applied to $\psi^{-1}$,
\[
 \bar b_\psi B+\bar a_\psi
  =\bar a_\psi\big(1-B[\psi^{-1}]^*B\big),\qquad
 \|(\bar b_\psi B+\bar a_\psi)^{-1}\|
  \le (1-\|B[\psi^{-1}]\|)^{-1}.
\]
The bound is uniform on compact smooth families. Since $b_\psi$
is trace class, the fractional linear map preceding \eqref{B:db}
and its inverse are analytic in Hilbert--Schmidt norm near the
corresponding matrices. By \eqref{A:grdiag} and $\sum_{j=1}^{n-1}j(n-j)=D_n/6$,
\[
 \|P_1-P_2\|_H^2\le24\|B(P_1)-B(P_2)\|_{\rm HS}^2 .
\]
The diagonal map recovers the profile by a bounded linear
operation. By Hilbert--Schmidt holomorphy as in
Proposition~\ref{reg:thm}, the action identities on smooth
profiles extend locally in $H$. Differentiating both yields
\[
 D\mathcal A_{\psi^{-1}}(R)\mathcal L_\psi
 =\mathcal L_\psi D\mathcal A_{\psi^{-1}}(R)=\id_H,
\]
with the same uniform bounds.
\qed

\subsubsection{Proof of Lemma~\ref{block:mark}}\proofdestination{block:mark}

By \eqref{A:RN}, \eqref{A:stress} and \eqref{A:polarH}, the
Schwarzian contribution to the logarithm is
\[
 \frac{a_\kappa}{2}H_{\det}(B[\gamma],P_i(T_{i,\gamma}\omega)),
 \qquad \frac{a_\kappa}{2}=\kappa^{-1}+\frac{13}{24}+\frac{\kappa}{16}.
\]
Contraction and the trace norm bound control the determinant.
In Lemma~\ref{late:lik} take $N=\lceil\kappa^{-3}\rceil$.
The radial comparison before division costs
\[
 O(\kappa^{M-3}+\kappa^{3/2})=o(\kappa).
\]
Thus in \eqref{block:markeq} only the marked term remains up to
a uniform $o(1)$. For this term put $F_i=f\circ\alpha_i$. At fixed $0<r_0<1$,
the disks $\alpha_i(r_0\D)$ have bounded overlap at boundary
distance $\asymp\varepsilon$. Univalence, distortion and area give
\[
 \sum_i\int_{r_0\D}|F_i'/F_i|^2\,dA
   \le C\int_{c_1\le |z|\le C_1\varepsilon^{-2}}|z|^{-2}\,dA(z)
   \le C'\log(1/\varepsilon).
\]
By submean and the grid size $\asymp\varepsilon^{-1}$,
\[
 \E|F_I'(0)/F_I(0)|^2\le C\varepsilon\log(1/\varepsilon)=o(1).
\]
Normalize the input by $\widehat F_i=(F_i-F_i(0))/F_i'(0)$, with
marks $m_i=-F_i(0)/F_i'(0)$ and infinity. For $T>0$,
\[
 \Prob\{|m_I|\le T\}\le CT^2\varepsilon\log(1/\varepsilon).
\]
By Lemma~\ref{late:lik} the insertion and intermediate inverse
changes in \eqref{A:RN} have uniformly quasiconformal disk
extensions $\Psi$. Their collar support fixes a common disk about
zero and the mark $\alpha_i^{-1}(0)$. For target straightenings $A$
fixing $0,1,\infty$, compactness gives
\[
 \inf_A |A(m_I)|\longrightarrow\infty\quad\text{in probability}.
\]
Distortion and compactness bound $G=A\circ\widehat F_i\circ\Psi$
uniformly on compact subdisks. By Cauchy's estimate for $r<1$,
\[
 \sup_{\rm paths}\sup_{|w|\le r}
 \left|\frac{G'(w)}{G(w)-A(m_I)}\right|=o_{\Prob}(1).
\]
This is the logarithmic derivative after restoring the first
mark to zero.

In the collar of depth $y$, the marked integrand in
\eqref{A:stress} is bounded by $Cy^{-2}y^2$ in disk coordinates
as in Lemma~\ref{late:lik}. For fixed small $\epsilon>0$, splitting
at $y=\epsilon$ gives
\[
 \|e_{I,\cdot}\|_{L^\infty(\sigma_\kappa)}
       \le C\epsilon+o_{\Prob}(1).
\]
The same estimates at fixed collar depth before taking limits
give a deterministic bound by the stress estimate. Fubini
identifies the straightened versions almost everywhere in path
and insertion parameters at fixed $\kappa$. Send $\epsilon$
to zero and apply the estimate also at $J'$.
\qed

\subsection{Proof of Lemma~\ref{int:approx}}\label{ef:sample}\proofdestination{int:approx}

Along arbitrary deterministic mark sequences pass to convergent
box parameters and component endpoints with fixed component counts.
Since $J(x,z_a)\le K\kappa$, every limit of $R$ minimizes. Extract
also limits of
\[
 \frac{J(x,z_a)}{\kappa},\qquad \frac{r}{\sqrt\kappa},
 \qquad \left|\frac{\Pi(R-R_{b'})}{\sqrt\kappa}\right|\in[0,\infty]
 \quad(b'<a),
\]
using \eqref{germ:grad}, and vector limits for the bounded shifts.
Take \eqref{motion:version} and input radii $1-\kappa^{M+4}$,
$1-\kappa^{M+12}$ for $s,s'$. By \eqref{late:flat} and
\eqref{late:near}, with probability tending to one,
\[
 \sup_{|h|\le2}\big(\|Q_h-R\|_{\rm B}+\|Q'_h-R\|_{\rm B}\big)
    \le C\sqrt{\kappa L_\kappa}.
\]
Put $U_h=(Q_h-R)/\sqrt\kappa$. The estimates in \eqref{price:in}
apply on $|h|\le2$ with enlarged constants. In particular
\[
 \sup_{|h|\le2}\|U_h-W_h-\dot P_h\|_{\rm B}
        =O_{\Prob}(\sqrt\kappa L_\kappa).
\]
At finitely many $h$, apply Lemma~\ref{tests:completion} with
$r_\kappa=\rho$, $\ell_\kappa=s/\rho$. In the indicated tests,
\[
 (U_h)_h\Longrightarrow(\mathcal L Z^0+\dot P_h)_h ,
\]
with limiting operators, one Gaussian per index and independent
limits at two sampled indices. For analytic families sum the tails
as after \eqref{germ:probes}, using \eqref{D:dualbound} and
Lemma~\ref{reg:factor} for linear $\ell$ and bilinear $B$,
\[
 \|\ell W_h\|_2\le C\|\ell\|,\qquad
 \E|B[W_h,W_h]|\le C\|B\| .
\]
Replacing $W_h+\dot P_h$ by $U_h$ in bounded bilinear tests costs
$O_{\Prob}(\sqrt\kappa L_\kappa^{3/2})$.

\smallskip\noindent\emph{Changing the two integration variables.}
For $\Psi_\kappa(h)=X_{z_a}(Q_h)/\sqrt\kappa$ put
$y'=\Psi_\kappa(h)/\sqrt\kappa$. At $h=0,e_1,e_2$,
\[
 \Psi_\kappa(h)=M_1U_h+O_{\Prob}(\sqrt\kappa L_\kappa),\qquad
 \Psi_\kappa(0)\Longrightarrow M_1\mathcal L Z^0 ,
\]
where $M_1$ includes the moving target adjustment. The common
Gaussian term cancels in the differences. Lemmas~\ref{C:collar}
and~\ref{D:level} give
\[
 \sup_{|h|\le1}\|D^2\Psi_\kappa(h)\|=O_{\Prob}(\sqrt\kappa).
\]
The differentiated augmented equations give the same bound for
fixed height derivatives. Integrating along the unit segments,
\[
 D\Psi_\kappa(0)e_j
   =\Psi_\kappa(e_j)-\Psi_\kappa(0)+O_{\Prob}(\sqrt\kappa)
   =M_2e_j+o_{\Prob}(1),\quad j=1,2.
\]
Thus $\sup_{|h|\le1}\|D\Psi_\kappa(h)-M_2\|=o_{\Prob}(1)$,
giving injectivity with probability tending to one and
\[
 \frac{dh}{\pi\kappa}
     =(1+o_{\Prob}(1))\frac{dy'}{\pi|\det M_2|}.
\]
Put $\zeta_\kappa=-M_2^{-1}\Psi_\kappa(0)$. For bounded $y'$,
\[
 \zeta_\kappa\Longrightarrow h_*,\qquad
 h=\zeta_\kappa+o_{\Prob}(1)
 \quad\text{at every inverse point}.
\]
The map $h\mapsto h-M_2^{-1}(\Psi_\kappa(h)-\sqrt\kappa\,y')$
has Lipschitz constant $o_{\Prob}(1)$ and value at zero
$\zeta_\kappa+O(\sqrt\kappa)$. Outside the event
\[
 \big||\zeta_\kappa|-1\big|\le u,\qquad
 \limsup_{\kappa\downarrow0}\Prob\{\,\big||\zeta_\kappa|-1\big|\le u\,\}
        \le Cu ,
\]
contraction on the disk or exclusion holds simultaneously up to
probability $o(1)$. Let $u\downarrow0$.

At each fixed $h$ we have, uniformly for $0\le w\le K+1$ and
heights in the box,
\begin{equation}\label{int:drift}
 X_z(Y_{\kappa w,h})-X_z(Q_h)=\kappa w V_z+o_{\Prob}(\kappa).
\end{equation}
Use \eqref{motion:drift} at $R$ with \eqref{price:in} and
\eqref{D:dualbound} for $W_h+\dot P_h$. The velocity formula before
\eqref{motion:drift} gives uniform convergence to
$V_z$ as $\varepsilon\to0$. By Lemma~\ref{D:level}, on a
slightly larger ball, with probability tending to one,
\[
 A(h)=\frac{X_z(Y_{\kappa w,h})-X_z(Q_h)}{\kappa},\qquad
 \sup\|D_h^2 A\|\le C .
\]
On a triangulation of mesh $\epsilon$ let $\lambda_j$ be the
barycentric coordinates of $h$ at vertices $h_j$. Then
\[
 \sum_j\lambda_j(h_j-h)=0,\qquad
 \left|A(h)-\sum_j\lambda_j A(h_j)\right|
       \le C\sum_j\lambda_j|h-h_j|^2\le C\epsilon^2 .
\]
Take $\kappa\to0$ at the finite set of vertices, then
$\epsilon\to0$. This proves \eqref{int:drift} uniformly in $h$.

Apply Lemma~\ref{block:mark} with counting measure on the mesh
vertices. By \eqref{motion:matrix} and \eqref{germ:kkt}, Taylor
expansion at $(G,R)$ gives there
\begin{align*}
 &\frac{K_h-I_*-J(x,z_a)-\lambda X_{z_a}(Q_h)-r L(Q_h-R)}{\kappa}\\
 &\qquad=\frac{13I_*}{24}+q(h,U_h)
           +O_{\Prob}(\sqrt\kappa L_\kappa^{3/2})+o_{\Prob}(1).
\end{align*}
The limiting quadratic test is $q(h,\mathcal L Z^0+\dot P_h)$.
At each fixed $h'$ in the enlarged ball,
\eqref{motion:affine} gives
\[
 K_h-K_{h'}=\kappa^{3/2}\sum_j(h_j-h'_j)
     (\rho_{w_j}\circ T_{iah'})+O(\kappa |h-h'|^2)
\]
using the straightened score. The collar bounds give
\[
 \|D_h^2 X_{z_a}(Q_h)\|+\|D_h^2 LQ_h\|\le C\kappa,\qquad
 \|D_h LU_h\|+\|D_h\Pi U_h\|\le C .
\]
Thus the scaled expression has affine error $O(|h-h'|^2)$.
Let $E_{\rm inv}$ be the event of simultaneous inversion on the
given bounded closed $y'$ disk. Interpolate as
above. With $j_\infty,r_\infty$ the limits of
$J(x,z_a)/\kappa,r/\sqrt\kappa$, at the inverse points
\[
 \one_{E_{\rm inv}}\frac{I_*-K_h}{\kappa}\Longrightarrow
 -\one_{\{|h_*|<1\}}\left(\frac{13I_*}{24}+j_\infty+\lambda y'
                  +r_\infty LU_*+q(h_*,U_*)\right)
\]
in the uniform topology, jointly with the indicator and the other
tests. Set the product to zero off the inverse event.

\smallskip\noindent\emph{Different components of the height set.}
For the first component evaluated at $(z_a,1)$, \eqref{int:drift}
gives at the inverse points
\[
 g_a(Q_h)=\chi_D(\Pi U_h)
   \chi_\delta\big(y'+V_{z_a}-v+o_{\Prob}(1)\big).
\]
Here $X_{z_a}(R)=0$, $C_{z_a}=\id$, $E_{z_a}=0$ and the product
over earlier components is empty.

For the full maximum over $K_a$, at each fixed $h$,
\[
 \frac{X_z(Q_h)-C_z X_{z_a}(Q_h)-X_z(R)}{\kappa}
       = E_z U_h/\sqrt\kappa+
         O_{\Prob}(|z-z_a|L_\kappa) .
\]
Since $\operatorname{diam}K_a=O_K(\kappa^{1/(2m)})$, the error is
$o_{\Prob}(1)$. The left side has bounded second $h$ derivatives.
Use \eqref{germ:probes} on a finite mesh. The Gaussian comparison
is affine in $h$, so interpolation, inversion and \eqref{int:drift}
give $\bar g_a$. For the maximum extract a Hausdorff limit of
\[
 \left\{\left(z,X_z(R)/\kappa,C_z,(e_j/\sqrt\kappa)_j,V_z\right):
                          z\in K_a\right\}
\]
in a common compact set by \eqref{germ:transporteq} and
\eqref{germ:probes}. Continuous maxima converge.

For $b'<a$ the cutoff uses
\[
 \Pi(Q_h-R_{b'})/\sqrt\kappa=\Pi U_h+\Pi(R-R_{b'})/\sqrt\kappa,
 \qquad \sup_h|\Pi U_h|=O_{\Prob}(1).
\]
For diverging shifts the cutoff tends to zero in probability in
both integrals.
For bounded shifts $\|R-R_{b'}\|_{H,\delta_H}=O(\sqrt\kappa)$ by
the choice of $\Pi$.
The common limiting minimizer has one height by Proposition~\ref{B:t:unique}.
Thus
\[
 \sup_{z\in K_{b'}}(|z-z_a|+\|C_z-1\|)=o(1).
\]
At fixed mesh points the analytic family
\[
 \frac{D_P^2X_z(R)-C_zD_P^2X_{z_a}(R)}{z-z_a}
\]
extends boundedly across $z_a$. Its evaluations are tight by the
bilinear bound, so both quadratic and cubic errors are $o_{\Prob}(1)$.

For the translations put
\[
 d'=\frac{X_{z_{b'}}(R)}{\kappa},\qquad
 E'=\frac{E_{z_{b'}}}{\sqrt\kappa}.
\]
Write $C^{b'}_z$ for the comparison matrix based at
$(R_{b'},z_{b'})$. Uniformly over $K_{b'}$,
\begin{equation}\label{int:cross}
 \frac{X_z(R)}{\kappa}=C^{b'}_z d'+O(1),\qquad
 \frac{E_z}{\sqrt\kappa}=C^{b'}_z E'+O_{\mathcal B_0'}(1).
\end{equation}
Use \eqref{germ:union} with deterministic bounded
$(R-R_{b'})/\sqrt\kappa$ for the first identity. For the second
use \eqref{germ:transporteq}, change the profile by $O(\sqrt\kappa)$
and project on the right by $1-D_0(M_1D_0)^{-1}M_1$. The difference
\[
 E_z-C_z^{b'}E_{z_{b'}}
    =O_{\mathcal B_0'}(\sqrt\kappa)
\]
is analytic in $(x,z_a,z_{b'},z)$. Lemma~\ref{germ:secants} before
scaling gives bounded scaled coefficients. Thus the series bound
after \eqref{germ:probes} is uniform under the height supremum,
even for unbounded $d',E'$.

If $T'=|d'|+\|E'\|\to\infty$, use Lemma~\ref{germ:secants} to
extract norm limits
\[
 (d'/T',E'/T')\to(d'',E''),\qquad |d''|+\|E''\|=1 .
\]
Divide the comparison by $T'$. By \eqref{int:cross} and the same
interpolation its limiting vector is $d''+E''U_*$ throughout
$K_{b'}$ on bounded $y'$ sets. If $E''\ne0$, then $E''D_0=0$
and invertibility of the limiting $M_1D_0$ give
$E''|_{\ker M_1}\ne0$. Thus by nondegeneracy,
\[
 \Prob\{d''+E''U_*=0\}=0 ,
\]
also true for $E''=0$. This component vanishes in the limit.
For bounded $T'$, \eqref{int:cross} bounds the scaled coefficients
in \eqref{germ:probes}, so the compact-set argument applies jointly.

\smallskip\noindent\emph{Removing integration cutoffs.}
Apply the two cutoffs of \eqref{int:formula} to the actual integral.
Set the result $D^{M_{\rm cap}}_{Ia}$ to zero unless the chart is injective
with $|\det D_h\Psi_\kappa|\ge c>0$. For fixed $M_{\rm cap}$,
\[
 \sup_h|\varphi_g(Q_h,Q'_h)-\varphi_g(R,R)|=o_{\Prob}(1),\qquad
 \one_{E_{\rm inv}}\eta(LU_h)\Longrightarrow \one_{\{|h_*|<1\}}\eta(LU_*)
\]
at the inverse points for $|y'|\le2M_{\rm cap}$. The preceding joint
limits and the Jacobian bound give
\[
 0\le D^{M_{\rm cap}}_{Ia}\le C M_{\rm cap}^3,\qquad
 |\E D^{M_{\rm cap}}_{Ia}-\mathcal I_{a,M_{\rm cap}}(v)|\to0 .
\]
Let $E_{M_{\rm cap}}$ be the union of chart failure and the exceptional input
events of \eqref{price:area} and \eqref{price:key}, together with
the events that their bounds on $|y'|$ and
$\exp((I_*-K_h)/\kappa)$ exceed $M_{\rm cap}$ on the contributing set.
By tightness and \eqref{price:UI},
\[
 \lim_{M_{\rm cap}\to\infty}\limsup_{\kappa\downarrow0}\Prob(E_{M_{\rm cap}})=0,
 \qquad
 \E|D_{Ia}-D^{M_{\rm cap}}_{Ia}|\le C_K\Prob(E_{M_{\rm cap}})^{1/2}
\]
by Cauchy--Schwarz. At two indices the bounded comparisons have
independent limiting inputs. For $D^C=D\wedge C$ the cost in
covariance of using $(D^{M_{\rm cap}})^C$ is at most
\[
 2C\big(\E|D_{Ia}-D^{M_{\rm cap}}_{Ia}|+\E|D_{J'a'}-D^{M_{\rm cap}}_{J'a'}|\big).
\]
Let $M_{\rm cap}\to\infty$ after $\kappa\downarrow0$. Arbitrariness of the
sequences gives uniformity.
\qed

\subsection{Counting positive crossings at one level}\label{snap:jets}

Write $F(P,s)=\mathcal F(P,s)$, $R=R_N(x,z)$ and $J=J_N(x,z)$
in a box of Section~\ref{germ:sec}, and use
\[
 C_j(P,s)=\partial_s^j F(P,s)/j!,\qquad
 M=M_1=X'_z(R),\qquad
 \Pi_M=1-D_0(MD_0)^{-1}M .
\]
Here $D_0$ gives the two omitted columns. On the interval $Z$ of
Section~\ref{snap:vol}, small $J$ keeps $z$ uniformly inside $Z$.
For fixed $K,C<\infty$ put $\tau=\kappa^6$ and suppose
\begin{equation}\label{snap:jetloc}
 J\le K\kappa,\qquad
 \|Y-R\|_{\rm B}\le C\sqrt{\kappa L_\kappa}.
\end{equation}
There is a rational $0<\beta<1/2$, depending only on the
box, such that for all sufficiently small $\kappa$,
\begin{equation}\label{snap:rootloc}
 s\in Z,\quad |F(Y,s)|\le \tau
       \quad\Longrightarrow\quad |s-z|\le\tfrac12\kappa^\beta .
\end{equation}
If the box misses $\{J=0\}$ then \eqref{snap:jetloc} is empty
for small $\kappa$. Otherwise the function
\[
 m_0(h)=\max\{|s-z|:s\in Z,\ (x,z)\text{ in the box},\
                       J(x,z)+|F(R(x,z),s)|\le h\}
\]
is globally subanalytic. At $h=0$ the two heights give disks
for the same minimizing profile, hence agree by
Proposition~\ref{B:t:unique} and the physical height normalization.
Compactness and Section~\ref{law:volume} give
$m_0(h)\le C'h^{\beta_0}$ for some $\beta_0>0$. By the bounded profile
derivative of $F$,
\[
 J+|F(R,s)|\le K\kappa+\tau+C'\sqrt{\kappa L_\kappa},
 \qquad |s-z|=O((\kappa L_\kappa)^{\beta_0/2}).
\]
Take $\beta<\beta_0/2$, independently of fixed $K,C$.

\subsubsection{Polynomial probes for the coefficient derivatives}

Fix $n_0$ with $n_0\beta\ge2$. Put
\[
 B_j=D_P C_j(R,z)\Pi_M,\qquad 2\le j\le n_0 .
\]
Let $\mathcal L$ be an isomorphism of $H$ and $A_0$ a right inverse
of $M$ in $H$, with $\mathcal L,\mathcal L^{-1},A_0$ uniformly
bounded. For $T=(H_i)_{i=1}^{d_T}$ with $H_i\in\mathcal B_0'$
and a standard cylindrical Gaussian $Z^0$ on $H$ write
\[
 Y_T=T(1-A_0M)\mathcal L Z^0 .
\]

\begin{lemma}\label{snap:basis}
On each member of a finite cover by closed boxes there are fixed
polynomials $p_1,\ldots,p_{d_T}$ and analytic covectors $H_i$ such that
\begin{equation}\label{snap:basisrep}
 H_iD_0=0,\qquad H_i p_k=\delta_{ik},\qquad
 B_j=\sum_{i=1}^{d_T}a_{ji} H_i,\qquad a_{ji}=B_j p_i .
\end{equation}
For $d_T>0$ and uniform $0<c<C$,
\[
 c\,\id\le\operatorname{Cov}(Y_T)\le C\,\id .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{germ:ana} and Proposition~\ref{germ:high},
the $B_j$ are analytic with values in the closed subspace
\[
 V=\{\ell\in\mathcal B_0':\ell D_0=0\}.
\]
Polynomial evaluations separate $V$ by density in $\mathcal B_0$.
Apply Lemma~\ref{germ:secants} to the $B_j$ together and take
a finite cover inside the domains of analyticity. This gives
\eqref{snap:basisrep}. Use the first box on overlaps, so the rows
are relatively compact and the $a_{ji}$ bounded and globally subanalytic.

For $v_k=\mathcal L^{-1}\Pi_M p_k$, we have
\[
 \|v_k\|_H\le C,\qquad M\Pi_M=0,\qquad
 T(1-A_0M)\mathcal L v_k=T\Pi_M p_k=e_k .
\]
For $u\in\R^{d_T}$ put $\ell_u=u^t T(1-A_0M)\mathcal L$. Then
\[
 |u|^2=\sum_k|\ell_u v_k|^2
 \le C\|\ell_u\|_{H'}^2=C\E|u^t Y_T|^2\le C'|u|^2
\]
by $H\hookrightarrow\mathcal B_0$ and the uniform bounds.
\end{proof}

\subsubsection{Uniform comparison of the crossing counts}

Fix $0<a<A<\infty$ and take $Y$ satisfying \eqref{snap:jetloc} with
\[
 F(Y,z)=\tau v,\qquad F_s(Y,z)=\kappa u,\qquad
 a\le u\le A,\qquad |v|\le1 .
\]
Fix $t'\in\R^{d_T}$ independent of $u,v$. Suppose that
uniformly over the rectangle,
\begin{equation}\label{snap:jetfreeze}
 \left|C_j(Y,z)-C_j(R,z)-\sqrt\kappa\sum_i a_{ji}t'_i\right|
 \le C\kappa L_\kappa,\qquad 2\le j\le n_0 .
\end{equation}
By \eqref{snap:jetfreeze},
\begin{equation}\label{snap:jetpoly}
 \max_{2\le j\le n_0}\left|C_j(R,z)+\sqrt\kappa\sum_i a_{ji}t'_i\right|
 \le \max_{2\le j\le n_0}|C_j(Y,z)|+C\kappa L_\kappa\le C' .
\end{equation}
Write $p=p_{u,t'}$ and $q=q_{t'}$ as in Section~\ref{snap:int}.
For $|v'|\le1$ put
\begin{align*}
 \mathcal N(Y,v')&=\#\{s\in Z:F(Y,s)=\tau v',\ F_s(Y,s)>0\},\\
 \mathcal N_\kappa(u,t')&=\#\{r\in[-\kappa^\beta,\kappa^\beta]:
                    r p(r)=0,\ (r p(r))'>0\}.
\end{align*}
The second count is globally subanalytic in $\kappa$ and the
coefficients by projection of the polynomial tests for ordered
distinct roots, since $\beta$ is rational.

\begin{lemma}\label{snap:jetcount}
For each fixed $q$ there exists $E_\kappa(q)\subset[a,A]$ with
$|E_\kappa(q)|\le C_{n_0}\kappa^{\beta/4}$ uniformly in its
coefficients. For $u\in[a,A]\setminus E_\kappa(q)$,
\begin{equation}\label{snap:jetidentity}
 \mathcal N(Y,v')=\mathcal N_\kappa(u,t')\ge1
                     \qquad(-1\le v'\le1).
\end{equation}
All roots of the two equations on the respective intervals are simple.
\end{lemma}

\begin{proof}
Set $f(r)=(F(Y,z+r)-\tau v')/\kappa$, $g(r)=r p(r)$ and
$e=\kappa^{\beta/3}$. On $\kappa^2\le|r|\le\kappa^\beta$,
\eqref{snap:jetfreeze} and Taylor expansion through order $n_0$
with a differentiated remainder give
\[
 \frac{|f(r)-g(r)|}{|r|}+|f'(r)-g'(r)|
 \le C'\big(\kappa^3+\kappa^\beta L_\kappa+
                       \kappa^{n_0\beta-1}\big)=o(e).
\]
Here $\tau/(\kappa|r|)\le\kappa^3$. For $|r|\le\kappa^2$, \eqref{snap:jetpoly} and bounded $F_{ss}$ give
\[
 (\lambda f+(1-\lambda)g)'(r)=u+O(\kappa)>0\qquad(0\le\lambda\le1).
\]

Exclude those $u$ with $|u+q(\pm\kappa^\beta)|\le 4e$
at either endpoint. Also exclude those for which at some
$\kappa^2\le |r|\le\kappa^\beta$ both
\[
 |u+q(r)|\le4e,\qquad |r q'(r)|\le4e
\]
hold. These globally subanalytic tests define $E_\kappa(q)$.
By the degree bound the second inequality cuts out $O_{n_0}(1)$
intervals or points $I$ on the two halves together. Hence
\begin{align*}
 \sum_I\operatorname{osc}_I q
 &\le\sum_I\int_I |q'(r)|\,dr
 \le 8e\int_{\kappa^2}^{\kappa^\beta}\frac{dr}{r},\\
 |E_\kappa(q)|
 &\le16e+\sum_I(\operatorname{osc}_I q+8e)
 \le C_{n_0}eL_\kappa=o(\kappa^{\beta/4}).
\end{align*}
Outside $E_\kappa(q)$ a convex combination of $f,g$ cannot
vanish at an endpoint or have a multiple zero. In the outer
range a multiple zero would give
\[
 |p(r)|=o(e),\qquad |r q'(r)|\le|g'(r)|+|p(r)|=o(e).
\]
Simple roots persist with unchanged derivative sign along the
segment by compactness and local inversion. The polynomial has a
positive crossing at zero. By \eqref{snap:rootloc} this accounts
for every original root in $Z$ simultaneously for all $v'$.
\end{proof}

\subsubsection{Proof of Lemma~\ref{ef:count}}\proofdestination{ef:count}

With probability tending to one, by \eqref{late:near},
\[
 \sup_{|h|\le1}\|Y_h-R\|_{\rm B}
 \le \sup_{|h|\le1}\|Q_h-R\|_{\rm B}+C\kappa\le C'\sqrt{\kappa L_\kappa}.
\]
Lemma~\ref{D:level} with $d=\kappa$ gives, in the moving normalization,
\[
 \|D_h^k\partial_z^j\mathcal F(Y_h,z)\|\le C_{n_0}\kappa^{k/2},
 \qquad 0\le j\le n_0,\quad k=1,2 .
\]
Use the modified extension of Lemma~\ref{germ:ana}. Barycenter
recentering bounds two flow derivatives of the metric. Height
differentiation uses the same augmented inverse at every order.

With $U_h^Y$ as in Section~\ref{snap:int}, let $A(h)$ interpolate
$TU_h^Y$ affinely at $0,e_1,e_2$. For $2\le j\le n_0$ put
\[
 \widetilde C_j(P)=C_j(P,z)-D_PC_j(R,z)D_0(MD_0)^{-1}X_z(P),
 \qquad D\widetilde C_j(R)=B_j .
\]
Writing $a_j=(a_{ji})_i$ as a row, \eqref{snap:basisrep} gives
\begin{align*}
 \widetilde C_j(Y_h)&=C_j(R,z)+\sqrt\kappa\,a_jTU_h^Y+O(\kappa L_\kappa),\\
 \|D_h^k\widetilde C_j(Y_h)\|&\le C\kappa^{k/2},\qquad k=1,2 .
\end{align*}
For affine interpolation $I$ at the same vertices, Taylor's formula gives
\[
 \|f-If\|_\infty\le C\|D^2f\|_\infty\quad (|h|\le1).
\]
Applying this to $h\mapsto\widetilde C_j(Y_h)$ yields
\[
 \sup_{|h|\le1}|a_j(TU_h^Y-A(h))|\le C\sqrt\kappa L_\kappa .
\]
On the inverse event $E$ of Section~\ref{snap:int},
$U^\circ=U_{h_0}^Y$. For $h=h(u,v)$ and $t'\in\{TU^\circ,A(h_0)\}$,
\begin{align*}
 |C_j(Y_h,z)-C_j(R,z)-\sqrt\kappa\,a_jt'|
 &\le C\big(|X_z(Y_h)|+\sqrt\kappa\,|h-h_0|+\kappa L_\kappa\big)\\
 &\le C_K\kappa L_\kappa .
\end{align*}
Apply Lemma~\ref{snap:jetcount} to both choices. Outside the union
of the two exceptional sets of total length $O(\kappa^{\beta/4})$,
uniformly in $v$, \eqref{snap:weight} gives
\begin{equation}\label{snap:counts}
 S(Y_h)=\int_{-1}^1\rho(v')\mathcal N(Y_h,v')\,dv'
       =\mathcal N_\kappa(u,T U^\circ)=\mathcal N_\kappa(u,A(h_0)).
\end{equation}

Along a subsequence fix the box and take norm limits of the rows
of $T$. Write $U_h=(Q_h-R)/\sqrt\kappa$ as in the proof of
Lemma~\ref{int:approx}. At the three vertices, Lemma~\ref{tests:completion}, measure
representation, \eqref{motion:movemoment} and
$\|p_\kappa^* R-R\|_{\rm B}=O(\kappa)$ give jointly
\[
 TU_h^Y=T U_h+o_{\Prob}(1)
       \Longrightarrow T(\mathcal L Z^0+\dot P_h).
\]
With $\zeta_\kappa$ as in Section~\ref{snap:int}, extend $A$ and $\zeta_\kappa$ by zero
outside the chart and put
\[
 t'_\kappa=\begin{cases}
 A(h_0),&\text{on }E,\\
 A(\zeta_\kappa),&\text{on }E^c.
 \end{cases}
\]
Since $h_0-\zeta_\kappa=o_{\Prob}(1)$ on $E$ and the slopes of $A$ are tight,
\[
 t'_\kappa=A(\zeta_\kappa)+o_{\Prob}(1),\qquad
 (t'_\kappa,\one_E)\Longrightarrow(TU_*,\one_{\{|h_*|<1\}}).
\]
Partial coverage of the rectangle has probability $o(1)$ by
Section~\ref{snap:int}. Convergence is joint with the other tests at both centers.

By Proposition~\ref{C:right} and Lemma~\ref{block:isom},
$M_2=M_1\dot P$ and $\mathcal L$ are uniformly invertible.
For $A_0=\dot P M_2^{-1}$ we have $M_1A_0=\id$ and $\|A_0\|\le C$.
If $d_T>0$, Lemma~\ref{snap:basis} with $M=M_1$ gives
\[
 TU_*=T(1-A_0 M_1)\mathcal L Z^0,\qquad
 c\,\id\le\operatorname{Cov}(TU_*)\le C\,\id .
\]

\smallskip\noindent\emph{Varying root tests.}
By real quantifier elimination the function
\[
 G_\kappa(u,t')=\frac{1}{1\vee\mathcal N_\kappa(u,t')}
\]
uses a fixed finite list of polynomial signs in $(u,t')$,
with coefficients and endpoints as parameters. Along a subsequence
fix $d_T$ and the identically zero polynomials. For each
remaining $p_\kappa$ with coefficient vector $c_\kappa$ extract
\[
 c_\kappa/|c_\kappa|\to c,\quad |c|=1,\qquad
 p_\kappa/|c_\kappa|\to p\ne0
 \quad\text{locally uniformly}.
\]
Let $\mu$ be the limiting law of $TU_*$. For $d_T>0$, $\mu$ has
a density by the covariance bounds. For $d_T=0$, $p$ depends only
on $u$ and has finitely many roots. In either case
\[
 (du\otimes\mu)\{(u,t'):p(u,t')=0\}=0 .
\]
Let $G_\infty$ use the limiting signs. By Skorokhod representation
take joint versions of the finite vectors converging almost surely.
For the resulting $t'_\kappa\to t'$ with limiting law $\mu$, Fubini
and bounded convergence give
\[
 \int_\delta^K |G_\kappa(u,t'_\kappa)-G_\infty(u,t')|\,du\to0
 \qquad\text{almost surely}.
\]
This holds jointly with the other tests at one or two indices.
Since $\int\rho(v)\,dv=1$, the numerator of Section~\ref{snap:int}
gives \eqref{snap:formula}, also with the factor $\chi(u)$. At
fixed cap the excluded slopes in \eqref{snap:counts} cost at most
\[
 C_{K,M_{\rm cap}}\kappa^{\beta/4}=o(1).
\]
Remove the cap by \eqref{snap:key} and \eqref{snap:UI} as for
Lemma~\ref{int:approx}, also at two indices for the capped covariance.

On each box of Lemma~\ref{snap:basis} keep the coefficients
$a_{ji}$ in \eqref{snap:basisrep} exact. Approximate the analytic
rows $H_i$ and the projection defining $U_*$ as in
Section~\ref{law:central}. This gives finite Gaussian tests
$\widehat T$ with subanalytic coefficients and arbitrarily small
uniform $L^2$ error in $TU_*$.
For such approximants,
\[
 \sup_a\int_\delta^K
  \E|G_\kappa(u,\widehat T)-G_\kappa(u,TU_*)|\,du\to0
\]
as the error vanishes. Otherwise extract test dimensions, covariances and
normalized polynomials. At the diagonal limit sign stability gives
zero error. Truncate and approximate as in \eqref{int:constant},
keeping $\chi$ exact. Error $\epsilon$ per mark costs at most
\[
 \epsilon\sum_g\kappa^{-n/2}V_s(K\kappa)\le C_K\epsilon A_\kappa^s .
\]
The approximating integrals are constructible by
\cite[Theorem 1.3]{CM}. Section~\ref{law:volume} gives the limit
after division by $A_\kappa^s$ and passage to $\epsilon\downarrow0$.
\qed

\subsection{Uniform estimates in depth}\label{ef:uniform}

\subsubsection{Proof of Lemma~\ref{ef:input}}\proofdestination{ef:input}

On $\{g_{ia}>0\}$, \eqref{late:near} at both radii gives
\[
 \sup_{|h|\le1}(\|Q_h-R\|_{\rm B}+\|Q'_h-R\|_{\rm B})
       \le C\sqrt{\kappa L_\kappa}<\kappa^{1/3},
 \qquad \chi_{ia}\circ T_{iah}=1 .
\]
At $h=0$, use \eqref{price:in} and Lemma~\ref{nec:trace} on $W_0$.
For $0\le d\le\kappa$,
\begin{align*}
 |X_z(p_d^*Q_0)-\sqrt\kappa M_1W_0|
 &\le C(d+\sqrt{\kappa L_\kappa}\,d^{3/4}+\kappa L_\kappa),\\
 |L(Q_0-R)|+|X_z(p_d^*Q_0)|
 &\le\sqrt\kappa(2\epsilon+o(1)).
\end{align*}
Differentiate in height at fixed $Q_h$. Put
\[
 F_h(s)=\mathcal F(p_d^*Q_h,s),\qquad
 \Psi_d(h)=\kappa^{-1/2}\big(F'_h(z),F_h(z)\big).
\]
Let $M_*$ be the base flow derivative with least singular value
$\sigma_*>0$. Both truncations stay in the chart on the unit ball.
Lemma~\ref{D:level} gives on the box of Section~\ref{last:sec}
\[
 \sup_{0\le d\le\kappa,\ |h|\le1}\|1-M_*^{-1}D_h\Psi_d(h)\|
 \le\tfrac14+C\sqrt\kappa/\sigma_*\le\tfrac12 .
\]
For $(u,v)\in[1,2]\times[-1,1]$ put
$y=(\sqrt\kappa u,\tau v/\sqrt\kappa)$ and
$A_y(h)=h-M_*^{-1}(\Psi_d(h)-y)$. Uniformly in $d,u,v$,
\[
 |A_y(0)|\le C(\epsilon+\sqrt\kappa)+o(1),\qquad
 |A_y(h)|\le |A_y(0)|+\tfrac12|h|.
\]
Contract on $|h|\le2|A_y(0)|<1$. The unique inverse satisfies
\[
 (F'_h(z)/\kappa,F_h(z)/\tau)=(u,v),\qquad
 |h|\le C_6(\epsilon+\sqrt\kappa)+o(1).
\]
Since $D_h(LQ_h/\sqrt\kappa)$ is bounded, on this rectangle
\[
 |L(Q_h-R)|/\sqrt\kappa\le 2\epsilon+C|h|+o(1),
 \qquad \eta\big(L(Q_h-R)/\sqrt\kappa\big)\ge c>0
\]
for small $\epsilon$, by the choice in Section~\ref{law:central}.

Let $r$ be the low multiplier. On $\{g_{ia}>0\}$, throughout
the support of $w_{ia}(d)\circ T_{iah}$ and on the inverse rectangle,
\begin{align*}
 J(x,z),d&\le\kappa,\qquad |F'_h(z)|\le3\kappa,\qquad |F_h(z)|\le\tau,\\
 |r|+|L(p_d^*Q_h-R)|&\le C\sqrt\kappa,\qquad D_\mu(\kappa)\le2C_5 .
\end{align*}
Use $0\le d\le\kappa$ in the measure estimate. In the absolute bound preceding
\eqref{snap:key}, the remainder satisfies
\[
 \kappa^{3/2}\|Z_{\rm in}\|_{\rm B}^3+\kappa^2\|Z_{\rm in}\|_{\rm B}^4
       \le C(\kappa^{3/2}L_\kappa^{3/2}+\kappa^2 L_\kappa^2)=o(\kappa).
\]
Thus by the multiplier and derivative estimates,
\[
 |K_h-I_*|\le C_7\kappa,\qquad
 \left|\det\frac{\partial h}{\partial(u,v)}\right|
     =\frac{\tau}{|\det D_h\Psi_d|}\asymp\tau
\]
on the inverse rectangle, with the bound on $K_h$ valid throughout
the support. On the rectangle $\beta=1$, so
\[
 \int b_{iah}(d)\,d\nu_{\rm d}(h)
 \ge c e^{-I_*/\kappa}\int_1^2\!\int_{-1}^1
               \frac{\kappa u}{\tau}\rho(v)\,\tau\,dv\,du
 \ge c_2\kappa e^{-I_*/\kappa}.
\]
The other bound in \eqref{last:input} follows from
$w_{ia}(d)\le C\kappa/\tau$.

Take $I,J'$ as in Section~\ref{tight:sec}, with deterministic marks.
The first cutoff tends to one in probability
by \eqref{late:flat}. With $D_\mu(0)$ the norm at zero depth,
\eqref{motion:movemoment} gives
\[
 \E|D_\mu(\kappa)-D_\mu(0)|^2\le C'\int
       \min\{1,\kappa^2/(1-|w|)^2\}\,d\mu(w)=o(1).
\]
Apply Lemma~\ref{tests:completion} to the three bilinear tests
in $D_\mu(0)^2$. For converging marks the limits at $I,J'$ are
independent. Bounded Gaussian covariance and
the moment bound yield, uniformly over marks by compactness,
\[
 \liminf_{\kappa\downarrow0}\inf_a
 \Prob\{|M_1W_0|+|LW_0|<\epsilon\}\ge p_\epsilon>0,\qquad
 \sup_a\Prob\{D_\mu(\kappa)>C_5\}\le C'/C_5^2 .
\]
Choose $C_5$ large. Then
\begin{align*}
 \liminf_{\kappa\downarrow0}\E H_0
 &\ge\liminf_{\kappa\downarrow0}\inf_a\E g_{Ia}\ge p_\epsilon/2,\\
 \operatorname{Var}(H_0)
 &=\frac1{m_\kappa^2}\iint\operatorname{Cov}(g_{Ia},g_{J'a'})\,da\,da'\\
 &\le\sup_{a,a'}|\operatorname{Cov}(g_{Ia},g_{J'a'})|\longrightarrow0 .
\end{align*}
For $2c_3<p_\epsilon/2$,
\[
 \Prob\{H_0<2c_3\}\le
   \frac{\operatorname{Var}(H_0)}{(\E H_0-2c_3)^2}\longrightarrow0 .\tag*{\qedsymbol}
\]

\subsubsection{Proof of Lemma~\ref{ef:length}}\proofdestination{ef:length}

If the set is nonempty fix one witnessing pair
$(x_0,z_0)$, put $R=R(x_0,z_0)$ and $V=Q-R$. For
$0\le d\le 2K_0\kappa L_\kappa$ we claim that uniformly in
height $s$,
\begin{equation}\label{end:move}
 X_s(p_d^*Q)=X_s(Q)+d\,V_s^R+O(\kappa^{1+\omega_0}),\qquad
 V_s^R=X'_s(R)\left.\partial_d p_d^*R\right|_{d=0},
\end{equation}
for some $\omega_0>0$, at the current chart size.
By Proposition~\ref{st:velocity} and continuity, on small boxes
\[
 |(V_s^R)_2|\ge c>0,\qquad |\partial_s V_s^R|\le C .
\]

Separate the increment $p_d^*R-R$ from $(p_d^*-1)V$. The
former gives the stated linear term up to
$O(d^2+d\kappa^{1/3})$ by smoothness. For the latter use
\[
 P_\lambda=p_d^* R+(1-\lambda)V+\lambda p_d^*V,\qquad
                   0\le\lambda\le1 .
\]
Set $q=(1-\kappa^M)/(1-\kappa^{M+8})$, so $Q=S_qQ'$.
By \eqref{end:tests} and $1-|p_d(w)|\ge c(1-|w|)$ as in the proof
of Proposition~\ref{last:main},
\begin{align*}
 |V(w)|&\le \frac{2q^2\kappa^{1/3}}{(1-q^2|w|^2)^2}
                          +\|S_qR-R\|_\infty,\\
 |P_\lambda(w)-R(w)|&\le C\big(d+|V(w)|+|V(p_d(w))|\big)
 \le C'\kappa^{1/3}(1-|w|+\kappa^M)^{-2}.
\end{align*}
The integral operator in the proof of Lemma~\ref{dst:trunc} on the full disk
has norm bounded by
\[
 C\kappa^{1/3}\int_0^1\frac{1-r}{(1-r+\kappa^M)^2}\,dr
       =O(\kappa^{1/3}L_\kappa).
\]
The Wronskian argument gives $C^1$ closeness. At fixed $\kappa$
the normalized maps $g_\lambda$ of $P_\lambda$ embed the closed disk
smoothly. In a bounded chart the compact reference family gives
\[
 c|w-w'|\le |g_\lambda(w)-g_\lambda(w')|\le C|w-w'|.
\]
For $d>0$ put $\delta=d\log(e/d)$. As in the proof of Lemma~\ref{nec:trace},
the inner velocity $V_{\rm int}$ at $P_\lambda$ for $(p_d^*-1)U$,
with $U$ a polynomial of Bers norm at most one, satisfies
\[
 \|V_{\rm int}\|_\infty\le C\delta,\qquad
 |V_{\rm int}''(g_\lambda(w))|\le C/(1-|w|).
\]
Extend the boundary displacement along reference normals with
a fixed cutoff. Conjugate reflection by this small $C^1$ change.
For the current inner domain $\Omega$, reflection $x\mapsto x'$
and outer velocity $V_{\rm ext}$ we obtain
\begin{align*}
 \|Dx'\|&\le C,\qquad |x-x'|\le C\operatorname{dist}(x',\partial\Omega),\\
 |\bar\partial V_{\rm ext}(x)|
   &=|V_{\rm int}''(x')(x-x')\bar\partial x'|\le C
\end{align*}
in the uncut collar. The reflection derivatives cancel at
the boundary, giving a $C^1$ extension for each smooth input.
Thus the metric and weighted inverse estimates there hold
uniformly in $\lambda$. Taking $\xi=3/4$ and using polynomial density,
\begin{align*}
 \sup_{\lambda,s}|X'_s(P_\lambda)(p_d^*-1)U|
 &\le C d^{3/4}\|U\|_{\rm B}\qquad(U\in\mathcal B_0),\\
 |X_s(p_d^*Q)-X_s(p_d^*R+V)|
 &\le\int_0^1|X'_s(P_\lambda)(p_d^*-1)V|\,d\lambda\\
 &\le C d^{3/4}\|V\|_{\rm B}\le 2C d^{3/4}\kappa^{1/3}.
\end{align*}
For $d\le2K_0\kappa L_\kappa$ the combined remainder satisfies
\[
 d^2+d\kappa^{1/3}+d^{3/4}\kappa^{1/3}
 \le C_{K_0}\big(\kappa^2 L_\kappa^2+\kappa^{4/3}L_\kappa
                 +\kappa^{13/12}L_\kappa^{3/4}\big)
 =o(\kappa^{17/16}).
\]
This proves \eqref{end:move} with $\omega_0=1/16$.

Use the modulus $m_0$ after \eqref{snap:rootloc} at the fixed mark
$(x_0,z_0)$. For every witnessing height $s$,
\begin{align*}
 J(x_0,z_0)+|\mathcal F(R,s)|
 &\le K_0\kappa L_\kappa+\tau+C\|p_d^*Q-R\|_{\rm B}
 \le C_{K_0}\kappa^{1/3},\\
 |s-z_0|&\le m_0(C_{K_0}\kappa^{1/3})
       \le C'_{K_0}\kappa^{\beta_0/3}\le\kappa^{\omega_1}
\end{align*}
for fixed $0<\omega_1<\beta_0/3$.
By \eqref{end:move} these heights belong to
\[
 \{s: |s-z_0|\le\kappa^{\omega_1},\
              |\partial_s \mathcal F(Q,s)|\le C'\kappa L_\kappa\}.
\]
Each of the two boundary slope values is attained at most $2m$
times by the sign of the derivative of order $2m+1$. Thus there
are at most $4m+1$ intervals or points. On each piece $I$,
\[
 \operatorname{osc}_I \mathcal F(Q,\cdot)
   +d\sup_{s\in I}|V_s^R-V_{z_0}^R|
      \le C'\kappa^{1+\omega_1}L_\kappa .
\]
For two depths $d_1,d_2$ witnessed on $I$, \eqref{end:move} gives
\[
 c|d_1-d_2|\le |(V_{z_0}^R)_2|\,|d_1-d_2|
 \le 2\tau+C'(\kappa^{1+\omega_0}+\kappa^{1+\omega_1}L_\kappa).
\]
Divide by $\kappa a_0$ and sum over $I$ to obtain
\eqref{end:length} with $0<\omega<\min(\omega_0,\omega_1)$.
\qed

\subsubsection{Proof of Lemma~\ref{ef:deficit}}\proofdestination{ef:deficit}

At size $\varepsilon$ the cost from \eqref{snap:mass} summed
over centers is
\[
 C'e^{-A}L_\kappa a_0 e^{-c a_0}.
\]
Sum over the geometric progression for \eqref{end:upper}.
On the common event in \eqref{ef:localrate} use the bound at
each scale in the proof of \eqref{snap:remote}. Uniformly in $1\le u\le2$,
\[
 \sum_{a_0\notin[\kappa^\gamma,K L_\kappa]}
     a_0 u e^{-ca_0u}
 \le C(\kappa^\gamma+e^{-c'K L_\kappa}).
\]
Thus the probabilities of missed crossings on this event are bounded by
\begin{align*}
 \text{omitted scales}\quad & C'e^{-A}L_\kappa
                       (\kappa^\gamma+e^{-c'K L_\kappa}),\\
 \text{dropped centers}\quad & C_A\kappa^\gamma L_\kappa,\\
 |F'_d|\le4\kappa^{1+\gamma}\quad & C_A\kappa^{2\gamma}L_\kappa .
\end{align*}
The rotation drops each center with probability $O(\kappa^\gamma)$
independently of its test. Apply Corollary~\ref{snap:sum} at
$\delta=4\kappa^\gamma$. Off the exceptions, the substitution after
\eqref{snap:necessary} and the interior margin give in a plateau gauge
\[
 S\ge1,\qquad \int d\omega_Q(x)\,\frac{S}{1\vee S}=1 .
\]
By \eqref{snap:mass}
the slope and cost restrictions lose in total expectation at most
\[
 C_A L_\kappa(\kappa^{2\gamma}+e^{-c'K L_\kappa}).
\]

For the $\chi_{ia}$ loss take $Z_f$ from Section~\ref{last:sec}
at each center and $B_i=\{\|Z_f\|_{\rm B}>C_q\sqrt{L_\kappa}\}$.
By \eqref{late:flat} and both buffer estimates,
\[
 \Prob(B_i)\le\kappa^q,\qquad
 1-\chi_{ia}\circ T_{iah}\le\one_{B_i}
\]
throughout the parameter ball. Write $\widetilde w_{ia}$ for the
density of the gauge weight before this cutoff, with cost and
slope restrictions. Change of variables and Cauchy--Schwarz give
\begin{align*}
 \E[(1-\chi_{ia})\widetilde w_{ia}]
 &\le\kappa^{q/2}\left\|\int
       [(\widetilde w_{ia}/r_{iah})\circ T_{iah}]\,d\nu_{\rm d}(h)\right\|_2\\
 &\le C_K\kappa^{q/2}\kappa^{-5} L_\kappa\,\tau e^{-I_*/\kappa}.
\end{align*}
The last bound sums \eqref{snap:shell} over nonnegative slope
intervals using the exponential tail. Summing over centers and
marks costs $O_{A,q}(\kappa^{q/2-C})$ for $C$ independent of $q$.

For any such plateau gauge $(i_0,g_0)$ of unrestricted weight one,
\[
 P_1(u)=\prod_{i,g}(1-w_{ig}(u))\le1-w_{i_0g_0}(u).
\]
Add $\Prob(\Omega_\kappa^c)\le\kappa^3$, take $q$ large and
$c'K>\gamma$. This gives \eqref{end:deficit} with
$\sigma'=\gamma/2$.
\qed

\subsubsection{Proof of Lemma~\ref{ef:transfer}}\proofdestination{ef:transfer}

On the active set the slope is $O(\kappa L_\kappa)$ and
$w_{ia}(u)\le C\kappa^{-5}L_\kappa$. On the good input event of
\eqref{snap:key},
\[
 X=\frac{e^{I_*/\kappa}}{r_{iah}\circ T_{iah}}\le Ce^{Z_1}
\]
simultaneously for contributing $h$, with $e^{Z_1}$ bounded in
$L^4$ there. The complementary contribution is exponentially small
after normalization as in \eqref{snap:key}. Since
$(X-\kappa^{-B_0})_+\le\kappa^{B_0}X^2$,
\[
 \E(b_{iah}(u)-\bar b_{iah}(u))
 \le C e^{-I_*/\kappa}\kappa^{B_0-5} L_\kappa .
\]
The total mass over centers is bounded by $e^{I_*/\kappa}$ times
a polynomial, giving \eqref{end:truncate}. By change of variables,
\[
 \E\Lambda_u\le\sum_D\E W_D(u)\le C'e^{-A}L_\kappa
\]
by \eqref{end:upper}.

For \eqref{end:change} fix a target $j,a',h'$ and $b>M+40$.
Write $\theta_i,\varepsilon_i$ for the angle and size at $i$.
Call $i$ close to $D(j)$ if $\operatorname{dist}_{\T}(\theta_i,D(j))
\le\varepsilon_1\kappa^{-b}$. The angular meshes give
\[
 \#\{i:\text{$i$ close to }D(j)\}
 \le C\sum_{a_0}(1+\kappa^{-b}a_0)\le C'\kappa^{-b}L_\kappa .
\]
These close insertions cost at most the cap times a polynomial.

For distant $i$ the support lies within
$C\varepsilon_i\kappa^{-4}$ of $e^{\mathrm i\theta_i}$.
At every center $l$ of the target block, the fractional
linear formula on this support gives
\[
 |1-\alpha_l^{-1}(w)|
 \le C\varepsilon_l/|w-e^{\mathrm i\theta_l}|
 \le C\kappa^{b-\gamma},
\]
since $\varepsilon_l\le\varepsilon_1\kappa^{-\gamma}$. As
$\kappa^{b-\gamma}=o(\kappa^{M+8})$, this misses both profile
tests, submean disks and the arc cutoff. Color as in \eqref{block:poly}
at the insertion scale for disjoint supports commuting with the
path at $j$. Put
\[
 \ell_j=(\log r_{ja'h'})\circ T_{ja'h'},\qquad
 V_j(v)=w_{ja'}(v)\circ T_{ja'h'}.
\]
For each fixed insertion scale, mark and $h$, the polydisk
estimates give
\[
 \sum_{i\text{ in class}}\left(
     |\Delta_{iah}\ell_j|+|\Delta_{iah}V_j(v)|\right)\le C_A\kappa^{-C}.
\]
Apply \eqref{A:diff} along the inverse path at $j$. At depth $y$
on the stress support, disks of radius $c\kappa^4y$ avoid the other
supports and $\alpha_j^{-1}(0)=1+O(\varepsilon_j)$.
For the intermediate marked map $F_j$ and velocity extension $\eta$
in disk coordinates, Koebe and the Schwarzian bound give
\[
 (a_\kappa|\Sf F_j|+|F'_j/F_j|^2)|\db\eta|
       \le C\kappa^{-9}y^{-2}y^2
\]
in \eqref{A:stress}, with the collar factor from Lemma~\ref{late:lik}.
Apply \eqref{A:poly} and integrate in time.

For a distant class $\mathcal C$ put $T_j=T_{ja'h'}$ and $\Delta_i=\Delta_{iah}$.
Commutation and the Lipschitz bounds on preceding factors give
\[
 \sum_{i\in\mathcal C}|\Delta_i V_j(v)|
 \le C\kappa^{-C}
     \sum_{\substack{l\in D(j)\\r\in\{s,s'\}}}
       \left(\sum_{i\in\mathcal C}
             \|\Delta_i(S_rP_l)\|_{\rm B}\right)\circ T_j .
\]
By \eqref{late:profiles} each inner sum is at most $C(1-r)^{-4}$.
The profile and density bounds are independent of $v$, so Fubini
in the target parameters gives a single event for all $v$.
With $M_0=\kappa^{-B_0}e^{-I_*/\kappa}$,
\[
 |\Delta_{iah}(V_j(v)(e^{-\ell_j}\wedge M_0))|
 \le M_0\big(|\Delta_{iah}V_j(v)|+\|V_j(v)\|_\infty
                                  |\Delta_{iah}\ell_j|\big).
\]
For fixed insertion scale, mark and $h$, the numbers of classes,
target scales and centers per block are polynomial. Hence
\[
 \sum_i|\Delta_{iah}\Lambda_v|
 \le C_A\kappa^{-C}M_0\sum_j\int da'\,d\nu_{\rm d}(h')
 \le C_A'\kappa^{-B_1},
\]
proving \eqref{end:change}.

For \eqref{end:other} first take close blocks distinct from $D(i)$.
Summing in $i$ first, the old terms cost at most
\[
 C_A\kappa^{-C}M_0\sum_D\E W_D(v)=O_A(\kappa^N).
\]
Each retained center $j$ there satisfies
\[
 \varepsilon_1\kappa^{-2\gamma}
 \le |\theta_i-\theta_j|_{\T}\le2\varepsilon_1\kappa^{-b},
\]
using cyclic angular distance. The disk distance formula gives
\[
 1-|\alpha_i^{-1}\alpha_j(0)|^2\asymp
 \frac{\varepsilon_i\varepsilon_j}
 {(\varepsilon_i+\varepsilon_j)^2+
                      |e^{\mathrm i\theta_i}-e^{\mathrm i\theta_j}|^2}.
\]
For both centers
$\varepsilon_1/(K L_\kappa)\le\varepsilon_l\le
\varepsilon_1\kappa^{-\gamma}$. Hence on any fixed compact
set of detection points, by hyperbolic invariance,
\[
 c\kappa^{2b+4}\le 1-|\alpha_i^{-1}\alpha_j(w)|^2
                           \le C\kappa^{2\gamma}.
\]
Put $r_f=1-\kappa^{2b+12}$ and $z=\alpha_i^{-1}\alpha_j(w)$.
Then $|z|<r_f$ and
\[
 |J_{\rm B}P_i(z)|\le(1+C\kappa^8)|J_{\rm B}(S_{r_f}P_i)(z/r_f)|,\qquad
 |z|=1-O(\kappa^{2\gamma}).
\]
For any $q$ take the input event from \eqref{late:flat},
\[
 F_i=\{\|S_{1-\kappa^{2b+16}}P_i\|_{\rm B}\le
            C_{2b+16,q}\sqrt{\kappa L_\kappa}\},\qquad
 \Prob(F_i^c)\le\kappa^{q+1}.
\]
On $F_i$, \eqref{late:near} and uniform
little Bers decay give, at all detection points,
\[
 |J_{\rm B}P_i(z)|\circ T_{iah}
 \le C\sqrt{\kappa L_\kappa}+(1+C\kappa^8)|J_{\rm B}R_a(z/r_f)|=o(1).
\]
This excludes new tests as in Proposition~\ref{block:void}.
The cap and the minimum by one bound the summed cost of
$F_i^c$ by $O_{A,q}(\kappa^{q-B_0-C})$
with $C$ independent of $q$. Choose $q$ after $B_0$.

For distant blocks first use
\[
 |\Delta_{iah} W_D(v)|\le
          \sum_{(j,g)\in D}|\Delta_{iah}w_{jg}(v)|.
\]
In the notation of the proof of Lemma~\ref{D:distant}, the classes
in \eqref{end:change} satisfy
\[
 \alpha_j^{-1}E_i\subset B(1,C\kappa^{b-\gamma}),\qquad
 1-\rho=e^{-(I_*+1)/\kappa}=o(\kappa\min_i\varepsilon_i).
\]
Hence $E_i^0\subset\rho\D$. Equicontinuity on the event of
Corollary~\ref{A:uniform} and Lemma~\ref{late:lik} give
\[
 \operatorname{diam}_{\rm sph}K_{ij}=o(1),\qquad
 \|\mu_{W_i}\|_{L^\infty(K_{ij}^c)}\le C\kappa .
\]
The finite-mode argument gives \eqref{tight:small}. For fixed $j,g$ and
insertion size the comparison densities after \eqref{block:poly} give
\[
 \sum_{i\ {\rm distant}}\E|\Delta_{iah}w_{jg}(v)|
 \le C_A\kappa^{-C}e^{-c/\kappa}
\]
for almost every insertion parameter, uniformly by compactness.
Summing over targets with
$\bar b\le C\kappa^{-5-B_0}L_\kappa e^{-I_*/\kappa}$
leaves exponential decay, proving \eqref{end:other}.
\qed

\section{Quantitative geometry of turning points}\label{app:turns}

\subsection{Proof of Lemma~\ref{G:compact}}\proofdestination{G:compact}
\noindent For fixed finite-energy $\Gamma$, choose a stable spanning disk
$S_0$ by \cite[Theorem 2.6]{HLS}. Use a closed normal tube of
radius $\sigma$ below that of Lemma~\ref{A:end}, with projection
$\pi$. Let $\rho$ be intrinsic distance from a point of $S_0$.
By \eqref{A:eq:thin-hull}, the hull lies in the tube near infinity and
\[
 \sup\{d(x,S_0):x\in C(\Gamma)\cap\operatorname{dom}\pi,\
                        \rho(\pi x)>T\}\longrightarrow0
 \quad(T\to\infty).
\]
Escaping hull points $x_j$ have escaping feet $\pi x_j$. Recenter
their adapted frames by isometries $g_j$. For the resulting tangent
plane $P$ and each fixed ball $B$ about the origin, the proof of
Lemma~\ref{A:end} gives
\[
 g_j S_0\to P\ \text{smoothly on }B,\qquad
 \sup_{x\in g_j C(\Gamma)\cap B}d(x,P)\to0 .
\]
By \cite[Corollary 2.5]{HLS} and interior estimates, each stable
sheet converges smoothly to $P$ on smaller patches. Hence all sheets
are transverse to the fibers near infinity. The local heights $v$
over fixed-size patches of $S_0$ satisfy for every fixed $k$,
\[
 \sup_{\text{patches over }\rho>T}\|v\|_{C^k}\to0
 \quad(T\to\infty)
\]
uniformly over the disks. By thinness the tube walls miss the hull
over $\{\rho>T\}$ for large $T$. Projection is proper over compact
subannuli, with nonempty open and closed image. Ordering heights
splits the finite cover into graphs. Escape of the feet gives
\[
 C(\Gamma)\setminus
 \{x\text{ in the tube}:\rho(\pi x)>T\}
 \quad\text{is relatively compact}.
\]
Each graph gives a distinct end, hence there is only one. Cutting
at $\rho=T$ leaves a compact subdisk $D_T$ with uniformly bounded
boundary length.

Given compact $K$, take $T$ so the tube over $\{\rho\ge T\}$ misses
$K$. Integrating \eqref{A:buse} gives
\[
 \Area(S\cap K)\le\Area(D_T)\le\operatorname{length}(\partial D_T)
 \le C_{\Gamma,T}.
\]
Apply \cite[Theorem 2.1]{Wh} with genus zero. Curvature bounds
exclude singularities. The end graph has multiplicity one. A
component missing it would be compact without boundary, contrary
to \eqref{A:buse}. Thus along a subsequence
\[
 S_j\to S\quad\text{smoothly with multiplicity one on compact sets}.
\]
Transversality at the cut preserves the disk topology, bounded
displacement preserves the trace, and compact tests give stability.
Uniform closeness to the reference end gives
$d_H(\overline S_j,\overline S)\to0$.

For the end heights $u_j,u$ over $S_0$ the common decay gives
\[
 \sup_j\|u_j\|_{C_b^{k+2}(\rho>T)}+
       \|u\|_{C_b^{k+2}(\rho>T)}\longrightarrow0 .
\]
Hence the change of projection in unit charts tends uniformly
to $\id$ in $C^{k+1}$ as $T\to\infty$.

For varying traces use smooth convergence in the compact family
and Lemma~\ref{A:collar}. Extend the trace displacements by planar
foot projection with smooth cutoffs. In Euclidean coordinates the
planar maps $W_j$ and their lifts $\widehat W_j$ tend smoothly to $\id$, with
\[
 W_j(\Gamma)=\Gamma_j,\qquad \widehat W_j(w,y)=(W_j(w),y)
 \quad\text{near infinity}.
\]
Take the lift equal to $\id$ near the height test. For $(w,y)\in S_j$
with foot $w_*$ on $\Gamma_j$,
\[
 y^{-1}|W_j^{-1}(w)-W_j^{-1}(w_*)|
 \le Cy^{-1}|w-w_*|\le Cy .
\]
Rescaled patches converge smoothly to the vertical tangent plane
by interior estimates. With the identity lift for fixed trace,
both end estimates and convergence on compact sets give
\[
 S'_j=\widehat W_j^{-1}(S_j),\qquad
 \sup_{p\in S'_j}d(p,S)\to0,\qquad S'_j\ \text{transverse to the normal fibers}.
\]
In a closed subtube the projection $S'_j\to S$ is proper since
tubes over compact sets are compact. Simple connectivity of $S$ gives
a single graph $v_j$. For an exhaustion $K_T$ of $S$,
\[
 \lim_{T\to\infty}\limsup_j
 \|v_j\|_{C_b^{k+1}(S\setminus K_T)}=0,\qquad
 \lim_{j\to\infty}\|v_j\|_{C^{k+1}(K_T)}=0.
\]
Thus $v_j\to0$ in $C_b^{k,\beta}$, $0<\beta<1$. Uniqueness of the
Hausdorff limit gives full convergence.

The metrics and potentials converge uniformly in graph coordinates.
For large fixed $C$ put
\[
 \widetilde Q_j[u]=Q_{S_j}[u]+C\|u\|_{L^2(S_j)}^2 ,
 \qquad \widetilde Q[u]=Q_S[u]+C\|u\|_{L^2(S)}^2 .
\]
Uniform $H^1$ coercivity gives
\[
 (1-o(1))\widetilde Q[u]\le\widetilde Q_j[u]
             \le(1+o(1))\widetilde Q[u].
\]
Use the volume comparison in the Rayleigh quotients,
\[
 \|u\|_{L^2(S_j)}^2=(1+o(1))\|u\|_{L^2(S)}^2
 \quad\Longrightarrow\quad
 \lambda_0(S_j)+C=(1+o(1))(\lambda_0(S)+C).\tag*{\qedsymbol}
\]

\subsection{Proof of Lemma~\ref{G:arc}}\proofdestination{G:arc}
\noindent For $1\le j\le L(h)$ the cosine and sine columns give
\[
 |c_j-\overline{c_{-j}}|
 =2\big(|u^t D_{\cos(j\theta)}X|^2+|u^tD_{\sin(j\theta)}X|^2\big)^{1/2}
 \le 4h^{10}.
\]
On $\rho_3\le|w|\le1-h$ set
\[
 H_*(w)=c_0+\sum_{j\ge1}
             (c_{-j}w^{-j}+\overline{c_{-j}}w^j).
\]
Since $\rho_3-\rho_2\ge D^{-1}$, the geometric series gives
$\|H_*\|_{C^2}\le D^{C_1}$. Using $hL(h)\ge1/h$,
\begin{align*}
 \|H-H_*\|_{C^2}
 &\le C' h^{10}\sum_{j\ge1}j^2(1-h)^{j-2}
   +C' D\sum_{j>L(h)}(1+j)^8(1-h)^{j-2}\\
 &\le C''(h^7+D h^{-9}e^{-1/(2h)})\le1
\end{align*}
for $h\le D^{-2C}$ and $C$ sufficiently large. Thus
$\|H\|_{C^2}\le D^{C_2}$ there.

Where $|H|\ge D^{-1}$ on $\rho_4\T$ we have
$|J_*(g)|\ge D^{-3}$. Write
$M(s)=\max_{|w|=s}|H(w)J_*(g(w))|$. By the three-circles theorem,
\[
 D^{-4}\le M(\rho_4)\le M(\rho_3)^{1-\theta}M(1-h)^\theta,
 \qquad \theta=\frac{\log(\rho_4/\rho_3)}{\log((1-h)/\rho_3)}
 \ge \beta_* .
\]
At a maximizer $w_*$ on $(1-h)\T$ the common upper bound $D^{C_2+1}$
gives
\[
 \min\{|H(w_*)|,|J_*(g(w_*))|\}\ge D^{-C_3}.
\]
For large $C_4$ the derivative bound preserves half the lower bound for
$H$ on $|w-w_*|\le D^{-C_4}$, $|w|\le1-h$. Until $|J_*(g)|$ drops by half,
\[
 |g'|^2=\frac{|H|}{|w|^2|J_*(g)|}\le D^{C_5},\qquad
 |(J_*\circ g)'|\le D^{1+C_5/2}.
\]
Integration along segments excludes a first drop for large $C_4$.
Set $R=g''/g'$. Then
\[
 2R=\frac{H'}H-\frac2w-\frac{J_*'(g)}{J_*(g)}g',\qquad
 \Sf f=\Sf g=R'-\tfrac12R^2 .
\]
Differentiation bounds $|R|+|R'|$ by a fixed power of $D$.
For $C$ large center $J$ at $w_*/|w_*|$. Its sector lies in
$|w-w_*|\le2D^{-C}\le D^{-C_4}$, proving \eqref{G:sector}.
\qed

\subsection{Proof of Lemma~\ref{G:flow}}\proofdestination{G:flow}
\noindent Use Section~\ref{G:tworows} with fixed cutoff in $L(1-|w|)$
supported where $1-|w|<c_0/L$. Here $w^{\pm j}$ is uniformly
bounded for $j\le L$, so the field $V$ satisfies
$\|\nabla^kV\|_\infty\le C_kL^k$. Put $Z=L(w-w_0)$ and $T=Lt$. Then
\[
 \frac{dZ}{dT}=V(w_0+Z/L).
\]
Uniform bounds persist under inversion and composition through
two time derivatives of the spatial differential. Returning to
the original variables, the ordered composition $\Psi$ satisfies,
for $c$ small,
\[
 \|\mu_{\Psi^{-1}}\|_\infty<1/2,\qquad
 \|\partial_t^j\mu_{\Psi^{-1}}\|_\infty\le C L^j
 \quad(j=1,2).
\]

Put $R=1-c_0/L$. Each flow fixes $R\D$ pointwise and is holomorphic
near $\T$. For the composite sphere map $W$ the Beltrami rule gives
\[
 W(\infty)=\infty,\qquad \mu_W=\one_{f(\D)}f_*\mu_{\Psi^{-1}},
 \qquad \supp\mu_W\subset f(\D\setminus R\D).
\]
Pushforward preserves the bounds. For $\mu$ supported outside
$f(R\D)$ with $\|\mu\|_\infty<1$, let $W_\mu$ solve the Beltrami equation fixing
$0,1,\infty$. Affine normalization gives on $R\D$
\[
 F_\mu(w)=\frac{W_\mu(f(w))}{W_\mu'(0)},\qquad f_t=F_{\mu_W}.
\]

By \cite[Theorem 11]{AB}, $F_\mu$ is holomorphic on each finite-dimensional
slice in $\mu$. Since $R-(1-3\delta/4)\ge\delta/4$, distortion
and Cauchy estimates in $\mu$ then $w$ give
\[
 \sup_{\|\mu\|_\infty\le3/4}\sup_{|w|\le1-3\delta/4}|F_\mu(w)|
   \le C\delta^{-2},\qquad
 \sup_{\|\mu\|_\infty\le1/2}\|D_\mu^jF_\mu\|_{C^k(|w|\le1-\delta)}
   \le C_k\delta^{-k-2}
\]
for $j\le2$ in operator norm. The chain rule gives \eqref{G:flowmap}.

The coefficient bound in the proof of Lemma~\ref{A:modes} gives
$|\rho_v|\le CL^2/\kappa$.
\qed

\subsection{Proof of Lemma~\ref{H:records}}\label{G:coding}\proofdestination{H:records}
\noindent \textit{A common truncation.}
For $r\in I_n$ put $a=a_0=d|\gamma'|$,
$\gamma(\theta)=f(re^{i\theta})$ and $w_0=re^{i\theta}$.
Use hyperbolic distances and areas. The maps
\[
 v\longmapsto
 \frac{f(w_0+d w_0 v)-f(w_0)}{d w_0 f'(w_0)}
\]
are normalized univalent on $\D$. Substitution of $v=(e^{idu}-1)/d$
gives, up to rotation, the arc at scale $a$, with uniform smooth
bounds and positive lower speed for $|u|\le u_0$ small.
By the quarter theorem on $B(w_0,c_1rd)$ and injectivity,
\[
 |\theta'-\theta|_{\T}\ge u_0d
 \ \Longrightarrow\ |re^{i\theta'}-w_0|\ge c_1rd
 \ \Longrightarrow\ |\gamma(\theta')-\gamma(\theta)|\ge ca(\theta).
\]
On the remaining arc use scaled arclength $s$ and let $\gamma_*$ be
the curve centered at $\gamma(\theta)$ and divided by $a(\theta)$.
For $p=(t/a(\theta))\mathbf n(\theta)$, $|t|<b_{\rm tan}a(\theta)$,
\[
 \tfrac12\partial_s^2|\gamma_*-p|^2
 =1+\langle\gamma_*-p,\partial_s^2\gamma_*\rangle
 \ge 1-C(u_0+b_{\rm tan})>0 .
\]
Choose $u_0$ small, then $b_{\rm tan}$ small. The unique minimum
is at $\theta$ by separation, so both open tangent disks of radius
$b_{\rm tan}a$ miss $\gamma$. With $\partial_\ell^2\gamma=k_\gamma\mathbf n$
in arclength $\ell$, distortion gives
\[
 \left|\frac{da}{d\ell}\right|\le C,\qquad
 |k_\gamma|\le C/a,\qquad
 c r_{\rm in}d^2\le a\le C d^{-2},\qquad |\gamma|\le d^{-2}.
\]
Indeed $a=dr|f'(w_0)|\ge rd^2/(1+r)^3$ and
$|a'|\le C a/d=C|\gamma'|$ by distortion.

Inside the convex hull $\operatorname{dist}(w,\gamma)\le y$.
For a nearest foot with $y\le 4c_0a$ and $c_0$ sufficiently small,
write $w=\gamma+t\mathbf n$. The two excluded hemispheres give
\begin{equation}\label{G:tube}
             (b_{\rm tan}a-|t|)^2+y^2\ge b_{\rm tan}^2a^2,\qquad
             |t|\le y^2/(b_{\rm tan}a).
\end{equation}
Rescale by $1/y$ at the foot as $y/a\to0$. For hull points
$(w',y')$ in a fixed hyperbolic ball about $(w,y)$, separation
and the short arc estimates give
\[
 y'\asymp y,\qquad |\ell'-\ell|\le Cy,\qquad
 a(\theta')\asymp a(\theta),\qquad |t'|\le Cy^2/a
\]
by \eqref{G:tube}. The arc curvature bound traps the rescaled hull
within $O(y/a)$ of the vertical tangent plane. Stable curvature
bounds and interior estimates give smooth local convergence to this
plane. Thus projection to $(\ell,y)$ is locally invertible with
small slopes for $y<4c_0a$. The ambient metric is
\[
 y^{-2}\big((1-k_\gamma t)^2d\ell^2+dt^2+dy^2\big),\qquad
 |k_\gamma t|\le C(y/a)^2<1/2 .
\]
Projection is proper over compact subannuli by \eqref{G:tube}.
Its image is open and closed, nonempty since $\min a>0$ and
$\inf_S y=0$. Ordering fibers in $t$ splits the cover into graphs.

Off this collar $\operatorname{dist}(w,\gamma)\le y$ and an
enclosing hemisphere give
\[
 4c_0\min a\le y\le Cd^{-2},\qquad |w|\le Cd^{-2}.
\]
Thus the complement is compact. Each graph gives a distinct end,
so there is only one. Cut at $y=c_0a(\theta)$ to leave a compact
disk $K_S$. Then
\begin{equation}\label{G:area}
 \Area(K_S)\le\operatorname{length}(\partial K_S)
       \le C\int_0^{2\pi}\frac{|\gamma'|+|a'|}{a}\,d\theta
       \le C/d
\end{equation}
by \eqref{A:buse}, also for cuts at $c_0a/2,c_0a/4$.
Every path between adjacent cuts crosses the intervening band. There
\[
 |\nabla_S\log(y/a)|\le1+Cc_0
 \quad\Longrightarrow\quad
 \operatorname{dist}_S(\text{adjacent cuts})\ge\frac{\log2}{1+Cc_0}.
\]
The three cores satisfy $y\ge cd^2$ and lie in a hemisphere of
radius $Cd^{-2}$. Hence
\[
 \cosh d_{\HH^3}((w,y),(0,1))
 =\frac{1+|w|^2+y^2}{2y}\le C d^{-6},
 \qquad d_{\HH^3}((w,y),(0,1))\le C\log(e/d).
\]

Take $\rho_0=c_0$ small. In charts scaled by the local height the
vertical cylinder has curvature $O(\rho)$ with all fixed derivatives
by distortion. Subtracting its equation from the minimal graph
equation and applying \eqref{G:tube} and interior Schauder estimates gives
\[
 \|\xi/y\|_{C^k}+\|A\|_{C^k}\le C_k\rho
 \quad\text{in scaled charts},\qquad 2-|A|^2\ge1\quad\text{off }K .
\]

\paragraph{Local analytic approximation.}
In geodesic coordinates centered at $p$ by ambient isometries,
let $\pi$ project to the tangent plane. The disk is complete and
simply connected with curvature in $[-C,-1]$. Along intrinsic
geodesics in a small fixed ball of radius $R$ the curvature bounds give
\[
 \|d\pi\|,\ \|(d\pi)^{-1}\|\le1+\epsilon,\qquad
 0<\epsilon<1/4 .
\]
Lift radial segments over the plane disk of radius $R/3$. Since
\[
 (1+\epsilon)R/3<R,\qquad
 \pi(B_S(p,R/4))\subset B(0,(1+\epsilon)R/4)\subset B(0,R/3),
\]
the graph contains $B_S(p,R/4)$ by uniqueness of lifts.
Interior estimates bound all fixed derivatives on smaller disks.

Scale a small disk of radius $r_1$ and its graph heights by $1/r_1$.
In this analytic metric close to Euclidean, the graph $u$ and signed
mean curvature $\mathcal M$ satisfy on zero-boundary increments
\[
 u(0)=0,\quad Du(0)=0,\quad \|u\|_{C^{2,\beta}}\le Cr_1,\qquad
 \|D\mathcal M(u)-\Delta\|_{C^{2,\beta}\to C^{0,\beta}}\le Cr_1 .
\]
Thus the Dirichlet linearization has a uniform inverse.

Choose a smooth cutoff $\alpha$ equal to one near zero and zero
near the boundary. For real $v$ put $\Phi_v(p)=p+\alpha(p)v$.
The pulled-back operator
\[
 H(v,b)=\big[\mathcal M((u+b)\circ\Phi_v^{-1})\big]\circ\Phi_v ,
 \qquad b|_{\partial\D}=0 ,
\]
is analytic on a common complex neighborhood. Indeed the graph
gradient is $\nabla(u+b)(\nabla\Phi_v)^{-1}$, its Hessian uses
derivatives through order two, and the metric is evaluated at
$(\Phi_v(p),u(p)+b(p))$. The cutoff enters only as a coefficient.
Uniform analytic bounds and nonvanishing denominators give
\[
 \|[D_bH(0,0)]^{-1}\|\le C,\qquad \|DH\|+\|D^2H\|\le C .
\]
Contraction gives an analytic solution $b(v)$ of $H(v,b(v))=0$
on a uniform ball. For real $v$, interior bounds on $\supp\alpha$
and uniqueness give
\[
 b(v)=u\circ\Phi_v-u,\qquad u(v)=u(0)+b(v)(0).
\]
Thus $u$ extends with a uniform bound on a polydisk of radius $R_0$.
Choose $\tau$ with $2\tau$ below the separation of adjacent cuts
and all $50\tau$ patches in the concentric polydisk of radius
$\beta_0R_0$, $\beta_0<1$. Cauchy's estimate gives
\[
 u(p)=\sum_{\alpha}u_\alpha p^\alpha,\qquad
 R_0^{|\alpha|}|u_\alpha|\le C .
\]
Truncation at degree $m$ and rounding the scaled coefficients to
mesh $h$ cost in $C^1$ at most
\[
 C\sum_{j>m}(j+1)^2\beta_0^{j-1}
       +Ch\sum_{j\ge0}(j+1)^2\beta_0^{j-1}\le C'h
\]
for $m=\lceil C_1\log(e/h)\rceil$ and large $C_1$. Returning to
the fixed scale changes only constants. With $O(m^2)$ coefficients
and $\le C/h$ choices each, the logarithmic cost is $\le C\log^3(e/h)$.

\paragraph{The records.}
Take an ordered maximal $\tau$-separated set $(p_i)_{i=1}^{N_0}$
on the core cut at $c_0a/2$, in the complete surface distance.
The disjoint $\tau/2$ balls lie in the core cut at $c_0a/4$.
By curvature comparison each has area $\ge c\tau^2$, so \eqref{G:area} gives
\[
 N_0\le C/d,\qquad
 \max_i\#\{j:d_S(p_i,p_j)<5\tau\}\le d_{\max}
\]
for fixed $d_{\max}$. Record frames to accuracy $h$, rounded Taylor
coefficients and neighboring indices.

For an $h$-net of frames, combine a base net in the ball of radius
$C\log(e/d)$ with a rotation net transported over each base patch.
By volume comparison,
\[
 \#\{\text{frames in the net}\}\le (C/(dh))^C .
\]
In a left invariant frame metric an $O(h)$ change costs $O(h)$ in
local $C^2$ coordinates. Thus $N_0\le C/d$ centers give at most
\[
 \left[(C/(dh))^C (1+N_0)^{d_{\max}}\exp\{C\log^3(e/h)\}\right]^{N_0}
\]
records, with ordered entries and neighbor lists padded by blanks.
Summing in $N_0$ gives a logarithm bounded by
\begin{equation}\label{G:records}
              C d^{-1}\big(\log(e/d)+\log^3(e/h)\big).
\end{equation}

Use a common frame net in a ball of radius $C\log(2en)$ for
the entire interval $I_n$. Since $1/d\le2n$, the same bound
holds with $1/d$ replaced by $n$ after increasing $C$.

\paragraph{Matching local sheets.}
Suppose $S,\widetilde S$ have equal records with centers $p_i,\tilde p_i$.
In the first frame the two graphs differ by $O(h)$ in $C^1$ on a
smaller common disk. For $d_S(p,p_i)<2\tau$ evaluate the second
graph's defining function at $\exp_p(s\nu)$ to obtain $G(p,s)$. Then
\[
 \|G(\cdot,0)\|_{C^1}\le Ch,\qquad |\partial_sG|\ge1/2
\]
on a fixed short segment by the slope and curvature bounds.
Implicit differentiation at the unique short root gives
\[
 G(p,s(p))=0,\qquad ds=-d_pG/\partial_sG,\qquad
 \|s\|_{C^1}\le Ch .
\]
For small $h$ the intersection lies within intrinsic distance
$4\tau$ of $\tilde p_i$ by metric comparison. On an overlap
the neighbor lists put both candidates $z_i,z_j$ in a common patch,
\[
 d_S(p_i,p_j)<4\tau
 \ \Longrightarrow\ d_{\widetilde S}(\tilde p_i,\tilde p_j)<5\tau
 \ \Longrightarrow\ z_i,z_j\in B_{\widetilde S}(\tilde p_i,9\tau).
\]
Uniqueness gives $z_i=z_j$ on this larger patch. Maximality of
the net covers the enlarged core.

Orient the collar equation $\mathcal H$ for $u=t/y$ by increasing $t$.
The scaled cylinder and graph converge to a plane with unit normal
$y\partial_t$. For two small graphs $u,\tilde u$ use
\[
 D\mathcal H\longrightarrow\Delta_{\HH^2}-2,\qquad
 L_*=\int_0^1D\mathcal H(\tilde u+s(u-\tilde u))\,ds .
\]
For small $c_0$, $L_*$ is uniformly elliptic in scaled coordinates and $L_*1\le-1$.

\paragraph{Matching across a change of trace.}
Take $h=\eta$, $\Delta_{\rm tr}\le\eta$. The scaled $C^3$ displacement
on the enlarged core is $O(\eta)$, so the segment estimate persists.
For $\tilde\gamma=\gamma+b$, $\tilde a_0=\tilde d|\tilde\gamma'|$,
\[
 \left|\frac{\tilde a_0}{a_0}-1\right|
  +|\tilde{\mathbf n}-\mathbf n|
 \le C\big(|\tilde d/d-1|+|\partial_q b|/a_0\big)\le C\eta .
\]
Both collars extend past the cut. For the matched point $(\tilde w,\tilde y)$,
\[
 |\tilde w-\tilde\gamma(\theta)-\xi(\theta,y)\tilde{\mathbf n}(\theta)|
 +|\tilde y-y|\le C\eta y+|b|\le C'\eta y .
\]
Separation localizes the foot $\tilde\theta$. Since $|k_{\tilde\gamma}\tilde\xi|<1/2$,
normal coordinates and the slope bounds give
\[
 \frac{|\tilde\theta-\theta|_\T}{d}
 +\frac{|\tilde\xi(\tilde\theta,\tilde y)-\xi(\theta,y)|}{y}\le C\eta
 \quad\Longrightarrow\quad
 |u(\theta,y)-\tilde u(\theta,y)|=\frac{|\xi-\tilde\xi|}y\le C'\eta .
\]
Let $\widetilde{\mathcal H}$ be the second cylinder equation.
After subtracting horizontal centers, the scaled cylinder jets
through order three, including the normal change, differ by $O(\eta)$.
Thus
\[
 L_*(u-\tilde u)
 =(\widetilde{\mathcal H}-\mathcal H)(\tilde u)=O(\eta),
 \qquad |u|+|\tilde u|\le C\rho .
\]
The maximum principle gives
\[
 \sup_{\epsilon\le\rho\le\rho_0}|u-\tilde u|\le C(\eta+\epsilon)
 \quad\Longrightarrow\quad |u-\tilde u|\le C\min(\eta,\rho).
\]
Where $\chi_\infty=1$, the scaled distance at common $(\theta,y)$ is
\[
 |u\mathbf n-\tilde u\tilde{\mathbf n}|
 \le |u-\tilde u|+|\tilde u|\,|\mathbf n-\tilde{\mathbf n}|
 \le C\min(\eta,\rho).
\]
Transversality gives the same bound for the displaced normal
segment. On the transition band $|(1-\chi_\infty)b|/y\le C\eta$.
The displacement has differential $O(\eta)$ in scaled charts.
Uniqueness on overlaps thus gives a local diffeomorphism
\[
 X_{b,w}:S\longrightarrow\widetilde S,\qquad
 y\circ X_{b,w}\asymp y\quad\text{on the end}.
\]
Properness and simple connectivity of the target make $X_{b,w}$ a
diffeomorphism. Transverse intersection gives uniform $C_b^4$ bounds.
For orders up to three use
\[
 \left(\int_0^1D_wM(b,sw)\,ds\right)w=-M(b,0).
\]
Smooth dependence on $b$ gives $O(\eta)$ in scaled $C^{1,\beta}$
for the source. On the remote collar $X_{b,0}$ is $O(\rho)$ from
its vertical tangent plane in scaled $C^{3,\beta}$, so
\[
 \|M(b,0)\|_{C^{1,\beta}}\le C\min(\eta,\rho)
\]
there. Interior Schauder estimates preserve both bounds for $w$.
Using \eqref{G:area}, $dA\le C\,dq\,d\rho/\rho^2$ on the collar
and $\int dq=2\pi/d$ gives
\[
 \|w\|_{H^3}^2
 \le Cn\eta^2+Cn\int_0^{\rho_0}\min(\eta,\rho)^2\frac{d\rho}{\rho^2}
 \le C'n\eta ,
\]
which proves \eqref{H:match}.
\qed

\subsection{Proof of Lemma~\ref{H:spec}}\proofdestination{H:spec}
\noindent Since $2-|A|^2\ge1$ outside $K$ and is bounded below on $K$,
the spectral theorem gives, for $u\in E$,
\[
 \|\nabla u\|_2^2+\|u\|_2^2-C\int_K u^2
        \le Q[u]\le\tfrac12\|u\|_2^2 .
\]
Thus $\|u\|_2^2\le C\int_K u^2$ and $\|\nabla u\|_2^2\le C\|u\|_2^2$.
A maximal intrinsic $\delta$-net of $K$ as in Section~\ref{G:coding}
gives $O_\delta(n)$ balls $B_i$ with bounded overlap for fixed dilates.
By Poincar\'e,
\[
 \int_{B_i}u=0\ \text{for all }i
 \quad\Longrightarrow\quad
 \|u\|_2^2\le C\int_K u^2\le C\delta^2\|\nabla u\|_2^2
                       \le C'\delta^2\|u\|_2^2 .
\]
Take $C'\delta^2<1$. The ball integrals separate $E$, giving
$\dim E\le Cn$.

At a degenerate disk, core mass, \eqref{G:area} and elliptic estimates give
\[
 \sup_K\phi\ge c/\sqrt n,\qquad \|\phi\|_{H^k}\le C_k .
\]
Use a similar net on $K^+$, enlarging once more for the disjoint
balls. Connectedness gives chains of $\le Cn$ overlapping balls.
Harnack on fixed dilates yields
\[
 \inf_{K^+}\phi\ge e^{-Cn}\sup_K\phi\ge e^{-C_1 n}.
\]
For $v=u/\phi$ the ground state identity on compact tests and
density in $H^1$ give
\[
 \int_{K^+}|\nabla v|^2\le e^{Cn}\int_{K^+}\phi^2|\nabla v|^2
 \le e^{Cn}Q[u].
\]
Let $v_i$ be the mean of $v$ on $B_i$ in the net of $K$ and impose
$v_1=0$. Fixed dilates lie in $K^+$ by separation of cuts.
For consecutive balls, Poincar\'e on a common dilate gives
\[
 |v_i-v_j|^2\le C\int_{4B_i}|\nabla v|^2 .
\]
Cauchy--Schwarz along a simple chain and bounded overlap give
\[
 |v_j|^2\le Cn\int_{K^+}|\nabla v|^2,\qquad
 \int_K v^2\le Cn^2\int_{K^+}|\nabla v|^2 .
\]
A spectral subspace below $e^{-C'n}$ of dimension at least two
would contain a nonzero $u$ satisfying this one constraint. Since
$\|\phi\|_\infty\le C$, the mass estimate gives
\[
 \|u\|_2^2\le C\int_K v^2
 \le Cn^2 e^{Cn}Q[u]\le Cn^2e^{(C-C')n}\|u\|_2^2 .
\]
This is impossible for large $C'$. For $u\perp\phi$ the resulting
$L^2$ gap and $\|\nabla u\|_2^2\le Q[u]+C\|u\|_2^2$ give the
$H^1$ bound.
\qed

\subsection{Proof of Lemma~\ref{H:map}}\label{H:graphs}\proofdestination{H:map}
\noindent In \eqref{H:graph} use the trace norm of Section~\ref{H:result}.
The metric $y^{-2}(|du|^2+dy^2)$ is independent of horizontal position.
Denote by $\partial_*$ derivatives on a ball scaled by its central
height $y_*$. For $1\le j\le4$,
\[
 y_*^{-1}|\partial_*^j(\chi_\infty b)|\le C\|b\|_* .
\]
Indeed $y_*\asymp a_0$ on the transition band and
$|\partial_*^j q|\le Cy_*/a_0$ farther out by Section~\ref{G:coding}.

Normal exponentiation and the area density are analytic on a common
complex ball with denominators bounded away from zero. Locally
\[
 M(b,w)=\sum_{i,j} a^{ij}(b,w,\nabla w)\nabla_{ij} w
                    +a^0(b,w,\nabla w),
\]
with $b$ entering through the scaled jets above. One spatial
derivative of the coefficients gives
\[
 D_wM(b,w)-Q=\sum_{j=0}^2 c_j\nabla^j,\qquad
 \sum_{j=0}^2\|c_j\|_{C_b^1}\le C(\|b\|_*+\|w\|_{C_b^3}).
\]
For the expansion about $w_0$, bounded geometry gives
\[
 \|uv\|_{H^1}\le C\|u\|_{H^2}\|v\|_{H^1},\qquad
 \|uv\|_{H^2}\le C\|u\|_{H^2}\|v\|_{H^2}
\]
by $H^2\subset L^\infty$, $H^1\subset L^4$. Sum one factor from
$v$ in squared local norms and bound the others uniformly on each
chart. With bounded overlap, for $j\ge1$ this gives
\[
 \|D_w^jM(b,w_0)[v,\ldots,v]\|_{H^1}
 \le j!\,C^{j+1}\|v\|_{H^3}^{j}
\]
uniformly for small complex $b$, independently of $\|w_0\|_{H^3}$.

At a remote collar center $(\theta_*,y_*)$ take reference arclength
$\ell$, $\ell_*=\ell(\theta_*)$ and $\rho_*=y_*/a_0(\theta_*)$.
After centering and scaling, the parametrization at $w_0$ is
\[
        (s\,\partial_\ell(\gamma+b)(\theta_*),\,v)+O(\rho_*)
        \quad\text{in }C^3,\qquad
        s=(\ell-\ell_*)/y_*,\quad v=y/y_* .
\]
Taylor expansion extends this to complex $b$. The leading vertical
plane remains minimal by analyticity, so in scaled charts
\[
 \|M(b,w_0)\|_{C^1}\le C\rho_* .
\]
Truncation gives analyticity in $H^1$. For $\|\dot b\|_*\le1$,
Cauchy's estimate on a smaller ball gives
\[
 \|D_bM(b,w_0)[\dot b]\|_{H^1}^2
 \le C\Area(K^+)+C\int_0^{2\pi/d}\int_0^{\rho_0}
               \rho^2\,\frac{d\rho\,dq}{\rho^2}\le C'n .
\]
Taking $w_0=0$ and integrating from $b=0$ gives the bound
on $M(b,0)$.
\qed

\subsection{Proof of Lemma~\ref{H:pairings}}\proofdestination{H:pairings}
\noindent For the graph $X_{b,w}:S\to S'$ with target normal $\nu'$,
\[
 (Tv)\circ X_{b,w}
 =\langle D_wX_{b,w}[v],\nu'\circ X_{b,w}\rangle .
\]
Transversality bounds the modulus of the multiplier above and below.
The $C^6$ trace bounds and implicit differentiation control four
scaled derivatives. Metric and volume comparison give
\[
 \|T\|_{H^k(S)\to H^k(S')}+\|T^{-1}\|_{H^k(S')\to H^k(S)}
 \le C\qquad(k=0,1,3).
\]
Second variation gives \eqref{H:tr}. Take
$v_j\in C_c^\infty$ tending to $v$ in $H^3$. Over $S'$ the normal
graph for $w+sv_j$ has speed $a_j=Tv_j$, acceleration $b_j$ and area density $J$.
Thus
\[
 \langle v_j,D_w^2M[v_j,v_j]\rangle
 =\int_{S'}D^3J(0,0)[(a_j,\nabla a_j)^{\otimes3}]\,dA_{S'}
       +3Q_{S'}(a_j,b_j).
\]
In local normal coordinates over $S'$ write the varying immersion
as $(\Psi_s,\tau_s)$ with $\Psi_0=\id$. Twice differentiating the
height $\tau_s\circ\Psi_s^{-1}$ gives
\[
 b_j=\ddot\tau_0-2\,da_j(\dot\Psi_0),\qquad
 \|b_j\|_{H^1}\le C\|v_j\|_{H^3}^2 .
\]
Indeed $\dot\Psi_0$ and $\ddot\tau_0$ are linear and quadratic in
$v_j\circ X_{b,w}^{-1}$ with bounded $C^1$ coefficients.
If $Tv=\alpha\phi_{S'}$,
\[
 |Q_{S'}(a_j,b_j)|
 =|Q_{S'}(a_j-\alpha\phi_{S'},b_j)|
 \le C\|a_j-\alpha\phi_{S'}\|_{H^1}\|b_j\|_{H^1}\to0 .
\]
The integral tends to $\alpha^3\mathcal C(S')$ by \eqref{G:third}
and $H^3$ convergence.

For the remaining identity take $\alpha=1$ by linearity and
$v=T^{-1}\phi_{S'}$. Write $W_0,W$ for
the normal speeds of $\dot b$ and its target foot lift.
By first variation on compact tests and Lemma~\ref{H:map},
\[
 D_bM[\dot b]=-T^*L_{S'}W_0,\qquad
 L_{S'}W_0\in L^2
\]
since $T^*$ is invertible on $L^2$. Thus
\[
 \langle v,D_bM[\dot b]\rangle=-\int_{S'}\phi_{S'}L_{S'}W_0\,dA_{S'} .
\]
By \eqref{H:match} and \eqref{G:tube} the horizontal error at
$\gamma(\theta)+b(\theta)$ is $O(a_0\rho^2)$. Write
$\tilde\theta$ for the target foot parameter. For a smooth
variation with $\|\dot b\|_*\le1$, on the remote collar,
\[
 |\tilde\theta-\theta|_\T\le Cd\rho^2,\qquad
 |W_0-W|\le\frac{|\dot b(\tilde\theta)-\dot b(\theta)|}{y'}
          \le C\rho ,
\]
where $y'\asymp y$ is target height. Including the transition band,
\[
 \int_{\rm collar}|W_0-W|^2\,dA\le C\int dq\,d\rho<\infty .
\]
At the target Lemma~\ref{H:map} gives $L_{S'}W\in L^2$, hence
$W_0-W\in H^2$ by elliptic regularity.

For $Y$ from Section~\ref{G:charts} take $\int\chi_0\phi_{S'}=1$.
The lifts agree near infinity, so $Y-W$ is bounded and
\[
 L_{S'}(Y-W)=q_{S'}(\dot b)\chi_0-L_{S'}W\in L^2.
\]
Hence $Y-W\in H^2$ by \eqref{G:bounded}. Pairing both
differences against the kernel after applying $L_{S'}$ yields
\[
 \int_{S'}\phi_{S'}L_{S'}W_0\,dA
 =\int_{S'}\phi_{S'}L_{S'}W\,dA=q_{S'}(\dot b).
\]
The pairing extends by $C^6$ approximation using Lemma~\ref{H:map}
and \eqref{G:mu}.
\qed

\subsection{Proof of Lemma~\ref{G:variations}}\label{H:frame}\proofdestination{G:variations}
\noindent Write $F=F_1$ in \eqref{H:scalar}. At any degenerate center
$r>r_{\rm in}$, so $r\in I_n$ for large dyadic $n$.

At zero the linearization of \eqref{H:scalar} and its inverse are
\begin{align*}
 J_0(v,c)&=(Qv+c\phi,\langle v,\phi\rangle),\\
 J_0^{-1}(u,t)&=
  \big(t\phi+Q_{\phi^\perp}^{-1}(u-\langle u,\phi\rangle\phi),
                          \langle u,\phi\rangle\big).
\end{align*}
Lemma~\ref{H:spec} and elliptic regularity give
$\|J_0^{-1}\|_{H^1\times\R\to H^3\times\R}\le A_n=e^{Cn}$. Put
\[
 G(w,F)=(w,F)-J_0^{-1}\big(M(b,w)+F\phi,\langle w,\phi\rangle-z\big).
\]
By Lemma~\ref{H:map} the first two derivatives of the residual
have a polynomial bound $B_n\ge1$. For $R_*=c/(A_nB_n)$ and
$\|b\|_*+|z|\le R_*^2$,
\[
 \|G(0)\|\le A_nB_nR_*^2=cR_*,\qquad
 \sup_{\|(w,F)\|\le R_*}\|DG(w,F)\|\le A_nB_n(R_*+R_*^2)\le2c .
\]
Taking $c<1/4$ gives contraction also in the complexification.
On the ball $\|b\|_*+|z|\le R_*^2/2$, Cauchy estimates give
\[
 R_*^2\ge e^{-P(n)},\qquad
 \|D_{(b,z)}^k(w,F)\|\le C_k R_*^{1-2k}\le e^{P_k(n)}
 \qquad(k\ge1).
\]
Here $P_k$ is a polynomial for each fixed $k$.

At zero,
\[
 Qw_z+F_z\phi=0,\quad \langle w_z,\phi\rangle=1
 \quad\Longrightarrow\quad F_z=0,\quad w_z=\phi .
\]
Differentiate again in $z$ and once in $b$ at the base.
Lemma~\ref{H:pairings} gives
\[
 F_{zz}=-\langle\phi,D_w^2M[\phi,\phi]\rangle=-\mathcal C(S),
 \qquad
 D_bF[V]=-\langle\phi,D_bM[V]\rangle=q_S(V).
\]
This proves \eqref{H:jet}.

\paragraph{The radial variation.}
Take $V_0(\theta)=re^{i\theta}f'(re^{i\theta})$ and let $W$
be the normal component of its cutoff lift in \eqref{H:graph}.
By the collar slopes and the plane comparison for $D_bM$,
\[
 W=\frac{1+O(\rho^2)}{d\rho}\ \text{on the remote collar},
 \qquad \sup_S |LW|\le C n^C .
\]
Choose $\Lambda=C_1n^{C_2}\ge1+\sup |LW|$ large enough that $\{W>\Lambda\}$
lies in this collar.
Convexity and $2-|A|^2\ge1$ give, in distributions,
\[
 W_+=(W-\Lambda)_+,\qquad
 LW_+\ge\one_{\{W>\Lambda\}}\big(LW+\Lambda(2-|A|^2)\big)
                       \ge\one_{\{W>\Lambda\}} .
\]
For integration by parts we use
\begin{equation}\label{H:phidec}
        \sum_{j=0}^3|\nabla^j\phi|\le C\rho^{3/2}.
\end{equation}
The scaled plane comparison and the bounds on $a_0$ give
\[
 \rho^{-\alpha}L\rho^\alpha=\alpha(\alpha-1)-2+O(\rho).
\]
Comparison with $\alpha=3/2$ gives on $\epsilon\le\rho\le\rho_0$
\[
 \phi\le C\rho^{3/2}+\sup_{\rho=\epsilon}\phi,\qquad
 \sup_{\rho=\epsilon}\phi\to0\quad\text{since }\phi\in H^3 .
\]
Interior estimates give the derivatives. Since $W-W_+=\Lambda$ sufficiently
far out, the boundary term in Green's formula at $\rho=\epsilon$ is at most
\[
 \Lambda\operatorname{length}\{\rho=\epsilon\}
                  \sup_{\rho=\epsilon}|\nabla\phi|
 \le C\Lambda n\epsilon^{1/2}\longrightarrow0 .
\]
Convex approximation makes $LW_+$ a positive measure. Its pairing
with $\phi$ converges since near infinity
\[
 LW_+=LW+\Lambda(2-|A|^2),\qquad
 \phi\,dA\le C\rho^{-1/2}\,dq\,d\rho .
\]
For large $C_3$ take a scaled ball $B$ at $\rho=cn^{-C_3}$ in
$\{W>\Lambda\}$. A Harnack chain reaches $K$ in $O(\log n)$ steps.
Lemmas~\ref{H:pairings} and~\ref{H:spec} give
\[
 q_S(V_0)=\int_S\phi LW\,dA
  =\langle LW_+,\phi\rangle
  \ge\int_B\phi\,dA\ge e^{-P(n)} .
\]

\paragraph{Tangential analyticity.}
Put $U=\xi/y$. For fixed small $\rho$ the functions $U,\phi$
extend in $q$ to a common strip $|\Im q|<\delta$, with
\begin{equation}\label{H:strip}
          |U|\le C\rho,\qquad |\phi|\le C\rho^{3/2}
\end{equation}
also for two scaled derivatives on a smaller strip.

Use $C_b^{k,\beta}$, $0<\beta<1$, on scaled balls of radius $c\rho$
in $(q,\rho)$ and half-balls at $\rho=\rho_0$.
The cylinder metric is uniformly analytic in $q$ since
\[
 d\ell=a_0\,dq,\qquad
 \frac{dy}{y}=\frac{d\rho}{\rho}+(\partial_q\log a_0)dq,\qquad
 1-k_\gamma yU=1-(a_0k_\gamma)\rho U .
\]
Distortion on the local disks of Section~\ref{G:coding} gives
bounded analytic extensions of $\partial_q\log a_0$, the unit
tangent and $a_0 k_\gamma$ to a common strip. For the scale use
\[
 a_0(\theta)=d\sqrt{\gamma'(\theta)\overline{\gamma'(\bar\theta)}} ,
\]
with positive branch on the real axis. The local ratio to the
central value stays close to one. Thus the mean curvature operator
is uniformly analytic in the scaled jets of $U$.

Pull back the cylinder equation $\mathcal H$ of
Appendix~\ref{G:coding} by
\[
 \Phi_\tau(q,\rho)=(q+\tau\alpha(\rho),\rho),
 \qquad \alpha=1\ \text{near }0,\qquad \alpha=0\ \text{near }\rho_0 .
\]
For real $\tau$ and $v$ with zero top data set
\[
 H(\tau,v)=\mathcal H\big((U+v)\circ\Phi_\tau^{-1}\big)\circ\Phi_\tau,
 \qquad D_v H(0,0)[v]=L(cv).
\]
Here $c=1+O(\rho^2)$ is the normal component of the unit horizontal
graph velocity. As in Appendix~\ref{G:coding}, the chain rule gives
analytic dependence on $\tau,v$. For $\sigma=0,1,3/2$ the map
\[
 L:\rho^\sigma C_b^{2,\beta}\longrightarrow
                     \rho^\sigma C_b^{0,\beta}
\]
with zero top data has uniformly bounded inverse. For small
$\delta'>0$ the indicial estimate gives
\[
 \rho^{-\sigma}L\rho^\sigma\le-\tfrac12,\qquad
 \rho^{-\sigma}L\rho^{\sigma-\delta'}\le-\tfrac12\rho^{-\delta'} .
\]
For $Lv=f$ with zero data at both cuts the maximum principle gives
\[
 \|\rho^{-\sigma}v\|_\infty\le2\|\rho^{-\sigma}f\|_\infty .
\]
Exhaust by Dirichlet problems using scaled Schauder estimates off
the lower cut. Comparison with $\epsilon\rho^{-\delta'}$ as
$\epsilon\downarrow0$ gives uniqueness for bounded conjugated solutions.

The complex-shifted cylinder residual and $U$ are $O(\rho)$ in
scaled norms. Since $\alpha'$ has support in a fixed band and
$H(0,0)=0$, Cauchy's estimate gives
\[
 \|\rho^{-1}H(\tau,0)\|_{C_b^{0,\beta}}\le C|\tau|.
\]
The analytic implicit function theorem gives a common radius with
weights $1,\rho$. Real translations are continuous at zero in the
unweighted norm by truncation and the $O(\rho)$ tail. Unweighted
uniqueness therefore gives
\[
 v(\tau)(q,\rho)=U(q+\tau\alpha(\rho),\rho)-U(q,\rho)
\]
for both solutions. The germs agree on overlaps, giving the common strip.

On the translated graph pull back $L\phi=0$ with unchanged top data.
For the pulled-back operator $L_\tau$, scaled Schauder estimates
and analyticity give
\[
 \|L_\tau-L\|_{\rho^{3/2}C_b^{2,\beta}\to\rho^{3/2}C_b^{0,\beta}}
 \le C|\tau|.
\]
Using the inverse with zero top data and \eqref{H:phidec} gives
\[
 \phi_\tau=\phi-L_\tau^{-1}(L_\tau-L)\phi,\qquad
 \|\rho^{-3/2}(\phi_\tau-\phi)\|_{C_b^{2,\beta}}\le C|\tau|.
\]
Uniqueness identifies real translates, proving \eqref{H:strip}.
Cauchy's estimate preserves
both powers under ordinary $q$ derivatives. At fixed $y$,
\[
 \partial_\ell\xi
 =\rho\big(\partial_q U-(\partial_q\log a_0)\rho\partial_\rho U\big)
 =O(\rho^2).
\]

\paragraph{An infinitesimal solution of the Gauss equation.}
Put $\lambda^2=|A|^2/2$. We construct an ideal velocity $V_1$
analytic on $|\Im\theta|<c d$ and bounded there by $e^{P(n)}$,
and $a_1\in\R$ such that
\begin{equation}\label{H:col}
 \begin{split}
 D_b F[V_1]&=0,\\
 D_b F_z[V_1]+a_1 F_{zz}
           &=4\int_S(1+\lambda^2)\phi^3\,dA,\qquad
                       |a_1|\le e^{P(n)} .
 \end{split}
\end{equation}
Prescribe $\dot g=-2\phi g$, $\dot A=0$ for the metric and covariant
second form. For $(e^{2v}g,A)$, conformal invariance preserves the
trace-free Codazzi equation. The Gauss equation is
\[
 -\Delta_g v+e^{2v}-1+\lambda^2(e^{-2v}-1)=0 ,
\]
whose linearization on $-\phi$ vanishes by $L\phi=0$.

For the adapted hyperboloid frame $E_S=(X_S,e_1,e_2,\nu)$ put
$\omega=E_S^{-1}dE_S$. Let $\alpha_i$ be the coframe,
$h_i=A(e_i,\cdot)$ and $\Omega_{ij}=\langle e_i,\nabla e_j\rangle$.
Under $g_u=e^{-2u\phi}g$ the conformal connection formula gives
\[
 \dot\alpha_i=-\phi\alpha_i,\qquad \dot h_i=\phi h_i,\qquad
 \dot\Omega_{ij}=(e_i\phi)\alpha_j-(e_j\phi)\alpha_i .
\]
Thus $|\dot\omega|\le C(|\phi|(1+|A|)+|\nabla\phi|)$.
For $D=\dot E_S E_S^{-1}$ the linearized structure
equations give
\[
             dD=E_S\dot\omega E_S^{-1},
             \qquad d(E_S\dot\omega E_S^{-1})=0 .
\]
The right side is invariant under tangent frame changes independent
of $u$. Since $S$ is simply connected, integrate from a core point
where $D=0$. The varied frame equations
\[
 \dot E_S=DE_S,\qquad
 d\dot E_S=\dot E_S\omega+E_S\dot\omega
\]
realize the prescribed $\dot g,\dot A$ by $\dot X_S=DX_S$.
Core paths of length $\le Cn$ in a fixed enlargement stay within
$O(\log n)$ of the ambient origin. Hence $|D|\le n^C$ there.

On the end use exterior two-vectors. The hyperboloid position in
coordinates $(w,y)$ is
\[
 X_S=\left((1+|w|^2+y^2)/(2y),\ w/y,\ (|w|^2+y^2-1)/(2y)\right).
\]
For the standard basis $\mathbf e_i$ of the horizontal plane,
\[
 y\partial_{w_i}X_S=(w_i,\mathbf e_i,w_i),\qquad
 X_S+y\partial_yX_S=(y,0,y).
\]
Thus every two-row minor of this frame is $O(n^C/\rho)$.
The adapted frame differs by a bounded rotation, continued using
\eqref{H:strip} and orthonormalization with bilinear products.
Polynomial bounds for $\gamma,a_0,a_0^{-1}$ on a smaller strip give
\[
 \|\operatorname{Ad}_{E_S}\|\le Cn^C/\rho,\qquad
 |\partial_\rho D|+|\partial_q D|
 \le Cn^C\rho^{-2}\rho^{3/2}\le Cn^C\rho^{-1/2}.
\]
First integrate the analytic $q$-entry from a real point on a
fixed collar cut, then the $\rho$-entry down the collar. Closedness
persists by analyticity, and uniformly on the strip,
\[
 D_\infty(q)=\lim_{\rho\downarrow0}D(q,\rho),\qquad
 |D_\infty(q)-D(q,\rho)|\le Cn^C\int_0^\rho s^{-1/2}\,ds
 \le C'n^C\rho^{1/2}.
\]
Thus $D_\infty$ is analytic. Let $V_1$ be its infinitesimal M\"obius
action at $\gamma(\theta)$.

For $0<\rho'<\rho$ at fixed $q$, \eqref{G:tube} and the half-space
distance formula bound the distance by $\log(\rho/\rho')+C$.
The boost on exterior two-vectors has norm $\le C\rho/\rho'$, so
\[
 \big|\operatorname{Ad}_{E_S(q,\rho)^{-1}}
       (D-D_\infty)\big|
 \le C\int_0^\rho (\rho/\rho')(\rho')^{3/2}\frac{d\rho'}{\rho'}
 \le C\rho^{3/2}.
\]
At fixed $q$ the Killing field of $D_\infty(q)$ has components
\[
 V_{\rm hor}=V_1+O(n^C\rho^2),\qquad V_{\rm vert}=O(n^Cy)
\]
by the formulas for translations, rotations, dilations and special
conformal motions. The Euclidean normal has vertical component $O(\rho)$.
After subtracting the horizontal lift of $V_1$, the normal difference
$w_1$ satisfies
\[
 |w_1|\le C\rho^{3/2}+Cn^C(\rho^2/y+\rho)\le e^{P(n)}\rho .
\]
Since $\partial_\ell\xi=O(\rho^2)$, the estimate persists after
adding a tangential field of $\|\cdot\|_*$ norm $\le e^{P(n)}$ to the
lift, or adding a Killing motion and its ideal field to immersion
and lift. In each case $w_1\in L^2$ and the mean curvature variation
vanishes. For the adjusted velocity $V_1$,
\[
 Qw_1+D_bM[V_1]=0,\qquad
 \|w_1\|_{H^3}\le C\big(\|w_1\|_2+\|D_bM[V_1]\|_{H^1}\big)
                 \le e^{P(n)}
\]
by Lemma~\ref{H:map} and elliptic regularity. Plane comparison for
the source and Schauder estimates give the same collar decay through
three scaled derivatives. Thus in \eqref{H:scalar},
\[
 a_1=\langle w_1,\phi\rangle,\qquad
 D_bw[V_1]+a_1 w_z=w_1,\qquad D_bF[V_1]=0 .
\]
Along $(b,z)=(uV_1,ua_1)$ put $B_u=D_wM(b,w(b,z))$.
Differentiating $B_uw_z=-F_z\phi$ and using $Q\phi=0$ gives
\[
 \left.\frac d{du}\right|_0\langle B_u\phi,\phi\rangle
      =-D_b F_z[V_1]-a_1 F_{zz}.
\]
In the prescribed coordinates $g_u=e^{-2u\phi}g$ to first order.
The Dirichlet term is unchanged, while
\[
 \left.\frac d{du}\right|_0\big[(2-|A|_{g_u}^2)dA_{g_u}\big]
  =\left.\frac d{du}\right|_0
      (2e^{-2u\phi}-2\lambda^2 e^{2u\phi})dA_g
  =-4(1+\lambda^2)\phi\,dA_g .
\]

For a smooth cutoff $\beta$ take $h_\epsilon=\phi$ on the core and
on the collar set
\[
 h_\epsilon=\beta(\rho/\epsilon)\phi,\qquad
 \beta|_{[0,1]}=0,\qquad\beta|_{[2,\infty)}=1 .
\]
On the support of $h_\epsilon$ write $S_u$ for the varying graph
and $\psi_u\nu_u+Y_u$ for its test velocity, with $Y_u$ tangential.
Set $L_{S_u}=\Delta_{S_u}+|A_u|^2-2$ and $Q_{S_u}=-L_{S_u}$.
Write $H_u$ for signed trace curvature. By interior regularity the
normal factor times the area ratio is $1+O_\epsilon(u)$ in $C^1$.
Thus \eqref{H:scalar} gives
\[
 F(0)=\dot F(0)=0\quad\Longrightarrow\quad
 \|H_u\|_{C^1}=O_\epsilon(u^2).
\]
Differentiating the first variation along the test gives
\[
 \delta H_u=L_{S_u}\psi_u+Y_u(H_u),\qquad
 \langle B_u h_\epsilon,h_\epsilon\rangle
 =-\int_{S_u}\psi_u\delta H_u\,dA_u+O_\epsilon(u^2)
 = Q_{S_u}[\psi_u]+O_\epsilon(u^2).
\]
The two immersion velocities have the same normal component.
In the prescribed coordinates let $\Psi_u$ be the tangential
reparametrization, $Z=\dot\Psi_0$ and $c$ the derivative of the
normal factor. Then
\[
 \psi_u=(1+uc)\,h_\epsilon\circ\Psi_u+O_\epsilon(u^2),\qquad
 \Psi_0=\id,\quad
 k_\epsilon=\dot\psi_0=c h_\epsilon+Z(h_\epsilon).
\]
It follows that
\[
 \left.\frac d{du}\right|_0
    \langle B_u h_\epsilon,h_\epsilon\rangle
 =-4\int_S(1+\lambda^2)\phi h_\epsilon^2\,dA
       +2Q_S(h_\epsilon,k_\epsilon).
\]
A Killing field with bounded Lorentz coefficients has value and
covariant derivatives $O(n^C/\rho)$. The frame and lift equations
therefore bound $c,Z$ through one scaled derivative by $e^{P(n)}/\rho$.
Subtract $\phi$ in the first slot of $Q_S$. Only the band
$\epsilon\le\rho\le2\epsilon$ contributes to the pairing.
By \eqref{H:phidec},
\begin{align*}
 |Q_S(h_\epsilon-\phi,k_\epsilon)|
 &\le C\epsilon^{3/2}\,e^{P(n)}\epsilon^{1/2}\,\frac{Cn}{\epsilon}
 \le e^{P(n)}\epsilon ,\\
 \|h_\epsilon-\phi\|_{H^3}^2
 &\le Cn\int_0^{2\epsilon}\rho^3\frac{d\rho}{\rho^2}\le C'n\epsilon^2 .
\end{align*}
Pass to the limit by Lemma~\ref{H:map}. This proves \eqref{H:col}
also for the stated changes of ideal velocity.

\paragraph{Passage to Schwarzian coordinates.}\label{H:tests}
Fix the two-jet of $p(z)=f(rz)$. Put
$\mathcal P=\Sf p$, $X=(F_z,F)$ and $b_0=1+c_*d$ with $c_*$
small relative to \eqref{H:strip}. For the fundamental matrix $Y$
of $(p')^{-1/2},p(p')^{-1/2}$ in Section~\ref{G:charts},
the Wronskian is one and distortion on $b_0\overline\D$ gives
\[
 \|Y\|_\infty+\|Y^{-1}\|_\infty\le n^C,\qquad
 \inf |(p')^{-1/2}|\ge n^{-C}.
\]
For $\mathcal P+\delta\mathcal P$ write the perturbed matrix
as $Y Z$ with $Z(0)=\id$. Then
\[
 Z'=Y^{-1}\begin{pmatrix}0&0\\-\delta\mathcal P/2&0\end{pmatrix}YZ,
 \qquad
 \|Z-\id\|_\infty\le \exp(n^C\|\delta\mathcal P\|_\infty)-1
\]
by radial integration. For $\|\delta\mathcal P\|_\infty\le n^{-C'}$
with $C'$ large the denominator has modulus $\ge n^{-C}/2$.
Cauchy's estimates in $\|\cdot\|_*$ give polynomial bounds on
each fixed derivative of the representative. Thus
$\|D_{\mathcal P}X\|\le e^{P(n)}$ on $A_{b_0}$.

For $V=V_0,V_1$ take
\[
       B(\theta)=\Re\frac{V(\theta)}{e^{i\theta}p'(e^{i\theta})},
 \quad G(z)=B_0+2\sum_{j\ge1}B_j z^j,\quad
                        \dot p(z)=zp'(z)G(z),
\]
where $B_j$ are the Fourier coefficients. If $A_1$ is the
quotient in the real part, continue $B$ by
$(A_1(\theta)+\overline{A_1(\bar\theta)})/2$. By strip
analyticity and distortion, after decreasing $c_*$,
\[
 |B_j|\le e^{P(n)}e^{-cd|j|},\qquad
 \sup_{|z|\le1+8c_*d}|\dot p(z)|\le e^{P(n)} .
\]
Since $\Re G=B$ on $\T$, the boundary difference is tangential.
Fixing the two-jet subtracts a Killing motion, a polynomial in $p$
of degree $\le2$ with coefficients bounded by $e^{P(n)}$. Before
this subtraction put $U=\dot p\circ p^{-1}$. Then
\[
 \dot{\mathcal P}=(U'''\circ p)p'^2
          =p'^2\big((p')^{-1}\partial_z\big)^3\dot p,\qquad
 \|\dot{\mathcal P}\|_{A_{b_0}}\le e^{P(n)}
\]
by Cauchy's estimate and distortion. The columns of
$D_{\mathcal P}X$ have second entries $q_S(V_0),0$.
The first entry of the second column is
\[
 4\int_S(1+\lambda^2)\phi^3\,dA+a_1\mathcal C(S)
\]
by \eqref{H:col} with adjusted $a_1$ and $F_{zz}=-\mathcal C(S)$.
For $V_0$, $B=G=1$, so $\dot p(z)=zp'(z)$ gives
$v_0=\partial_x\mathcal P$. Taking $v_1$ as the second velocity
proves Lemma~\ref{G:variations}.
\qed

\subsection{Proof of Lemma~\ref{H:uniform}}\proofdestination{H:uniform}
\noindent The contraction and radial variation in
Appendix~\ref{H:frame} give the radius and derivative bounds
and \eqref{H:rad}. For the Schwarzian velocities of
Lemma~\ref{G:variations} put
$A_*=(D_{\mathcal P}X[v_0],D_{\mathcal P}X[v_1])$.
By \eqref{G:area} and the mass estimate in the proof of
Lemma~\ref{H:spec},
\[
 \int_S(1+\lambda^2)\phi^3\,dA
 \ge \Area(K)^{-1/2}\left(\int_K\phi^2\,dA\right)^{3/2}
 \ge cn^{-1/2}.
\]
Fix a polynomial $P_1$ with $\|A_*\|+|a_1|\le e^{P_1(n)}$.
Choose $P_0$ in \eqref{H:pre} so that
$e^{P_1(n)-P_0(n)}\le cn^{-1/2}$. By \eqref{H:rad} and
the column formula above,
\begin{align*}
 |\det A_*|&\ge q_S(V_0)\big(4cn^{-1/2}-e^{P_1(n)-P_0(n)}\big),\\
 \inf_{|u|=1}|u^tA_*|&\ge\frac{|\det A_*|}{\|A_*\|}\ge e^{-P(n)} .
\end{align*}

For each unit $u$ set $\ell=u^tD_{\mathcal P}X$ and use
\eqref{G:complex} and \eqref{G:infinity} with $g=1/f$.
Select $j$ maximizing $|\ell(v_j)|$ and take $U=\dot p\circ p^{-1}$
before the two-jet correction. Apply \eqref{G:outer} with
$V=U$, $\sigma=\rho_4$. On this circle
$|U(f(w))|+|1/f'(w)|\le e^{P(n)}$, whence
\[
 e^{-P(n)}\le|\ell_\C(v_j)|\le e^{P(n)}\sup_{|w|=\rho_4}|H(w)|.
\]
For $|z|\le b_0$ and $\rho_2\le|w|<1$ the quarter theorem gives
\[
 |w-rz|\ge rc_*d\quad\Longrightarrow\quad
 |f(w)-p(z)|\ge\tfrac14 rc_*d|f'(rz)|\ge c r_{\rm in}d^2 .
\]
Separate $|f(w)|>2\|p\|_\infty$ from its complement. Since
$\|p\|_\infty\le Cd^{-2}$, for some $c_1,c_2>0$,
\[
 |1-p(z)/f(w)|\ge c_1 d^4,\qquad
 \inf_{|\zeta-g(w)|\le c_2 d^6}|1-\zeta p(z)|\ge\tfrac12 c_1 d^4 .
\]
Using \eqref{G:infinity} and $\|\ell\|\le e^{P(n)}$, Cauchy's
estimates on these disks give \eqref{H:initial}.
\qed

\phantomsection

\end{document}